\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Translation symmetry breaking in a continuum gas of hard rhombic dodecahedra},pdfauthor={}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\allowdisplaybreaks
\title{Translation symmetry breaking in a gas of\\parallel hard rhombic dodecahedra}
\makeatletter
\newcommand{\proofcontents}{%
  \clearpage
  \begingroup\small
  \renewcommand*\l@section{\@dottedtocline{1}{0em}{2.4em}}%
  \tableofcontents
  \par\endgroup
  \clearpage}
\newcommand{\guide}[1]{\addtocontents{toc}{\protect\par\protect\addvspace{.65em}\noindent\textbf{#1}\protect\par\protect\nopagebreak}}
\makeatother
\date{Working draft, December 2026}
\author{}
\begin{document}
\maketitle

\begin{abstract}
We propose a proof of broken translation symmetry at high activity
for the three-dimensional gas of parallel hard rhombic dodecahedra.
The only interaction is exclusion. The argument predicts a small
rotation of the lattice of centers relative to the tiling, even
though the particles cannot rotate. We estimate the entropy of
displacements with prescribed neighbors, then compare integrals in
which the neighbors and even the number of particles can change.
The quantity we track is the cost of selecting a translation of
the crystal in a large periodic box.
\end{abstract}

\guide{The phase event and the replacement rule}
\section{The result and the finite-volume question}

Take the rhombic dodecahedron with vertices at the six signed
coordinate vectors and at $(\pm1/2,\pm1/2,\pm1/2)$. Its translates
with centers in the face-centered cubic lattice
\[
 \Lambda=\{v\in\mathbb Z^3:\textstyle\sum_i v_i\in2\mathbb Z\}
\]
tile space. Keep the orientation fixed and allow the centers to
move freely subject to disjoint interiors. In a bounded region,
given the exterior particles, the weight of $n$ allowed centers is
$z^n\,dX_1\cdots dX_n/n!$. We ask whether the resulting Gibbs
equations admit a solution whose intensity is periodic and nonconstant.

\begin{theorem}\label{thm:main}
There exist $t_0<\infty$ and $c,C>0$ with the following
property. At each activity $z=e^t$, $t\ge t_0$, there is a
Gibbs measure $\nu$ whose group of translation symmetries
is exactly $A\Lambda$. One may take
\[
 A=I+t^{-1}(S+\Theta),\qquad S=S^{\mathsf T},\quad
 \Theta=-\Theta^{\mathsf T}.
\]
The matrices can be chosen to satisfy
\[
 |S-I|\le C M/\sqrt t,\quad
 c M\le\min_i|\Theta e_i|\le|\Theta|\le C M ,
\]
where $M=(\log t)^{1/3}$.
Let $T$ have columns $(1,1,0)^{\mathsf T},(1,0,1)^{\mathsf T},
(0,1,1)^{\mathsf T}$, let $D$ be one half-open fundamental
cell of $A\Lambda$, and put $G_i=2\pi(AT)^{-\mathsf T}e_i$.
Writing $\xi$ for the counting measure of the centers, one has
\[
 \operatorname{Re}\mathbb E_\nu
       \int_D e^{iG_i\cdot x}\,d\xi(x)
 \ge 1-C t^{-2}-\exp\{-c(\log t)^{5/8}\},
                    \qquad i=1,2,3 .
\]
There is also an extremal Gibbs measure whose translation
symmetries are contained in $A\Lambda$.
\end{theorem}

In particular the translates of $\nu$ give uncountably many
Gibbs measures. The last assertion leaves open whether the extremal
measure itself has all the periods of $\nu$.

Richthammer \cite{Rich} proved translation invariance for a class of
planar gases including hard cores. In three dimensions Giuliani and
Theil \cite{GT} obtained positional order in an elastic lattice model
with dislocations. Here the lattice on which to estimate displacements
must itself be found in the gas.

\subsection{How much can it cost to choose a phase?}

Fix the activity. Let $A_\ell\to A$ be nonsingular matrices with
nonsingular limit, along a sequence of integers $\ell\to\infty$.
Write $P_\ell$ for the unmodified periodic gas on
$\mathbb T_\ell=\mathbb R^3/A_\ell\ell\Lambda$, with $n_\ell=\ell^3$
primitive cells and volume $V_\ell=2|\det A_\ell|n_\ell$.
The number of particles is random. Define
\[
 G_{\ell,d}=2\pi(A_\ell T)^{-\mathsf T}e_d,\qquad
 H_{\ell,d}(\xi)=\frac1{n_\ell}\sum_{x\in\xi}\cos(G_{\ell,d}\cdot x)
 \quad(1\le d\le3),\qquad H_{\ell,0}(\xi)=\frac{\#\xi}{n_\ell}.
\]
All three cosines have the same prescribed phase. Put
\[
 \mathcal E_\ell(\varepsilon)=
 \{H_{\ell,0}\le 1+\varepsilon,\ 
             \min_{1\le d\le3}H_{\ell,d}\ge1-\varepsilon\}.
\]

\begin{lemma}\label{lem:phase}
If $0<\varepsilon<1/5$ and
\begin{equation}\label{eq:phaseexpense}
       -\log P_\ell(\mathcal E_\ell(\varepsilon))=o(V_\ell),
\end{equation}
there is a Gibbs measure with group of periods $A\Lambda$ and
with the three cell bounds of Theorem~\ref{thm:main} with
right side $1-\varepsilon$. The extremal assertion holds as well.
\end{lemma}

\begin{proof}
Condition $P_\ell$ on $\mathcal E_\ell(\varepsilon)$ and extend
periodically to space. The law $\nu_\ell$ is invariant under
$A_\ell\Lambda$. Minimum separation bounds all local counts.
By vague compactness \cite{Kal} there is a weak subsequential
limit $\nu$, invariant under $A\Lambda$ by continuity of translation.

We give the local entropy argument, related to the variational
principle for point processes \cite{VP}. Let $\Gamma_Q$ resample
the gas in a fixed cube $Q$ given the exterior, and let $f$ be
continuous, local and bounded by one. Choose $q\ge c_{f,Q} V_\ell$
lattice translates on the torus so that the translated copies of
$Q$, its interaction neighborhood and the support of $f$ lie in
pairwise disjoint boxes. Under $P_\ell$, conditional on the
exterior of the union of the cubes, the fillings are independent.
The corresponding translates $Y_i$ of $f-\Gamma_Q f$ are centered
with conditional ranges of length at most two. Hoeffding's
inequality \cite{Hoeffding} and Jensen's inequality give, for every
$u\in\mathbb R$,
\[
 u q\,\nu_\ell(f-\Gamma_Q f)
 \le \log\mathbb E_{\nu_\ell} e^{u\sum_iY_i}
 \le \tfrac12 q u^2-\log P_\ell(\mathcal E_\ell(\varepsilon)).
\]
Divide by $q$, send $\ell$ to infinity and then $u$ to zero
from both sides. Thus $\nu_\ell(f-\Gamma_Q f)\to0$.

Take an exhaustion by cubes whose boundaries almost surely
contain no centers under $\nu$. This is possible by local finiteness
of the intensity. At each such configuration $\Gamma_Q f$ is
continuous. Indeed all contact equalities have measure zero in the
integrated positions, the particle count is bounded and the empty
filling has weight one. Dominated convergence gives the assertion.
Consequently $\nu\Gamma_Q=\nu$ on the exhaustion, since continuous
local functions determine the law. Consistency gives all the Gibbs
equations.

Choose a continuous compactly supported $\phi\ge0$ with
$\sum_{v\in\Lambda}\phi(x-Av)=1$ by dividing a bump positive
on the closed cell by its periodization. Put
$\phi_\ell(x)=\phi(A A_\ell^{-1}x)$. By lattice invariance,
\[
 \mathbb E_{\nu_\ell} H_{\ell,d}
  =\mathbb E_{\nu_\ell}\sum_{x\in\xi}
       \phi_\ell(x)\cos(G_{\ell,d}\cdot x),
\]
where the left uses the torus and the right its periodic extension,
and $G_{\ell,0}=0$. The tests on the right converge uniformly on
packings. Periodizing the limit gives the claimed cell bounds and
$\mathbb E_\nu \xi(D)\le1+\varepsilon$. A period $y$ of $\nu$
must preserve every nonzero Fourier coefficient of its intensity.
Thus $e^{iG_d\cdot y}=1$ for $d=1,2,3$, or $y\in A\Lambda$.

For the extremal assertion, disintegrate $\nu$ over its exterior
tail field \cite[Chapters~8--9]{Kal}. We recall the extremality argument of \cite[Chapter~7]{Georgii}. Almost every component is Gibbs
by the equations on the exhausting cubes, tested on a countable
determining family. For each such test $f$, the reverse martingale
theorem gives $\Gamma_Q f\to\mathbb E_\nu(f\mid\text{tail})$
as these cubes grow. Under almost every component the limits are
constant and equal its expectations of $f$. In a decomposition of
this component into two Gibbs laws with positive coefficients the
same limits hold under each by absolute continuity. Integration
and the Gibbs equations force both laws to agree on the determining
family. This proves extremality.

Let $C_b$ consist of $b^3$ adjacent fundamental cells arranged in a
cube in primitive coordinates. For a component $\rho$ write
\[
 F_{b,d}(\rho)=b^{-3}\mathbb E_\rho
       \sum_{x\in\xi\cap C_b}e^{iG_d\cdot x},
 \qquad G_0=0.
\]
The average over components of
$S_b=\sum_{d=1}^3\operatorname{Re} F_{b,d}-2F_{b,0}$
is at least $1-5\varepsilon>0$ for every $b$. Packing bounds $S_b$
uniformly, so some extremal component has $\limsup_b S_b>0$.
For this component $S_b\le |F_{b,d}|$ for each $d$, since
$|F_{b,k}|\le F_{b,0}$. If $y$ is a translation symmetry, then
\[
 (1-e^{iG_d\cdot y}) F_{b,d}=O_y(b^{-1})
\]
by counting points in a boundary strip. Thus $y\in A\Lambda$ also
for this component.
\end{proof}

\subsection{The argument for \eqref{eq:phaseexpense}}

We couple the periodic gas to a configuration obtained by a
sequence of local replacements. On a particular event in this
coupling, the final configuration has one center for each
label $v\in\Lambda/\ell\Lambda$, at
\[
       \theta+A_\ell v+t^{-1}u_v,\qquad \sum_v u_v=0 .
\]
Section~\ref{sec:endgame} combines three estimates.
\begin{enumerate}
\item The log probability of this event is $-o(V_\ell)$ at fixed
$t$. This is a comparison of pressures.
\item On the event, $\theta$ is uniform and independent of the
displacements, and $\sup_v\mathbb E|u_v|^2\le C$. In particular
the variance bound holds as $\ell\to\infty$.
\item Conditional even on the final positions on that event,
the expected number of centers lost or gained in undoing the
replacements is at most $n_\ell e^{-c(\log t)^{5/8}}$, counting
a move as a deletion and an insertion.
\end{enumerate}
The last estimate lets us read off the Fourier coefficients
of the original gas. The event concerns the output of the
replacements. The input may have defects of arbitrary topology.

\paragraph{Face and vertex contacts.}
In a small perturbation $X_v=v+t^{-1}y_v$ of a tiling, neighbors
across a face impose the linear inequalities
$b\cdot(y_{v+b}-y_v)\ge0$, $|b|=\sqrt2$. Adding $\Theta v$ to
$y_v$ leaves them unchanged for skew $\Theta$. But the two
particles at $v,v+2e_i$ meet at a vertex. A transverse displacement
can separate this pair. Section~\ref{sec:pure-skew} compares the
entropy lost to these vertex constraints with the increase of
volume per particle, quadratic in the angular displacement.
This competition accounts for the scale $(\log t)^{1/3}/t$ in
Theorem~\ref{thm:main}.

\paragraph{Long wavelengths.}
A small error on every bond can add up to an arbitrary drift.
For fixed neighbors the essential estimate is a Poincar\'e
inequality in the face increments. Sections~\ref{sec:contact}--%
\ref{sec:uniformcontact} prove it using the KLS inequality
\cite{contactKLS,BKL} and the argument for subgaussian log-concave
measures in \cite{contactLSI}. Lemma~\ref{lem:contactsemiconvex}
gives the extension needed for the small nonconvex terms generated
by the replacements. The displacement variance is then controlled
by summing $|k|^{-2}$, as in the infrared argument of
Fr\"ohlich, Simon and Spencer \cite{FSS}.

\paragraph{Changing the neighbors.}
Sections~\ref{sec:geometry}--\ref{sec:step} describe the replacement
and its reverse. The key comparison is between two interior
integrals with the \emph{same} exterior positions. To make it,
couple the positions in an annulus by optimal transport to those
of a second, regular crystal. Exchange the interiors and interpolate
in the annulus, leaving both far exteriors untouched
(Proposition~\ref{prop:exchange}). The remaining estimate is
a pressure bound with an affine exterior. Different regions may
favor different local rotations. Proposition~\ref{prop:pp}
bounds the resulting error. Failed attempts and the number of
possible defect locations enter the estimates in
Sections~\ref{sec:witness}--\ref{sec:auxcount}.

The construction runs twice. With fixed labels, removing large
increments produces small smooth interactions (Lemma~\ref{lem:cmp-aux}).
Allowing the number and neighbors of the particles to change
produces bounded measurable factors (Proposition~\ref{prop:cmp-physical}).
We expand each such factor into two nonnegative terms before the next
calculation with fixed labels. Section~\ref{sec:unblock} explains
how to handle a term whose support obstructs many smaller
replacements.

\paragraph{Why the two calculations can be iterated.}
Suppose that we have completed $j$ stages of replacements in
the gas. The density now includes small local functions
of the physical positions. These functions can be discontinuous.
Freeze the entire list. On each fixed graph first expand the
factors $1+U$ by recording which of the terms $U$ were selected.
The selected terms initially prevent any change of the positions
they read. They become eligible for removal once the scale of a
replacement is large enough to contain their support. Thus the
calculation on a fixed graph can use smooth estimates without
ever differentiating $U$. Section~\ref{sec:comparison} proves the
estimates at every auxiliary scale for this fixed input list.

We can now choose the reference periods for the next step in the
gas. We use the pressure with the frozen list, which can be recovered
by taking the auxiliary scale to infinity. The actual test on a
configuration uses only finitely many auxiliary steps. The estimate
in Section~\ref{sec:cmp-physical} then gives the bound on the new
physical factor, closing the induction. The argument needs no
prior choice of a maximizing rotation common to all scales.

\proofcontents

\section{The gas and the reference chambers}
\label{sec:setup}
We fix units by writing
\[
 \Lambda=\{x\in\mathbb Z^3:\textstyle\sum x_i\in2\mathbb Z\},
 \quad V=\{b\in\Lambda:|b|=\sqrt2\},\qquad
 P=\{x:|x_i|+|x_j|\le1\ (i<j)\}.
\]
The inequalities are precisely the Voronoi inequalities of the twelve
roots in $V$. The other nonzero lattice points have length at least
two, and $P$ lies in the unit ball. Indeed its vertices are the
signed coordinate vectors and $(\pm1/2,\pm1/2,\pm1/2)$.
Thus $P$ is a regular rhombic dodecahedron of volume two.
Particles are translates of $P$. Their interiors are required to be
disjoint, that is, a center difference cannot belong to the interior
of $2P$. In particular distinct centers have Euclidean distance at
least $\sqrt2$. There is no further interaction.

Write $z=e^t$. The finite volume weights are
$e^{tn}\prod_{i=1}^n dX_i/n!$ on legal configurations. In a
conditional law one imposes legality with the prescribed exterior
and counts only centers inside the region. We call a probability
measure on locally finite sets of centers Gibbs if its conditional
laws in bounded regions are these normalized laws.
Write $V_+$ for one choice of six roots, one from each opposite pair.
The norm on a matrix is the Frobenius norm. Identify a skew matrix
$\Theta$ with the vector $\omega$ for which
$\Theta x=\omega\times x$.

\paragraph{Displacements and neighbors.}
A chart labels a collection of centers by a subset of $\Lambda$.
It need only be defined locally. On the overlap of two such charts
we allow a common lattice translation of the labels. The labels
will be determined by the centers, as described in
Section~\ref{sec:geometry}. We measure displacements on the scale
$t^{-1}$, using the thermal coordinates
\[
    y_v=t(X_v-v),\qquad d_ey=y_{v+b}-y_v\quad(e=(v,v+b)).
\]
Only the differences are independent of the choice of origin.
We call $S+\Theta$ a reference gradient, with $S=S^{\mathsf T}$.
Its physical matrix is $I+(S+\Theta)/t$.
Two tolerances used below are
\[
      \delta=(\log t)^{-6},\qquad L=(\log t)^{1/4}.
\]
Throughout, the Huber cost of a scalar, vector or matrix $x$
means $\psi(x)=\min(|x|^2,|x|)$. When using Jensen's inequality
up to a constant we use the comparable convex function
$\sqrt{1+|x|^2}-1$.

We reserve $M=(\log t)^{1/3}$ for the larger scale of the
optimizing skew. A port in direction $b$ at $X$ is occupied if
there is a particle at $X+b+t^{-1}q$ with $|q|_\infty<\delta t$.
Such a particle is unique, and occupies the opposite port toward $X$.
This designation of edges is deterministic. Equality on the
boundary can be assigned to the unoccupied side. It has zero
Lebesgue measure.

\paragraph{Entropy conventions.}
For probabilities we write $H(\nu\mid\mu)=\int\log(d\nu/d\mu)\,d\nu$,
with value $+\infty$ if $\nu\not\ll\mu$. For a nonnegative
function $g$, $\operatorname{Ent}_\mu(g)=\int g\log g\,d\mu-
(\int g\,d\mu)\log\int g\,d\mu$. The variational identity used
below is the Gibbs formula \cite[Section~1.4]{DE}. If
$d\mu_f=e^f\,d\mu/Z$, then
\[
 \int f\,d\nu-H(\nu\mid\mu)=\log Z-H(\nu\mid\mu_f).
\]
It follows by substituting the density, first for bounded $f$,
then by truncation whenever the integrals exist. In particular
the left side is at most $\log Z$. With Lebesgue reference
measure its entropy term is the differential entropy
$-\int p\log p$ of a density $p$. When both trial and reference
laws have mean zero, a linear term added to the exponent contributes
zero to the trial expectation. This explains the choice of linear
terms in Section~\ref{sec:contact}.

\subsection{Which pairs can meet?}
On a complete chart the root condition is
$g_e=b\cdot d_ey\ge0$. Near $b$ all other faces of $2P$ have
strict slack. The axial pairs $v,v+2e_i$ are different. With
$q=y_{v+2e_i}-y_v$, their exact condition is
\begin{equation}\label{eq:actual-axial}
 q_i+\max_{k\ne i}|q_k|\ge0 .
\end{equation}
The remaining lattice differences have a positive distance from
$2P$, bounded below by a positive multiple of their length.
The chart estimates below therefore suffice to exclude all other
overlaps locally. These two kinds of constraints have different
effects. A skew change $y_v\mapsto y_v+\Theta v$ preserves every
$g_e$. It can change the answer to \eqref{eq:actual-axial}.

\subsection{Two weights on a fixed chart}
We want to integrate small increments in a convex domain and to
record the remaining increments explicitly. To do this without
introducing a discontinuity, we split the weight of a face pair.
An auxiliary field, called the gauge, specifies the skew part of
the reference gradient for this calculation.
Choose a skew matrix $R_v$ at each site and put
$R_e=(R_v+R_{v+b})/2$. The matrices are fixed during integration.
We impose $|R_v|\le H=\delta t/\log t$. Define a convex scalar
function $b_*$ on $(-1,1)$ vanishing on $[-1/2,1/2]$.
For $x>1/2$ prescribe
\[
 b_*''(x)=\vartheta(4x-2)(1-x)^{-102}
\]
and extend evenly, where $\vartheta$ is the smooth step from
zero to one used in Section~\ref{sec:auxsmooth}. Extend by
$+\infty$ at and beyond the walls. Set
$V_L(p)=\sum_{i=1}^3 b_*(p_i/L)$.
On each edge keep the hard constraint and split the unit weight as
\begin{equation}\label{eq:splitbase}
 1=e^{-V_L(d_ey-R_e b)}
       +\big[1-e^{-V_L(d_ey-R_e b)}\big].
\end{equation}
The first choice is regular. The second puts a mark on the edge.
Only the second choice needs the original port cutoff.
The positive part of the second choice requires
$|d_ey-R_e b|_\infty>L/2$. We refer to the first term as a cap.

For use in upper bounds we also specify a weakening of
\eqref{eq:actual-axial}. Fix a smooth function $J_i$ supported
in $|q+e_i|<1/2$, with values in $[0,1]$, equal to one in
$|q+e_i|\le1/4$. Set $\epsilon_0=e^{-L^{1/2}}$. Use the pair weight
\begin{equation}\label{eq:axial-upper}
  (1-\chi)\mathbf1_{\{q_i+\max_{k\ne i}|q_k|\ge0\}}
        +\chi\exp[-\epsilon_0 J_i(q)] .
\end{equation}
Let $\mathcal P$ contain the two endpoints and all intermediate
vertices on two-step root paths between them. Define $1-\chi$ to
be the product of the following smooth cutoffs on squared norms.
\begin{itemize}
\item At each endpoint $w$ use an increasing cutoff in $|R_w e_i|^2$,
zero for $|R_w e_i|\le20L$ and one for $|R_w e_i|\ge30L$.
\item For each pair $w,w'\in\mathcal P$ use a decreasing cutoff
in $|R_w-R_{w'}|^2$, one up to distance $L/2$ and zero from
distance $L$ onward.
\end{itemize}
Use the step $\vartheta$ on each rescaled interval. This rule is invariant under inversion of
the labels and simultaneous negation of the positions, reading the
pair in positive direction. When all edges of the paths are
regular and $1-\chi>0$, the transverse component of $q$ has
norm at least $40L-2L-2\sqrt3 L$, and $|q_i|\le 2L+2\sqrt3 L$.
Thus the indicator is then one, also on a neighborhood of the
closed cap domains. In particular on a regular patch the weight
is just $\exp[-\epsilon_0 J_i(q)]$, with $J_i=0$ on the part
where the hard term is present. This gives a global smooth extension
in the edge arguments. When several two-step paths are used, average
the extensions. They agree on compatible arguments. Formula
\eqref{eq:axial-upper} dominates the true weight because $J_i$
vanishes at every allowed axial displacement. Indeed on its support
$q_i+\max_{k\ne i}|q_k|\le-1+\sqrt2/2$. Everywhere we use it
as an identity for the physical gas we shall have $\chi=0$.

In a finite graph keep all vertices at bounded graph distance
of a missing port fixed, including endpoints of any ambiguous
axial pair. We only perform the split well inside the complete
stars. The fixed neighboring layers can always be included in the
pins, at bounded cost per missing port. On every edge with a free
endpoint keep \eqref{eq:splitbase} and on axial pairs meeting
the free sites use the rule just given. Pure pin factors unaffected
by the integration can be carried outside. The free domain in these
conditions stays on the same sheet of the material graph. This is
proved in the chart and vacancy lemmas below.

\subsection{Scales}
There are two applications of the same integration procedure.
The auxiliary procedure acts on a fixed graph. The physical
procedure can change that graph and the number of centers. Use
superscripts $a,p$ when necessary. For either procedure write
\[
 r_i=r_0 B^i,\qquad h_i=2K r_i,\qquad R_i=10^5 K r_i,
 \qquad m_i=m_0\tau^i,\qquad i\ge0 .
\]
$R_i$ with a level subscript is a radius. $R_v$ with a vertex
subscript denotes the prescribed skew. The constant $K$ is a large
fixed integer. The scale ratio $B$ is a sufficiently large integer
and $1<\tau<1.1$ is sufficiently close to one. Set
\[
 r_0^a=\lceil L^N\rceil,\quad m_0^a=L^{5/2},\qquad
 m_0^p=t\delta^2,
\]
\[
 h(i)=i+h(0),\quad
 h(0)=\min\{l:m_l^a\ge\zeta m_0^p\},\quad
 r_0^p=C_*R^a_{h(0)} .
\]
Here $\zeta$ is a small fixed number and $C_*$ a large fixed
integer. The notation $h(i)$ denotes a level, not the radius $h_i$.
In particular $\zeta m_i^p\le m_{h(i)}^a<\tau\zeta m_i^p$.
The initial power $N$ can be taken arbitrarily large, independently
of $t$. We can and do ensure $m_i\le r_i^{.005}$ at both scales.
Every fixed power of $r_i$ times $e^{-c m_i}$ is summable in $i$
with sum $O(e^{-c m_0/2})$ for fixed $c>0$. We will use exponents
$\eta>0$ so small that
\begin{equation}\label{eq:clockpowers}
 \sum_{i\ge0}\frac{(R_i)^{20\eta}}{m_i}=o(1),\qquad
 L^{1.95} (R_i)^{3\eta}\log^3(2R_i)=o(m_i).
\end{equation}
These follow by taking $B^{20\eta}<\tau^{1/2}$ and then
decreasing $\eta$ further, with all the fixed scale factors and
$N$ known. In fact $\log r_0^p=O(\log t)$ and
$\log r_0^a=O(\log L)$. The estimates are uniform in the level.

\section{Local replacement of marked configurations}\label{sec:geometry}
\begingroup
\newcommand{\geN}[1]{\left|#1\right|_{\rm mat}}
\newcommand{\geP}[1]{\left|#1\right|_{\rm ph}}
\newcommand{\geB}{\mathcal B}
\newcommand{\geA}{\mathcal A}
\newcommand{\geC}{\mathcal C}
\newcommand{\geL}{\mathcal L}

A shell of fully coordinated particles can enclose a region whose
contents have no lattice labels. Its ports specify a cut and label
a regular filling. In reverse the same ports tell us where to
integrate over the old contents, including any components
disconnected from the shell.

\subsection{Charts and cuts}\label{subsec:ge-charts}

Put
\[
 T=\big[(1,1,0)^{\mathsf T},(1,0,1)^{\mathsf T},(0,1,1)^{\mathsf T}\big],
 \qquad
 \geN{v}=\|T^{-1}v\|_\infty,\qquad \geP{x}=\|T^{-1}x\|_\infty.
\]
Write $\geB_s=\{v\in\Lambda:\geN v\le s\}$ and
$\partial\geB_s=\{v\in\Lambda:\geN v=s\}$, using the same notation
for the solid box and its surface. In primitive coordinates the
roots are $\pm e_i$ and $e_i-e_k$ for $i\ne k$, so a step changes
the radius by at most one. We use the same norm in material
and physical space, even for a reference $A\ne I$.
Work in a convex box of allowed centers, or on a torus large enough that each local
neighborhood used below fits in one lift.

A full vertex has all twelve ports occupied. Read a word in the
roots by following the indicated ports up to the first missing one.
An \emph{ideal chart} assigns distinct particles to its sites
and has all internal root edges in the prescribed directions.
Fullness on its boundary also requires the outward ports.
We call an occupied port edge marked when following paths,
independently of the additional binary choice in
\eqref{eq:splitbase}.

\begin{lemma}[Chart geometry]\label{lem:ge-chart}
For $\delta$ sufficiently small the following
hold uniformly in the radii.
\begin{enumerate}[label=(\roman*)]
\item Full stars throughout a sufficiently large neighborhood
give an ideal chart on a smaller box, determined by the central
vertex and port directions. On ideal boxes and cubical annuli of
integer radii the piecewise affine interpolation satisfies
\[
 \big\|X(v)-X(w)-(v-w)\big\|\le C\delta\|v-w\|.
\]
Away from a fixed number of boundary layers the image contains
no additional centers. On local overlaps there the material labels
differ by a translation.
\item In a full chart collar cut along the interpolated surface
$\partial\geB_h$ and retain the trace and exterior. Any ideal
filling of $\geB_{h-1}$ satisfying the port tolerances and the root and axial
conditions for all affected pairs is compatible with the retained packing.
Conversely, for an arbitrary filling with a full inner collar,
all tests against the exterior can be made in the collar. In both
statements the collar has sufficiently many layers on each side.
\end{enumerate}
\end{lemma}

\begin{proof}
Two words of length at most two from the same vertex with the same
root sum end within
$4\sqrt3\delta$ of each other whenever both can be followed. Hard
separation forces equality. Thus basis steps commute, inverse steps
cancel, and root diagonals agree with pairs of basis steps. In a
box of radius $s$ one can order the steps of coordinate paths
using these relations if all stars reached within $3s+2$ steps of
the center are full. This gives the required labels and edges.
Injectivity follows from the next estimate.

Subdivide each primitive cube into the six Freudenthal simplices,
one for each ordering of its three positive steps \cite{Freudenthal}.
On each simplex $DX-I=O(\delta)$. A segment meeting the hole
of a cubical annulus can be detoured on its surface at bounded
length ratio, using the common edge for adjacent faces and a third
face for opposite ones. Integration proves the estimate. We will
also use it on the whole space. Extend each component of $X-\mathrm{id}$
by the Lipschitz extension theorem \cite{McShane}. Adding back
the identity gives a global bi-Lipschitz homeomorphism, since solving for
the preimage of a point is a contraction problem. In particular
the image of a box is the closed region bounded by its surface,
and material depth controls distance to the image boundary.

The covering radius of $\Lambda$ is one. A point with a fixed
material buffer is therefore within $1+C\delta<\sqrt2$ of a chart
vertex. This excludes extra centers and identifies the vertices
of overlapping charts away from their boundaries. Following ports
then identifies neighboring labels up to the same translation, and
the subdivisions agree there. For a nonzero lattice difference
other than a root or axial vector, the gauge of $2P$ is bounded
away from one on the high side. A perturbation by $C\delta$ times
its length preserves the inequality. For the remaining pairs
we impose exactly the two tests of Section~\ref{sec:setup}.
This proves local hard compatibility.

The bounded region inside the cut lies in the convex hull of the
surface vertices and hence in the allowed box. The annular chart
and the ideal filling together form a chart across the cut. Every
pair across it within interaction range lies in this chart by
the depth and covering bounds. A root edge from the interior can
reach only as far as the trace. At a full vertex every particle
in a port neighborhood must be the unique occupant of that port.
This proves (ii), also for arbitrary contents behind a second
surface in the inner collar. Existence of a legal filling when
the accepted integral is positive will follow from the integral
comparison.
\end{proof}

\paragraph{Moving on a fixed graph.}
We will also use this geometry for conditional means. Start with
a legal realization and pin a sufficiently thick fixed neighborhood
of each deficient vertex. Interpolate the positions linearly,
respecting all edge lifts and keeping the prescribed steps within
$C\delta$ of their roots. No pair can first reach distance $1.3$.
One of the pair would be moving and would have a complete chart
covering its neighborhood to distance $1+O(\delta)<1.3$. This
forces the other site into the chart, where separation is at
least $\sqrt2-O(\delta)>1.3$. The same argument excludes extra
sites from all buffered charts along the interpolation. It works
even when the axial tests are relaxed.

In a convex free box every nonconstant linear functional on the
centers attains its maximum at a deficient vertex. At a full star
some root step strictly increases it, uniformly under these small
distortions. Thus the centers stay in the box. A fixed cut with
a full collar also retains its interior vertices. A site crossing
the surface would have to belong to the collar chart, whose
interpolation is injective. In particular if the original port
tolerances are imposed at the end, the graph is unchanged.
A missing port cannot acquire a new partner since both endpoints
would have to be deficient and hence fixed.

We call a deficient vertex or a vertex covered by an active tag a
\emph{trigger}. A tag occupies every vertex visited in determining
it, including paths connecting its pieces and the last vertex of
a failed port query. This connected set is its \emph{certificate}.
The tag may extend far from its root. At level $j$ count only tags
born before $j$. A test at an earlier level is evaluated on the
current carrier with the corresponding earlier tags.

\subsection{Packets and their separation}\label{subsec:ge-packets}

Fix a level $j$ and abbreviate
\[
 r=r_j,\qquad R=10^5Kr,\qquad h=2Kr .
\]
Take the radii integral, $K\ge100$ and $r$ large compared with
the fixed collars. The following rules use only the port graph
and the tag occupancies. We first describe the choice of the least
center. At the end of the section we average this rule with its
image under inversion.

\begin{enumerate}[label=(\roman*)]
\item A \emph{frame} is an ideal chart on
$\geA_{r,R}=\{v:r\le\geN v\le R\}$ free of triggers. Prescribed
paths from the particle at $d=T(\lfloor R/10\rfloor,0,0)^{\mathsf T}$
determine the chart. Its center is a material index which need
not correspond to a particle.
\item Call the frame \emph{raw} if it fails to extend to an ideal
chart on $\geB_R$ free of triggers. A successful extension is
unique by connectivity.
\item Compare two raw frames at
$v_*=T(10r,0,0)^{\mathsf T}$ in the first. Identify them if the
particle there occurs at $v_*-w$ in the second for some
$\geN w\le4r$. In each class select the lexicographically least
center in the common material coordinates. Denote the selected
frames of $G$ by $\geC(G)$. The \emph{packet} of a selected frame
consists of all triggers inside its surface of radius $2r$.
The replacement cuts farther out, at $h$.
\end{enumerate}

\begin{lemma}[Separation and detection]\label{lem:ge-packets}
These comparisons give equivalence classes with consistent offsets.
Distinct selected centers have physical distance at least $3R/4$
in the norm $\geP{\cdot}$, with centers defined below. Each packet
is nonempty. A regular replacement removes exactly its triggers
and creates none before the next tags are introduced.

Conversely, suppose a trigger $x$ is surrounded by no triggers at
physical distances in $[r/100,10R]$ and the ball of radius $10R$
lies inside the allowed box. Then $x$ belongs to a selected packet
or the physical annulus $[r/10,5R]$ about $x$ contains no particles.
\end{lemma}

\begin{proof}
Use the inner reference point $v_0=T(r,0,0)^{\mathsf T}$ to define
$x_C=X_C(v_0)-v_0$. Lemma~\ref{lem:ge-chart} gives
\begin{equation}\label{eq:ge-anchor}
 \geP{X_C(v)-x_C-v}\le C_0\delta(\geN v+r).
\end{equation}
The error near the hole is thus $O(\delta r)$ independently of $K$.
The global extension in the proof of that lemma shows that the
annulus $[1.1r,0.99R]$ about $x_C$ is covered with a fixed buffer,
so it contains no triggers. The outer surface encloses the whole
ball of radius $0.99R$, which therefore lies in the allowed box.

A raw frame must have a trigger within $1.1r$ of $x_C$. Otherwise
follow coordinate paths from $v_0$ in $\geB_r$. All paths of
length at most $6r$ staying in this box, with two extra steps to
check edges, remain within the stated physical ball by the port
tolerance. Reordering monotone paths and canceling inverse pairs
gives a consistent chart in the box. On the common surface
both charts agree by following basis steps from $v_0$.
Every root joining the two parts meets this surface, since a
step changes the radius by at most one. The union is injective
by the interpolation estimate on the whole box. This contradicts
rawness. The surface at $2r$ encloses the near triggers, and
all layers from there to the cut are clear.

A trigger near one raw center excludes the other center at
distances between $2.2r$ and $3R/4$. At distance at most $2.2r$
the vertex at $v_*$ lies deep in both charts. Covering identifies
the particle and \eqref{eq:ge-anchor} bounds the offset by $3r$.
Conversely a successful comparison gives distance less than $5r$.
Thus comparison is equivalent to distance at most $2.2r$.
The distance gap gives transitivity. A trigger within $1.1r$
of one center is within $3.3r$ of every other center in its class,
hence within $1.1r$ of each by the clear annulus. Offsets add
in triples by following basis paths within $3r$ of $v_*$, where
all three charts overlap after the indicated shifts. Zero offset
identifies the whole frame by the port paths. Separation and the replacement
claim now follow.

For the converse, suppose the stated physical annulus contains a
particle. The points in it within physical distance $10$ of a particle
form a relatively closed and open set. Indeed each such particle
has a chart covering a ball of radius $11$ with a fixed buffer,
by Lemma~\ref{lem:ge-chart}. All the required steps stay in
$[r/100,10R]$. Every point in that ball is within physical
distance less than $10$ of a chart vertex. By connectedness
the charts cover the annulus. The inverse charts agree modulo
$\Lambda$ on local overlaps. The annulus retracts onto a cubical
sphere, so their common map to $\mathbb R^3/\Lambda$ lifts to
a map $F$ to $\mathbb R^3$ \cite[Prop.~1.33]{Top}. On its simplices
$DF=I+O(\delta)$. The detour and extension argument above
applies to $F-\mathrm{id}$.

Take $y$ at distance $r/4$ from $x$ and round
$F(y)-(y-x)$ to a lattice point $c$. On the extended map,
\[
 \geN{F(z)-c-(z-x)}
 \le C+C\delta(\geP{z-x}+r).
\]
Thus the inverse image of $c+\geA_{r,R}$ lies inside the physical
annulus with several layers to spare. The lattice sites there give
a frame whose surface at $2r$ encloses $x$. A full clear extension
would make $x$ a particle of that chart by covering, contradicting
its trigger status. The frame is raw, and its class supplies the
required packet.
\end{proof}

\subsection{One pass and its inverse}\label{subsec:ge-pass}

For $C\in\geC(G)$ let $\chi_C(G)\in[0,1]$ depend on chart traces
within radius $10Kr$, as in the tests below. Put
\begin{equation}\label{eq:ge-floor}
 s_C(G)=(1-e^{-\rho m_j})\chi_C(G),\qquad
 d_C(G)=1-s_C(G),\qquad
 \geL(G)=\prod_{C\in\geC(G)}d_C(G).
\end{equation}
Choose independently at the selected frames, with acceptance
probabilities $s_C(G)$ all evaluated on the input. For an accepted
set $S$ erase every open interior at radius $h$. Write $E_S$ for
the data retained by the \emph{whole} pass, including the traces
and their identifications. At $C\in S$ draw a full untagged filling
$Y_C$ of $\geB_{h-1}$ with density $g_C(Y_C\mid E_S)$, independently
given $E_S$ and the specified cuts. Each density integrates to one
and is supported on legal regular fillings. A kernel can use
a common exterior collar. Its inputs exclude the old contents
of every erased region. Acceptance requires existence of the
normalized law.

To recognize a possible erasure in the output $H$, call a vertex a
\emph{slot} if it centers an ideal chart on
$\geB_{\lfloor R/2\rfloor}$ free of triggers. Slots conflict if
either lies in the other's box of radius $\lfloor R/4\rfloor$.
For an actual acceptance the new central particle is within
$C\delta h$ of the old $x_C$, by comparison at the trace.
Separation by $3R/4$ before replacement leaves each half box
untouched by the other cuts, even if they affect the full frame.
Thus the new centers are nonconflicting slots. Conversely,
nonconflicting slots have physical separation at least $0.24R$
by covering. In particular their cuts and collars out to $10Kr$
are disjoint.

For a family $S$ of nonconflicting slots, put back admissible old
interiors, requiring the clear chart from $r$ to the retained trace.
On the resulting \emph{joint} configuration $G$ require that each
specified frame be selected, identifying it at the unchanged
anchor $d$. This checks the entire radius $R$. We identify $S$
with these selected frames. The operation inverts the pass uniquely
given the old contents, including disconnected components.

\begin{lemma}[One-pass identity]\label{lem:ge-pass}
For input density $W(G)$ relative to the marked unordered measure,
the output density at $H$ is the sum over these unordered families
and integrals over their old contents of
\begin{equation}\label{eq:ge-identity}
 \geL(H)\, W(G)
 \left(\prod_{C\in S}s_C(G)\,g_C(Y_C\mid E_S)\right)
 \frac{\prod_{D\in\geC(G)\setminus S}d_D(G)}
      {\prod_{D\in\geC(H)}d_D(H)} .
\end{equation}
The fraction is at most $\exp(C_3\rho m_j |S|)$ for an absolute $C_3$.
\end{lemma}

\begin{proof}
Expand $\prod_{C\in\geC(G)}(s_C+d_C)=1$, insert the sampling
densities and use the inverse description. For fixed retained
particles the multinomial formula gives each old interior its own
factorial. In a full output interior the port paths label every
site uniquely, canceling its permutation factorial. Multiplying
and dividing by the positive $\geL(H)$ gives the formula.

All tests from an anchor use port paths of length $O(R)$.
Indeed take coordinate paths detouring around the hole for a frame,
and ordinary coordinate paths for its extension. To test a competing
center of offset $w$, go to $v_*$ and follow the candidate's path
from $v_*-w$ to its anchor, then check its raw frame and the common
vertex. One round suffices. A failure is recorded at the last
vertex reached. Thus every denominator factor which fails to cancel
is within physical distance $CR$ of a changed slot. The selected
frames in $H$ are separated by $3R/4$, so at most $C_3|S|$ factors
remain. Use $d_D(H)\ge e^{-\rho m_j}$ and $d_D(G)\le1$.
\end{proof}

\subsection{Local dependence on the output graph}\label{subsec:ge-dependence}

Let $d_H$ count marked steps in $H$, ignoring tags. It is infinite
between distinct components. Fix an order of the twelve ports.
In each graph ball order \emph{all} its vertices by breadth-first
search from its center in this port order, independently of any
proposed insertions. A ball of radius $CR$ has at most $C'R^3$
vertices by physical packing. A rank in this list will suffice to
name a neighboring slot, even if many words reach the same vertex.

\begin{lemma}[Query supports]\label{lem:ge-queries}
For an absolute $D_0$, join slots at $d_H$-distance at most $D_0R$.
This graph contains all conflicts. On a nonconflicting set of slots the
joint selection indicators and the fraction in
\eqref{eq:ge-identity} factor over its connected components. The
factor of a component can be evaluated from the old interiors of
that component and balls of radius $D_0R$ around its slots in $H$,
with positions and earlier tag occupancies. The degree is $O(R^3)$,
and is bounded by an absolute constant on nonconflicting families.
\end{lemma}

\begin{proof}
Take nonconflicting slots with proposed local contents and put
back any subset of these interiors, before checking joint selection.
In every such configuration each raw anchor is a retained vertex.
Indeed a trigger is within $2h$ of an insertion center or at least
$0.49R$ from every slot of the family by the clear output half
boxes. A raw center lies within $1.1r$ of a trigger, and its
anchor is between $0.09R$ and $0.11R$ from that center.
The $0.24R$ separation keeps the anchor out of all interiors.
We can therefore index rejection factors by retained anchors,
using one for absent or unselected frames.

Consider a marked path of length $O(R)$ between retained vertices
in any of these configurations. Each excursion into an inserted
interior starts and ends at its retained trace. Indeed at either
crossing the chart collar identifies the port edge, and one
step changes the radius by at most one. If the two trace
indices are $v,w$, Lemma~\ref{lem:ge-chart} on the output gives a
coordinate path in its box of length at most
\[
 3\geN{v-w}\le C\geP{X_v-X_w}
       \le C'\,(\text{length of the excursion}).
\]
Replacing the excursions therefore gives a path in $H$ of length
$O(R)$, however often the original path revisits a cut.

View a test at a retained anchor as a function of the subset
inserted. If changing slot $i$ ever changes its value, some
determining path reaches the trace of $i$ before the first changed
port, occupancy or coordinate. The path bound in
Lemma~\ref{lem:ge-pass} and the preceding construction put the
anchor within $D'R$ marked steps of $i$ in $H$, for a fixed $D'$.
This includes failed queries and the paths to the numerical traces.
Include the specified anchor of $i$ in this ball as well. Hence all
slots on which a given factor depends lie in a single component
for $D_0\ge 2D'$, even if the dependencies arise for different
subsets. At a proposed anchor the slot itself governs both the
selection requirement and omission of its rejection. All unchanged
rejections at the remaining anchors cancel.

To evaluate the factors, enumerate the retained anchors in these
balls, removing the open slot interiors by their output labels.
The same path estimate locates every retained vertex queried
from these anchors within a further $O(R)$ steps. At a crossing
of a trace the remaining data on the inside are supplied by the
insertion. Enlarging $D_0$ once covers all these searches and the
conflict tests. This proves locality and factorization. The degree
bounds follow by packing, using the $0.24R$ separation for the
second bound.
\end{proof}

\paragraph{Certificates across scales.}
For a term on $k$ slot occurrences linked by a tree in this graph,
include in its certificate the full graph searches, positions and
occupancy tests used at the reached vertices. Include the origins
of failed queries, even when the term is zero. To list neighbors
one tests slots at the ranked vertices in a ball, a single further
enlargement. Only prescribed tree links require continuing the
search. Thus the certificate is connected and covered by $k$
physical balls of radius $CR$ joined by steps of at most $CR$.
If decoding fails, include the last reached vertex and pad
the list of centers to length $k$ by repetitions there.
The visited set is determined before evaluating numerical weights.
On tori all vertex comparisons use identities modulo periods.

In a later pass an active certificate cannot cross a clear annulus.
For an exterior tag every query is unchanged, by induction on birth
level. A first discrepancy would require a changed port or position
or a changed earlier occupancy at a visited site. All such changes
are confined behind the clear annulus. For an old tag proposed inside
a cut, check its searches in birth order and reject it on the first
visit to the required clear annulus. Otherwise its data are internal.
Occupancy at a visited site is enough, even when the root of the tag
covering that site is far away.

Earlier rejections have a trigger in the corresponding earlier set
of tags or deficient sites. If it lies inside the later cut, the
entire earlier test fits inside by $R_{j-1}\ll r_j$. If it lies
outside, the test is unchanged. The same argument applies to local
terms supported near such triggers. Regular interactions can cross
a cut and must be included in the conditional energy. Their earlier
ranges keep them from meeting two cuts.
\endgroup

\subsection{The choice of sign and the fixed graph version}
Use an independent fair sign in each class to choose its least
or greatest center. If these are $C_-$ and $C_+$, the rejection
factor for the class becomes $(d_{C_-}+d_{C_+})/2$. The accepted
term for each choice gets a factor $1/2$. When the two coincide,
add the two contributions. In \eqref{eq:ge-identity} sum over
these choices for the specified frames and omit the rejection
of each accepted class just once. The positive floor and all
separation estimates are unchanged. For the locality proof index
the rejection by the least center even when the other is chosen.
The comparisons for both centers still use paths of length $O(R)$.
This convention ensures covariance under inversion of all the
material axes with negation of the positions.

In the auxiliary operation keep the underlying port graph fixed.
A candidate must have a complete chart on the entire ball,
including the interior, with no fixed pin there. Only auxiliary
obstructions, including endpoints of the second choice in
\eqref{eq:splitbase}, are tested for absence on the annulus.
All geometric comparisons now take place in material coordinates.
An unoccupied annulus with an occupied core gives a raw frame.
Require every full determining neighborhood to avoid permanent
walls and still dormant marks. Such a requirement can suppress
the use of a class near a wall. The same comparison of packet
centers applies to the remaining classes and the detection
statement holds at distance larger than a fixed multiple of
$R$ from those walls. There is no empty-space alternative in
the fixed graph. New fillings use only the first choice of
\eqref{eq:splitbase}. The true axial constraint is automatic
on the support of the corresponding hard part of
\eqref{eq:axial-upper}. Material labels have no integration
multiplicity in this operation.

\section{The cost of specifying the material graph}\label{sec:chartcount}
Partition physical space into half-open cubes, called bins,
of a small fixed side $\ell_{\rm bin}$. Specify $J\ge1$ bins
and name one vertex per bin, including all deficient vertices.
We count the named graphs admitting \emph{some} legal realization
with these placements, up to isomorphism preserving names,
port directions and prescribed material labels. Choose one such
witness for each named graph. No constraint on the positions of
the named vertices in later integrations is implicit in this count.
We consider two cases.
\begin{enumerate}[label=(\roman*)]
\item In a free box all missing ports count.
\item Inside a frame prescribe material labels from radius
$\lfloor s/2\rfloor$ through radius $s$, for $s$ large. The
remaining interior lies inside the inner surface. The outward
ports of the outer trace have their prescribed continuation and
do not count as missing.
\end{enumerate}
\begin{lemma}\label{lem:chartcount}
A record with at most $C^J$ choices and one lattice vector at
each named bin center determine the graph. These vectors are
values of a uniformly Lipschitz field. Outside a fixed enlargement
of the box in (i) the field is zero. In (ii) it is constant
outside a ball of radius $C(1+s)$ about any named bin and has
size at most $C(1+s)$ throughout.
\end{lemma}
\begin{proof}
Away from the named bins we compare inverse charts. Each inverse
may have periods around holes. We lift their difference after a
local modification around the bins.

\paragraph{Continuing the frame.}
In (ii) put $w(v)=Y_v-v$ on the prescribed annulus of a graph $H$.
By Lemma~\ref{lem:ge-chart} it has Lipschitz constant $C\delta$.
Choose any one value $c_H$ of $w$ there and set $w=c_H$
at material radii $\ge 2s$. This preserves a $C\delta$ bound.
Extend across the intervening band componentwise \cite{McShane},
sample at the lattice sites and supply all exterior ports.
The new sites have separation at least $1.3$ from each other
and from the prescribed annulus. The thick annulus separates
them from the inner filling. We use the extension only to follow
port labels, so separation and the enlarged $C\delta$ tolerance
suffice.

\paragraph{Matching near defects.}
Write $z_i$ for the centers of the prescribed bins and
$r(x)=\min_i |x-z_i|$ in Euclidean distance. Choose a sufficiently
large fixed $R$. Record the occupancy of every bin with center at
$r\le R+200$ and the colored edges between their occupants, including
all sites of the continuation there in (ii). There are at most
$C^J$ records. Indeed only $O(J)$ bins occur and each port has a
bounded number of possible partner bins.

On $\{r\ge R\}$, every point within distance four of a particle
has a complete chart on a fixed large neighborhood, by
Lemma~\ref{lem:ge-chart}. In particular its distance from the particle
set is less than two by the covering radius. Thus the region locally
splits into filled and empty parts, distinguished by distance less
than two or greater than four. The record determines the split.
The segment toward a nearest $z_i$ reaches $r=R$ within the
same part. There the record distinguishes the alternatives by
the distance to the nearest occupied bin, since the bin
diameter is much smaller than one.

On the filled part the local inverse charts agree modulo $\Lambda$,
giving a map
\[
 F_H(x)\in\mathbb R^3/\Lambda,\qquad
 \|DF_H-I\|_\infty\le C\delta .
\]
The centers are the inverse images of zero. Following a material
segment from $0$ to $b\in V$ in a local chart reads the port $b$.

\paragraph{A single lift.}
In each record choose any reference graph $H_0$.
On the filled part of $R\le r\le R+100$, the difference $F_H-F_{H_0}$
has a unique small representative of length at most
$\varepsilon=C(\delta+\ell_{\rm bin})$. To see this, take a nearby center and
its mate in the same bin. Both map to zero in their own charts.
Integrating the derivative bounds from them to the point gives the
claim, using the local charts also a few steps across $r=R$.

Multiply this small representative by $\min(1,r-R)$ on the strip.
Use the original torus difference farther out on the filled part
and zero on the empty part and on $r\le R$. The resulting continuous
map on $\mathbb R^3$ lifts to a real vector field $W_H$
\cite[Prop.~1.33]{Top}. Normalize it near infinity by the constant
\[
 \omega_H=0 \ \text{in (i)},\qquad
 \omega_H=c_{H_0}-c_H\ \text{in (ii)} .
\]
In (ii) the entire filling is within $Cs$ of $c_H$ by the annulus
bound and the convex hull property of the cut. A single prescribed
occupied bin therefore gives
\begin{equation}\label{eq:chartanchor}
 |\omega_H|\le C(1+s).
\end{equation}
This lift has Lipschitz constant $C\varepsilon$. Indeed on
each local chart the inverse derivatives cancel to order
$\delta$, and the cutoff derivative is multiplied by the small
representative. The estimate extends across $r=R$ by continuity,
splitting a segment where it crosses the finitely many spheres. In (ii) the difference
is constant outside a ball of radius $C(1+s)$ about any named
bin, so \eqref{eq:chartanchor} also bounds $W_H$ everywhere
up to a fixed factor.

Record the lattice vectors $t_i=W_H(z_i)$. On $r\le R+100$ the lift
is within $\varepsilon$ of $t_i$ for any nearest $z_i$. Indeed along
the segment to $z_i$ it stays within $\varepsilon$ of the lattice
and hence close to the same lattice point throughout.

\paragraph{Recovering the graph.}
For two graphs with the same record and vectors put $W=W_{H_2}-W_{H_1}$.
Then $W=0$ on $r\le R$, and $|W|\le2\varepsilon$ up to $R+100$.
On the filled open part of $r>R$ deform the map $F_{H_1}$ by
\[
 \Phi_\alpha=F_{H_1}+\alpha W\pmod\Lambda,\qquad 0\le\alpha\le1 .
\]
All local derivatives stay within $C\varepsilon$ of $I$.
For a small step $\alpha\to\alpha'$ solve
$\Phi_{\alpha'}(x')=\Phi_\alpha(x)$ using the local lift continued
in $\alpha$. Subtracting the identity gives a contraction
on a ball of radius $\min\{1,(r(x)-R)/2\}$ with
\[
 |x'-x|\le C|\alpha'-\alpha|\,|W(x)|.
\]
A uniform step for this pair suffices since $W$ is bounded and
$|W(x)|\le C\varepsilon(r(x)-R)$ near the boundary. Take the step
small enough that displacement is less than a quarter of the ball
radius. Local uniqueness gives continuity and the reversed step
is the inverse. Composing the steps gives a homeomorphism $h$ of
the filled part with $\Phi_1\circ h=\Phi_0$.

While a path moves in the strip $R<r<R+100$ its total travel is at
most $C\varepsilon$, by the step estimate. Every star centered at
$r>R+40$ lies in $r>R+35$, so all its paths stay beyond $R+1$,
where the final map is $F_{H_2}$. Thus $h$ matches centers and
their ports by uniqueness of continuation along material segments.
In $R+50\le r\le R+80$ this match agrees with the bin match
by separation. Use the bin match up to $R+65$
and $h$ farther out. The overlap exceeds a bond length and the reverse
construction gives the inverse. At infinity in (ii) the map is
translation by $c_{H_2}-c_{H_1}$, so it preserves material labels
there and hence throughout the prescribed frame by following ports.
This proves that the record and the $t_i$ determine the graph.

\end{proof}

\subsection{A projection estimate for the Huber energy}

For this subsection put $\psi(x)=\min\{|x|^2,|x|\}$.

\begin{lemma}\label{lem:ha-pins}
Suppose $k$ real integration variables $x$ satisfy $x=a+Tq$ on
all admissible sectors under consideration, with fixed
$a\in\mathbb R^k$ and a fixed $k\times n$ matrix $T$ whose rows have Euclidean norm at most $C$.
Then for fixed $d>0$,
\[
 \int_{\mathbb R^k}
 \sup_{q:\,a+Tq=x}\exp\left(-d\sum_{i=1}^n\psi(q_i)\right)\,dx
 \le C_d^k.
\]
An empty supremum is zero. The constant depends only on $C$ and $d$.
\end{lemma}
\begin{proof}
Translate away $a$. We may assume $k\ge1$ and full row rank,
since otherwise the assertion is immediate. Let $Z$ have independent
entries of density proportional to $e^{-d h(z)}$, where
$h(z)=\sqrt{1+z^2}-1$. The density $f$ of $TZ$ is even and
log concave by Pr\'ekopa's theorem \cite{Prekopa}, hence
maximal at zero. The row bound gives $\mathbb E|TZ|^2\le C_d k$,
so a ball of radius $C'_d\sqrt k$ carries at least half the
mass. Its volume is at most $(C''_d)^k$, giving $f(0)\ge c_d^k$.

Since $|h'|\le1$ and $0\le h''\le1$,
\[
 \tfrac12\big(h(z+q)+h(z-q)\big)\le h(z)+\min(|q|,q^2/2)
                                       \le h(z)+\psi(q).
\]
Translate the central fiber $\ker T$ by $q$ and by $-q$.
The Jacobian factor in the two density integrals is the same
as at zero. Averaging their integrands and using the geometric
mean gives
\[
 f(Tq)=\tfrac12\big(f(Tq)+f(-Tq)\big)
       \ge e^{-d\sum_i\psi(q_i)} f(0).
\]
The integrand in the lemma is therefore bounded by $f(x)/f(0)$.
\end{proof}

In the application first fix the physical pins near missing stars.
Use $x$ for the thermal coordinates of the additional pins on
auxiliary marked edges. Suppose the common graph before severing
the cut edges has the pinned quadratic Korn--Sobolev estimate
\[
 \|v\|_\infty\le C\left(\sum_e |b_e\cdot(v_j-v_i)|^2\right)^{1/2}
\]
for fields vanishing at the first pins. For the normal increments
$q_e=b_e\cdot t(X_j-X_i)-c_e$ use any fixed offsets, which may
depend on the prescribed regions and references. Subtracting two
realizations removes these offsets and the first pins. The estimate
then expresses each coordinate of $x$ as an affine function of $q$
with row norm at most $C$, by extension from the range of the
normal map. Thus whenever the sector bound retains a positive
multiple of the Huber cost on \emph{all} these rows, the added
pins cost $O(1)$ each in log weight, independently of $t$.
This also works when an arbitrary mean is taken before optimizing
over the remaining coordinates. The mean must still have the same
prescribed pins.

\subsection{Root translations on the forest of locations}

Use the field $W=W_H$ from Lemma~\ref{lem:chartcount}.
At every vertex of the forest of Section~\ref{subsec:entropy-forest}
record a nearest lattice point to $W$ at the center of its bin,
breaking ties by a fixed rule. Do this also at
artificial vertices such as centers of balls covering a tag, and at
the wall endpoint of a wall link. On a forest edge of level $i$
these lattice values differ by at most $C(1+R_i)$ by the Lipschitz
bound. Hence the difference costs $O(\log(2R_i))$ bits, already
allowed in the forest estimate. The values on named bins are
recovered exactly. In the framed case there is only one tree and
its first value costs $O(\log(2s))$ bits.

In a free box of volume $V$ and bounded aspect ratio let $k$ be
the number of tree roots after identifying repeated wall
addresses. For $k>0$ join these known addresses by a deterministic
Euclidean minimum spanning tree. If $N(r)$ is the number of its edges longer than
$r\ge1$, then
\[
 N(r)\le\min(k,C V/r^3).
\]
Indeed deleting those edges leaves components at mutual distance
greater than $r$, by minimality, and one can pack a point from
each component. For $r$ larger than the diameter the count is zero.
The same bound holds with a fixed enlargement to include the wall
addresses. Thus the total bit cost of specifying differences along
these edges, plus the first value, is bounded by
\[
 C\log(2+V)+C k(1+\log_+(V/k)).
\]
To check this, sum $N(2^j)$ over nonnegative $j$ and split at
$2^{3j}=V/k$. Include the edges of length at most one at bounded
cost each. A root value has norm $O(1+\operatorname{diam}\Omega)$
by the normalization outside the box.

Roots at a common wall address use the same lattice value.
Thus $k=k_0+k_1$, with
$k_0$ interior roots and $k_1\le C|\partial\Omega|$ distinct
wall roots. The contribution from $k_1$ is at most
$C|\partial\Omega|\log(2+V)$. For any fixed $d>0$,
\[
 C k_0(1+\log_+(V/k_0))
 \le d m_j k_0 + C' V e^{-c m_j}
\]
for large $m_j$, by maximizing over $0\le k_0/V\le 1$
and using $C\le d m_j$ beyond this interval.

\section{One exact step of integration}\label{sec:step}

We compute the law after one pass, assuming the single insertion
bound proved in Sections~\ref{sec:comparison} and~\ref{sec:cmp-physical}.
This also gives the conditional law for reversing the pass. We
work in finite volume, at any finite level with either set of
scales from Section~\ref{sec:setup}. By scale separation each
earlier single-patch radius is much smaller than the new inner
radius.

\subsection{The input density}
Write $\omega_j$ for the unnormalized density relative to the unordered thermal
measure in a physical step and to labelled thermal measure in
an auxiliary step. Use counting measure for discrete marks, including
finite sets of codes from a countable list. These are standard Borel
spaces. All draws below may be realized by independent uniform
variables, with the prescribed conditional distributions
\cite[Lemma~4.22 and Chapter~8]{Kal}. In particular a fresh draw at a step
uses the present state alone. We use \emph{carrier} for the present
graph, positions and surviving marks. The prefix of a carrier at
level $i$ uses its present positions and those marks visible at $i$.
It need not equal a state visited at time $i$.

Start the physical procedure with hard exclusion and log activity
$h^{(0)}=t-3\log t$. In the auxiliary procedure keep the given port
graph and its restrictions, with the split \eqref{eq:splitbase},
weights \eqref{eq:axial-upper} and binary marks coming from the
physical calculation. Its site count is fixed, so we may start
its log activity at zero. In both procedures update the activity
by \eqref{eq:hupdate}. Include the following additional factors.
\begin{enumerate}
\item At each earlier level $i<j$ use a regular interaction
$W_i$ with weight $\exp(-W_i)$ on each complete cube of radius
$C_1R_i$, ignoring tags.
Completeness requires the underlying port chart, with all its
internal edges. For physical steps $W_i$ is bounded, measurable
and nonpositive. For auxiliary steps $W_i$ is bounded with two
bounded derivatives in its relative edge data and the explicit
gauge. In both cases we use placement tests of range $CR_i$,
and $W_i$ is zero on missing patches. In the auxiliary calculation
permanent and temporary walls also require the conventions below.
\item At each $i<j$ include the rejection product $\mathcal L_i$
of \eqref{eq:ge-floor} evaluated on the prefix at $i$. For the
auxiliary procedure this includes the wall and activation
conventions of Section~\ref{sec:unblock}.
\item Include $\exp E_i$ for $i<j$, and the weight of each active
tag. Each $E_i$ is a sum of local terms supported within $C_2R_i$
of a deficient vertex, an earlier obstruction or a wall.
\end{enumerate}
All occupations and placement tests use the graph rules of
Section~\ref{sec:geometry}. The physical distance bounds there
will be used for counting.

\subsection{Cancellation of the regular filling}

Use the acceptance probability \eqref{eq:ge-floor}. At an auxiliary
step write $G_v$ for the crossing cutoff of
Section~\ref{sec:auxsmooth}. At a physical step put $G_v=1$.
At each accepted frame $v$ draw the regular filling $Y_v$
conditionally on the data retained by the whole pass, with density
\[
 \frac{G_v(Y_v) w_{0,v}(Y_v)}{Z_{0,v}},\qquad
 Z_{0,v}=\int G_v(Y_v)w_{0,v}(Y_v)\,dY_v .
\]
In $w_{0,v}$ include the activity at every free vertex, each
original interaction and restriction with a free endpoint, and
all regular terms meeting the filling, even those centered outside
the cut. For the auxiliary filling
every new edge uses the regular choice in \eqref{eq:splitbase}.
These data require only the filling and an $O(R_{j-1})$ collar
(a fixed collar at $j=0$). Thus the draws use common retained
data as required in Lemma~\ref{lem:ge-pass}. A zero normalizer
prohibits the draw. The insertion estimates below give zero
integrated acceptance weight there even with the numerical test
alone. We use the version with numerical rejection factors in
all density identities, including $D_I$ and the formula for a
singleton on a hypothetical patch, as justified in
Section~\ref{sec:cmp-physical}.

Fix the output $H$ before adding the new tags. For nonconflicting
slots $I$ let $G$ be obtained by inserting local old contents
$X_v$, $v\in I$. With a common exterior factor $\omega_{\rm ext}$
we have
\[
 \omega_j(H)=\omega_{\rm ext}\prod_{v\in I} w_{0,v}(Y_v),
 \qquad
 \omega_j(G)=\omega_{\rm ext}\prod_{v\in I} w_{1,v}(X_v).
\]
Indeed, no earlier regular term can reach two cuts. On the old
side $w_{1,v}$ includes every internal factor, also on disconnected
components, and the regular terms crossing the cut. The earlier
rejections, exceptional terms and tags are either internal or
unchanged by the certificate argument of
Section~\ref{subsec:ge-dependence}. In the auxiliary case a
present physical factor can be erased only after activation, with
its entire enlarged footprint. Every earlier local test which saw
its temporary wall is then internal. Any surviving older tag
whose numerical formula could see the changed flags there would
have its own certificate there. An exterior tag of this kind
would cross the clear annulus. No such factors remain near the
regular filling. Consequently the density ratio in the inverse formula
simplifies to
\[
 \frac{\omega_j(G)}{\omega_j(H)}
 \prod_{v\in I}\frac{G_v(Y_v)w_{0,v}(Y_v)}{Z_{0,v}}
 =\prod_{v\in I}\frac{G_v(Y_v)w_{1,v}(X_v)}{Z_{0,v}} .
\]

This cancellation can equivalently be performed by multiplication
without dividing by a density. The regular draws have zero density
where a required $w_{0,v}$ vanishes.

Identify a slot with its old frame by the retained anchor.
For a class $Q$ let $v(Q,\pm)$ be its two representative choices
and $s(Q,\pm)$ their acceptance probabilities. Give the class the
rejection weight $1-\tfrac12\sum_{\pm}s(Q,\pm)$, and the alternative
of accepting at $v$ the weight
\[
       s_v(G)=\tfrac12\sum_{\pm:\,v(Q,\pm)=v}s(Q,\pm).
\]
This counts both signs if the two representatives coincide.
Write $J_I(G)$ for the indicator that the proposed frames are
representative choices of distinct classes on the joint input $G$.
In the fraction $D_I(G,H)$ of \eqref{eq:ge-identity} use the class
rejections, omitting each accepted class once from the numerator.
The density after the pass is
$\omega_j(H)\mathcal L_j(H)\Xi$, where
\begin{equation}\label{eq:slotgas}
 \Xi=\sum_I A(I),\qquad
 A(I)=\int J_I(G)D_I(G,H)
       \prod_{v\in I}\left[\frac{G_v(Y_v)s_v(G)w_{1,v}(X_v)}{Z_{0,v}}\,dX_v\right] .
\end{equation}
At auxiliary steps $s_v(G)$ includes the factor
$G_v(X_v)$ evaluated on the input. The integrals also sum
over possible old marks, with value zero for conflicts, failed
joint tests and forbidden draws (including $Z_{0,v}=0$). Set $A(\varnothing)=1$.
The summand before integration in \eqref{eq:slotgas}, divided by
$\Xi$, gives the reverse law of $I$ and the old contents given
$H$. In particular the conditional probability of $I$ is $A(I)/\Xi$.

Use the slot graph of Lemma~\ref{lem:ge-queries}. Then
$A(I)=\prod_P A(P)$ over the connected components of $I$.
Indeed the joint tests and rejection fraction factor by that
lemma, and the remaining factors and integration domains are local
to individual slots. To see the latter point, an old interior tag
is read in order of birth and its entire certificate must stop short
of the clear annulus. This also checks invalid codes carrying
positive weight. Auxiliary physical indices with activation still to
come cannot be inserted. An absent index has weight one. The
remaining indices eligible for erasure have range $O(R_{j-1})$ by
the two clocks and use the same fixed list on the whole patch.
Earlier rejection and correction terms require only their local
arguments and the appropriate prefix flags. Thus computing the
integrand introduces no query of the numerical weight of a retained
faraway tag.

Suppose the old integral at one slot, including acceptance for
either fixed sign and divided by $Z_{0,v}$, is at most $e^{-b m_j}$ when
we require a trigger and a clear annulus from $r_j$ through
$\lfloor R_j/2\rfloor$ but omit the representative test. Then
\begin{equation}\label{eq:Abound}
 0\le A(I)\le \exp[-(b-C_3\rho)m_j |I|].
\end{equation}
First restrict to $J_I=1$. Before replacement the centers are at
least $3R_j/4$ apart, and they move by at most $C\delta h_j$.
Thus each half box misses the other changes. This is where we need
joint selection. Even in an affine chart, two slots at distance
$\lfloor R_j/3\rfloor$ need not conflict.
Now bound $D_I$ by Lemma~\ref{lem:ge-pass} and enlarge the domain
to the product of the indicated single integrals, averaging the
two bounds for the signs. All tests used for the numerical bound fit into this shorter
annulus. In the auxiliary calculation a prescribed gauge mask
can also use the fixed data of a wider neighborhood.

\subsection{The logarithm from occupation probabilities}

Take $b\ge .90d$ and $C_3\rho<.01d$ with $d>0$. The components
$P$ give a hard-core polymer gas \cite{KP}. We give the expansion by
deleting one slot at a time, analogously to the site-addition
identity and telescoping argument of \cite[(2.42) and (3.3)]{FP}.
Here polymers also exclude their neighbors. Keeping track of these
deletions will locate the data used by each term. For $U$ a subset of the slots and $v\in U$ put
\[
 \Xi_U(\xi)=\sum_{I\subseteq U}\xi^{|I|}A(I),\qquad
 p_v(U)=1-\frac{\Xi_{U\setminus\{v\}}(\xi)}{\Xi_U(\xi)} .
\]
For $0\le\xi\le1$ this is the probability of occupation of $v$.
Write $N_U[P]$ for $P$ and all its neighbors in $U$. Summing over
connected $P\subseteq U$ that can be the component of $v$ gives
\[
 p_v(U)=
 \sum_{P\ni v}
 \xi^{|P|}A(P)\frac{\Xi_{U\setminus N_U[P]}(\xi)}{\Xi_U(\xi)}
 =
 \sum_{P\ni v}
 \xi^{|P|}A(P)\prod_{x\in N_U[P]}(1-p_x(U_x)).
\]
The second equality telescopes in any ordering of $N_U[P]$, with
$U_x$ obtained from $U$ by deleting the vertices preceding $x$.
By packing, the slot graph has degree at most $H_j^*=C R_j^3$.
Encoding an ordered spanning tree from $v$ gives at most
$(4H_j^*)^{k-1}$ connected sets of size $k$ containing $v$.
At $\xi=1$ the quotient in the first sum is at most one, so
for large $t$
\begin{equation}\label{eq:slot-probability}
 p_v(U)\le\sum_{k\ge1}(4H_j^*)^{k-1}e^{-(b-C_3\rho)k m_j}
           \le 2e^{-(b-C_3\rho)m_j}.
\end{equation}

Let $U$ now be the full slot set. Since
$\xi(\log\Xi_U)'=\sum_{v\in U}p_v(U)$, expand the last product
recursively at $\xi=0$ and divide each coefficient of degree $k$
by $k$ to obtain the logarithm. Formally
each recursion increases the total degree, even if a slot repeats.
A term of degree $k$ consists of connected sets with a total of $k$
slot occurrences. Its contribution is the product of their $A(P)$,
times $1/k$ and a minus sign for each recursive call.

To fix the ordering, explore $P$ from $v$ by breadth-first search
using the ranks of Section~\ref{subsec:ge-dependence}. Scan the
closed neighborhoods of the vertices in this order, each in its
own rank order, keeping first occurrences in $U$ to list $N_U[P]$.
Join each chosen recursive call at $x$ to the vertex that first
listed it. Together with the search trees of the sets $P$ this gives
one rooted plane tree on $k$ occurrences. Order internal children
first, then recursive children, each by rank. Label each edge by
its kind and the rank of its endpoint in the parent's entire
marked graph ball in $H$. The center itself is a possible endpoint.
Use ranks $1,\ldots,\lceil C R_j^3\rceil$ with a fixed packing bound.

To decode, follow the ranks from the root. Removing the recursive
edges leaves the search trees of the sets $P$. Starting with the
full slot set, each such tree determines the ordered neighborhood
and hence the deletions for every child call. Keep a code only if
these searches reproduce it. This recovers a unique summand, even
when different calls use the same set $P$. Use the same list of
codes at every particle, with value
zero for invalid codes, including a failed slot test at the root.
Encoding the plane tree by its traversal gives at most
$4^{k-1}$ shapes. With all ranks and edge types there are
$(C R_j)^{Ck}$ possible codes per root at most. By \eqref{eq:Abound} each contribution satisfies
\begin{equation}\label{eq:treemajorant}
 |\Phi_\sigma|\le k^{-1}\exp(-.89 d k m_j).
\end{equation}
The series therefore converges absolutely even at $|\xi|=2$ for
large $t$. Exponentiating the formal series and using convergence
proves the identity at $\xi=1$.

Take as certificate the union of the full marked graph balls of
radius $C_2R_j$ about the occurrences reached in decoding. Include
the first occurrence where validation fails. A missing rank is
tested at its parent. For the auxiliary calculation
use the deterministic enlarged certificate of
Section~\ref{sec:unblock}, tracing ranks independently of every
occupancy or validity test. The balls cover the rank and slot tests,
adjacency and the data of Lemma~\ref{lem:ge-queries} for $A(P)$.
Read earlier occupancies as given indicators. Membership in $U_x$
uses only deletions along the tree. Thus even a zero term has a
certificate determined before numerical evaluation and covered by
at most $k$ such balls, also when the tree winds around a torus.

\subsection{The regular singleton and the next tags}\label{subsec:regular-singleton}

At order one the term at $v$ is $A(\{v\})$, taken as zero off
the slots. Choose $C_1$ large enough that the determining searches
fit strictly inside the primitive cube of radius $C_1R_j$. When
this cube is complete and free of obstructions and walls, the term is a
single function of relative positions on the complete patch,
together with prescribed gauge arguments at auxiliary steps.
The rule is covariant with translations. To check the rejection fraction,
there are no triggers of $H$ in the determining region. On the
old side all triggers there belong to the inserted packet. Each
affected raw frame therefore has a trigger in common with the
proposed frame. Their centers are within $2.2r_j$ of each other
and belong to one class by Lemma~\ref{lem:ge-packets}. This whole
class is omitted from the numerator of $D_I$, and unaffected
factors cancel. Thus $D_{\{v\}}=1$ on the contributing domain.

At a physical step put $W_j=-A(\{v\})$ on this complete
tag-free local pattern and extend the resulting local formula
to the same complete chart when older tags are present, by
ignoring their presence. Use this only where the arguments
describe a legal chart. The insertion estimate is local and
requires no further continuation. Write
\[
                1+U_j=\exp(-W_j).
\]
Then $0\le U_j\le e^{-.85d m_j}$ for large $t$.
At auxiliary steps take $W_j$ to be the negative of the local
function extended to independent edge arguments as in
Section~\ref{sec:auxsmooth}. The same small bound now includes
derivatives through order two. On a full determining patch,
the formula uses prescribed gauge arguments even at a numerical
eligibility failure, with the smooth mask included. A prohibition
due to a wall is treated as an exceptional term.
Place $W_j$ on every complete cube, ignoring tags, and
write $W_j[v]=0$ where it is absent. Set
\[
 E_j=\sum_v\big(A(\{v\})+W_j[v]\big).
\]
Each summand is bounded by $2e^{-.85d m_j}$ and vanishes outside
the stated exceptional neighborhoods. Indeed a failed chart requires
a missing star nearby by Lemma~\ref{lem:ge-chart}, and an obstruction
or wall interfering with the homogeneous formula must meet the cube.
In particular a cap mark is tested at both endpoints and a dormant
physical mark on its whole prescribed footprint.

First fix the neighborhoods for individual moves, including
gauge masks, wall tests and collars of fixed relative width. Next
take $C_1$ to contain the singleton searches and $C_2$ to cover
the certificates and exceptional neighborhoods. Finally take $B$
large enough that these earlier ranges fit into the next collars.

To preserve inversion covariance, replace each code of order at
least two by two codes of half its weight, one read with each choice
of port order related by inversion. The two full series are
equal by the recursion for $\log\Xi$, applied with the two
orders. The determining sets are carried to each other by
inversion. For each code $\sigma$ of size $k\ge2$ at every particle put
\[
 a_{j,k}=e^{-.87d k m_j},\qquad
 e^{\Phi_\sigma}=e^{-2a_{j,k}}(1+T_\sigma),\qquad
 T_\sigma=e^{2a_{j,k}+\Phi_\sigma}-1.
\]
By \eqref{eq:treemajorant}, $0<T_\sigma\le4a_{j,k}$ for large $t$.
Selecting $T_\sigma$ introduces a tag occupying its entire
certificate. The other choice contributes one. Including the zero
codes makes the extracted shift the same at every particle,
\begin{equation}\label{eq:hupdate}
 h^{(j+1)}=h^{(j)}-2\sum_{\sigma:\,k\ge2}a_{j,k}.
\end{equation}
Given $H$, draw the new tags independently with probabilities
$T_\sigma/(1+T_\sigma)$, independently of the input history.
Summability gives finitely many active tags almost surely in
finite volume. To see the joint density, the probability of a
specified finite set $F$ of new tags is
\[
   \prod_{\text{all new codes}}(1+T_\sigma)^{-1}
                   \prod_{\sigma\in F}T_\sigma .
\]
Multiplication by $\Xi$ leaves the regular and exceptional
singletons, the constant shift \eqref{eq:hupdate} at each
particle and the displayed product over $F$. Thus the density
has the asserted form at level $j+1$, with total mass preserved.
The reverse law $A(I)/\Xi$ is unchanged on conditioning also on
these new tags and any later history generated from the resulting
carrier. This follows by factoring the forward kernels at that
carrier. In particular, on a fixed terminal physical chart, split
the cap and physical factors with the conditional probabilities
given by their two weights. When \eqref{eq:axial-upper} is the true
interaction, this appends the exact auxiliary coupling to the
physical one.

\guide{Fluctuations on a fixed lattice}

\section{The entropy of linear contact inequalities}\label{sec:contact}

In this section and the next two we normalize the reference face
slacks to one. For thermal offsets $c_b=b\cdot S b$ near two,
halve $u,c_b$ and the cap widths and offsets. Multiply the mass
matrix by four and compose each perturbation with dilation by two
in its displacement arguments. These changes preserve the hypotheses
with adjusted constants. The Jacobian adds a parameter-independent
constant to the log integral.

Consider a finite FCC chart with free sites and pins, or a sufficiently
large periodic FCC lattice. Write
\[
 (Bu)_e=b_e\cdot(u_j-u_i),\qquad S_e=c_e+(Bu)_e,\qquad e=ij,
\]
for the twelve nearest-neighbor directions $b_e$, the signed permutations
of $(1,1,0)$. Retain each edge with a free endpoint once. Every free site
has all twelve neighbors with their assigned directions. The field $u$
is zero on pins. On an unpinned torus take the quotient by
translations, with the zero-average representative. We assume $B$ injective in these
coordinates. Since $\sum_e(Bu)_e=0$ by cancellation at every free
site, the chamber $S\ge0$ is bounded. Indeed a recession direction
would satisfy $Bu\ge0$ and hence $Bu=0$.

In the pinned case we allow a chart in space or on a large flat
torus. The stars and cells incident to free sites, including a fixed
collar, have their usual FCC combinatorics. Neighbors have physical
steps differing from their root labels by at most $\delta_{\rm geom}$.
In material coordinates the cells are regular tetrahedra and
octahedra. Split each octahedron along a diameter and interpolate
affinely on the resulting simplices. The physical cells have uniformly
bounded shape, disjoint interiors and all vertices on exposed faces
pinned. Within a bounded distance of any pin adjacent to a free site
there is a simplex on which the interpolant is identically zero,
or a comparably sized ball in the zero exterior. These hypotheses
allow a complete FCC box with a pinned boundary layer and a fixed
pinned collar around holes.

We require ordinary FCC charts on balls of a sufficiently large
fixed radius that stay away from pins, and any period must be
large enough to lift the fixed neighborhoods used below. For
each proposition the required radius and the upper bound on
$\delta_{\rm geom}$ are absolute once the other fixed constants
are chosen. In the intermediate fiber lemma they may also depend
on the prescribed failure probability. This order of choices
will matter in Section~\ref{sec:contactweak}.

Let $H$ be a convex $C^2$ function of the free coordinates with
$0\preceq H''\preceq K I$, where $K$ is fixed. We allow, for example,
$\tfrac12\sum_i m_i^2|u_i|^2$ with $0\le m_i\le 1$. Define
\[
 F(c)=\inf_h\log\int_{\{S\ge0\}}e^{-H(u)+h\cdot u}\,du,\qquad c_e>0 .
\]
The support has zero in its interior, so the minimizer exists and is
unique, and its probability law $\mu$ has $\mathbb E_\mu u=0$.
All constants below can depend on $K$ and the geometric constants.

\begin{proposition}\label{prop:contactentropy}
There are fixed $a,\alpha>0$ and $C<\infty$ such that for
$|c_e-1|\le a$ the following bounds are uniform in the chart.
\begin{enumerate}
\item On $E=\operatorname{ran}B$ the law of $y=Bu$ has Poincar\'e
constant at most $C$ for the Euclidean metric. In particular,
$\operatorname{Cov}(u)\preceq C(B^*B)^{-1}$ on the free coordinates.
\item The entropy is $C^{1,1}$ and
$\alpha I\preceq -F''(c)\preceq C I$ in the distributional sense.
The components $\lambda_e(c)=\partial_e F(c)$ satisfy
$\alpha\le\lambda_e(c)\le 1/c_e$.
\item For a fixed $\alpha'>0$ and any $c'>0$,
\[
 F(c')\le F(c)+\lambda(c)\cdot(c'-c)
       -\alpha'\sum_e\min\{|c'_e-c_e|^2,|c'_e-c_e|\}.
\]
\end{enumerate}
\end{proposition}

\subsection{Slacks and local exposure of a facet}

Take $|c_e-1|\le 2a$ with $a<1/16$. The one-dimensional survival
function of $S_e$ is log concave by Pr\'ekopa's theorem \cite{Prekopa}. Its value at
zero is one and its integral on the positive half-line is $c_e$. Thus
the density at zero is at most $1/c_e$, and all fixed moments of $S_e$
are bounded uniformly. For the latter assertion use Markov's inequality
at $2c_e$ and log concavity beyond that point. At any support $c>0$
the derivative $\lambda_e$ equals this one-sided density by slicing.
Indeed coinciding supporting facets are excluded by the distinct root
directions and the positivity of $c$. A redundant inequality touching
only on a lower-dimensional set has zero density there. Slicing gives
continuous derivatives in a neighborhood at fixed tilt, and the optimum
tilt varies continuously by coercivity and uniqueness. This proves the
assertion for $F$ by the envelope formula. At fixed tilt the logarithm
of the integral is concave in the supports by Pr\'ekopa, hence so is $F$.

Suppose $J$ is a matching of edges, or a matching together with up to
three row-independent edges disjoint from the matching. For intervals
$I_e$,
\begin{equation}\label{eq:contacttiny}
 \mu(S_e\in I_e,\ e\in J)\le C^{|J|}\prod_{e\in J}|I_e|.
\end{equation}
Choose a linear map $D$ from the selected edge coordinates to the sites
with $B_JD=I$, supported on their endpoints. For the matching move one
free endpoint per edge. For the three extra rows use the right inverse
on their free endpoints, of bounded norm by integrality and bounded
entries. Project out the mean on an unpinned torus. For $z$ uniform in
$[-1,1]^J$, replacing $u$ by $u+Dz$ enlarges at most $C|J|$ supports
by a bounded amount. The average of the translated weight is at least
$e^{-C|J|}$ times the original by Taylor's inequality and Jensen.
After translation, each admissible inverse $z_e$ is confined to an
interval of length $|I_e|$. The integral on the enlarged supports at the
original tilt costs at most $e^{C|J|}$ by the supporting plane there at
the original supports, since $\lambda_e\le1/c_e$. This proves
\eqref{eq:contacttiny}.

We will need a bound on the oscillation of the log density on a fixed
set of moving sites. Integration by parts gives
$\mathbb E(\nabla H-h)= B^*\lambda$. The sign follows by differentiating
the indicators of $S_e\ge0$. Thus every component of this mean is bounded.
Brascamp--Lieb \cite{BL} applied to each $\partial_i H$, with an extra positive
quadratic tending to zero if necessary, gives
$\operatorname{Var}(\partial_i H)\le\mathbb E H''_{ii}\le K$.
Consequently on any fixed number of sites, with arbitrarily high fixed
probability the components of $\nabla H-h$ are bounded by a fixed constant.

\begin{lemma}\label{lem:contactfiber}
For every fixed $p>0$ and each edge $e$, a fixed neighborhood of its
free endpoints has a set of exterior data of probability at least $1-p$
with the following properties. In the fiber over these data the chamber
has bounded diameter and a ball of fixed positive radius. Its facet
$S_e=0$ contains a disk of fixed positive relative radius, and the
conditional density relative to uniform measure is between two positive
constants. The constants can depend on $p$. On an unpinned
torus fix the translation by setting the value at a site outside the neighborhood to zero. The energy is still
evaluated on the zero-average representative.
\end{lemma}
\begin{proof}
Use a witness sampled from $\mu$. The following short-path estimate
will be used several times. For a sufficiently small fixed $\eta>0$,
the probability of a simple path of length $n$ from a prescribed site
with $\sum_{f\ \mathrm{on\ path}}\min(1,S_f)\le\eta n$ is at most
$e^{-cn}$. Indeed at least half the path has $S_f\le2\eta$, and one
can extract a matching of at least $c'n$ such edges. Use
\eqref{eq:contacttiny} and count at most $24^n$ paths with designated
subsets. We can take $\eta$ arbitrarily small.

First suppose no pin is close. Take $e=(i,j)$, $v=b_e$, $o=(i+j)/2$
in its local material chart. To hit this facet, add to $u$ the field
\[
 f_i=S_e v/(2|v|^2),\qquad f_j=-f_i,\qquad
 f_x=C S_e\,\operatorname{proj}_{\{|z|\le4\}}(x-o)\quad(x\ne i,j).
\]
It has $(Bf)_e=-S_e$, and every other increment is nonnegative.
This follows from monotonicity of projection away from $i,j$. At an
edge of direction $w\ne v$ from $i$ use
$w\cdot(w-v/2)\ge1$, and likewise at $j$. Its supremum is at most
$C'S_e$. Let $\chi$ be one on the two endpoints and their neighbors,
decreasing linearly to zero at distance $C''S_e$ from that set in
the path metric with costs $\min(1,S_f)$. For $C''$ sufficiently
large the perturbation $\chi f$ leaves every other gap at least
$S_f/2$. By the moment bound and the short-path estimate the
perturbation is supported in a fixed ball except on an event of
probability at most $p/4$. This fixes the distance to pins needed
in this first case.

For the remaining edges a pin is within the preceding fixed distance.
Use a different field $f$, now setting $f=0$ except at the free
endpoints of $e$. Choose their values along $v$ to give $(Bf)_e=-c_e$,
splitting the shift evenly if both are free. For $l\ne e$,
$c_l+(Bf)_l\ge 1-2a-(1+2a)/2\ge 1/4$ after reducing $a$.
Interpolate $u'=(1-\chi)u+\chi f$. For a step $l=xy$, the error from
using different interpolation weights is bounded by
$C|\chi_y-\chi_x|(1+|u_x|+|u_y|)$. Thus it suffices to have $\chi=1$
at the endpoints of $e$ and to let it decrease to zero by path distances
with edge lengths
\[
 d_l=\frac{c_*\min(1,S_l)}{1+|u_x|+|u_y|},
\]
where $c_*$ is a sufficiently small positive constant. This leaves
every other slack at least $c\min(1,S_l)$. Pins can be given any
interpolation weight. Only paths through free vertices are needed
for the cutoff, since on an edge to a pin one can use the weight
of the free endpoint at both ends.

We show that with probability at least $1-p/4$ such a cutoff is
supported inside a fixed large radius. Write $\widetilde u$ for
the interpolant extended by zero. On physical balls of radii $r$ from
a fixed $r_0$ to a fixed large $R$, centered at the nearby pinned
simplex, we have
\begin{equation}\label{eq:contactkorn}
 \mathbb E\sup_{B_r}|\widetilde u|\le C r(1+\log r).
\end{equation}
The constant is independent of $R$ provided $\delta_{\rm geom}$ is small enough
depending on $R$. Here are the details. On a regular tetrahedron,
the six normal increments determine the symmetric gradient. On an
octahedron the axial increment along a diameter is a fixed linear
combination of the twelve normal increments. Indeed summing along
the four edges of the square with vertices $\pm e_i,\pm e_j$
relative to the octahedron center gives $2(a_i+a_j)$, where
$a_i=e_i\cdot(u_{+e_i}-u_{-e_i})$. Solve the three equations
and apply the tetrahedron bound after splitting. Perturbing the vertex
positions by $O(\delta_{\rm geom})$ in each cell gives
\[
 |\operatorname{sym}\nabla\widetilde u|
 \le C\max_{\mathrm{cell}} |Bu|+
          C\delta_{\rm geom}\max_{\mathrm{cell}}|\nabla\widetilde u|.
\]
On a fixed enlargement of $B_R$ the last term has bounded fourth
moment for $\delta_{\rm geom}$ sufficiently small. To see this, use a still
larger fixed patch, adjoining pinned zero values wherever necessary.
For cells connected through faces to a pinned simplex the finite
linear system of root increments has trivial kernel. In fact on
each cell a zero-strain field is a single infinitesimal rigid motion
in the material chart, and three common noncollinear vertices
propagate that motion from cell to cell. A straight path from any
cell toward the pinned simplex, perturbed to avoid lower-dimensional
faces and stopped on meeting a zero exterior, supplies such a chain.
With a bounded number of sites there are finitely many labelled
systems and the resulting bound $C_R$ on fourth moments uses only
the slack moments. Take $\delta_{\rm geom} C_R\le 1$.

Thus the expected fourth power of the $L^4$ norm of the symmetric
gradient on any such $B_r$ is at most $Cr^3$. By the scaled Korn
inequality \cite{KornLp} and Morrey's inequality \cite{skSob} on a ball there is an infinitesimal
rigid motion $t_r+A_r x$, $A_r$ skew, whose expected supremum error
is at most $Cr$. At $r_0$ the pinned simplex bounds the motion.
On each pair of doubled balls the expected difference of the fitted
skews is at most $C$, by restricting both motions to the smaller
ball. Comparing also the constants at the common center proves
\eqref{eq:contactkorn}.

Use disjoint physical dyadic annuli between radii $2^{k_0}$ and
$2^{k_1}$ about this center. Except on an event of probability $p/8$,
every crossing has sum of $\min(1,S_l)$ at least $c 2^k$ in each
annulus, by the short-path bound with $O(2^{3k})$ possible starting
sites and $k_0$ sufficiently large. Use inner subannuli if needed
to avoid counting an edge twice. Set
$X_k=(1+\sup_{B_{2^{k+2}}}|\widetilde u|)/(k2^k)$.
Every path to the outside now has cost at least
\[
 c\sum_{k=k_0}^{k_1}\frac1{kX_k}
 \ge c\frac{(\sum_{k=k_0}^{k_1}k^{-1})^2}
               {\sum_{k=k_0}^{k_1}X_k/k}.
\]
By \eqref{eq:contactkorn} and Markov's inequality this exceeds one
with the required probability on choosing $k_1$ large. These choices
fix $R$ before the tolerance $\delta_{\rm geom}$ is chosen.

In either construction take the fiber on the free sites of the
fixed ball with a few extra layers. With probability at least
$1-p$ all original incident gaps are between fixed positive
constants, by the moment and small-interval bounds, and the log
density gradient is bounded on its sites at the witness.
To bound the diameter, subtract the original witness
and write $J$ for the matrix of the affected rows on the moving
coordinates. Every fiber displacement $v$ satisfies $Jv\ge-S$ there.
On the unit sphere $\|(Jv)_-\|$ has a positive minimum, since a
fiber recession direction would extend by zero to a global one.
There are only finitely many labelled systems on the fixed ball.
Thus the bound on the witness slacks gives a uniform diameter.
The gradient bound at the witness and the Hessian bound then
control the density ratio. The original witness gives an interior
ball and the modified one a
facet disk, since the other slacks have a fixed margin. All these
conclusions concern the exterior data alone.
\end{proof}

In particular the one-sided density at zero is uniformly positive.
To see this, integrate on a cylinder over the smaller facet disk in these fibers.
Also for any scalar $W\in H^1(\mu)$ vanishing in trace on the facet
$S_e=0$, with gradient in the Euclidean coordinates $y=Bu$,
\begin{equation}\label{eq:contacttrace}
 |\mathbb E W|^2\le C_p\mathbb E|\nabla_E W|^2+2p\mathbb E W^2 .
\end{equation}
Indeed on the good fibers the trace Poincar\'e inequality holds
uniformly. To see this, use Poincar\'e on a convex body of bounded
diameter, and bound the squared average on an interior cylinder
by integrating along lines from its zero base. The cylinder has
a fixed fraction of the total volume. Such a cylinder is supplied by
the fixed slack margins of the witness on the facet. Fiber derivatives
are bounded by $C|\nabla_E W|$ since $B$ has bounded operator norm.
Use Cauchy--Schwarz on the bad fibers. These arguments first apply to
smooth functions with their trace term and extend by the trace theorem.

\subsection{The strain covariance and the centered Hessian}

To avoid differentiating a moving polytope, replace its indicators
by the weight with energy
\[
 V_n(S)=\frac n2\sum_e(S_e)_-^2,\qquad
 D_n=\operatorname{diag}\big(n\mathbf1_{S_e<0}\big).
\]
Use a subscript $n$ for the corresponding centered laws and entropies.
For each fixed chart the support parameters may vary over a compact
subset of the positive orthant. The negative parts of the rows of
$Bu$ bound $|u|$ up to a chart-dependent factor by trivial recession.
The regularizations thus have Gaussian upper tails locally uniformly
in the tilt. A common admissible ball and coercivity give uniform
bounds on the optimal tilts. Consequently as $n\to\infty$ and $c_n\to c$,
the laws and all moments converge to those in the chamber, and
$F_n(c_n)\to F(c)$.

We record a variational identity. Use linear coordinates $x$ in
which $Bu=Jx$, either the site coordinates $u$ or the strain
coordinates $y\in E$. The fixed Jacobian changes no derivative.
Let $K_n=H+V_n-h\cdot u$ in those coordinates at the optimizing
tilt. Write $L=-\Delta+\nabla K_n\cdot\nabla$. For a centered
$L^2$ function $f$ with square-integrable derivatives let $g$ solve
$Lg=f$ with mean zero. Then
\begin{equation}\label{eq:contactbochner}
 \mathbb E_n|D^2g|^2+
 \mathbb E_n K_n''[\nabla g,\nabla g]=\mathbb E_n f^2.
\end{equation}
More precisely $\nabla g$ solves
$(L+K_n'')\nabla g=\nabla f$ weakly, the Helffer--Sj\"ostrand
identity \cite{contactjohnsen}. Existence follows by Poincar\'e
at fixed volume. For the regularity needed here use local $H^2$
regularity of the Laplacian in the scalar equation and differentiate
in distributions. Test the differentiated equation against
$\chi_R^2\nabla g$ for a smooth cutoff equal to one on the ball of
radius $R$, with $|\nabla\chi_R|\le C/R$. Cauchy--Schwarz absorbs half
the second derivative term, with error $CR^{-2}\mathbb E_n|\nabla g|^2$.
Letting $R$ tend to infinity gives finite total energy and then the
identity by retesting without the cutoff. Use
$\mathbb E_n\nabla f\cdot\nabla g=\mathbb E_n f^2$.
Only locally Lipschitz first derivatives of the potential are needed.

The same argument works if the Hessian has a finite negative lower
bound, provided the law satisfies Poincar\'e. The cutoff estimate
then includes the lower-bound constant times $\mathbb E_n|\nabla g|^2$.
We will use that version in Section~\ref{sec:contactweak}.

For a support direction $d$ we have
\begin{equation}\label{eq:contactvariational}
 -F_n''(c)[d,d]=\min_{\mathbb E_n U=0}
  \mathbb E_n\big\{|DU|^2+H''[U,U]+
                        |D_n^{1/2}(d+JU)|^2\big\}.
\end{equation}
The minimum is over vector fields in weighted $H^1$.
Indeed differentiation under the integral and minimization in the
tilt give
$\mathbb E_n d^TD_n d-\min_l\operatorname{Var}_n(d\cdot V_n'(S)-l\cdot x)$
on the left. This differentiation is justified by the Gaussian tails
and the fact that all hyperplanes $S_e=0$ are null. Let $f$ be the
optimally detrended scalar, centered. Then $\nabla f=J^TD_n d-l$
and $\mathbb E_n\nabla g=\mathbb E_n x f=0$.
On testing the vector equation against any mean-zero field $Z$,
the term $l\cdot\mathbb E_n Z$ drops out. This is precisely the
Euler equation for the minimum at $U=-\nabla g$. The quadratic part
of the objective there equals $\mathbb E_n f^2$ by
\eqref{eq:contactbochner}, and the linear part equals
$-2\mathbb E_n f^2$ by testing with $U$.

We use the dimension-free Poincar\'e estimate of Song and Zhang
\cite[Theorem~6.1]{contactKLS}. In the covariance formulation of
Bizeul, Klartag and Lehec \cite[Theorem~1.1, (6)]{BKL} it gives on $E$
\[
 \operatorname{Var}_n f\le C_0\lambda_n\mathbb E_n|\nabla_E f|^2,
 \qquad \lambda_n=\|\operatorname{Cov}_n(y)\|.
\]
This follows by making the log-concave law isotropic. The same bound
holds in the limit with $\lambda=\|\operatorname{Cov}_\mu(y)\|$.

Here is a useful passage to boundary traces. In strain coordinates
let $W_n$ have bounded $L^2$ and gradient norms under $\mu_n$, with
$n\mathbb E_n\mathbf1_{S_e<0}W_n^2$ bounded. On each fixed compact
part of the chamber interior the density is bounded below, so weak
compactness and lower semicontinuity give a subsequence with limit
$W$ in $H^1(\mu)$ and both norm bounds. Expectations converge by
Cauchy--Schwarz off such compact subsets. On a disk inside the
relative interior of a facet $e$ with all other slacks strictly
positive, take a short inward cylinder. For varying $c_n$ translate
the cylinder normally to place its base on the shifted facet. On this
cylinder and for an additional outward depth $n^{-1/2}$ the densities
remain bounded below. Integrating in the normal direction gives
a bound on the squared trace norm on the base by
\[
 C\sqrt n\int_{\text{outer layer}} W_n^2\,d\mu_n
 +C n^{-1/2}\int_{\text{outer layer}}|\nabla_E W_n|^2\,d\mu_n=o(1).
\]
The translated functions converge weakly in $H^1$ on the inward
cylinder to the same interior limit, as is seen by testing away from
its boundary. Continuity of the trace map gives zero trace for $W$.
The argument applies componentwise.

In \eqref{eq:contactbochner} use strain coordinates and $f=q\cdot y$
for a unit top eigenvector $q$ of the limiting covariance. For
$W_n=\nabla_E g$,
\[
 \mathbb E_n W_n=\operatorname{Cov}_n(y)q,\quad
 \mathbb E_n|W_n|^2=\mathbb E_n fg\le C_0\lambda_n^2,\quad
 \mathbb E_n|DW_n|^2+\mathbb E_n W_n^TD_n W_n\le\lambda_n.
\]
The second bound uses Poincar\'e for $g$. In the last expression
$W_n\in E$ is viewed as an edge vector. Apply the trace passage to
each component. Summing \eqref{eq:contacttrace} gives
\[
 \lambda^2\le C_p\lambda+2p C_0\lambda^2.
\]
Fix $p<1/(4C_0)$. This proves the uniform covariance bound and hence
the first assertion of Proposition~\ref{prop:contactentropy}.

Next take the minimizing fields in \eqref{eq:contactvariational}
in strain coordinates. For a bounded sequence of values the fields
have bounded $L^2$ norm by their centering and the Poincar\'e bound.
In the limit $U$ has mean zero and $W=d+U$ has vanishing $e$th
component on each corresponding facet. Thus
\[
 |d|^2\le C_p\mathbb E|DU|^2+
       2p\big(|d|^2+C\mathbb E|DU|^2\big)
\]
by \eqref{eq:contacttrace} and Poincar\'e once more. This proves
$\liminf_{n\to\infty}-F_n''(c_n)[d,d]\ge\alpha |d|^2$.

\subsection{An upper bound by moving the close contacts}

We give a trial vector field in site coordinates for
\eqref{eq:contactvariational}. The difficulty is that several
nearby facets can prescribe inconsistent shifts. The cutoff used
below has a square-integrable derivative precisely because the
smallest relevant linear dependencies have rank at least three.

Choose $\eta>0$ small. Let $r_e=\max(S_e,n^{-1/2})$, and take
independent uniforms $U_e,V_e$ in $[1,2]$. Keep the candidate rows
$r_e\le\eta U_e$. Visit these in increasing order of $r_e V_e$,
accepting each row independent of those already accepted. On the
accepted rows solve $B_e T=-d_e$ by the minimum-norm solution.
Project to the mean-zero gauge on an unpinned torus. Average $T$ over all
the uniforms to obtain $T_n$.

Link two rows when they share a free endpoint. Distinct components
of the graph of $\{S_e\le 2\eta\}$ involve disjoint free sites,
and the construction separates over these components. On a component
$C$ with $k$ rows every possible solution has norm at most
$C_1^k |d_C|$. Indeed the independent row matrix has integer entries
and bounded operator norm, and the product of its nonzero singular
values is at least one by the determinant of its row Gram matrix.
The projection on an unpinned torus makes no difference since all rows vanish
on translations.

Here and below, estimates outside $\{\min_e S_e\ge-\eta\}$ are
negligible as $n\to\infty$ at fixed chart. The probability of this
exception is $O_G(e^{-c_\eta n})$ by leaving half the penalty in the
integral. On it the field and its derivatives are bounded by
$C_G(1+\sqrt n)|d|$, as also follows from the next construction.

For a row $e$ within $C$, the derivative of the averaged field with
respect to $r_e$ is bounded by
\begin{equation}\label{eq:contactpriority}
 C_2^k |d_C|\big(\eta^{-1}+r_e^{-1}\mathbf1_{\mathcal A_e}\big).
\end{equation}
Here $\mathcal A_e$ means that the rows in $C$ with $r_f\le3r_e$
contain a linearly dependent subset. Indeed the selection probability
has slope at most $\eta^{-1}$. Conditional on selection, the
distribution of its priority is uniform on $[r_e,2r_e]$ with
total variation derivative bounded by $C/r_e$, in the sense of
difference quotients. If the rows up to $3r_e$ are independent,
a small change of this priority merely reorders an independent
initial set. Its selected rows are all accepted. Conditioning on
the other uniforms proves \eqref{eq:contactpriority} as a local
Lipschitz bound in each argument.

To restrict this estimate to the subspace of realizable slacks,
vary the coordinates one at a time. Strict inequalities $r_f>3r_e$
persist locally, and the component graph cannot grow since rows at
equality with $2\eta$ were included. By Cauchy--Schwarz the sum
of the squared bounds in a component controls the squared local
Lipschitz constant in the Euclidean metric of the slacks.
The derivative of that output block has rank at most $k$, so its
squared Hilbert--Schmidt norm costs at most another factor $k$,
absorbed in the exponential constant. Different blocks have
disjoint outputs. The bounded norm of $B$ gives the same estimate
in the site variables.

Every dependent subset in this component contains three independent
rows when $\min S_e\ge-\eta$. In fact a minimal dependency of rank
at most two has at most three rows. A free vertex of degree one
is impossible, and a free vertex of degree two requires collinear
opposite bonds with equal coefficients. Thus a chain between pins
or a cycle would give a relation with positive coefficients, impossible
when all $|S_e|\le2\eta$ and $c_e\ge 1-2a$. If only one free vertex
is involved, three noncollinear roots of rank two have a relation
with coefficients $\pm1$. To check this, their normalized pairwise
inner products belong to $\{0,\pm1/2\}$. Vanishing Gram determinant
requires all three to have absolute value $1/2$ and the product to be
negative. An odd signed sum of three $c_e$ has absolute value at
least $1-6a$, excluding such a relation for sufficiently small $\eta$.
If a vertex of degree three and another free vertex occur, that
other vertex has degree one since the graph is simple. This covers
all cases.

For each fixed chart and three independent rows $D$, uniformly for
$n^{-1/2}\le t\le 1$,
\begin{equation}\label{eq:contactfixed}
 \mu_n(S_i\le t,\ i\in D)\le C_G t^3 .
\end{equation}
Indeed take their slacks as three coordinates. Leave half of the full
penalty to dominate the remaining variables by a Gaussian as in the
coercivity argument. Integrate the negative half-lines in these
three coordinates using the remaining penalty. It follows that the
expected squared contribution in \eqref{eq:contactpriority} from
$r_e\le t$ and $\mathcal A_e$ is $O_G(t)|d|^2$ by dyadic summation.
Moreover if $S_e<0$ then $e$ is a candidate for $n$ large, and is
accepted unless three independent rows have $S_i\le 2n^{-1/2}$.
Hence
\[
 \mathbb E_n |D_n^{1/2}(d+BT_n)|^2=o_G(1)|d|^2 .
\]

We may now bound the limsup of the remaining terms using the hard
law. For any fixed positive lower cutoff on $r_e$ this follows by
convergence of the densities, using only closed inequalities for
upper bounds and taking a finite dyadic partition. Then remove
that cutoff by \eqref{eq:contactfixed}. For a specified connected
set of $k$ edges the event that it lies in $\{S\le2\eta\}$ has
probability at most $(C\eta)^{c k}$ by \eqref{eq:contacttiny} and
matching extraction. If additionally three specified independent
rows in it have slack at most $t\le 6\eta$, its probability is
at most
\[
 C t^3(C\eta)^{\max(0,c k-C_3)} .
\]
Remove edges touching those three before extracting the matching.
For \eqref{eq:contactpriority} sum over at most $k^3$ possible
triples and over dyadic $t$, using $\sum_{l\ge0} 2^{-l}<\infty$.
Since the number of connected sets of size $k$ containing a given
edge is at most $C_4^k$ by a tree traversal, choosing $\eta$ small
enough absorbs every exponential in $k$. Summing $|d_C|^2$ by its
individual edges proves
\[
 \limsup_n\mathbb E_n(|T_n|^2+|DT_n|^2)\le C|d|^2 .
\]

To center, choose a smooth $f_i\in[0,1]$ equal to one if all incident
slacks exceed $2\eta$, zero if any is below $\eta$, with bounded
derivative. The means $\mathbb E_n f_i$ are bounded below for large
$n$ by \eqref{eq:contacttiny}. Subtract
$(\mathbb E_n T_{n,i})f_i/\mathbb E_n f_i$ at each site and project
out translations on an unpinned torus. This preserves the penalty estimate,
since at a negative slack both endpoint corrections vanish. The
other two terms above still satisfy the same bound with a larger
constant. By $H''\preceq K I$ this proves
$\limsup_n -F_n''(c_n)[d,d]\le C|d|^2$.

At each fixed chart these two bounds hold for every convergent
sequence of supports in the indicated compact cube. They therefore
give locally uniform Hessian bounds for large $n$ for each fixed
direction. Integration on segments and convergence of $F_n$ give
the claimed $C^{1,1}$ estimate and the strong concavity inequality,
also on the larger cube with radius $2a$. To prove the last part of
Proposition~\ref{prop:contactentropy}, first suppose all $c'_e\le L$
for a fixed $L>2$. Use strong concavity on the initial fraction
$a/(2L)$ of the segment from $c$ to $c'$, and concavity on the rest.
This gives a quadratic loss with a constant depending on $L$. For
larger entries truncate at $L>2/\alpha$. Restoring them costs at most
$\sum_{c'_e>L}\log(c'_e/L)$ by the upper bound on the derivative.
This is at most half the corresponding linear increase at the original
tangent, which proves the assertion.

\section{Small nonconvex perturbations of the contact law}\label{sec:contactweak}

Here the contacts are still the linear face constraints. A cap on
the full vector increments supplies a finite bound $L$ in thermal
units. We allow a smooth interaction with negative Hessian in this
section.

\subsection{A consequence of the subgaussian logarithmic Sobolev proof}

Write $R(\mu)$ for the best constant in
$\operatorname{Ent}_\mu(f^2)\le2R(\mu)\int|\nabla f|^2\,d\mu$ for compactly supported smooth $f$.
We use the following extension of the argument in
\cite{contactLSI}. We detail the changes since the distinction
between convexity and approximate convexity is important here.

\begin{lemma}\label{lem:contactsemiconvex}
There is no sequence of centered compactly supported densities
$\mu=e^{-V}$ on Euclidean spaces of arbitrary finite dimensions with
$R=R(\mu)\in(0,\infty)$, $V+\kappa|x|^2/2$ convex, and
\[
 \kappa R\longrightarrow0,\qquad
 R^{-1}\sup_{v\ne0}|v|^{-2}
                   \log\mathbb E_\mu e^{v\cdot X}\longrightarrow0 .
\]
Extended-valued convex potentials are allowed. We can take the
lower semicontinuous hull of the convex function, since this
changes at most its boundary values and the boundary has
Lebesgue measure zero.
\end{lemma}

\begin{proof}
The reference throughout this proof is the September 23, 2026
version of \cite{contactLSI}. We give the changes to its proof
in Sections 3--7. Its theorem for log-concave measures alone
would not justify the assertion with $\kappa>0$.

Assume such a sequence exists and divide $X$ by $\sqrt R$.
The new logarithmic Sobolev constant is one and the new curvature
lower bound is $-\varepsilon$, where $\varepsilon=\kappa R\to0$.
The moment generating function assumption and integration of
the resulting one-dimensional Gaussian tails give (3.1)--(3.2)
with $a\to0$. We may take $\varepsilon\ge0$.

\paragraph{Gaussian regularization and the critical fields.}
Let $\mu_s$ be the law of $Y=X+\sqrt{s}G$, with $G$ standard
Gaussian independent of $X$. Put $R_s=R(\mu_s)$,
$b_s(Y)=\mathbb E(X\mid Y)$, $M_s=Db_s$ and
$K_s=D^2(-\log\mu_s)$. We use $0<s<1/2$.
The posterior potential has curvature at least
$s^{-1}-\varepsilon$. By the positive curvature bound of Lemma 2.1
and Gaussian differentiation as in (3.3),
\[
 0\preceq M_s=s^{-1}\operatorname{Cov}(X\mid Y)
       \preceq(1-s\varepsilon)^{-1}I,\qquad
 -\frac{\varepsilon}{1-s\varepsilon}I
       \preceq K_s=\frac{I-M_s}{s}\preceq s^{-1}I .
\]
The Jacobian $J$ of the heat continuity flow in Lemma 3.2 solves
$\dot J=K_t J/2$. Integrating the lower differential bound on
$|Jv|^2$ and transporting tests by the inverse flow gives
\[
 R_s\frac{1-t\varepsilon}{1-s\varepsilon}\le R_t\le R_s+t-s
 \qquad(0<s\le t<1/2),
\]
where the upper bound uses Gaussian addition. Compact smooth tests
at $s\downarrow0$ and $R_s\le1+s$ give $R_s\to1$ at zero for
each member of the sequence. Hence $R_s$ is locally Lipschitz,
$1-s\varepsilon\le R_s\le1+s$, and $1-s/R_s$ stays bounded
away from zero.

Lemmas 3.3--3.4 apply directly to the convolution of a compactly
supported probability. In Lemma 3.5 the optimizer equation,
the change of density (3.15), and the commutation of one derivative
with the generator use bounded $K_s$ and require no sign. In
particular, writing $\lambda=1/R_s$ and $A_\eta$ for the positive
weighted Laplacian of the critical law $\eta$, both constructions in
Lemma 3.7 give
\[
 A_\eta w=(\lambda I-K_s)w,\qquad R(\eta)\le R_s,\qquad
 \mathbb E_\eta\langle w,K_sw\rangle\le
                    \lambda|\mathbb E_\eta w|^2 .
\]
The last bound follows by pairing with $w$ and applying Poincar\'e
under $\eta$. In the entropy case $w$ is the relative score of the
optimizer law. In the gap case it is the gradient of the first
eigenfunction and $\eta=\mu_s$.

For the translation estimate of Lemma 3.6 set
$d=b_s(Y)-b_s(Y-p)$, with $p$ the mean under the trial law
$\sigma$. The integral of $M_s$ along the translation segment
is a positive matrix of norm at most $(1-s\varepsilon)^{-1}$
taking $p$ to $d$. Thus
$|d|^2\le(1-s\varepsilon)^{-1}p\cdot d$.
The endpoint estimates on $\mathbb E_\sigma b_s$ use only (3.2)
and the upper bound on $K_s$ along the segment. This proves (3.20)
with a bounded extra factor, so (3.16) holds with an adjusted
constant on each compact $J\subset(0,1/2)$. Its gain coefficient
$s^{-2}(1-\lambda s)$ remains positive. Consequently the mean
estimates in both cases of Lemma 3.7 are unchanged. With
$I_w=\mathbb E_\eta|w|^2$, the bound
$K_s^2\preceq s^{-1}K_s+C_J\varepsilon I$ now gives
\[
 |\mathbb E_\eta w|^2\le C_J\sqrt a\, I_w,\qquad
 \mathbb E_\eta|K_s w|^2\le C_J(\sqrt a+\varepsilon) I_w.
\]
The two-sided flow calculation (3.26) therefore yields
\[
 -C_J\varepsilon\le R_s'
     =R_s\mathbb E_\eta\langle w,K_sw\rangle/I_w
     \le C_J\sqrt a
\]
at differentiability points. Integrate from a fixed small positive
time and then send that time to zero. This gives $R_s\to1$ along
the sequence, locally uniformly. At $s=1/8$ the conclusions
(3.28)--(3.30) and the two alternatives of Proposition 3.9 follow.

\paragraph{Entropy loss and prediction.}
In Lemma 4.2 take the base $q=\mu_s$, of curvature at least
$-\varepsilon'$ with $\varepsilon'=\varepsilon/(1-s\varepsilon)$.
For $0<z<1/4$ put $b=1/z$. The initial and all subsequent
observation precisions $B$ in (4.10) satisfy $B\succeq bI$.
The base posterior thus has curvature at least
$B-\varepsilon'I\succeq(1-z\varepsilon')B$. Use $b-\varepsilon'$
in the single-step moment bounds. The observation mesh error
still vanishes at fixed dimension, number of copies and total
precision. In (4.11) the anisotropic curvature bound multiplies
the right side by $(1-z\varepsilon')^{-1}$. The subsequent comparison
with full histories uses $B^{-1}$ and the observation laws, both
unchanged. Thus in the notation of (4.9) we obtain
\[
 2(H_0-H_z)\le (1-z\varepsilon')^{-1}
        \int_0^z \mathbb E_p|\bar w_r(U_r)|^2\,dr.
\]
The same factor enters its linearization (4.23). In either branch
the integral divided by $I_w$ is at most $z$ by conditional Jensen.
The change in the normalized inequality is therefore $o(1)$.
Lemma 4.1 uses (3.16) and the critical field identities already
established. Consequently the integral comparison in Proposition 4.3
still gives the prediction limit $e^{-r}$ for $0<r<1/4$.
The projection bounds in Lemma 4.4 use this limit, (3.2), and
conditional second moments.

\paragraph{The tensor and matrix estimates.}
In Proposition 5.1 retain $K=K_s$, with $\|K\|\le s^{-1}$.
The drift identities and (5.1)--(5.4) have just been verified.
Lemmas 5.2--5.6 use these hypotheses, including the drift
decomposition for centering and the projection estimates for
the symmetric tensors. For the
curvature estimate itself, take $F,P,Q$ as in (5.33).
The bound on $D^*P$ in Lemma 5.7 uses only the upper bound on
$K$ in $D^2(-\log\eta)=K-Q$. Equation (5.31) then gives
\[
 \langle DF,KP\rangle_2
 =\langle(A_\eta-1)F,D^*P\rangle_2
 -\langle DF,(A_\eta-1)P\rangle_2+\langle DF,QP\rangle_2=o(I_w).
\]
By (5.33) and (5.5), the $L^2$ distances of both $P$ and $DF$
from $T_{\ell+1}$ are $o(\sqrt{I_w})$. Replacing both by
$T_{\ell+1}$ costs $o(I_w)$ by the operator norm bound. This
proves (5.6) on the derivative slot, and symmetry gives the
remaining slots.

The positivity needed in Lemma 6.1 can now be recovered exactly.
Write $Z$ for the reduced square root there and put
$N=(1-s\varepsilon)M_s$, so $0\preceq N\preceq I$.
The hierarchy gives $\mathbb E\operatorname{tr}((I-M_s)Z^2)=o(1)$.
Replacing $M_s$ by $N$ changes this by
$O(\varepsilon)\mathbb E\operatorname{tr}Z^2=o(1)$.
The proof of (6.4) applies to $N$ since its deterministic
outlier spaces satisfy the same rank bounds. Thus also
$\operatorname{tr}((\mathbb E N)(\mathbb E Z^2))=o(1)$.
Inserting $(I-N)+N$ between independent copies of $Z$ and using
Cauchy--Schwarz gives $\|\mathbb E Z\|_{\rm HS}=o(1)$ as required.
The remaining arguments of Sections 6--7 use the tensor hierarchy,
this square-root estimate and $R(\eta)\le1+o(1)$. In particular
Propositions 7.2 and 7.9 bound the scalar scale integral uniformly
after taking the sequence limit at fixed time and cap. Lemma 7.10
makes it unbounded as those fixed parameters increase together.
This is the desired contradiction.
\end{proof}

\subsection{The perturbed chart}

In the notation of Section~\ref{sec:contact} suppose also that
$|du|_2\le C|Bu|_2$, where $du$ collects the full edge differences.
For sufficiently small geometric tolerance this follows by the
interpolation bound used in \eqref{eq:contactkorn}, the whole-space
Korn inequality and absorption of the geometric error. Use the
periodic Korn inequality on a torus, extending by zero in any
pinned holes. Take $c_e\in[1-a,1+a]$, and in the centered chamber use the energy
\begin{equation}\label{eq:contactweaklaw}
 H(u)=\tfrac12\langle u,Mu\rangle+
       \sum_j b_*\big((D_j u+q_j )/L_j\big)+W(u).
\end{equation}
Here $0\preceq M\preceq K I$, $D_j$ are the scalar full increments
on all of the edges, $L\le L_j\le25L$, $|q_j|\le L/4$, and $b_*$ vanishes on
$[-1/2,1/2]$, is smooth convex on $(-1,1)$ and blows up at its
endpoints as a fixed power of the inverse distance, up to affine terms. Its exponential
weight is extended by zero outside that interval. The $C^2$ function
$W$ is defined on the whole free space, with
\[
 D^2W[u',u']\ge-\delta|Bu'|^2,\qquad
 \sup_i\|\partial_iW\|_\infty\le\delta,\qquad
 \delta\le L^{-2}.
\]
Here $\delta$ controls the perturbation independently of the
geometric error $\delta_{\rm geom}$. On an unpinned torus we use
the compression of $M$ to the zero-average space and take site
derivatives after projection off translations.

For the purposes of this section we may also soften any of the
contact inequalities by replacing its indicator by the factor
$\exp\{-P_e(S_e)\}$ where
\[
 P_e(s)=m_e(s_-)^2/2,\qquad L^2\le m_e<\infty .
\]
Here $s_-=\max(0,-s)$. Write $m_e=\infty$ at hard contacts.

\begin{proposition}\label{prop:contactweak}
For all sufficiently large $L$, the centered law in strain coordinates
$y=Bu$ satisfies $R(\mu)\le C L$ uniformly in the chart.
\end{proposition}
\begin{proof}
If the asserted uniform bounds failed, we could take
$L\to\infty$ and $\delta_{\rm geom}\to0$, requiring the chart
hypotheses on successively larger fixed neighborhoods.
Thus for each fixed failure probability all geometric requirements
of Lemma~\ref{lem:contactfiber} hold eventually. We first rule
out a sequence of this type such that
\begin{equation}\label{eq:contactbridge}
 R/L\longrightarrow\infty,\qquad R/L^2\longrightarrow0 .
\end{equation}
We verify that the hypotheses are inconsistent, then use continuity
in $W$ to finish the proof.

\paragraph{A transport estimate at the facets.}
Write $\Omega\subset E$ for the interior of the polytope defined
by the hard slacks and cap boundaries, and $p_0$ for the density
of $\mu$ there. For any probability $\nu$ with
$D=H(\nu\mid\mu)<\infty$, let $T$ be the optimal quadratic
transport from $\mu$ to $\nu$, a gradient of a convex function
\cite{Brenier}. Set $U=T-y$. The Otto--Villani inequality
\cite{contactOV} gives
\[
 \mathbb E_\mu |U|^2\le2R D .
\]
For the version with a boundary one can convolve both laws with
a Gaussian of variance $h$. The source constant is then at most
$R+h$ by tensorization, the relative entropy cannot increase, and
the distances converge as $h\downarrow0$.
Also $|U_e|\le C L$ for each edge by the caps. Put
$A=D_{\rm ac}T-I_E$ for the absolutely continuous derivative of
$U$, and let $D^s T$ be the singular part of $DT$, a positive
semidefinite matrix measure. We claim
\begin{equation}\label{eq:contactOT}
\begin{split}
 &\int p_0\,\operatorname{tr}\big[A-\log(I_E+A)\big]
  +\int_\Omega p_0\,d\operatorname{tr}(D^sT)
  +\sum_{e:m_e=\infty} \int_{S_e=0}
       \frac{p_0\,U_e}{|\nabla_E S_e|}\,d\mathcal H^{\dim E-1}
   \le (1+\delta R)D .
\end{split}
\end{equation}
Each term is nonnegative. For the boundary term use the interior
trace of $T$, which belongs to the closed convex hull of the
target support. In particular any affine inequalities satisfied
by $\nu$ almost surely hold there too.

To verify the formula, set $V=-\log p_0$. The change of variables
for convex gradients \cite[Proposition~4.2 and Theorem~4.4]{contactMcCann}
gives $I_E+A>0$ almost everywhere and
\[
 D=\int_\Omega p_0\big(V(T)-V(y)-\log\det(I_E+A)\big)\,dy.
\]
All terms are integrable. In fact $V$ is bounded below and
$\int e^{V/2}d\mu<\infty$ by boundedness of $\Omega$ and $p_0$.
Entropy duality gives $\int |V|\,d\nu<\infty$. The pointwise
Jacobian identity then gives integrability of the log determinant.

Restricting the dual slopes of the transport potential to the
closed convex hull above gives a globally Lipschitz convex
potential with the same gradient almost everywhere on $\Omega$.
Its gradient is locally of bounded variation on the whole space.
The density $p_0$ is $C^1$ up to the faces from inside and vanishes
on the cap boundaries. Thus the trace theorem
and Gauss--Green formula \cite[Theorem~3.87]{contactAFP} give
\[
 \int_\Omega p_0\nabla V\cdot U\,dy
 =\int_\Omega p_0\operatorname{tr} A\,dy+
   \int_\Omega p_0\,d\operatorname{tr}(D^sT)
    -\int_{\partial\Omega}p_0\,U\cdot n\,d\mathcal H^{\dim E-1}.
\]
On a hard facet $n=-\nabla_E S_e/|\nabla_E S_e|$ and
$U\cdot\nabla_E S_e=U_e$. Use
$V(T)-V(y)\ge\nabla V\cdot U-\delta|U|^2/2$ to get
\eqref{eq:contactOT}. Before applying Otto--Villani the upper
bound is $D+\delta W_2^2(\mu,\nu)/2$.

One may add on the left side of \eqref{eq:contactOT} each integrated
Taylor remainder of a convex summand $P$ in the energy, including
each cap and $P_e$ at softened faces. We write
$\mathcal B_P(y,T)=P(T)-P(y)-\nabla P(y)\cdot U$. A linear change
of coordinates of bounded norm with bounded inverse permits optimal
transport for the corresponding metric, replacing $\delta R$ in
\eqref{eq:contactOT} by $C\delta R$ and using the new coordinates
for all the derivatives.

\paragraph{Finite-dimensional projections.}
For $0<t<1$ and two events of positive probabilities, interpolate
the two conditional laws by optimal quadratic transport. The
entropy at the interpolated law is at most the linear interpolation
of the two relative entropies plus
$\delta t(1-t)W_2^2/2$, by displacement convexity
\cite{contactMcCann}. By the transport consequence of logarithmic
Sobolev \cite{contactOV} the squared distance between those laws is at
most $4R$ times the sum of their relative entropies. In particular
for events $A,B$ the probability of their midpoint set is at least
\begin{equation}\label{eq:contactalmost}
 \mu((A+B)/2)\ge
   \{\mu(A)\mu(B)\}^{(1+\delta R)/2}.
\end{equation}
Indeed the conditional entropies are the negative logarithms of
the two probabilities, and every law carried by the midpoint set
has entropy relative to $\mu$ at least the negative logarithm of
its probability. The bound passes to affine projections by taking
preimages. Since $\delta R\to0$, every tight sequence of projections
into a fixed dimension has log-concave subsequential limits. Indeed apply the inequality on
small open neighborhoods of compact sets, bound the left side by the
probability of a closed neighborhood of their midpoint set, and pass
first to the limit and then to shrinking neighborhoods. Iteration and
regularity give all interpolation parameters.

At softened contacts take the target $\nu$ to be the law conditional
on $S_e\ge c_e/2$. This has entropy at most $C\log L$ by
Cauchy--Schwarz, since $\mathbb E S_e=c_e$ and $|S_e|\le CL$.
The Taylor remainder of $P_e$ on the source set $S_e<0$ is at
least $m_e(S_e)_-c_e/2$, so
$\mathbb E(S_e)_-\le C\log L/m_e$. In particular the absolute
first moments of all slacks are bounded and every limiting law
of slacks is supported on the nonnegative orthant.

For clarity, consider any family of scalar affine projections
having probability at least $b>0$ in a fixed interval, which
we may take to be $[-1,1]$. For $p(r)=\mu(X>r)$,
\eqref{eq:contactalmost} gives
\[
 p(2r+1)\le b^{-1}p(r)^{2/(1+\delta R)} .
\]
The exponent is eventually at least $3/2$, and the other tail
obeys the same bound. Starting below $b^2/2$ gives uniform
decay faster than any power by iteration. If the family were
not tight, choose $0<\rho<b^2/2$ small enough that along a
subsequence the $(1-\rho)$-quantile of $|X|$ tends to infinity.
Nonconstant projections have densities. After dividing by this
quantile both tails at one are at most $\rho$, hence the rescaled
laws are tight. A limiting log-concave law would have an atom at
zero of mass at least $b$ and mass at least $\rho$ on
$\{|x|\ge1\}$, impossible. Indeed a log-concave probability on
the line with an atom is a point mass. Thus the original family
is tight, and the same iteration gives uniform moments of every
fixed order. Applied to slacks this preserves their positive
means in every limit, so no limiting slack has an atom at zero.

Let $g_i=h_i-(Mu)_i$ be the affine part of the force at a free site.
These variables are tight. Indeed the incident slacks have, with
uniformly positive probability, values in a small neighborhood of
their means. Otherwise a limiting law would exclude its barycenter
from its support. On any fixed patch the upper caps, including those
incident to the site, are flat with room to spare with probability
tending to one since each increment has variance at most $C R=o(L^2)$
by the linearized logarithmic Sobolev bound, centering and Korn.
On this event translate one free site by a small fixed amount in
the signed direction of a large component of $g_i$. The incident
slacks remain admissible, caps stay flat, and the log density
increases by at least $c|g_i|-C$ for one of six possible translations.
The total integral therefore bounds the probability of this event
with $|g_i|>A$ by $6e^{-cA+C}$. It follows that each scalar $g_i$
has fixed positive probability in a fixed bounded interval, proving
the assertion by the preceding argument.

\paragraph{Simultaneous small gaps.}
Take $J$ to be a matching of arbitrary size, possibly augmented
by up to three independent rows disjoint from that matching,
as in \eqref{eq:contacttiny}. For any fixed $0<\rho<1$,
eventually along our sequence we have
\begin{equation}\label{eq:contactweaktiny}
 \mu(S_e\in I_e,\ e\in J)\le
           \prod_{e\in J}(C_\rho |I_e|)^{1-\rho}.
\end{equation}
Take $x=S_J$ and $z=y-BD (x-c_J)$ where $D$ is the local right inverse
of $B_J$ used for \eqref{eq:contacttiny}. Then $z$ is in the kernel
of restriction to $J$. This affine change of coordinates and its
inverse have uniformly bounded linear parts. This construction also works for
a matching with any fixed number of additional independent rows
disjoint from the matching, using the integer Gram determinant to
bound the corresponding right inverse. In this extension the
constant may depend on the fixed number of extra rows. Transport to the law
conditioned on the indicated intervals, in these coordinates.
By \eqref{eq:contactOT} and convexity of $t-1-\log t$ applied to
the diagonal entries, the relative entropy times $1+C\delta R$
dominates
\[
 \mathbb E\sum_{e\in J}\big(\partial_{x_e} T_e-1-
                              \log\partial_{x_e}T_e\big).
\]
Here $T_e$ is the target coordinate in $x$. On almost every line
parallel to $x_e$ this is a nondecreasing function with values in
$I_e$ almost everywhere on the source interval. Thus the integral
of its absolutely continuous derivative along that interval is at
most $|I_e|$.

With probability at least $1-\rho/4$ the conditional probability
density on such a line is bounded above by a constant depending
only on $\rho$. Indeed the direction changes only a bounded number
of sites before projection off translations. With this probability
there is a witness where all affected slacks have a fixed positive
margin, all affected caps are flat with room to spare, and the
affected affine forces are bounded. On a short fixed segment around
this witness the log-density variation and the first derivative
are bounded. On either side the derivative can increase at rate at
most $C\delta$ in the outward direction by semiconvexity. The
whole line interval has length at most $CL$ by the caps. An
outward increase of the log density therefore has slope bounded
above, and a point beyond the short segment has a preceding short
interval with density at least a constant times its density.
Normalization proves the bound. Jensen's inequality on this event
now gives the contribution at least
$(1-\rho/4)\log(1/(C_\rho|I_e|))$ whenever the latter is positive.
Sum over the rows and use
$(1-\rho/4)/(1+C\delta R)\ge1-\rho$ eventually. Rows with
$C_\rho|I_e|>1$ may simply be discarded. This proves
\eqref{eq:contactweaktiny} uniformly in $|J|$.

These estimates give the conclusion of Lemma~\ref{lem:contactfiber}
with any fixed $p>0$, with the following interpretation if some
contacts are softened. Use the part of the fiber where all incident
contacts are satisfied, and regard points outside it as bad as well.
The probability of a negative slack on a fixed patch tends to zero.
Count such occurrences as failures, taking the path costs to
use $\min(1,\max(0,S_e))$.
All tests in the lemma concern fixed neighborhoods once $p$ is
chosen, and \eqref{eq:contactweaktiny} with $\rho=1/8$ suffices
in the path estimates. On this restricted fiber all touched cap
terms vanish with high probability, since a bounded displacement of
any fixed number of sites preserves flatness at a typical witness.
The affine forces on these sites are tight. This bounds the
log-density oscillation on the restricted fiber. If $e$ is softened,
a fixed small cylinder extends from the facet disk in both directions
while maintaining the remaining slacks and cap margins. To depth
$2/\sqrt{m_e}$ on the negative side the density remains comparable
with the density on the restricted fiber.

\paragraph{Trace bounds for the transport.}
We use a local $L^1$ version of the trace estimate. Put
$\Psi(t)=t-\log(1+t)$ for $t>-1$.
Split $A=A_0+A_1$ at eigenvalue one, retaining the eigenvalues
larger than one in $A_1$. Thus
$|A_0|^2+\operatorname{tr} A_1\le C\operatorname{tr}\Psi(A)$.
View all these matrices as matrices on the ambient edge space by
extending by zero on $E^\perp$. For the good fibers of a given
edge $e$ we have
\[
 \int_{\rm good}|U_e|\,d\mu\le C_p(\beta_e+\omega_e)
\]
where
\[
 \sum_e\beta_e^2+\sum_e\omega_e\le C_p(1+\delta R)D .
\]
In detail, on each good fiber use $L^1$ Poincar\'e on its convex
body and compare its mean with the mean on the cylinder over the
facet disk. Integrate to the base of the cylinder. This bounds
the integral of $|U_e|$ by its derivative variation and its absolute
trace integral. For a convex body of fixed dimension and diameter,
the $L^1$ Poincar\'e bound follows also by integrating differences
along segments and changing variables on each half segment. These
arguments apply to functions of bounded variation by slicing or
approximation with their traces.

In integrating the resulting estimates recall that the fiber uses
only the fixed site directions $B_I$, hence only finitely many
neighboring edge directions $f\sim e$. Thus the absolutely continuous
derivative term from $A_0$ is bounded by
$\beta_e=\int p_0\sum_{f\sim e}|(A_0)_{ef}|$, and
$\sum_e\beta_e^2\le C_p \int p_0 |A_0|^2$.
For $A_1$ and $D^sT$ use
$2|A_{ef}|\le A_{ee}+A_{ff}$ for positive matrices, also for
their Radon--Nikodym derivatives with respect to their trace
measures. The sum of these contributions is bounded by $C_p$ times
the corresponding trace terms. Here one uses the slicing theorem for
directional derivatives of functions of bounded variation
\cite[Theorems~3.107--3.108]{contactAFP}, with the directions given by columns of $B_I$. For the boundary integrate in site coordinates
$(v,z)$ with moving block $v$ and exterior $z$, and let $J_0$
be the constant volume Jacobian to $y$. For the affine slack
the coarea formula
\cite[Theorem~2.93]{contactAFP} gives the identity of measures
\[
 \frac{d\mathcal H^{\dim E-1}(y)}{|\nabla_E S_e|}
   =J_0\,dz\,\frac{d\mathcal H^{\dim v-1}(v)}{|\nabla_v S_e|}
       \quad(S_e=0).
\]
Here $\dim v$ is the number of moving coordinates, and
$|\nabla_v S_e|$ lies between fixed positive constants. The same
$J_0$ multiplies the fiber volume integral. Thus the integrated
trace costs at most a constant times the boundary term of
\eqref{eq:contactOT}, independently of the full dimension.
These nonnegative terms constitute $\omega_e$. Incidence of all
the fixed neighborhoods is bounded, so \eqref{eq:contactOT} proves
the asserted bounds.

At a softened contact replace the base trace by an average over the
depths $1/\sqrt{m_e}\le -S_e\le 2/\sqrt{m_e}$ in the extended
cylinder. The integrated variation is controlled as before. On
this strip
\[
 \sqrt{m_e}|U_e|\le C\big(\sqrt{\mathcal B_{P_e}(y,T)}
                                +\mathcal B_{P_e}(y,T)\big).
\]
Indeed for $S_e(T)\le0$ the remainder is $m_e U_e^2/2$.
For $S_e(T)>0$ the linear term also controls the overshoot through
zero. Cauchy--Schwarz and the Taylor remainders in
\eqref{eq:contactOT} give precisely the same bounds for $\beta_e$
and $\omega_e$. Throughout these arguments a restricted fiber is
compared with its cylinder using unnormalized densities and the
same ambient normalizing constant.
Taking account of the independent bound $C L$ on $|U_e|$, we have
\[
 \left(\int_{\rm good}|U_e|\,d\mu\right)^2
 \le C_p(\beta_e^2+L\omega_e).
\]
For the remaining points, including the discarded parts of
restricted fibers, use Cauchy--Schwarz with their mass at most $p$. Consequently
\begin{equation}\label{eq:contactweakcenters}
 \left|\int y\,d\nu\right|^2
       =|\mathbb E_\mu U|^2
       \le \big(C_p L(1+\delta R)+4pR\big)D.
\end{equation}
If $B_p$ denotes the coefficient of $D$ in this bound, entropy
duality gives $\log\mathbb E_\mu e^{v\cdot y}\le B_p|v|^2/4$
by maximizing $|v|\sqrt{B_pD}-D$. For each fixed $p$ we have
$\limsup B_p/R\le4p$ on \eqref{eq:contactbridge}. Sending
$p\downarrow0$ contradicts Lemma~\ref{lem:contactsemiconvex}.

\paragraph{The convex starting point.}
For $W=0$ we first bootstrap the norm of the strain covariance.
At each fixed chart start with all widths infinite and all contacts
hard, when Proposition~\ref{prop:contactentropy} gives a uniform
constant. Decrease all widths and all finite softening parameters
continuously to their given values, for instance dividing them by
$t\in(0,1]$. Covariance is continuous by dominated convergence
and coercivity of the tilt problem. The domination at zero follows
by retaining a fixed positive penalty on negative slacks, as in
Section~\ref{sec:contact}. Suppose the claimed uniform covariance
bound fails. We can choose a sequence of first crossings at levels
tending to infinity arbitrarily slowly compared to $L$, whose
geometric tolerance tends to zero. At such crossings caps are flat
with room to spare on every fixed patch with high probability by
Korn and the covariance estimate. Repeat the arguments on
finite-dimensional projections and good fibers with $\delta=0$.
No estimate of $R$ is needed there. The interpolating widths may
exceed $25L$, but only their lower bound is needed. In fact
$\mathbb E S_e^2\le C+o(L)$ at the crossing, so conditioning on
$S_e\ge c_e/2$ still costs at most $C\log L$, and the line density
argument requires no length bound in the convex case.

The covariance proof of Section~\ref{sec:contact} now applies.
Continue each upper cap quadratically just before its wall,
using its nonnegative Hessian, and use the same quadratic penalties
on negative slacks as in Section~\ref{sec:contact}.
In the limit the trace argument uses only short cylinders away
from the caps. At softened contacts use the cylinder extending to
depth $2/\sqrt{m_e}$ as above, obtaining the additional term
$C_p\sqrt{m_e}\mathbb E[\mathbf1_{S_e<0}W_e^2]$ in
\eqref{eq:contacttrace}, with $W_e$ the corresponding component
of the Bochner field. Indeed average along the extended cylinder over negative depths
$[1/\sqrt{m_e},2/\sqrt{m_e}]$, using Cauchy--Schwarz on the
normal derivative to compare with the interior. The additional
term is controlled by the Hessian part of
\eqref{eq:contactbochner}, since $\sqrt{m_e}\le m_e$.
Thus for the top covariance eigenvalue $\Lambda$ we obtain
$\Lambda^2\le C_p\Lambda+2pC_{\rm KLS}\Lambda^2$.
Fixing $p<1/(4C_{\rm KLS})$ contradicts the crossing.
This proves that in the convex case the caps are flat on every
fixed patch with high probability. The contradiction from
\eqref{eq:contactweakcenters} now rules out $R/L\to\infty$ in this
case at the prescribed widths, without the second assumption
of \eqref{eq:contactbridge}.

For general $W$ interpolate by $sW$ for $0\le s\le1$. At fixed
chart the optimized tilt is continuous, and the bounded density
ratio between nearby parameters tends uniformly to one in both
directions. The Holley--Stroock comparison \cite{contactHS}
therefore gives continuity of $R$. Indeed for two laws with
density ratio in $[a,b]\subset(0,\infty)$ their constants differ
by a factor at most $b/a$. Compare the energies and use
$\operatorname{Ent}(f^2)=\inf_{r>0}\mathbb E[f^2\log(f^2/r)-f^2+r]$,
whose integrand is nonnegative. At the convex starting point
finiteness follows by adding a strictly positive quadratic, applying
Bakry--\'Emery \cite{contactBE} and removing this bounded addition
on the compact support. If the claimed bound failed, we could now choose
a sequence with final ratios $b=R/L\to\infty$ and stop at the
first crossing of $R/L=\min(\sqrt b,\sqrt L)$. This gives
\eqref{eq:contactbridge}, already excluded.
\end{proof}

\subsection{Shifting the hard and soft walls}

Here put $W(u)=\mathcal W(r+du)$, where $r$ is a free edge
parameter. We may include additional explicit parameters, such
as the prescribed skew at each site, by appending zeros to $du$
in their coordinates. We assume
\[
 \sup_x\left(\|\mathcal W'(x)\|_\infty+
             \|\mathcal W''(x)\|_{2\to2}\right)\le\epsilon .
\]
By Korn and bounded degree, $\delta=C\epsilon$ suffices in
\eqref{eq:contactweaklaw}. Let $F(c,q,r)$ be the centered log
integral with hard contacts and arbitrary widths $L_j\in[L,5L]$, held fixed at the two endpoints. The slacks $c$,
cap centers $q$ and interaction shifts $r$ need not be compatible.
Write $\lambda=F_c$, $\tau=F_q$, $\rho=F_r$, and let
$h_0(s)=\min(s^2,|s|)$.

\begin{proposition}\label{prop:contactweakshape}
For $L$ sufficiently large and $0\le\epsilon\le c_0 L^{-2}$,
at $|c_e-1|\le a$ and $|q_j|\le L/8$ we have
$\lambda_e\in[c_0,C]$, $|\tau_j|\le Ce^{-c_0 L}$ and
$|\rho_i|\le\epsilon$. Write $P=L$ if $\epsilon>0$ and $P=1$
otherwise. Locally $F$ is $C^{1,1}$ with
\begin{equation}\label{eq:contactweaklocal}
 \frac{c_0}{P}|d|^2-C\epsilon |w|^2
 \le -F''[(d,v,w),(d,v,w)]
 \le C\big(|d|^2+e^{-c_0L}|v|^2+\epsilon |w|^2\big).
\end{equation}
The squared Wasserstein distance in $y$ between the centered laws
at the two ends of a segment in this region is bounded by the last
expression times $CP$, with the total changes as directions.

For $c'=c+d>0$, $|q'_j|=|q_j+v_j|<L_j$ and $r'=r+w$ arbitrary,
put
\[
 H=F(c,q,r)+\lambda\cdot d+\tau\cdot v+\rho\cdot w-F(c',q',r').
\]
Then
\begin{equation}\label{eq:contactweakglobal}
 H\ge\frac{c_0}{P^2}\sum_e h_0(d_e)
            -C\epsilon\big(L |v|^2+|w|^2\big)
 \qquad\text{if }\epsilon\le c_0 L^{-7}.
\end{equation}
The constants can be adjusted by shrinking $a$ and the threshold
$c_0$.
\end{proposition}

\begin{proof}
Reduce $a$ once so that $|c_e-1|\le2a$ is in the range of
Proposition~\ref{prop:contactweak}. We first collect consequences
for this enlarged box, $|q_j|\le L/4$, and widths in $[L,25L]$,
allowing also the softened contacts. The fixed-patch conclusions
of that proof now hold uniformly. Indeed $R\le CL$ implies
$R/L^2\to0$ and $\delta R\to0$, the only properties of the
sequence used for those conclusions. Thus the good fibers with a
single fixed sufficiently small $p$ and the matching bound
\eqref{eq:contactweaktiny} with $\rho=1/8$ hold uniformly.
If no fixed geometric tolerance sufficed, a sequence with
tolerance tending to zero would contradict the same estimates.

\paragraph{Tails and first derivatives.}
The derivative $\lambda_e$ at a hard contact is the facet density
as in Section~\ref{sec:contact}. Its lower bound follows from the
good fibers. For any set of hard contacts and $t_e\ge0$, take
the target law in \eqref{eq:contactOT} to be conditioned on
$S_e\ge t_e$ for all of these contacts. Its transport has
$U_e\ge t_e$ in trace on the respective facets. Hence
\begin{equation}\label{eq:contactweaklarge}
 \mu(S_e\ge t_e\ \text{for all selected }e)
 \le \exp\Big\{-\sum_e\lambda_e t_e/(1+\delta R)\Big\}.
\end{equation}
Integrating the singleton bound gives
$\lambda_e\le(1+\delta R)/c_e$.

Write $V_j(s)=b_*(s/L_j)$ and $s_j=D_j u+q_j$. The logarithmic
Sobolev bound, centering and Korn give
$\mu(|s_j|\ge L_j/2)\le C e^{-cL}$ by the usual exponential
moment argument. Moreover $\mu(V_j(s_j)\ge A)\le C e^{-cA}$.
Indeed, for a target conditioned on this event, the cap Taylor remainder
in \eqref{eq:contactOT} is at least $A$ on the flat source part,
which has probability at least $1/2$. Since the first two derivatives
are polynomially bounded in $1+V_j$, Cauchy--Schwarz yields
\begin{equation}\label{eq:contactweakcaps}
 \mathbb E(|V'_j(s_j)|^k+|V''_j(s_j)|^k)\le C_k e^{-c_k L}
\end{equation}
for each fixed $k\ge1$. Differentiation of the integral gives the
claimed first derivative bounds. It also shows that increasing any
cap width from $L_j$ to $5L_j\le25L$ costs at most $Ce^{-cL}$ in centered
log integral, by differentiation with respect to $\log L_j$.

For a softened contact we have
$\mathbb E m_e(S_e)_-\le C$ by the argument following
\eqref{eq:contactalmost}, now with bounded second moments of slacks.
Also $\mu((S_e)_->s)\le C e^{-c m_e s^2}$ by using this conditioning
as target in \eqref{eq:contactOT}, with the Taylor remainder of
$P_e$ on the positive source part. Consequently
$\mathbb E m_e(S_e)_-^2\le C m_e^{-1/4}$ by splitting at
$m_e^{-1/4}$. The derivative of the centered log integral with respect
to $\log m_e$ is $-\mathbb E m_e(S_e)_-^2/2$. Integration to
infinity thus shows that softening a hard contact to strength $L^2$
costs at most $C$ uniformly, even with all the other changes of
this paragraph in effect.

\paragraph{Regularization and the local estimates.}
Use the regularizations in \eqref{eq:contactvariational} with
strength $n$ and continue each cap quadratically just before its
wall with the matching first and second derivatives. The cutoff
point increases to the wall and is chosen in the power-law region.
Use strain coordinates and set $u=B^{-1}y$ on $E$. For each fixed
chart the regularized laws at converging parameters converge to the
limiting law, including moments, optimizers and log integrals, by
the same domination and interior-ball argument as in
Section~\ref{sec:contact}. The continuation satisfies the same
polynomial derivative bounds in its value, uniformly. For any
fixed chart expectations of the cap derivative powers also converge,
by absorbing such powers into half the cap weight.

We justify the Poincar\'e constants used in the regularization.
For a fixed chart along the indicated sequence the regularized
laws have uniformly finite logarithmic Sobolev constants, which at
this step may depend on the chart. Indeed each cap continuation can
be made uniformly strictly convex in its scalar argument by adding
a bounded smooth function independent of $n$. In the normalized
scalar argument choose an even smooth correction whose second
derivative is one on a closed central interval, is supported in
$(-1,1)$, and has integral zero. Place its negative part in the
power-law region beyond the central interval, and choose the
continuation points still closer to the walls. Multiplying the
correction by a sufficiently small fixed positive number gives
uniformly positive curvature everywhere, since the original cap
has curvature bounded below by a positive constant outside the
central interval. Undoing the normalization gives at least
$c/L^2$ in each scalar increment. Since $|Bu|\le C|du|$, this
absorbs the negative curvature of the perturbation for small $c_0$.
Apply the Bakry--\'Emery criterion \cite{contactBE}
(see also \cite[Lemma~2.1]{contactLSI} for nonsmooth potentials)
and bounded comparison \cite{contactHS} for the finite sum of
added functions.

In fact the limsup of the Poincar\'e constants is at most the
limiting Poincar\'e constant, hence at most $CP$ by
Proposition~\ref{prop:contactweak} and the convex covariance
bootstrap with KLS. To see this, for mean-zero tests of variance one
and bounded Dirichlet integral the preceding fixed-chart bound gives
uniformly bounded entropy of the squares. Their squared integrals
therefore tend uniformly to zero on sets of vanishing probability.
On each compact subdomain of the limiting chamber interior the
densities converge locally uniformly to positive densities, giving
$H^1$ weak compactness and $L^2$ compactness there. Exhaustion and
the entropy estimate preserve means and variances. Lower
semicontinuity of the energy proves the assertion.

The variational formula now reads
\begin{equation}\label{eq:contactweakvar}
 -F_n''=\min_{\mathbb E_n U=0}
   \mathbb E_n\big\{|D_y U|^2+K_n''[(1,U),(1,U)]\big\}.
\end{equation}
Here $K_n$ is the energy in $(t,y)$, excluding the linear tilt,
along the given segment at velocity $(d,v,w)$, and the double prime
on $F_n$ is along that segment. The proof of
\eqref{eq:contactvariational} applies with the optimally detrended
scalar $\partial_t K_n$ and $U=-\nabla_y g$. The vector-field
quadratic form on mean-zero fields is coercive by the preceding
Poincar\'e bound, since the perturbation contributes at worst
$-C\epsilon(|w|^2+|U|^2)$ to the displayed expression.
In particular the value controls
\[
 c\mathbb E_n\big(|D_yU|^2+P^{-1}|U|^2+
                 |D_n^{1/2}(d+U)|^2\big)-C\epsilon|w|^2 .
\]
For the lower bound, take limits as for
\eqref{eq:contactvariational}, using interior compactness and the
boundary trace test on the good fibers. Then $d+U$ has vanishing
$e$th component on each hard facet $e$, and $\mathbb E U=0$.
If $Q$ denotes the liminf of the minimum plus $C\epsilon |w|^2$,
we have $\mathbb E|D_y U|^2+P^{-1}\mathbb E|U|^2\le C Q$.
Summing \eqref{eq:contacttrace} gives
$|d|^2\le C_p Q+2p(|d|^2+C P Q)$, proving the first inequality
of \eqref{eq:contactweaklocal} for a fixed $p<1/4$.

For the upper bound use the centered trial $U=BT_n$ from
Section~\ref{sec:contact}. This trial depends only on slacks, so
its derivative in $y$ is controlled directly by
\eqref{eq:contactpriority} without applying $B^{-1}$ to the input.
All estimates there at fixed volume continue to hold by the same
domination. In the uniform estimates for the hard limiting law use
\eqref{eq:contactweaktiny}, giving the exponent $21/8>2$ in
place of $3$ for the triple, still summable. For a specified site
$i$, the same component count gives
\[
 \limsup_n(\mathbb E_n|T_{n,i}|^4)^{1/2}
          \le C\sum_e e^{-c\operatorname{dist}(i,e)}|d_e|^2.
\]
Indeed for each connected set of $k$ edges touching the site the
square of the field is bounded by $C^k |d_C|^2$. Use the triangle
inequality in $L^2$ and the square root of the matching bound, taking
$\eta$ in the trial small enough. Centering costs at most the same
estimate up to constants. On an unpinned torus apply this
site estimate before subtracting the spatial mean, since cap
differences kill translations. By decreasing $\eta$ we can make
the decay exponent larger than the exponential growth rate of
balls in the bounded-degree graph. Hence summing the displayed
right side over sites costs at most $C|d|^2$. By
\eqref{eq:contactweakcaps} and Cauchy--Schwarz the cap contribution
$\mathbb E_n\sum_j V_j''(s_j)(v_j+D_j T_n)^2$ therefore has limsup
at most $C e^{-cL}(|v|^2+|d|^2)$. The other terms are bounded as
before using $\|M\|\le K$ and the upper bound on the perturbation.
This proves \eqref{eq:contactweaklocal} by the same integration on
segments as in Section~\ref{sec:contact}.

For the Wasserstein bound observe that the minimizing field in
\eqref{eq:contactweakvar} solves the continuity equation for the
regularized centered laws along the segment. Indeed the derivative
of the log density is precisely the negative of the centered,
detrended scalar used to define $g$. The Poisson equation gives the
continuity equation against each smooth test. The field can be taken
measurable in the segment parameter by Galerkin approximation on a
countable dense family of smooth tests. Its squared norm integrates
to at most $CP$ times the right hand side of
\eqref{eq:contactweaklocal}, up to an error vanishing at fixed chart,
by coercivity and the segment bounds. Apply the dynamic transport
bound of Benamou and Brenier \cite{contactBB}, in the distributional
form of \cite[Proposition~3.30]{contactAG}, and pass to the limit
using moment convergence.

\paragraph{The tangent for arbitrary supports.}
First take $\epsilon>0$ and $|d_e|\le C_1L$, where $C_1$ is a fixed
large constant. Write $\mu,\nu$ for the two centered laws. Let
$J_c=\{e:|d_e|>a/2\}$ and $J_q=\{j:|v_j|>L/8\}$. Make just the
small changes, setting $d_e=0$ on $J_c$, $v_j=0$ on $J_q$, and
making the entire change $w$. Denote this parameter by $*$, its
centered law by $\mu_*$, and its centered log integral by $F_*$.
We use \eqref{eq:contactweaklocal} on the slightly larger parameter
range, as allowed above. Finally let $\widetilde\mu$ be the centered
law obtained from $*$ by softening the contacts in $J_c$ to strength
$L^2$ and enlarging the caps in $J_q$ to width $5L_j$. The changes are
relaxations. On the target chamber $|D_j u+q_j|<2L_j+L/8$
for $j\in J_q$, so every enlarged cap is flat. Both $\mu_*$ and $\nu$ are absolutely
continuous with respect to $\widetilde\mu$. The cost estimates above
give
\[
 0\le\widetilde F-F_*\le C(|J_c|+|J_q|),\qquad
 H(\mu_*\mid\widetilde\mu)\le C(|J_c|+|J_q|).
\]
Here relative entropy is written with its arguments to distinguish
it from the tangent deficit $H$. All linear tilts cancel in these
comparisons by centering. The extra soft penalties on the target
support are bounded by $C L^4 |J_c|$ by the original target caps,
so
\[
 H(\nu\mid\widetilde\mu)\le
      \widetilde F-F(c',q',r')+ C L^4 |J_c|.
\]
Expanding $F_*$ at the base by \eqref{eq:contactweaklocal} cancels
the small linear terms and the full $\rho\cdot w$. The remaining
linear terms have size at most $C(|d|^2+|v|^2)$ since only large
changes remain. By the local Wasserstein estimate, the transport
consequence of the logarithmic Sobolev bound for $\widetilde\mu$,
and the triangle inequality, we have proved
\begin{equation}\label{eq:contactweakfar}
 W_2^2(\mu,\nu)\le
    C L\big[H+C(L^4|d|^2+|v|^2+\epsilon |w|^2)\big].
\end{equation}

Interpolate $\mu,\nu$ by optimal quadratic transport in $y$. The
interpolated law is centered and admissible at the linearly
interpolated parameters because all the constraints are affine.
Displacement convexity of negative differential entropy, convexity
of the mass and caps, and the lower curvature of the perturbation
show by the variational formula for the centered integral that
\[
 F_t\ge(1-t)F_0+tF_1-
           C\epsilon t(1-t)(|w|^2+W_2^2(\mu,\nu)).
\]
Use $t=c_2/L$ with a sufficiently small fixed $c_2$, using $|v_j|\le 5L+L/8$, so the initial
segment lies in the local range. The upper bound on $F_t$ from
\eqref{eq:contactweaklocal} now yields
\[
 H\ge c L^{-2}|d|^2-
             C\epsilon(|w|^2+W_2^2(\mu,\nu)).
\]
Substituting \eqref{eq:contactweakfar} yields
\[
 (1+C\epsilon L)H
 \ge (cL^{-2}-C'\epsilon L^5)|d|^2
       -C'\epsilon(L|v|^2+|w|^2).
\]
Take $\epsilon\le c_0L^{-7}$ with $c_0$ sufficiently small.
If $c'_e$ exceeds $C_1L$, first truncate
it to $C_1L$. The corresponding contact is redundant throughout by
the cap bounds. Restoring the original value costs nothing and adds
the positive linear term $\lambda_e(c'_e-C_1L)$ to the deficit.
This gives \eqref{eq:contactweakglobal}.

When $\epsilon=0$ the centered integral is concave jointly by
Pr\'ekopa and infimization in the linear tilt. The derivative in
$c_e$ is at most $1/c_e$ at every admissible parameter by the
survival argument of Section~\ref{sec:contact}. Truncate $c'_e$ at
a sufficiently large fixed constant and interpolate through a fixed
small fraction of the segment, which keeps all offsets in the local
range. The uniform local stiffness and the proof at the end of
Section~\ref{sec:contact} give the assertion with $P=1$.
\end{proof}

\section{Uniform stiffness in a weakly perturbed contact chart}
\label{sec:uniformcontact}

\begin{proposition}\label{prop:contactuniform}
Take the setting of Proposition~\ref{prop:contactweakshape} with
$\epsilon\le c_0L^{-7}$. The Poincar\'e constant in the strain
metric is bounded by a numerical constant independent of $L$.
In \eqref{eq:contactweaklocal}, the corresponding Wasserstein
bound and \eqref{eq:contactweakglobal}, one may take $P=1$.
In the global bound the error can be reduced to
$C\epsilon(|v|^2+|w|^2)$. We give the additional linear gain
for large target supports in \eqref{eq:uniformrestore} below.
\end{proposition}

\subsection{Gaussian observation and the Poincar\'e bound}

\begin{proof}[Proof of the Poincar\'e and local estimates]
We add a weak Gaussian observation. It makes the posterior log
concave. For each fixed edge its original good fibers still
suffice except on a small event in observation space. We use
entropy to sum the contributions of those exceptional events.

Write $X=y=Bu\in E$. Let $\kappa=C\epsilon$ bound the curvature
loss, and set $R=\max(1,R(\mu))\le CL$. In this proof $P$ denotes
the actual Poincar\'e constant of $\mu$. For $\epsilon=0$ we may
take $\kappa$ arbitrarily small and positive. Let
\[
 Y=\sqrt{2\kappa}X+G
\]
with an independent standard Gaussian $G$ on $E$. The posterior
$\mu_Y$ is log concave with curvature at least $\kappa I$ inside
the chamber. Two entropy comparisons will be useful. For an event
$B$ in the observation and its probability $b>0$,
\begin{equation}\label{eq:contactobservation}
 H(\mathcal L(X\mid Y\in B)\mid\mu)\le 2\kappa R\log(1/b).
\end{equation}
Indeed $q(x)=\mathbb P(Y\in B\mid X=x)$ has
$\nabla\log q=\sqrt{2\kappa}\mathbb E(G\mid X=x,Y\in B)$.
Its squared norm is at most $4\kappa\log(1/q)$ by Gaussian
exponential moments. Apply the logarithmic Sobolev inequality to
$\sqrt{q/b}$ and use nonnegativity of the relative entropy to bound
the conditional mean of $\log(1/q)$ by $\log(1/b)$.
In the other direction, writing $\nu_Y$ for the observation law
when $X$ has law $\nu$ and $\pi$ for the original observation law,
\begin{equation}\label{eq:contactobservationreverse}
 H(\nu_Y\mid\pi)\le \kappa W_2^2(\nu,\mu)
                    \le 2\kappa R H(\nu\mid\mu).
\end{equation}
The first inequality follows by integrating the relative entropy
of the two Gaussian translates against an optimal coupling and
using joint convexity.

For each $e$ take the good exterior event of
Lemma~\ref{lem:contactfiber} in the unobserved law with probability
at least $1-p/2$. Call $e$ good at $Y$ if the posterior probability
of this event is at least $1-p$ and $\sqrt{2\kappa}|Y_f|\le1$
for each edge $f$ incident to its fixed patch. Then
\begin{equation}\label{eq:contactpostbad}
 \pi(e\ \text{bad})\le C_p e^{-c_p/(\kappa R)} .
\end{equation}
For the first condition the law of $X$ conditioned on failure
differs from $\mu$ by at least $p/2$ in total variation. Use
Pinsker's inequality \cite{contactPinsker} and
\eqref{eq:contactobservation}. The second follows by
Gaussian tails and $|X_f|\le CL$, since $R\ge1$.
At a good edge the bounded conditional density ratios on good
fibers persist. Indeed the additional log density, up to an additive
constant, is $\sqrt{2\kappa}\,Y\cdot X-\kappa|X|^2$.
On a moving patch only its finitely many incident coordinates
vary, by bounded amounts. The imposed bound on $Y_f$ and
$\kappa|X_f|\le C\kappa L$ therefore bound the oscillation by
$C_p$. The facet disks and the interior balls are unchanged.

Let $P_E$ denote orthogonal projection from the edge space onto
$E$ and $D$ the diagonal projection on the good edges. Put
$K=\kappa I_E+P_E D|_E$. We claim
\begin{equation}\label{eq:contactpostKLS}
 \operatorname{Var}_{\mu_Y}(f)\le C\mathbb E_{\mu_Y}
                \langle\nabla f,K^{-1}\nabla f\rangle .
\end{equation}
To prove this use the covariance argument of
Section~\ref{sec:contact} in the coordinates $\xi=K^{1/2}y$.
Keep the posterior tilt fixed in the approximations and take the
right side $q\cdot(\xi-\mathbb E_Y\xi)$ for a unit top covariance
eigenvector $q$, subtracting the corresponding approximating mean
at each stage. The Bochner solution gives
a field $U=K^{-1/2}\nabla_\xi g$ such that, with $\Lambda$ the
largest eigenvalue and $\mathbb E_Y$ denoting posterior expectation,
\begin{align*}
 |K^{1/2}\mathbb E_Y U|^2&=\Lambda^2, &
 \mathbb E_Y|K^{1/2}U|^2&\le C_{\rm KLS}\Lambda^2,\\
 \mathbb E_Y\big(\kappa|U|^2+|D_\xi(K^{1/2}U)|^2\big)&\le\Lambda,
 &U_e|_{S_e=0}&=0.
\end{align*}
For the last line first regularize the walls as above, at fixed
chart and observation. The quadratic observation is retained in
the approximation and the posterior curvature remains at least
$\kappa I_E$ in $y$ coordinates. Thus the Hessian terms in
\eqref{eq:contactbochner} include $\kappa|U|^2$ and the penalty
on $U_e$ at negative slacks. Lower semicontinuity and the trace
passage give the asserted estimates for the limiting field.
For each good edge use
\eqref{eq:contacttrace} on $U_e$, since the change to $\xi$ on
a moving patch has norm at most $C$. By construction
\[
 |K^{1/2}U|^2=\kappa|U|^2+\sum_{e\ {\rm good}} U_e^2,\qquad
 \sum_{e\ {\rm good}}|\nabla_\xi U_e|^2
 \le |D_\xi(K^{1/2}U)|^2 .
\]
Use also $\kappa|\mathbb E_Y U|^2\le\kappa\mathbb E_Y|U|^2$.
Summing gives $\Lambda^2\le C_p\Lambda+2p C_{\rm KLS}\Lambda^2$.
A sufficiently small fixed $p$ proves the claim by KLS.

We can test the original Poincar\'e constant on a first nonconstant
eigenfunction $f$ of variance one. In fact bounded $H^1$ sequences
are compact in $L^2$ here by the logarithmic Sobolev entropy bound
and interior compactness, exactly as for the regularizations above.
For this function
\begin{equation}\label{eq:contactpostbochner}
 \mathbb E|\nabla f|^2=P^{-1},\qquad
 \mathbb E|D^2 f|^2\le P^{-2}+\kappa/P.
\end{equation}
For precision, first solve the mean-zero Poisson equation at fixed
chart for a smooth bounded right side with mean subtracted, using
the whole-space regularizations of \eqref{eq:contactweakvar}.
Their Poincar\'e constants have limsup at most $P$ as shown
there. Uniform energy bounds and interior compactness pass the
equation to the limit against smooth tests, including those
meeting the facets, by Cauchy--Schwarz in the omitted layers.
For right side $h_n$ and solution $g_n$ the energies converge
since $\mathbb E_n|\nabla g_n|^2=\mathbb E_n h_n g_n$ and the
right side converges by the same argument. In
\eqref{eq:contactbochner} move the curvature loss
$\kappa\mathbb E_n|\nabla g_n|^2$ to the right before using
lower semicontinuity on the left. This also allows us to retain
any positive mass curvature. Smooth tests are dense in the
weighted $H^1$. To see this, first contract the argument towards
zero and then mollify. The contraction operators are
uniformly bounded near factor one since the density at $x$ divided
by that at the contracted point is bounded, by semiconvexity and
bounded support containing zero in its interior. Strong convergence on functions
and gradients follows first on continuous functions and then in
$L^2$ by density. Thus uniqueness identifies the solution. Approximate
the right side $f/P$ in $L^2$. The solutions converge in energy
by Poincar\'e. The Hessian bound for $f$ is therefore
$(1+\kappa P)\|f/P\|_2^2$, giving \eqref{eq:contactpostbochner}
with the mean-zero normalization.

Observation explains at most $2\kappa P$ of the variance of $f$.
For any unit-variance test $g(Y)$ we have
\[
 \operatorname{Var}\mathbb E(g(Y)\mid X)
 \le P\mathbb E|\nabla_x\mathbb E(g(Y)\mid X)|^2
 \le 2\kappa P .
\]
Indeed differentiate the Gaussian convolution first for bounded
$g$. Bessel's inequality against the Gaussian coordinates in an
orthonormal basis of $E$, conditionally on $X$, gives the last bound after subtracting the
mean of $g$. Approximation extends the inequality to $L^2$.
Duality now gives $\operatorname{Var}\mathbb E(f\mid Y)\le2\kappa P$. Also
$K^{-1}\preceq P_E(\kappa I+D)^{-1}|_E$, by maximizing the
quadratic dual over the larger space. With
$f_e=(\nabla_E f)_e$, the variance decomposition and
\eqref{eq:contactpostKLS} now give
\begin{equation}\label{eq:contactpostmain}
 1-2\kappa P\le C/P+
       (C/\kappa)\sum_e\mathbb E[f_e^2\mathbf1_{e\ \mathrm{bad}}].
\end{equation}
To bound this last term apply \eqref{eq:contactobservationreverse}
to the law with density $f_e^2/\mathbb E f_e^2$ relative to $\mu$,
omitting zero coordinates. Test the entropy in the observation by
$s\mathbf1_{e\ \mathrm{bad}}$, $s=c_p/(2\kappa R)$.
By \eqref{eq:contactpostbad} its log exponential moment under $\pi$
is $O_p(e^{-s})$. We obtain
\[
 s\mathbb E[f_e^2\mathbf1_{e\ \mathrm{bad}}]
 \le 2\kappa R\operatorname{Ent}_\mu(f_e^2)
       + C_p e^{-s}\mathbb E f_e^2
 \le 4\kappa R^2\mathbb E|\nabla f_e|^2+
       C_p e^{-s}\mathbb E f_e^2 .
\]
Insert this into \eqref{eq:contactpostmain} and use
\eqref{eq:contactpostbochner}. The added error is bounded by
$C\kappa R^3(P^{-2}+\kappa/P)+C R e^{-s}/P$.
We need only consider $P\ge1$. Then $P\le R\le CL$ and
$\kappa\le CL^{-7}$ make both this error and $2\kappa P$ uniformly
$o(1)$, giving $P\le C$. The same proof applies on the enlarged
local box used in Section~\ref{sec:contactweak}. With this
Poincar\'e bound, the limit and coercivity arguments for
\eqref{eq:contactweakvar} give the local Hessian and Wasserstein
estimates with $P=1$.
\end{proof}

\subsection{The uniform global tangent}

\begin{proof}[Completion of the proof of
Proposition~\ref{prop:contactuniform}]
We sharpen the error term in \eqref{eq:contactweakglobal} to
$C\epsilon(|v|^2+|w|^2)$. For $\epsilon=0$ the result is already
proved. For $\epsilon>0$ retain the relative entropy term in
the proof of \eqref{eq:contactweakfar} to obtain
\begin{equation}\label{eq:uniformfar}
 W_2^2(\mu,\nu)+L H(\nu\mid\widetilde\mu)
   \le C L\big[H+C(L^4|d|^2+L^{-2}|v|^2+\epsilon |w|^2)\big].
\end{equation}
Indeed $|J_q|\le64|v|^2/L^2$ and the linear term on this set is
bounded by $C e^{-cL}|v|^2/L$. On its complement the cap cost
is at most $C e^{-cL}|v|^2$ by the local estimates.

As before first truncate the target supports at $C_1 L$.
Fix $A\ge4$. If all target supports are at most $A$, then
the interpolation argument following \eqref{eq:contactweakfar}
can use a fixed interpolation fraction $t=t(A)>0$ within the
local range. The local stiffness is now numerical. By
\eqref{eq:uniformfar} and absorption this yields
\[
 H\ge c(A)|d|^2-C(A)\epsilon\big(L^{-1}|v|^2+|w|^2\big).
\]
For a general target let $c'_e(s)=\min(c'_e,Ae^s)$ for
$0\le s\le T=\log(C_1L/A)$. Set $d_s=c'(s)-c$ and
$J_s=\{e:c'_e>Ae^s\}$. Denote the associated target law,
deficit and contact derivatives by $\nu_s,H_s,\lambda_s$.
The facet slicing derivative holds also at these arbitrary
supports, by the same finite-chart argument as in
Section~\ref{sec:contact}. In particular $H_s$ is absolutely
continuous. We will not use a Poincar\'e bound on $\nu_s$.

Under $\nu_s$ let $N$ be the integer vector with coordinates
$N_e=\lfloor c'_e(s)+(Bu)_e\rfloor$ for $e\in J_s$. Write
$\nu_{s,n}$ for the conditional law given $N=n$, omitting values
of zero probability. Apply the proof of \eqref{eq:contactOT}
before the logarithmic Sobolev step, transporting $\nu_s$ to
$\nu_{s,n}$. The target slacks are at least $n_e$ also at the
traces, since these bounds are affine. Thus
\[
 \sum_{e\in J_s}\lambda_{s,e}n_e
 \le H(\nu_{s,n}\mid\nu_s)+C\epsilon W_2^2(\nu_s,\nu_{s,n}).
\]
Average over $n$. The mean of each coordinate on the left is
at least $c'_e(s)-1\ge c'_e(s)/2$. The first term on the right
averages to the discrete entropy $I_s$ of $N$. For the second
use the triangle inequality through the relaxed law
$\widetilde\mu_s$ from \eqref{eq:uniformfar}, whose transport
constant is $CL$. Thus
\[
 \mathbb E_n W_2^2(\nu_s,\nu_{s,n})
 \le CL\left[H(\nu_s\mid\widetilde\mu_s)
             +\mathbb E_n H(\nu_{s,n}\mid\widetilde\mu_s)\right].
\]
In fact
\[
 \mathbb E_n H(\nu_{s,n}\mid\widetilde\mu_s)
 =I_s+H(\nu_s\mid\widetilde\mu_s)
\]
by conditioning. By subadditivity and comparison with geometric
laws of the same means \cite{CT},
$I_s\le\sum_{e\in J_s}(1+\log(1+c'_e(s)))$.
Consequently \eqref{eq:uniformfar} gives
\[
 \sum_{e\in J_s}\lambda_{s,e} c'_e(s)
 \le C I_s+C\epsilon L
       \big[H_s+C(L^4|d_s|^2+L^{-2}|v|^2+\epsilon|w|^2)\big].
\]
These constants are independent of $A$. Write $\lambda_0>0$
for the original lower bound on contact pressures. Choose $A$
large enough that $C I_s\le(\lambda_0/2)\sum_{J_s}c'_e(s)$.
Differentiating $H_s$ yields almost everywhere
\[
 H_s'+C\epsilon L H_s\ge(\lambda_0/2)\sum_{J_s}c'_e(s)
       - C\epsilon L(L^4|d_s|^2+L^{-2}|v|^2+\epsilon |w|^2).
\]
The integrating factor $\exp(C\epsilon Ls)$ stays between one
and two. The first term integrates to a fixed multiple of
$\sum_e(c'_e-A)_+$ which together with the bounded-target
lower bound for $H_0$ controls $\sum_e h_0(d_e)$. Since
$|d_s|^2\le C L\sum_e h_0(d_e)$, the error involving $d_s$
is absorbed by $C\epsilon L^6\log L=o(1)$. The other errors
are at most $C\epsilon(|v|^2+|w|^2)$. Restore any originally
truncated supports using their positive linear gain, proving
the assertion.

In fact, with a numerical $A$ sufficiently large, the same
argument gives the stronger estimate
\begin{equation}\label{eq:uniformrestore}
 H\ge c\sum_e h_0(d_e)+
     \sum_e(\lambda_e-\lambda_0/2)(c'_e-A)_+
                       -C\epsilon(|v|^2+|w|^2).
\end{equation}
Indeed choose $A$ so that $C I_s\le (\lambda_0/8)\sum_{J_s}c'_e(s)$,
and retain the original $\lambda_e$ in differentiating the deficit.
The gain for each restored entry before the integrating factor
is at least $(\lambda_e-\lambda_0/8)(c'_e-A)_+$. The factor
$e^{-C\epsilon L T}=1-o(1)$ loses at most
$(\lambda_0/8)(c'_e-A)_+$ since $\lambda_e\le C$. Use the remaining
$\lambda_0/4$ per unit restored to pay the Huber term and absorb
the error as above. Beyond $C_1L$ the entire slope $\lambda_e$
is gained. For $\epsilon=0$ the same conclusion follows by taking
$1/A\le\lambda_0/8$ in the direct derivative bound.
\end{proof}

\subsection{Mass and translation coordinates}
The Poincar\'e and local Wasserstein estimates also hold in
the metric $K=B^*B+M$ on site variables. Indeed given a
mean-zero scalar $f$, solve $Lg=f$ in strain coordinates as in
\eqref{eq:contactpostbochner} and put $U=B^{-1}\nabla_E g$.
The Poincar\'e inequality gives $\mathbb E|BU|^2\le C\mathbb E f^2$.
By Bochner, retaining the mass curvature,
$\mathbb E|M^{1/2}U|^2\le\mathbb E f^2+\kappa\mathbb E|BU|^2$.
Apply Cauchy--Schwarz to
$\mathbb E f^2=\mathbb E\langle\nabla_u f,U\rangle$ in this
metric. For the Wasserstein estimate retain the same mass
term in \eqref{eq:contactweakvar}. Likewise the transport
consequence of logarithmic Sobolev holds with constant $CL$
in this metric by retaining the mass Taylor remainder in
\eqref{eq:contactOT}.

For periodic laws with a translation-invariant interaction and
nonnegative site masses of nonzero total mass, one may keep the
translation coordinate. Indeed write $u=v+\mathbf1 a$ with $v$
of zero ordinary average. Put
$A=\mathbf1^*M\mathbf1$ and
$\widetilde a=a+A^{-1}\mathbf1^*M v$, where $\mathbf1$ inserts
a constant vector. The mass energy separates into the Gaussian
energy $\widetilde a^*A\widetilde a/2$ and the energy on $v$
with matrix $M-M\mathbf1 A^{-1}\mathbf1^*M$. This matrix lies
between zero and $M$. The centered law is the independent
product in these coordinates, and the metric $B^*B+M$ splits
in exactly the same way. The Gaussian factor therefore causes
no loss in the estimates. The centered log integral includes
the corresponding constant Gaussian and Jacobian factors.

\guide{The shape and volume of a crystal}

\section{Thermal strains and the choice of a periodic chart}
\label{sec:pure-skew}

A skew gradient leaves every face slack unchanged. It helps open
the axial contacts, but increases the volume per particle.
The two effects balance at thermal angular size $(\log t)^{1/3}$.
We first prove this on a periodic chart with fixed labels.

Take a sufficiently large even period $\ell$ and put
$\Lambda_\ell=\Lambda/\ell\mathbb Z^3$, $N=\ell^3/2$. Write
\[
 A=I+t^{-1}(S+\Theta),\qquad S=S^{\mathsf T},\qquad
 \Theta x=\omega\times x,\qquad
 X_v=Av+t^{-1}u_v,\qquad\sum_{v\in\Lambda_\ell}u_v=0 .
\]
Write $d_eu=u_{v+b}-u_v$ and $(Bu)_e=b\cdot d_eu$ for a root
edge $e=(v,v+b)$, using one orientation per edge.
The face constraints are exactly
\begin{equation}\label{eq:sk-root}
 g_e=c_b+(Bu)_e\ge0,\qquad c_b=b\cdot S b ,
\end{equation}
as long as the increments in physical coordinates are sufficiently
close to the corresponding roots. They do not involve $\omega$.
At an axial pair $v,v+2e_i$ write
\[
 d=2(S+\Theta)e_i+u_{v+2e_i}-u_v .
\]
The constraint at a vertex of the exclusion body is
\begin{equation}\label{eq:sk-axial}
             d_i+\max_{k\ne i}|d_k|\ge0 .
\end{equation}
Indeed the physical separation is $2e_i+t^{-1}d$.
These two tests suffice for small $\|A-I\|$ and
$t^{-1}\max_e|d_eu|$ by Lemma~\ref{lem:ge-chart}. For instance
$S=\operatorname{diag}(-1,2,2)$, $\Theta=0$ and $u=0$
satisfy every root constraint but fail the first axial test.

Let $Z_\ell(S)$ be the volume defined by \eqref{eq:sk-root}
on the zero-average subspace, with Euclidean measure. Write
$\mathbb P_S$ for normalized volume and $f_\ell=N^{-1}\log Z_\ell$.
The next estimates are uniform in $\|S-I\|\le a_0$ for a sufficiently
small fixed $a_0$. We use the centered contact estimates of
Proposition~\ref{prop:contactentropy}, rescaling the supports by two.

\subsection{The cost of a large vector increment}

For $B_0\in[1,\infty]$ write $\mathbb P_{S,B_0}$ and $Z_{\ell,B_0}$
for the same law and integral with $|d_eu|_\infty\le B_0$ on each
root edge. Set $\psi(s)=\min(|s|^2,|s|)$.

\begin{lemma}\label{lem:sk-huber}
For $B_0$ larger than a fixed constant and any event $E$ of positive
probability under $\mathbb P_{S,B_0}$,
\[
 -\log\mathbb P_{S,B_0}(E)\ \ge\
 c\sum_e\psi((B\bar u)_e),\qquad
 \bar u=\mathbb E_{S,B_0}(u\mid E).
\]
\end{lemma}
\begin{proof}
We need one extension of Proposition~\ref{prop:contactentropy}.
Write $F(c,a)$ for the centered log integral with the extra
inequalities $a_{e,i,\pm}\pm (d_eu)_i\ge0$. For $c$ near two
and all $a_{e,i,\pm}\ge M$ with $M$ a sufficiently large fixed
constant, the covariance bound persists and
\[
       -F''[(d,d_a),(d,d_a)]\ge\alpha|d|^2
\]
in the sense of distributions. We explain the uniformity in $a$.

Suppose provisionally that $\|\operatorname{Cov}(Bu)\|\le C_*$.
Interpolate on the FCC tetrahedra and octahedra, splitting
octahedra along a diameter. As in the proof of
Lemma~\ref{lem:contactfiber}, the symmetric gradient on each
simplex is a fixed linear function of the bond extensions in
its cell. Thus the interpolant $U$ satisfies
\begin{equation}\label{eq:sk-korn}
 \int|\operatorname{sym}\nabla U|^q\le C\sum_e |(Bu)_e|^q,\qquad q=1,2.
\end{equation}
The same proof is local on unions of cells. On the torus
$\int|\nabla U|^2\le2\int|\operatorname{sym}\nabla U|^2$ by Fourier
expansion. Thus $\sum_e|d_eu|^2\le C|Bu|^2$ by fixed simplex
geometry. Each scalar increment is a linear functional of $Bu$
of norm at most $C$, so its centered second moment is at most
$C C_*$.

The proof of \eqref{eq:contacttiny} is unchanged. Enlarge
also the touched coordinate supports by a fixed constant. Each
new support derivative is at most $1/M$ by the one-dimensional
survival argument. Consequently the short-path and slack
estimates of Lemma~\ref{lem:contactfiber} hold uniformly. Its
tilt estimate now includes the bounded contributions from the
new rows. On its good event the original root fiber has bounded
diameter. With arbitrarily high fixed probability all the new
walls touching this fixed fiber lie outside it, by the second
moment bound above and a union bound. Choose $M$ after the
fiber size, the diameter and $C_*$. We obtain
\eqref{eq:contacttrace} for root facets with constants
independent of $C_*$.

Penalizing the extra rows in \eqref{eq:contactbochner} adds
a nonnegative term. The covariance argument there gives a
bound $C$ independent of $C_*$. Choose $C_*>2C$, also larger
than the bound without walls, then fix $M$. Decreasing the
walls continuously from redundant values at fixed volume cannot
reach $C_*$, since the centered moments are continuous by
boundedness of the root chamber and coercivity in the tilt.
In \eqref{eq:contactvariational} the extra terms are squares
involving $d_a$ and the trial field. Dropping them and using
the root traces gives the claimed lower bound.

The last step of Proposition~\ref{prop:contactentropy} therefore gives
the tangent upper bound for $F(c',a')$ with loss
$c\sum_e\psi(c'_e-c_e)$ for arbitrary positive $c',a'$, starting
from $a=B_0{\bf1}$ with $B_0\ge2M$. Indeed truncate the large $c'_e$ at a fixed upper bound. During the initial fixed fraction of the segment
$a$ remains above $M$, and the rest uses concavity.
Restore the large $c'_e$ at fixed $a'$ using the derivative
bound $1/c'_e$ and the positive root slope at the base point,
which follows from the good fibers.

For the translation-invariant supports in the lemma the
optimizing tilt is zero. The translated event $E-\bar u$ has
barycenter zero and lies in the chamber with
$c'=c+B\bar u$, $a'_{e,i,\pm}=B_0\pm(d_e\bar u)_i$.
These supports are positive because $E$ has positive volume.
Jensen's inequality for each linear tilt gives
\[
 \log\mathbb P_{S,B_0}(E)\le F(c',a')-F(c,a).
\]
All first-order terms vanish by translation invariance and
telescoping. This gives the assertion, with the same proof
omitting $a$ when $B_0=\infty$.
\end{proof}

\begin{lemma}\label{lem:sk-cubic}
Take $B_0$ as in Lemma~\ref{lem:sk-huber} and
$H$ sufficiently large with $H\le c_0\ell$. For $k$ prescribed
pairs of root or axial neighbors whose first endpoints have mutual
distances at least $H$,
\[
 \mathbb P_{S,B_0}(|u_q-u_p|\ge H\text{ on every pair})
       \le e^{-c k H^3}.
\]
Consequently for $M\le c_0\ell$ sufficiently large,
\begin{equation}\label{eq:sk-trunc}
       0\le f_\ell(S)-N^{-1}\log Z_{\ell,M}(S)\le C e^{-c M^3}.
\end{equation}
\end{lemma}
\begin{proof}
Specify a coordinate and sign witnessing an increment at least
$H/\sqrt3$ on each pair, at cost at most $6^k$. The conditional
mean $w$ still has these increments and satisfies \eqref{eq:sk-root}.
Put $E=\sum_e\psi((Bw)_e)$. We show $E\ge c k H^3$.

Use disjoint cubes of radius $r=\gamma H$ about the first endpoints,
with $\gamma>0$ small. If the sum of $\psi((Bw)_e)$ on edges in a
cube exceeds $r^3$, the cube is paid for. Otherwise its concentric
half cube has average $|\operatorname{sym}\nabla W|$ bounded by a
constant, by \eqref{eq:sk-korn}, where $W$ interpolates $w$.
There is a rigid motion $Rx+v$, $R$ skew, with average
$|W-Rx-v|$ on this half cube at most $Cr$. The average over $x,y$ of
$|(W(x)-W(y))\cdot(x-y)|$ is bounded by $Cr^2$ by segment
integration, splitting the segment at its midpoint to use the
endpoint with coefficient at least $1/2$. Choose four points in
fixed relative subcubes near four affinely independent corners,
so their six pair errors and four averages against $x$ are all
at most $Cr^2$. The affine interpolant through their values has
bounded symmetric gradient by the six pair errors. Discard its
symmetric part about the cube center. The four remaining estimates
against $x$ bound the average residual by $Cr$, since differences
of the four points give a uniformly conditioned basis after division
by $r$. By simplex norm equivalence the average residual on the
vertices of the concentric quarter cube also obeys this bound.

Unless $|R|\ge cH$, one endpoint of the pair has residual of size
at least $c'H$. This propagates to at least $c''r^3$ vertices
of the quarter cube. Indeed for any vector one can choose a root
having positive projection at least a fixed fraction of its norm,
even after excluding roots in a prescribed proper subspace spanned
by other roots. For this assertion, the roots having nonzero dot
product with a fixed nonzero vector span $\mathbb R^3$. Otherwise
a nonzero $z$ perpendicular to their span would satisfy
$(b\cdot z)(b\cdot v)=0$ for all roots, with $v$ the given
nonzero vector. The six root evaluations determine a symmetric
matrix and $\operatorname{sym}(zv^{\mathsf T})\ne0$. Compactness
gives the uniform fraction. Propagate the positive projection along
the selected root for $\lfloor r/100\rfloor$ steps, losing at most
$\max c_b$ per step by \eqref{eq:sk-root} since $R$ is skew. From
each endpoint of these partial paths choose a second independent
root, and similarly a third outside the first two directions.
Retain a fixed fraction with the same three directions. The three
path lengths then give distinct vertices, all with residual at least
$c'''H$ for small enough $\gamma$. This contradicts the average
bound after decreasing $\gamma$ once more.

For every remaining cube $|R|\ge cH$. Let $\phi_r$ be a smooth
unit-mass kernel supported in a ball of radius $r/8$, obtained by
rescaling a fixed kernel. Integration by parts against the residual
gives $|\nabla(\phi_r*W)-R|\le C$ on the quarter cube. On the
whole torus we have
\[
 |\{|\nabla(\phi_r*W)|\ge cH/2\}|\le C E/H .
\]
Indeed $\Delta W_i=2\partial_j D_{ij}-\partial_i\operatorname{tr}D$,
with summation over $j$ and $D=\operatorname{sym}\nabla W$.
The tensor $D$ splits into fields of squared $L^2$ norm and
$L^1$ norm respectively at most $CE$, by the cellwise linear
representation in \eqref{eq:sk-korn} applied separately to the
small and large bond extensions. Convolution preserves these bounds.
Apply Plancherel and the weak $(1,1)$ bound of Calder\'on
and Zygmund to the double Riesz transforms
\cite[Section~5.3.3]{skCZ}, obtaining $CE/H^2+CE/H$.
For uniformity, rescale to the unit torus. Its inverse Laplacian
kernel is the Euclidean fundamental solution near zero plus a
smooth remainder, as is seen by cutting off the fundamental
solution and solving the remaining smooth equation by Fourier series.
The singular part on each small cube has the Euclidean estimate
on its periodic enlargement, and the bounded kernel away from zero
acts on $L^1$. This proves the measure bound and hence $E\ge ckH^3$.
Lemma~\ref{lem:sk-huber} finishes the probability estimate.

For \eqref{eq:sk-trunc} vary the common wall $B_0$ from $M$ to $c_0\ell$.
By slicing, the logarithmic derivative of $Z_{\ell,B_0}$ is a sum of the
inner traces of the single-coordinate marginal densities at the two
walls. These marginals are log concave with mean zero and
bounded second moment. Their modes are uniformly bounded.
Indeed some point in a fixed interval has density bounded below,
and the whole segment to any mode has at least that density.
Integrating over the unit interval next to a wall thus bounds
its inner trace by $C e^{-c B_0^3}$ by the estimate at $B_0/2$. There are $36N$ walls. The log volume is
locally absolutely continuous by concavity. Integrate and divide
by $N$. Beyond $c_0\ell$ the union bound under the uncapped
law gives failure probability at most $6N e^{-c\ell^3}$, so
this tail costs at most $C e^{-c\ell^3}$ per site.
\end{proof}
\subsection{The entropy loss from small transverse offsets}

\begin{proposition}\label{prop:sk-small}
Suppose $|S-I|\le a_0$ and $|(S+\Theta)e_i|\le M$ for
some $i$, with $M\ge 2$. If $\ell\ge C M$, then
\[
 N^{-1}\log\mathbb P_S(\text{all axial constraints})
          \le -e^{-C M^3}.
\]
\end{proposition}
\begin{proof}
Use disjoint cubical boxes of radius $R=K M$, separated by at
least $R$, each centered at a prescribed axial pair $p,q=p+2e_i$.
There are $n\ge cN/R^3$ boxes. Write
$y_x=(S+\Theta)x+u_x$ in a lift, so every slack is a normal
increment of $y$. Call a box good if $|y_q-y_p|\le K_1M$ and every
simple root path starting at distance at most one root step from
$p$ or $q$, of length $\lfloor R/4\rfloor$, has total slack
greater than $K_2M$. Use large constants $K_1,K_2,K$ in this order.

Any $k$ specified boxes are all bad with probability at most
$e^{-4k}$. Indeed, for failure of the first test use
Lemma~\ref{lem:sk-cubic} with $B_0=\infty$ and
$H=(K_1-2)M$.
For the second test at least half of the edges of a witnessing path
have slack below $10 K_2/K$. Extract a matching of a fixed fraction
of these edges across all specified boxes. Use
\eqref{eq:contacttiny} and count at most $C^R$ path and subset
choices per box. Both estimates can be made less than $e^{-14k}$
for $k$ specified failures of one kind by the choices of constants.
If all $k$ are bad, one test fails on at least half of them.
Sum over the two choices and the at most $2^k$ subsets.

Pin a site outside all boxes to remove translations. Conditional on
the common exterior the interiors are independent. We claim that
in each box the conditional probability of a violation at its central
pair is at least $e^{-C R^3}$ times the conditional probability
of goodness. In a good box group $y_q-y_p$ into bins of diameter
$1/4$, choosing $O(M^3)$ bins. In each bin choose fixed vectors
$f_p,f_q$ with $|f_p|+|f_q|\le C K_1M$ so that
$y_q-y_p+f_q-f_p$ is within $1/4$ of $-e_i$. On all other sites put
\[
 f_x=C'K_1M\,\operatorname{proj}_{\{|x|\le4\}}(x-(p+q)/2).
\]
All root increments of $f$ are nonnegative in their normal direction.
This follows off $p,q$ from monotonicity of metric projection.
At a root step $b$ from $p$ or $q$ use $b\cdot(b\pm e_i)\ge1$
and choose $C'$ large. The targeted axial pair is not a root edge.

Let $J$ consist of the pair and its root neighbors and set
$\chi_x=(1-\operatorname{dist}_g(x,J)/(K_2M))_+$ using the slacks
as path costs. The good-path condition keeps the support well
inside the box. The change $y_x\mapsto y_x+\chi_x f_x$
causes the desired violation while keeping every root slack at
least half its initial value, since $|\chi_x-\chi_{x+b}|\le
g_{x,b}/(K_2M)$ and $K_2$ is large compared with $C'K_1$.

To compare volumes, on the active vertices outside $J$ record one
predecessor forest of shortest paths toward $J$. Null sets of zero
slacks can be discarded. For each given bin and forest, including
the inactive sites, the map is triangular in parent-first order.
The determinant at $x$ with incoming step $b$ is
$1-b\cdot f_x/(K_2M)\ge1/2$. It is one on the other sites.
Each affine map is injective and there are at most $e^{C R^3}$
records. This proves the conditional claim.

Put $\alpha=e^{-C R^3}$ for the lower bound just obtained.
Write $G_i$ for goodness in box $i$ and $\mathcal F$ for the
exterior data. Conditional independence gives
\begin{align*}
 \mathbb P_S(\text{all axial constraints})
 &\le \mathbb E\prod_{i=1}^n
             (1-\alpha\mathbb P_S(G_i\mid\mathcal F))\\
 &=\mathbb E\prod_{i=1}^n(1-\alpha+\alpha\mathbf1_{G_i^c})
 \le (1-\alpha+\alpha e^{-4})^n .
\end{align*}
The last inequality expands the product and uses the bound
on simultaneous failures. Since $n\ge cN/R^3$, this proves the assertion.
The same proof applies to a weight at most one everywhere and
at most $e^{-b}$ on each forced violation, with the weights
multiplied over pairs. Replace $\alpha$ by $(1-e^{-b})\alpha$.
\end{proof}

\subsection{Optimizing over affine periods}

For $0<\delta\le\delta_0$ with $\delta_0$ small and
$\delta t/(\log t)^{1/3}\to\infty$ consider the registered periodic
chart with \eqref{eq:sk-root}, \eqref{eq:sk-axial} and
$|(S+\Theta)b_e+d_eu|_\infty\le\delta t$. Denote its volume by $Z_\ell^{\rm reg}$
and put
\[
 p_\ell(S,\omega)=
 \frac{t-3\log t+N^{-1}\log Z_\ell^{\rm reg}(S,\omega)}
      {2\det(I+(S+\Theta)/t)} .
\]
We have omitted the subextensive translation and gauge factors.
Write $m=(\log t)^{1/3}$.

\begin{proposition}\label{prop:sk-tilt}
Over the compact region $|S|+|\omega|\le\delta t$, every maximizer
for sufficiently large $t$ and $\ell\ge t$ satisfies
\[
 |S-I|\le C m/\sqrt t,\qquad
 |\omega|\le Cm,\qquad
 \min_i|\omega\times e_i|\ge c m .
\]
The same conclusion holds with enlarged constants for log weights
per physical volume within $O(m^2/t)$ of the maximum.
\end{proposition}
\begin{proof}
First $|f_\ell(I)|\le C$. For the lower bound take independently
small values at the vertices in a one-site pinning. For the upper
bound use $3(N-1)$ independent rows of $B$ in this pinning. Their
matrix has integer entries and determinant at least one in absolute
value. The positive slacks sum to at most $12N$, so an ordinary
simplex volume gives the upper bound. The gauge factor is a power
of $N$.

At $S=I$ the root support gradient of $\log Z_\ell$ is constant by cubic symmetry
and lattice translations. Homogeneity gives its value
$(N-1)/(4N)$ per edge. Thus Proposition~\ref{prop:contactentropy}
and $\sum_{b\in V_+}bb^{\mathsf T}=4I$ yield
\[
 f_\ell(S)\le f_\ell(I)+(1-1/N)\operatorname{tr}(S-I)-c\psi(|S-I|).
\]
The six evaluations on the roots determine a symmetric matrix.
Nonpositive support in any direction has zero chamber volume by
telescoping, so only positive supports are needed.

Set $p_*=(t-3\log t+f_\ell(I))/(2(1+1/t)^3)$.
Using the identity
\[
 \det(I+(S+\Theta)/t)
 =\det(I+S/t)+t^{-2}\omega^{\mathsf T}(I+S/t)\omega,
\]
the root bound and Taylor expansion about $I$ in the variable $S$
give
\begin{equation}\label{eq:sk-upper}
 p_\ell(S,\omega)-p_*
 \le C(\log t/t+1/N)^2
      -c\left(\psi(|S-I|)+|\omega|^2/t\right)
      +\frac{\log\mathbb P_S(\text{all axial constraints})}{2N\det A}.
\end{equation}
Indeed the uncanceled linear coefficient is $O(\log t/t+1/N)$.
The quadratic determinant error $C|S-I|^2/t$ is absorbed by
taking $\delta$ small. The axial term is used only near $S=I$.

For the lower bound take $S=I$, $\omega=K m(1,1,1)$ with $K$
large and truncate $|d_eu|_\infty$ at $K m/4$.
The port cutoff then holds for large $t$.
Every axial increment of $u$ then has components bounded by $K m/2$
since it is the sum of two root increments. Thus \eqref{eq:sk-axial}
holds everywhere. Equation~\eqref{eq:sk-trunc} and the determinant
identity give
\[
 p_\ell(I,\omega)\ge p_*-C K^2m^2/t-Ce^{-c K^3m^3}
                   \ge p_*-C' m^2/t .
\]
This proves the first two estimates. If some $|\omega\times e_i|$
is below $c_0m$, Proposition~\ref{prop:sk-small} applies with
$M=2+c_0m$. For $c_0$ sufficiently small the loss is at least
$t^{-1/2}$ for large $t$, excluding such parameters.
The volumes are continuous on the compact domain by dominated
convergence since the equalities define finitely many hyperplanes
of zero measure. The positive trial volume then ensures attainment.
\end{proof}

\section{A local accounting of vacant volume}
\label{sec:sk-void}

In a periodic packing put $D(x)=1-\sum_i{\bf1}_{P+X_i}(x)$,
ignoring boundaries. We divide the vacant volume between the
centers and the space far from every center.
Choose an even smooth bump $\phi$ equal to one on the ball of radius
three and supported in the ball of radius four, $0\le\phi\le1$.
For $T(x)=\sum_i\phi(x-X_i)$ take
\[
 w_i(x)=\phi(x-X_i) f(T(x)),\qquad
 w_\varnothing(x)=1-\sum_iw_i(x)
\]
where $f$ is smooth and positive, $sf(s)\le1$ for $s\ge0$,
$f(s)=1/s$ for $s\ge1$. For example take $1/f(s)=s+\eta(s)$
with $\eta$ smooth, nonnegative, positive at zero and vanishing
for $s\ge1$. Put $V_i=\int w_iD$, including $i=\varnothing$.
Since $w_\varnothing$ vanishes on every solid,
$V_\varnothing=\int w_\varnothing$, even if the solids overlap.
In a packing every term is nonnegative and for any $p\ge0$,
\[
 z^n=e^{p|\Omega|+(t-2p)n}\,
       e^{-pV_\varnothing}\prod_i e^{-pV_i}.
\]
In a free box use the same formula by integrating on its enlargement
by a unit ball and replacing $|\Omega|$ by that enlarged volume.
Even for overlapping solids $\sum_iV_i+V_\varnothing=|\Omega|-2n$,
where the sum is over particles and $\Omega$ is the integration
region. Away from its boundary each $V_i$ is a smooth function
of local relative positions, with uniformly bounded derivatives
through order two for separations at least $1.3$. Indeed the
occupied terms integrate translated smooth weights over the
fixed solid $P$, and only boundedly many centers contribute.

\begin{lemma}\label{lem:sk-void}
For a fixed sufficiently small $\delta_0>0$ there is $c>0$
with the following properties at a center $X_i$. If some root
$b$ has no center $X_i+b+d_b$ with $|d_b|_\infty\le\delta_0$,
then $V_i\ge c$. Otherwise
\[
           V_i\ge c\sum_{b\in V}(b\cdot d_b+|d_b|^2).
\]
The estimates hold on a large torus or away from a free boundary.
In particular each center missing a port at tolerance
$0<\delta\le\delta_0$ has $V_i\ge c'\delta^2$.
\end{lemma}
\begin{proof}
Translate $X_i$ to zero. By packing $w_i$ has a positive lower
bound on the ball of radius three. A packing covering that ball
must match each face of $P$ by the full opposite face of a
neighbor. Indeed a seam inside a face would give, at a generic
point of the seam, a normal section with an angle $\pi$ and one
of $2\pi/3$, leaving $\pi/3$ which no tile can fill. Here the
tile angle follows from the inner product one of adjacent face
normals of length $\sqrt2$. To justify the seam alternative,
the finitely many neighbors meeting the relative interior of
a face there have supporting plane equal to its plane, by convexity
and disjointness of interiors. If no one opposite face covers it,
some edge of a covering face meets its relative interior. One may
avoid the finitely many vertices and noncollinear edge intersections.
The two equal-area faces that match are translates, hence coincide.
If $V_i$ could tend to zero with one fixed port missing at
tolerance $\delta_0$, pass to a subsequence of the boundedly
many centers within distance five. The limiting closed tiles
cover the ball of radius three, since any uncovered open subset
would give positive limiting vacancy. This forces the missing
neighbor to be exactly at its root in the limit, a contradiction.

In the second case hard separation gives $g_b=b\cdot d_b\ge0$.
On a fixed central subdisk of the face a slab of thickness
$g_b/\sqrt2$ is empty. Near a fixed middle subsegment of a ridge
between faces $b,c$, write $x=b\cdot y-1,\ z=c\cdot y-1$ for
the two transverse coordinates of the observation point $y$.
The only possible tiles there are those centered near $0,b,c$.
For clarity, in the exact tiling these three wedges fill a fixed
neighborhood of the subsegment. Any other tile meeting the
subsegment would have interior points in that neighborhood. The
same exclusion in a uniform smaller neighborhood for $\delta_0$
small follows by compactness, and likewise for the central subdisk.
With $d=(b-c)\cdot d_b$, $d'=(b-c)\cdot d_c$, the tiles
satisfy, respectively,
\[
 \{x\le0,\ z\le0\},\qquad
 \{x\ge g_b,\ x-z\ge d\},\qquad
 \{z\ge g_c,\ x-z\le d'\}.
\]
Since $b-c$ is a root, $d'\le d$. If $d>0$, the triangle
$0<x<d,\ x-d<z<0$ is vacant. If $d<0$, the triangle
$0<z<-d,\ z+d<x<0$ is vacant. Each gives vacant volume at
least a constant times $d^2$. For each $b$ the four vectors
$b-c$ span $\mathbb R^3$. For $b=(1,1,0)$ they are
$(1,0,\pm1)$ and $(0,1,\pm1)$.
Summing the bounded number of estimates proves the lemma.
\end{proof}

\subsection{Tapering the volume cost at missing contacts}

We record the linear term at an arbitrary reference $A$ since it
enters the cancellation with the centered chamber pressure. This
argument allows the positions being evaluated in a regular region
to be conditional means, which may violate the axial inequalities.

Take $|S-I|\le1/4$, $|\omega|\le Cm$ and let $\delta$ be a
sufficiently small geometric tolerance with $t\delta^2\gg1+m\delta$.
Use for now a large torus. At positions $X$ in a packing, join all
root neighbors within tolerance $\delta$ and call the set of sites
missing any port $D_0$. Pin all sites within a fixed graph distance
$k_*$ of $D_0$. Additional pinned sites are allowed. In a second
set of positions $Y$, keep all pins fixed and retain every marked
edge $e=(i,j)$ with the same lift and root $b=b_e$ and
\[
 |Y_j-Y_i-b|\le C_0\delta,\qquad b\cdot(Y_j-Y_i-b)\ge0.
\]
Use lifts consistent along the linear interpolation from $X$ to $Y$.
Write $d_e=Y_j-Y_i-Ab$, $Q_e=t d_e$, $q_e=b\cdot Q_e$.
Let $E_f$ consist of edges incident to a free site, $E_p$ of all
other marked edges. Write $N_p$ for the number of pinned sites.

\begin{lemma}\label{lem:sk-taper}
For sufficiently large fixed $k_*$ there are $c,C>0$ independent
of $t$ and $\delta$ such that
\begin{align*}
 |\Omega|-2n
 &\ge n(2\det A-2)+ V_\varnothing(X)
       + c\delta^2 |D_0| - C(1+m\delta)N_p/t\\
 &\quad + \sum_{e\in E_f}
   \left(\tfrac12 (\operatorname{cof}A)b_e\cdot d_e
          + c|d_e|^2-C(b_e\cdot d_e)^2\right).
\end{align*}
The pinned-site error may be replaced by the same expression with
$N_p$ equal to the number in the required collar, if the edge sum
then includes all edges incident to a site outside this collar.
In particular, after multiplication by $p\asymp t$, the adverse
quadratic term is at most $C\delta\sum_{e\in E_f}\psi(q_e)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ge-chart} and the fixed-graph interpolation
argument following it, sites sufficiently far from $D_0$ have
complete charts of any prescribed fixed radius along the whole
interpolation. These charts stay free of extraneous sites.
Wherever a moving site can affect $w_\varnothing$, its chart
ensures $T\ge1$. Hence $V_\varnothing(Y)=V_\varnothing(X)$.
This also holds in a free box. Moreover, for any fixed
distance from $D_0$ all $V_i$ up to that depth are unchanged
if $k_*$ is sufficiently large. A moving site within distance
ten of such a vertex would have it in its chart, contradicting
the graph distance. We can therefore use the exact signed
vacancy identity at $Y$ with nonnegative vacancies near $D_0$.

Denote the value at the center of a complete chart of affine
gradient $F$ by $V(F)$. For $F$ near $I$ we have
$V(F)=2\det F-2$, by integrating over a period cell, since
$w_\varnothing=0$ there. Let $\ell_i^A$ be the differential of the
local function at the chart of gradient $A$, in the increments
$d$. At $I$ it has the representation
\[
 \ell_i^I(d)=\sum_{e\in J_i} a_{ie} b_e\cdot d_e,\qquad
 a_{ie}=|b_e|^{-1}\int_{\text{shared face }e} w_i(x)\,dS(x).
\]
Indeed the derivative of the weight is multiplied by zero vacancy,
and the terms from the translates pair across their shared faces.
Each $a_{ie}$ is nonnegative, $a_{ie}\ge c$ for either endpoint,
and $\sum_i a_{ie}=1/2$ in the complete chart, by the face area
$1/\sqrt2$. Here $J_i$ is a fixed neighborhood of edges which
we enlarge below a bounded number of times.

Extend $\ell_i^A-\ell_i^I$ to edge variables by expressing the
relative positions along fixed paths. The resulting coefficients
are $O(m/t)$, with a translation-invariant rule on complete charts.
They may be chosen so that in the sum $\sum_i\ell_i^A$ each edge
receives exactly the coefficient $\frac12(\operatorname{cof}A)b_e$.
In fact, orient using three primitive basis roots $b_i$ and the
three differences $b_j-b_i$, $i<j$. If $t_b$ is the sum of all
coefficients of orientation $b$ in a single translated rule
$\ell_i^A$, affine differentiation gives
$\sum_b t_b b^{\mathsf T}=2\operatorname{cof}A$.
The target coefficients have the same moment since
$\sum_{b\in V_+}bb^{\mathsf T}=4I$. For $b=b_\nu-b_\mu$, subtract
the pairing of $t_b-\frac12(\operatorname{cof}A)b$ with
$d_{b_\mu,b_\nu}-d_{0,b_\nu}+d_{0,b_\mu}$ in coordinates
based at the site. This expression vanishes on compatible increments and
removes the residual on that difference root.
The remaining residual is supported on three independent roots
and has zero affine moment, so it vanishes. This adjustment uses
only $O(m/t)$ coefficients.

At a complete site we obtain
\begin{align*}
 c\sum_{e\ni i}|d_e|^2-C\sum_{e\in J_i}(b_e\cdot d_e)^2
 &\le V_i(Y)-V(A)-\ell_i^A(d)\\
 &\le C\sum_{e\in J_i}|d_e|^2.
\end{align*}
To see the lower bound, take $J_i$ large enough to include the
edges of a fixed face-connected union of tetrahedra and octahedra
containing all required vertices. Among compatible increments on
this patch the kernel of the six-direction extensions consists of
a common skew motion $d_e=R b_e$. Indeed the simplex argument
for \eqref{eq:sk-korn} gives a skew motion on each simplex, and
agreement on a triangle identifies the motions. Thus distance to
this kernel is bounded by a fixed multiple of the norm of the
extensions. The quadratic Taylor term at $I$ on the kernel equals
$2|r|^2$ by $V(I+R)$, where $Rx=r\times x$. Continuity, bounded
Hessian and Young's inequality give the lower estimate for
$A$ and local increments sufficiently close to the identity chart.
The upper bound is ordinary Taylor expansion.

Write $k_i$ for the distance to $D_0$, allowing infinity.
Choose a fixed $k_0$ giving the full chart for $k_i\ge k_0$,
and on these sites set
$\alpha_i=\min(1,\exp(k_i-k_0-L_0))$, with $L_0$ a large fixed
integer. Set $\alpha_i=0$ elsewhere. Choose $k_*$ larger than
$k_0+L_0$ by a sufficiently large fixed number of layers.
Retain $\alpha_i V_i(Y)$ on the regular sites and the full
deficient-site reserve from Lemma~\ref{lem:sk-void} on $D_0$.
The terms discarded are unchanged nonnegative vacancies.
Restoring $V(A)$ at all sites costs $O(N_p/t)$.
Every edge in $E_f$ receives the exact linear coefficient above
and a positive quadratic term. For $e\in E_p$ the coefficient
of $b_e\cdot d_e$ at $I$ is $a_e=\sum_i\alpha_i a_{ie}\ge0$.
The $O(m/t)$ corrections in the coefficient cost
$O(m\delta N_p/t)$. Put $s_e=b_e\cdot(Y_j-Y_i-b_e)\ge0$.
Since $b_e\cdot d_e=s_e+O(1/t)$, the pinned linear term retains
$\sum_{E_p}a_e s_e$ up to $O(N_p/t)$.

Let $k_1$ bound the graph radius of $J_i$. For
$k_i\ge k_0+k_1$ and $e\in J_i$ the endpoint lower bound and
the taper imply $a_e\ge c\alpha_i$. Since $s_e=O(\delta)$,
the adverse quadratic terms on these pinned edges are absorbed
by half the retained linear sum up to $O(N_p/t^2)$, by bounded
overlap. There are at most $C|D_0|$ remaining sites with
$k_0\le k_i<k_0+k_1$. Their adverse terms are bounded by
$Ce^{k_1-L_0}\delta^2|D_0|$ and hence absorbed by half the reserve
if $L_0$ is sufficiently large. This proves the estimate. Finally
$|q_e|\le C\delta t$ gives the last assertion.
\end{proof}

In a common complete exterior, cancel the identical local
vacancies before estimating Taylor remainders. Equivalently
continue both charts to the same affine end and truncate there,
as in Section~\ref{sec:sk-localvolume}.

\guide{Comparing two fillings with the same exterior}

\section{The one-sided taper in the annular exchange}
\label{sec:swap-caps}

We will exchange two interiors by varying the mixing fraction
across a common annulus. If an edge has little clearance, we
want nearly the same fraction at its two ends. The key point is
that we can choose the fractions using only the regular input.

Let $Q$ be a complete cubical annulus of radius and width comparable
to $r$ in primitive coordinates. Write $X,Y$ for the input fields
in common coordinates, $w=Y-X$ and $d_e w=w_j-w_i$ for $e=ij$.
The two inputs have identical affine rows on the match. On each
edge there is a hard slack $g_e$ and a bounded list of scalar
cap arguments $z$, with $V(z)=b_*(z/L)$ as in
Section~\ref{sec:setup}. In this section $L\ge1$ denotes the
width of the particular argument, and $P_*$ the divergence
exponent of $b_*$ at the wall ($100$ in our application).
Put $h_*=3+P_*/2$. On internal edges set
\[
 \ell_e=\min\left(1,g_e(Y),\min_{z\text{ on }e}
               [2(L-|z(Y)|)/L]^{h_*}\right).
\]
These lengths are uniformly Lipschitz in the local bond differences.
For each cap, writing $m=L-|z(Y)|$, we have
\begin{equation}\label{eq:swap-curvature}
 \ell_e\le C m,\qquad
 \ell_e^2\sup_{|x-z(Y)|\le m/2}|V''(x)|\le C .
\end{equation}
In fact $|V''(x)|\le C L^{-2}(m/L)^{-P_*-2}$ there.

\begin{lemma}\label{lem:swap-short}
Assume the matching bound \eqref{eq:contactweaktiny} for $Y$
and the simultaneous cap tail
\[
 \Pr(V_j(z_j(Y))\ge A_j\text{ for all }j\in J)
              \le \exp(-c\sum_{j\in J}A_j)
\]
for large thresholds. For a large fixed $A_0$ put $k_i$ equal
to one plus the maximum length of a simple path from $i$ having
average $\ell$-length at most $2/A_0$, with maximum zero if there
is no such path. For any fixed $P,d>0$, except on a set of
probability $O(r^{-P})$,
\begin{equation}\label{eq:swap-k}
 \max_{i\in Q} k_i\le C_P\log r,\qquad
 \sum_{i\in B\cap Q} k_i^d\le C_d |B|
\end{equation}
on every lattice cube $B$ of side at least $r^\alpha$, for any
fixed $\alpha>0$. Here $|B|$ counts all its sites. The choice of
$A_0$ need not depend on $P,d,\alpha$.
\end{lemma}

\begin{proof}
For the regular laws the simultaneous cap tail follows from
\eqref{eq:contactOT}. Condition the target on the displayed event
and retain the nonnegative Taylor remainders of all its caps.
For each $j$ the remainder is at least $A_j$ wherever the
\emph{source} cap $j$ is flat. This has probability at least
one half by the estimate preceding \eqref{eq:contactweakcaps}.
Summing the expectations gives the claim, without requiring
simultaneous flatness. For a convex law with the same flatness
bound one can take $\delta=0$.

The probability of $\ell_e\le4/A_0$ simultaneously on a matching
of size $n$ is at most $a^n$, with $a$ arbitrarily small by choice
of $A_0$. Indeed assign a responsible term to each edge, and apply
the joint small-slack or joint cap bound to a fixed positive fraction
of them, paying for the bounded choices. For the cap alternative the
threshold in the cap value tends to infinity with $A_0$, uniformly
in the widths. On any simple path of average length at most $2/A_0$
at least half the edges are this short. Extract a matching of fixed
positive fraction from these edges. Counting paths and choices
therefore gives a bound $e^{-cnu}$ for the event that each of $u$
specified sites at pairwise distance greater than $5n$ in graph
distance starts such a path of length between $n$ and $2n$.
The union of the selected matchings is still a matching. This
also applies to $u=1$. Summing over dyadic $n$ gives
$\Pr(k_i>t)\le C e^{-ct}$ and hence the maximum estimate.

For dyadic $n\le C_P\log r$, color the sites by residues modulo
$C n$ in each coordinate, giving $O(n^3)$ separated classes.
Fix a cube $B$ and a color. The probability that $u$ or more sites
of that color in $B\cap Q$ start the indicated paths is at most
$\binom{|B|}{u} e^{-cnu}$. For $n$ above a fixed constant
depending on $d$, take $u=\lceil |B| n^{-d-6}\rceil$.
This bound is $\exp(-cnu/2)$, smaller than every power of $r^{-1}$
by the size assumption on $B$. Sum over the colors, dyadic lengths
and cubes. Only polynomially many boxes need be considered, since
$Q$ has polynomial diameter and integer endpoints suffice. For
larger cubes the assertion follows by enlargement of the constant.
The contribution divided by $|B|$ is at most
$C n^d n^3 n^{-d-6}$ at this scale, summable over $n$. The shorter
paths contribute a constant deterministically.
\end{proof}

\subsection{The taper and the crossing edges}

Let $s\asymp r/(j+1)^2$ with $j\le C\log r$, and leave room
for two transitions of width $s$. For a fixed $p>0$ put
$d_0=s/(1+p\log r)$. Let $t_i^-,t_i^+$ count the radial layers
from the outer and inner cuts, respectively, starting at zero.
Use the signed depth
\[
 h_i=(s-\max(d_0,t_i^+))_+-(s-\max(d_0,t_i^-))_+ .
\]
It increases from $-s+d_0$ to $s-d_0$, vanishes on the middle
plateau and changes by at most one on every root edge. Set
\[
 d_i=s-|h_i|,\quad D_i=d_i^2/s,\quad u_i=\exp(1-s/d_i),\qquad
 \widetilde h_i=\min_{k\in Q}(h_k+A_0\operatorname{dist}_\ell(i,k)).
\]
The distances use paths in $Q$. For a fixed $b\in(0,1/2)$ such
as $.01$, put
\[
 \lambda_i=\begin{cases}
 (1-b)\exp(1-s/(s+\widetilde h_i))&\widetilde h_i\le0,\\
 1-b\exp(1-s/(s-\widetilde h_i))&\widetilde h_i>0 .
 \end{cases}
\]
Outside $Q$ the exchange fraction is zero on the exterior and one
on the interior. Take a simple minimizing path starting at $i$.
If it has $a>0$ steps, its total length in the $\ell$ metric
is at most $a/A_0$ by comparison with the constant path.
Thus $a\le k_i$. In particular on \eqref{eq:swap-k},
$0\le h_i-\widetilde h_i\le k_i=o(D_i)$. With constants depending on $b,A_0$ this proves
\begin{equation}\label{eq:swap-lambda}
 \min(\lambda_i,1-\lambda_i)\asymp u_i,\qquad
 |\lambda_i-\lambda_j|\le C u_i\ell_{ij}/D_i .
\end{equation}
The second estimate uses $|\widetilde h_i-\widetilde h_j|\le
A_0\ell_{ij}$ and the one-variable derivative bound on each branch.
The ratios of $u_i$ and $D_i$ tend uniformly to one between sites
at distance $O(r^{1-\eta})$ for any fixed $\eta>0$, since the
absolute logarithmic slopes are $O((1+p\log r)^2/s)$.
Between two good inputs the change at $i$ is bounded by
\[
 C\frac{u_i}{D_i}(k_i+k_i')
   \max_{e\text{ within }k_i+k_i'\text{ of }i}|d_e(Y'-Y)|,
\]
by testing the two minimizing paths. For a derivative one may use just
one minimizing path, so its coefficients as a linear combination
of bond differences have absolute sum at most $C u_i k_i/D_i$.
All formulas are locally Lipschitz in the open admissible region.
At ties their approximate derivatives agree almost everywhere
on the equality set. Finally, at distance at least $s+C_P\log r$
from both cuts the entire minimizing path stays on the plateau,
so $\lambda_i=1-b$ exactly.

\begin{lemma}\label{lem:swap-caps}
Suppose both inputs are admissible, $|w_i|\le C r^{.04}$
on $Q$, and \eqref{eq:swap-k} holds. On all edges crossing
either boundary of $Q$ require both input slacks and cap
clearances to be at least $r^{-P_0}$. For each crossing cap
require either $L\le r^{P_1}$ or the stronger fractional clearance
$(L-|z|)/L\ge r^{-P_0}$ in both inputs. For any fixed $n\ge0$,
if $p$ is sufficiently large depending on $P_0,P_1,P_*,n$,
the change
\[
             X'=X+\lambda w,\qquad Y'=Y-\lambda w\quad\text{on }Q
\]
together with exchange of the interiors preserves all matched rows. The
increase in the sum of the two cap energies is at most
\[
          C r^{-n-10}+ C\sum_{i\in Q}u_i D_i^{-2}|w_i|^2
          \le C r^{-n-10}+Cs^{-2}\sum_{i\in Q}|w_i|^2 .
\]
Only $Y$ needs quantitative protection on internal edges.
\end{lemma}

\begin{proof}
At an internal edge take $\lambda=\lambda_i$ and
$\mu=\min(\lambda,1-\lambda)$. Each affine row has outputs
\[
 (1-\lambda)x+\lambda y+e,\qquad
    \lambda x+(1-\lambda)y-e,
 \qquad |e|\le C\mu\ell_{ij}|w_j|/D_i=o(1)\mu\ell_{ij}
\]
where $x,y$ are its input values. This follows from
\eqref{eq:swap-lambda}. For a hard slack both unperturbed
interpolations are at least $\mu g_{ij}(Y)$ and the error fits.
For a cap both have margin at least $\mu(L-|y|)$, so
\eqref{eq:swap-curvature} gives admissibility.

If both outputs belong to the interval between $x,y$, convexity
and their unchanged sum imply no increase in cap energy.
Otherwise $|x-y|\le |e|/\mu$, putting the two inputs and two
outputs within $(L-|y|)/2$ of $y$ for large $r$.
Compare first with the convex interpolations. By Taylor expansion
in $e$ and the mean-value theorem applied to the difference of
their derivatives, the increase is at most
\[
 C\sup_{|v-y|\le(L-|y|)/2}|V''(v)|
                  (|e||x-y|+|e|^2)
     \le C u_i D_i^{-2}|w_j|^2 .
\]
We used \eqref{eq:swap-curvature} once more. Summing uses bounded
degree and comparability of neighboring $D_i,u_i$.

On each crossing edge both output rows, in the original order on
the outside and the reversed order on the inside, differ from
their respective input values by at most
$C r^{.04} r^{-p}$. Indeed only one endpoint is blended,
and the distance of the fraction there from the appropriate
endpoint is bounded by $C r^{-p}$, by $k_i=O(\log r)$.
This perturbation is smaller than half the prescribed margin.
The cap derivative is bounded by
$C r^{P_1 P_*+(P_*+1)P_0}$ in the first case, using the power
law with the absolute clearance. In the second case the derivative
is bounded by $C L^{-1}r^{(P_*+1)P_0}$ regardless of the width.
Taking $p>n+30+P_1P_*+(P_*+2)P_0$ gives total cost
$O(r^{-n-10})$ on all crossing edges. The last inequality
uses $u_i D_i^{-2}=s^{-2}(s/d_i)^4\exp(1-s/d_i)\le C s^{-2}$.
\end{proof}

\section{Local comparison and the exchange of interiors}
\label{sec:exchange}
\begingroup
\newcommand{\exE}{\mathbb E}
\newcommand{\exW}{\mathsf W}
\newcommand{\exH}{\mathsf h}
\newcommand{\exD}{\mathcal D}
\newcommand{\exPhi}{\Phi}

An insertion requires a comparison at each retained exterior,
even if that exterior forces a bond arbitrarily close to a wall.
We transport just the two marginal laws on a common annulus.
The first change exchanges the interiors and leaves an error
proportional to a weak interaction norm times the transport cost.
A second change on the same annulus controls this cost by an entropy
deficit on a regular chart. We first prove the estimates for one
change and explain how to iterate them when both charts are regular.
Proposition~\ref{prop:exchange} then deals with an arbitrary exterior.

\subsection{Conventions for local comparison}

For a free field $v$ write $d_ev=v_j-v_i$ on the bond $e=ij$.
On matched patches of the two charts use the same site, bond and
displacement coordinates. The matching includes the hard contacts,
full scalar caps and all the smooth terms with determining patches
contained there. The masses, when used, enter the energy as
$\sum_i m_i^2|v_i|^2/2$, $0\le m_i\le1$. For the smooth terms write
$w_A$ for an upper bound on the absolute value, gradient norm and
Hessian norm of the term with determining patch $A$, as a function
of its bond differences. The diameter $R_A$ includes this patch.
Use $\delta$ locally for a bound on the smooth terms, separate
from the geometric tolerance. We assume
\begin{equation}\label{eq:ex-weak}
 \sup_i\sum_{A\ni i}w_A\le\delta,\qquad
 \sup_i\sum_{A\ni i}(1+R_A)^H w_A\le C_H .
\end{equation}
We use $H\ge 102$ for comparison without a power of decay, and
$H\ge 2n+100$ for decay of order $r^{-n}$. We assume $L\delta$
is sufficiently small. The constants for the centered law estimates
of Sections~\ref{sec:contactweak} and \ref{sec:uniformcontact} are
assumed throughout. In particular $L$ is the thermal cap width.

In a regular chart use the centered law with its optimizing
linear source. Denote differential entropy by $\exH$ and relative
entropy by $\exD$. On a region $Q$ define
\[
  |v|_{g,Q}^2=\sum_{e\subset Q}|d_ev|^2+\sum_{i\in Q}m_i^2|v_i|^2.
\]
Write $\exW_{g,Q}$ for quadratic Wasserstein distance in this
seminorm, with the infimum over all couplings of the marginals
on $Q$. This is equivalently ordinary quadratic Wasserstein
distance between the images by the linear map defining the
seminorm, by disintegration. We will use
\begin{equation}\label{eq:ex-regular}
 \exW_{g,Q}^2(\nu,\mu)\le C L\,\exD(\nu\Vert\mu),\qquad
 \exE_\mu|\langle f,v\rangle|^2\le C\|f\|_{6/5}^2 ,
\end{equation}
where $\mu$ is regular, $\nu$ a trial law on the full chart, and
$f$ is supported on the complete match. For the first inequality
use Proposition~\ref{prop:contactweak}, the transport implication of
the logarithmic Sobolev inequality \cite{contactOV}, and Korn.
To include the mass cost in the same transport retain the mass
Taylor remainder on the left of \eqref{eq:contactOT}.
The second inequality follows from
Proposition~\ref{prop:contactuniform} and the discrete Sobolev
inequality, with Korn. In particular every fixed moment at one site
is bounded uniformly, by applying Poincar\'e to powers of the
absolute value of the centered coordinate. The same argument for
the average on a block of side $a$ gives second moment $C/a$.

For clarity about gauges, the coordinates in the comparison
region must be free. An affine Dirichlet exterior has this property.
On a massless periodic chart fix the average on a remote set of at
least a fixed fraction of the torus, outside the region of changes.
The change from the zero-average gauge has constant Jacobian.
For the second inequality in \eqref{eq:ex-regular} subtract the
average on the remote set in the zero-average gauge. Its contribution
to the dual norm is bounded by the same right side by H\"older.
For a periodic chart with common mass $m>0$ one may retain the
constant Gaussian mode. Its contribution to the variance bound
on a patch of diameter $O(r)$ is at most
$C r\,\|f\|_{6/5}^2/(m^2|\Lambda|)$ on a torus $\Lambda$.
Thus $m^2|\Lambda|\ge c r$ suffices. For the first estimate use
the product with this Gaussian, with its own mass norm.
More generally, the proof works in any gauge with free local
coordinates and the estimates just stated.

All entropies below use free coordinates in the chosen gauge.
If a remote average is fixed, we use an orthonormal basis on
that constraint space outside the changed region. Thus the local
site coordinates are ordinary product coordinates.

We sometimes restrict a regular input to a good event of probability
$1-O(r^{-P})$, with $P$ as large a fixed number as needed.
The original optimizing source is unchanged. The relative entropy
of this restriction is $O(r^{-P})$, and the change of any local
coordinate mean is $O(r^{-P/2})$. We include the estimates of
Lemma~\ref{lem:swap-short} with $d=2$, $\alpha=1/2$, the bounds $|v_i|\le r^{.04}$ on
the comparison region, and lower and upper margins at least
$r^{-P_0}$ on every bond at the cuts. These restrictions have
the claimed cost with $P_0$ sufficiently large, by
\eqref{eq:contactweaktiny}, \eqref{eq:contactweakcaps}, the
one-site moments and a union bound. We also require every
fractional cap clearance in that region to exceed
$r^{-1/(4P_*+8)}$, at the same cost, by the cap tail estimate.
We take the intersection of the good events for all the finitely
many stages below \emph{before} coupling their marginals.

\subsection{A choice of metric}

We use cubes or cubical annuli $Q$ of radius and width comparable
to $r$. We work in primitive coordinates. Let $s$ be a transition
width with
\[
       c r/(1+\log r)^2\le s\le r.
\]
Take the signed depth $h_i$, its adaptive version $\widetilde h_i$,
and $d_i,D_i,u_i,\lambda_i$ of Section~\ref{sec:swap-caps}.
At the outer and inner cut the fraction is within $C r^{-p}$ of
zero and one respectively. It has plateau $1-b$, with
$b=1/100$. We use also a fraction returning to zero at the inner
cut. For this take $-|h_i|$ in place of $h_i$ before the minimum
over paths. For a cube use only the outer transition. All the
estimates in Section~\ref{sec:swap-caps} hold with these choices,
including the second crossing estimate with the original ordering
of the outputs if no exchange is made. The plateau starts a distance
$s+O(\log r)$ from the relevant cut. We use repeatedly
\begin{equation}\label{eq:ex-depth}
 D_i\ge c r/(1+\log r)^4,\qquad
 \sup_i u_i D_i^{-2}\le C/s^2 .
\end{equation}
Ratios of $u_i$, and separately of $D_i$, tend uniformly to one
at distances $O(r^{1-\eta})$ for fixed $\eta>0$.

On $Q$ use the cost
\begin{equation}\label{eq:ex-K}
 |v|_K^2=\sum_{e=ij\subset Q}u_e|d_ev|^2
       +\sum_{i\in Q}u_i(MD_i^{-2}+m_i^2)|v_i|^2,\qquad
 u_e=\min(u_i,u_j),
\end{equation}
where $M$ here is a sufficiently large numerical constant. For positive
weights $z$ put $|v|_{K,z}^2$ equal to the same sum with an
additional factor $z_e$ or $z_i$ at each term. On bonds we take
$z_e=u_e$ or $1/u_e$ for $z=u$ or $1/u$ respectively.
In $K$-orthonormal coordinates let $\Lambda$ be the positive
matrix giving $|\cdot|_{K,u}^2$. Thus $0<\Lambda\le I$.

The metric $K$ depends only on the deterministic profile.
Couple the two marginals on $Q$ by quadratic optimal transport
for $K$. Given the two marginal values sample the
remaining coordinates independently between the copies, from
their respective conditional laws. The input $Y$ supplies the
path lengths in Section~\ref{sec:swap-caps}. Write $w=Y-X$ on
$Q$ and use
\begin{equation}\label{eq:ex-change}
    V_i=\lambda_i w_i-a_i f_i(Y),\qquad
    X'=X+V,\qquad Y'=Y-V \quad\text{on }Q .
\end{equation}
For an exchange all $a_i$ are zero. In a comparison without
exchange we may need a correction to preserve the means. Here
$f_i$ is a smooth product of factors in $[0,1]$ on the incident
internal edges, vanishing if any $\ell_e(Y)$ is smaller than
a fixed $\ell_0$, and equal to one if all $\ell_e(Y)\ge2\ell_0$.
Take separate smooth factors on the slacks and clearances in
the minimum defining $\ell_e$. These have bounded derivatives,
and $\exE f_i\ge1/2$ for small enough fixed $\ell_0$ by the
regular estimates for $Y$, including the restriction. We permit
\begin{equation}\label{eq:ex-correction}
 |a_i|\le C\frac{u_i}{D_i}
          \big(\exE |w_i|^2\big)^{1/2}+C u_i r^{-P/2}.
\end{equation}
If both inputs are restricted centered regular laws and the
fraction returns to zero, take $a_i=\exE(\lambda_i w_i)/\exE f_i$.
Indeed the deterministic profile in $h_i$ is $O(u_i)$, the
difference from that profile is bounded by $C u_i k_i/D_i$, and
$\exE k_i^2\le C$ by the path tail in
Lemma~\ref{lem:swap-short}. This proves \eqref{eq:ex-correction}
by Cauchy--Schwarz. These choices give $\exE V_i=0$.
All estimates involving $a_i$ below use only this centered case
or $a_i=0$.

\begin{lemma}[Change of entropy]\label{lem:ex-entropy}
Suppose the input laws have densities, finite entropy and
finite second moments. Assume their marginals on $Q$ have
bounded support, $|w_i|\le C r^{.04}$ there, and the good path
bounds hold for $Y$. Use \eqref{eq:ex-change} with deterministic
coefficients satisfying \eqref{eq:ex-correction}. On the two sides of
$Q$, keep the remaining coordinates fixed or exchange the
entire interiors according to the chosen fraction. Then
\begin{equation}\label{eq:ex-entropy}
 \exH(X')+\exH(Y')\ge\exH(X)+\exH(Y)
 -C\exE\sum_{i\in Q} \frac{u_i}{D_i^2} k_i^2 |w_i|^2 - C r^{3-P}.
\end{equation}
\end{lemma}

\begin{proof}
The annular coupling is supported on a graph. We estimate two
Jacobians, one from each input marginal to the corresponding
output marginal. This avoids any density assumption on the joint
coupling.

\paragraph{Contraction in the annular metric.}
Use $K$-orthonormal coordinates for all matrix arguments. Denote
multiplication by $\lambda_i$ in these coordinates by $P_\lambda$.
We have
\begin{align}
 |(I-2P_\lambda)v|_K^2
       &\le |v|_K^2-c|v|_{K,u}^2,\nonumber\\
 |(I-2P_\lambda)v|_{K,u}&\le C|v|_{K,u}.
 \label{eq:ex-contract}
\end{align}
In fact $(1-2\lambda_i)^2\le1-c'u_i$. The cross terms from
$d\lambda$ in the product rule are bounded by
$C\sum_{e=ij} u_i^2 |d_ev||v_j|/D_i$ by \eqref{eq:swap-lambda}.
Use part of the gradient gain, then the gain from
$M u_i^2/D_i^2$ for sufficiently large $M$. The square terms
in $d\lambda$ are absorbed in the same way. This also proves
the weighted boundedness. Both estimates persist with adjusted
constants under any addition $F$ satisfying
\begin{equation}\label{eq:ex-small}
 |\langle z,Fv\rangle_K|\le o(1)|z|_{K,u}|v|_{K,u}.
\end{equation}
Indeed \eqref{eq:ex-small} implies
$|Fv|_{K,u}\le |Fv|_K\le o(1)|v|_{K,u}$ and bounds the cross
term by $o(1)|v|_{K,u}^2$.
For every operator $S$ with the two estimates the adjoint satisfies
the first one as well. Indeed
\[
 |v|_K^2-|S^*v|_K^2
  =\inf_z\big(|v-Sz|_K^2+|z|_K^2-|Sz|_K^2\big)
  \ge c' |v|_{K,u}^2
\]
by weighted boundedness and the triangle inequality.

Differentiate $V$ on a smooth piece as $dV=-B\,dX+A\,dY$, so
$B=P_\lambda$ and $A=P_\lambda+F$ with
$(Fv)_i=w_i D\lambda_i[v]-a_i Df_i[v]$.
The error satisfies \eqref{eq:ex-small} and
\begin{equation}\label{eq:ex-trace}
 \operatorname{tr}(F^*\Lambda^{-1}F)
 \le C\sum_i
 \left(\frac{u_i}{D_i^2}k_i^2|w_i|^2+\frac{|a_i|^2}{u_i}\right).
\end{equation}
Indeed
\[
 |\Lambda^{-1/2} Fv|_K
 =\sup_{|z|_{K,u}=1}|\langle z,Fv\rangle_K|
 \le |Fv|_{K,1/u}\le C\Big(\sum_i |(Fv)_i|^2\Big)^{1/2}.
\]
Each row is a linear combination of gradients within distance
$C\log r$ of the site. The sum of the absolute coefficients
is at most $C(u_i k_i |w_i|/D_i+|a_i|)$ by the single minimizing
path formula. This proves \eqref{eq:ex-small} by the site bounds,
\eqref{eq:ex-depth}, comparable weights and overlap at most
$C(1+\log r)^3$. For \eqref{eq:ex-trace}, each gradient functional
in the row has $K$-dual norm at most $C u_i^{-1/2}$. Sum the
squared row norms in an orthonormal basis. The same smallness
bound \eqref{eq:ex-small} applies to finite differences
$\Delta V=P_\lambda\Delta w+F\Delta Y$ between two good input
pairs. Keep $\lambda$ at the first input and use the path
difference bound at the end of Section~\ref{sec:swap-caps}, with
$C\log r$ in place of $k_i$. A scalar difference bounded by a
multiple of a maximum of gradient differences can be written as
a bounded multiple of one attaining gradient difference.

\paragraph{Injectivity on the coupling.}
Restrict to a Borel set of full coupling measure on which the
transport and its inverse are single valued and monotonicity
holds for every two pairs \cite{Brenier,contactMcCann}.
Each output on $Q$ determines the pair there. If two $X'$ values agree, then
\[
 \Delta X+\Delta Y=(I-2P_\lambda)\Delta w-2F\Delta Y.
\]
Since $2\Delta Y=\Delta X+\Delta Y+\Delta w$, the weighted
bound in \eqref{eq:ex-contract} and \eqref{eq:ex-small} give
$|\Delta Y|_{K,u}\le C|\Delta w|_{K,u}$. Expanding the unweighted
square now bounds $|\Delta X+\Delta Y|_K^2$ by
$|\Delta w|_K^2-c'|\Delta w|_{K,u}^2$. Monotonicity of the
transport gives $|\Delta X+\Delta Y|_K^2\ge|\Delta w|_K^2$.
Thus $\Delta w=0$ and the two pairs agree. Equality of two
$Y'$ values reverses the sign on the right of the displayed
identity and has the same consequence.

\paragraph{The two Jacobians.}
In the chosen coordinates the map from $X_Q$ to $Y_Q$ is
a convex gradient. Its Alexandrov derivative $D$ is symmetric
positive definite almost everywhere for the first marginal, and
the inverse map has derivative $D^{-1}$ at the image
\cite[Theorem~4.4 and Proposition~A.1]{contactMcCann}.
These facts use absolute continuity of both marginals.
Write
\[
 C_0=(A+B)/2,\qquad E=(A-B)/2,\qquad
 T=(D-I)(D+I)^{-1},\qquad R=(I-2C_0)T-2E .
\]
The Jacobians of $X_Q\mapsto X'_Q$ and $Y_Q\mapsto Y'_Q$ are
$J_X=I-B+AD$ and $J_Y=I-A+BD^{-1}$, respectively. Factoring $(I+D)/2$ and
$(I+D^{-1})/2$ on the right leaves $I-R$ and $I+R$, so
\[
       \det J_X\det J_Y=\frac{\det(I-R^2)}{\det(I-T^2)}.
\]
The symmetry and positivity of $D$ imply $T=T^*$ and
$\|T\|<1$. The estimate below is uniform as $\|T\|$ approaches one.
In a complex orthonormal Schur basis $v_i$ of $R$ write
$q_i=\langle v_i,\Lambda v_i\rangle$,
$t_i=|T v_i|$ and $e_i=2|\langle v_i,E v_i\rangle|$.
Since $I-2C_0=I-2P_\lambda-F$, its adjoint satisfies the
first bound in \eqref{eq:ex-contract}. Consequently
\[
  |\langle v_i,Rv_i\rangle|\le(1-cq_i)t_i+e_i,\qquad
                 e_i=o(1)q_i .
\]
For $0\le t<1$, $0<h<1$ and $0\le e\le h/4$ one has
\[
 \log(1-[(1-h)t+e]^2)\ge\log(1-t^2)-C e^2/h .
\]
This is immediate for $ht\ge e$. Otherwise $t\le1/4$ and the
increase of the square is at most $C e^2/h$. Use this inequality
on the eigenvalues, $|1-z^2|\ge1-|z|^2$, and Hadamard's inequality
$\det(I-T^2)\le\prod_i(1-t_i^2)$. We obtain
\begin{equation}\label{eq:ex-det}
 \log|\det J_X|+\log|\det J_Y|
 \ge -C\sum_i e_i^2/q_i
 \ge -C'\operatorname{tr}(E^*\Lambda^{-1}E).
\end{equation}

For the last inequality apply Cauchy--Schwarz to
$\Lambda^{1/2}v_i,\Lambda^{-1/2}Ev_i$ and sum over the basis.

\paragraph{Change of variables and conditioning.}
The transport between the two input marginals and its inverse
can be restricted to countably many Lipschitz pieces covering almost
all pairs, by almost everywhere differentiability. On those
pieces the two output maps are also Lipschitz after subdivision.
At a tie in the minimum defining $\lambda$, the approximate
derivatives of any two attaining formulas agree almost everywhere
on their equality set. Thus the chain rules used above apply on
a common full-measure set. By \eqref{eq:ex-det} neither output
Jacobian vanishes there. Injectivity and the area formula
\cite{contactAFP} now give densities for the output marginals on
$Q$ and the usual log Jacobian terms in their entropies.
The positive parts of the log Jacobians have finite
integrals by injectivity, area and the input entropy bound.
At fixed volume every input marginal has finite entropy, by the
chain rule for relative entropy against a product of standard
Gaussians and the finite second moments \cite{CT}. This argument
also gives finite averaged conditional entropies.
For an annular input density $q$ and absolute Jacobian $J$,
$\log^+ J\le\log^+(J/q)+\log^+q$, and $\int J$ is bounded by
the volume of the bounded output set. Then \eqref{eq:ex-det}
controls the negative parts.

Either transformed annular array recovers the two original
annular arrays by injectivity, with measurable inverse on the
pieces. Write $I_X,O_X$ for the inner and outer arrays of $X$,
and likewise for $Y$. In an exchange the joint conditional
law of $(I_Y,O_X)$ given $X'_Q$ is the product of the input
conditional laws of $I_Y$ given $Y_Q$ and $O_X$ given $X_Q$,
by the independent conditional sampling. The analogous statement
holds for $(I_X,O_Y)$ given $Y'_Q$. Thus the sum of the two output
conditional entropies is
\[
 \sum_{Z=X,Y}\big[\exH(I_Z\mid Z_Q)+\exH(O_Z\mid Z_Q)\big]
 \ \ge\ \sum_{Z=X,Y}\exH(I_Z,O_Z\mid Z_Q).
\]
Without exchange the joint conditional entropies remain unchanged.
In either case the outputs have densities, even when the two
inner dimensions differ. Apply the entropy chain rule,
\eqref{eq:ex-det} and \eqref{eq:ex-trace}. The terms
$\sum_i |a_i|^2/u_i$ satisfy the required bound by
\eqref{eq:ex-correction} and $k_i\ge1$.
\end{proof}

\subsection{The energy and the block averages}

Put
\[
 A(Q)=\exE |w|_K^2,\qquad
 B(Q)=\exE\sum_{i\in Q}(u_i/D_i^2)k_i^2 |w_i|^2 .
\]
Here $A(Q)$ is the squared optimal cost in \eqref{eq:ex-K}.
Denote the associated distance by $\exW_{K,Q}$.
For a law $\nu$ on a given chart let
$\exPhi(\nu)=\exH(\nu)-\exE_\nu\mathcal E$, where $\mathcal E$
is the prescribed energy without any optimizing source.
Additive graph terms can be included when they cancel under
the exchange. Terms on an unchanged part must be kept on both
sides. Suppose the two laws meet the hypotheses of
Lemma~\ref{lem:ex-entropy} and the input bounds at the crossings
in Lemma~\ref{lem:swap-caps}. For fixed $n\ge1$ take $P,P_0,p$
sufficiently large in that order and $H\ge2n+100$ in
\eqref{eq:ex-weak}. We claim
\begin{equation}\label{eq:ex-cost}
 \exPhi(X)+\exPhi(Y)-\exPhi(X')-\exPhi(Y')
 \le C\delta A(Q)+C B(Q)+C_n r^{-n-10}.
\end{equation}
The separate $\exPhi$'s refer to the respective charts and laws.
The mass is used only without an exchange of interiors.
We assume the exchanged regions together have $O(r^3)$ sites.
At each cut the matching extends by a fixed fraction of $r$
on either side, or to a common Dirichlet boundary as specified
below.

The correction at a site $i$ vanishes unless every incident
internal $\ell_e(Y)$ is at least $\ell_0$.
Thus in the interpolation calculation of
Lemma~\ref{lem:swap-caps} the new error on $ij$ is bounded by
\[
 C\frac{u_i}{D_i}\ell_{ij}(Y)|w_j|
       + |a_i| f_i(Y)+|a_j| f_j(Y)
       = o(1)\min(\lambda_i,1-\lambda_i)\ell_{ij}(Y).
\]
This preserves support. If either cap output leaves the interval
between the inputs, the Taylor bound in Lemma~\ref{lem:swap-caps}
is at most $C|e|^2/(u_i\ell_{ij}^2)$ for total error $e$.
Squaring the three terms separately therefore costs at most
$C\sum_i |a_i|^2/u_i$ beyond the original bound.
The additional mass cost has the same bound by expanding the
squares and absorbing the cross terms against
$m_i^2\lambda_i(1-\lambda_i)|w_i|^2$. At the crossings the
changes from the original or exchanged inputs are at most
$C r^{-p+.04}$, so all errors are $O_n(r^{-n-10})$ by increasing
$p$. In expectation these estimates cost at most
$C B(Q)+C_n r^{-n-10}$ by \eqref{eq:ex-correction}.

For a weak term of diameter at most $r^{1/2}$ with patch in $Q$,
fix a site of the patch. Use the original output order if
$\lambda\le1/2$ there and the reversed order otherwise. In this order the two changes
of gradient arguments are $v,-v$ with
\[
 |v|^2\le C\sum_{e=ij\text{ in the patch}}
       \big[u_i^2(|d_ew|^2+D_i^{-2}|w_j|^2)
                       + |a_i|^2+|a_j|^2\big].
\]
This follows by the product rule and \eqref{eq:swap-lambda}.
If both choices of order occur in a patch, all the $u_i$ there
are bounded below by a fixed positive constant. For a term $W_A$ with input argument vectors $x,y$, integrate
\[
 [\nabla W_A(x+t v)-\nabla W_A(y-t v)]\cdot v
\]
over $0\le t\le1$. The increase of the pair of energies is bounded
by $w_A |v|(|v|+\|dw\|_{2,A})$. In the mixed term use the
comparable weight $u_i$ on the patch and Young's inequality,
which charges $C u_i^{-1}|v|^2+C u_i\|dw\|_{2,A}^2$.
Summing with
\eqref{eq:ex-weak} and using \eqref{eq:ex-correction} costs at
most $C\delta(A(Q)+B(Q))+C_n r^{-n-10}$. For short patches crossing
a cut use the bound $C r^{-p+.04}$ throughout the part in $Q$,
in the appropriate order. Indeed the fraction at the endpoint
is within $C r^{-p}$ of zero or one, and the corresponding small
weight has bounded ratio throughout this part of the patch by
\eqref{eq:ex-depth} and the profile estimates. A term traveling
wholly with either exchanged interior cancels exactly.
All longer patches touching modified
positions cost at most $C_H r^3 r^{-H/2}$ by the suprema. In
the exchange there are $O(r^3)$ sites in the entire changed
region, including the interior. In a local comparison only
sites in $Q$ are changed. Together with
Lemma~\ref{lem:ex-entropy} these facts prove \eqref{eq:ex-cost}.

We record one tolerance for a comparison \emph{without} exchange.
Suppose both cap widths are $L$, the cap offsets differ by at
most $C r^{-6}$, the hard rows agree exactly, and after matching
the weak terms the extra difference in their uniform norms sums
to $O(1)$ on patches meeting the comparison. Then
\eqref{eq:ex-cost} holds with an additional $O(1)$ on the right.
Indeed, with input arguments $x,y$ and offsets $q_X,q_Y$, the
first output is $(1-\lambda_i)x+\lambda_i y+e+\lambda_i(q_X-q_Y)$,
where $e$ is the previous error. The last two terms enter the
other output with the opposite sign. Since the fraction is at most
$1-b$, $\lambda_i\le C_b\min(\lambda_i,1-\lambda_i)$.
The fractional $Y$ margin test above makes this additional
error negligible compared with the available clearance.
If an output leaves the segment between the two cap arguments,
the curvature on the relevant interval is at most
$C r^{1/4}$ by that test and the power law. The additional
squared error in the calculation of Lemma~\ref{lem:swap-caps}
therefore costs at most $C r^{1/4-12}$ per bond. At the crossings
use the original ordering directly. The weak terms may be
replaced before and after the comparison at their stated uniform
cost. This tolerance will be used only when a bounded absolute
error suffices.

Choose a number $N$ with $r^\eta\le N\le r^{1/3}$ for some
fixed $\eta>0$. Partition $Q$ into rectangular blocks of
side lengths comparable to $l=r/N$. In an annulus first split
along the inner face planes and then subdivide the resulting
rectangles. Let $P_l$ repeat the block averages on their blocks.
If
\[
 r^{-2}\exE\big(\|P_l X\|_2^2+\|P_l Y\|_2^2\big)\le T_0
\]
then
\begin{align}
 B(Q)&\le C N^{-2}(1+\log r)^C A(Q)+C(r/s)^2 T_0 ,
       \label{eq:ex-block}\\
 A(Q)&\le(1+o(1))\exW_{g,Q}^2(X,Y)+C(r/s)^2 T_0 .
       \label{eq:ex-transfer}
\end{align}
For the average part in the first inequality use
$\sup u_i D_i^{-2}\le C/s^2$ and
$\sum_{i\in B} k_i^2\le C |B|$ for each block $B$ by
\eqref{eq:swap-k}, enclosing a rectangle in a cube of comparable
size. For the residual use $\max k_i\le C\log r$ and ordinary
block Poincar\'e. Each block contributes at most
\[
 C l^2 (1+\log r)^2 \sup_{i\in B} D_i^{-2}
         \sum_{e\subset B}u_e\exE|d_e w|^2 ,
\]
since $u_i$ are comparable there. This proves
\eqref{eq:ex-block}. For \eqref{eq:ex-transfer} use an optimal
coupling in the $g$ seminorm and bound the extra mass in
\eqref{eq:ex-K} by $C/s^2$ times the squared site norm.
Block Poincar\'e costs $O(l^2/s^2)=o(1)$ times the gradient
energy, and the averages give the last term. For regular inputs
$T_0=CN$ suffices by \eqref{eq:ex-regular}, even after restricting
to the good event. Importantly, the constant multiplying $T_0$
in \eqref{eq:ex-block} has no factor growing with $r$ or $L$.

If instead $m_i\ge r^{-1+\kappa}$ throughout the match, with
fixed $\kappa>0$, use $\max k_i\le C\log r$ and
\eqref{eq:ex-depth} to obtain
\begin{equation}\label{eq:ex-massblock}
 B(Q)\le C r^{-2\kappa}(1+\log r)^C A(Q),\qquad
 A(Q)\le (1+o(1))\exW_{g,Q}^2(X,Y).
\end{equation}
Here the second estimate follows from $D_i^{-2}=o(m_i^2)$.

\subsection{Two regular laws}

\begin{proposition}[Comparison on a large match]\label{prop:matchlarge}
Let $0<\kappa<1/4$ and $n\ge1$. Suppose two centered regular
laws agree in a complete cube of side comparable to $r$, as
above, with arbitrary optimizing sources. Let $Q_*$ be a smaller
concentric cube at distance at least $c r$ from the edge of the
match. For $r\ge L^{C_*/\kappa}$ with $C_*$ a sufficiently large
numerical constant, there is a coupling such that
\begin{equation}\label{eq:ex-large}
 \exE\left(|w|_{g,Q_*}^2+r^{-2}\sum_{i\in Q_*}|w_i|^2\right)
 \le C_\kappa r^\kappa .
\end{equation}
If $m_i\ge r^{-1+\kappa}$ throughout the match, the right side
can be replaced by $C_{n,\kappa}r^{-n}$ under
\eqref{eq:ex-weak} with $H\ge2n+100$. The same conclusions hold
for a cubical annulus with two such buffers. In the first estimate
one can more generally take a bound $C L N$, replacing the
size requirement $r\ge L^{C_*/\kappa}$ by $r\ge L^3$, provided
$r^\eta\le N\le r^{1/3}$ for fixed $\eta>0$ and
$L N^{-2}(1+\log r)^{C}$ is sufficiently small for a fixed power
$C$. This last bound allows the offset tolerance after
\eqref{eq:ex-cost}.
\end{proposition}

\begin{proof}
Let $J=\lceil(2n+40)\log_2 r\rceil$. Take nested enlargements
$Q_0,\ldots,Q_J$ of $Q_*$, all inside the match and leaving an unused
buffer of width comparable to $r$, with $Q_0$ containing a further $4c' r$ buffer around $Q_*$. Put
$s_j=c' r/(j+1)^2$, decreasing $c'$ if necessary so that each gap
from $Q_{j-1}$ to $Q_j$ can be taken between $2s_j$ and $10s_j$.
For the first estimate one can take $n=1$ throughout. For
$1\le j\le J$ apply the comparison without exchange on $Q_j$,
with the fractions returning to zero at all cuts. They are
identically $1-b$ on $Q_{j-1}$. Take $A_j=A(Q_j)$ and $B_j=B(Q_j)$
for the optimal couplings on the respective regions using the
same two restricted marginals for all $j$.

Use the correction \eqref{eq:ex-correction}, so both optimizing
sources pair with changes of mean zero. Writing $\mu_1,\mu_2$
for the original regular laws, the relative entropy identity
and \eqref{eq:ex-cost} give
\[
 \exD(X'\Vert\mu_1)+\exD(Y'\Vert\mu_2)
       \le C\delta A_j+C B_j+C_n r^{-n-10}.
\]
Restriction of either input costs $O(r^{-P})$. A permitted
bounded perturbation adds $O(1)$ here. In fact for either Gibbs law with source $h$ the change in
relative entropy from input to output is the drop of $\exPhi$
minus $h\cdot\exE(\text{output}-\text{input})$. The last term
vanishes site by site, even after restriction. On $Q_{j-1}$
we have $Y'-X=b w+a f(Y)$, so
\[
 \exE|Y'-X|_{g,Q_{j-1}}^2\le
       2b^2 A_j+C B_j+C_n r^{-n-10}
\]
by \eqref{eq:ex-correction} and bounded degree. Apply
\eqref{eq:ex-regular} to $Y',\mu_2$ and to $Y,\mu_2$, then the
triangle inequality from $X$ to $Y$ through $Y'$ on $Q_{j-1}$.
By \eqref{eq:ex-transfer} and \eqref{eq:ex-block} this gives
\[
 A_{j-1}\le \tfrac14 A_j+C L(j+1)^4 N.
\]
Indeed the coefficient of $A_j$ is at most
$4(1+o(1))b^2+C L(\delta+N^{-2}(1+\log r)^C)$.
The bounded offset tolerance is absorbed in the last term.
In the massive case use \eqref{eq:ex-massblock} instead,
giving $A_{j-1}\le\tfrac14 A_j+C_n L r^{-n-10}$.
The terminal cost is $O(r^4)$ by the site bound. Iteration proves
$A_0\le C L N$, or $A_0\le C_n r^{-n}$ in the massive case.
The metric for $Q_0$ controls the left side of
\eqref{eq:ex-large} on $Q_*$ by its plateau. Remove the good
event by total variation coupling and Cauchy--Schwarz using
the fourth moments on the match. This costs an arbitrarily
small inverse power of $r$ by the choice of $P$. Take
$N=r^{\kappa/2}$ and $C_*$ sufficiently large in the first
estimate. All fixed lower cutoffs in $r$ can be absorbed by
increasing the constants, using the uniform site moments.
\end{proof}

The proof includes an exterior annulus extending all the way to
a common fixed boundary, when the two laws and pins agree in
the entire exterior and that region has $O(r^3)$ sites.
Use the transition only at the inner cut and a constant
plateau up to the outer pins. At a pinned endpoint the fluctuation
and its difference are zero. For a bond to such a pin use the
fraction of its free endpoint at both ends. All product rules
and estimates hold with this convention, including the cap
calculation, since the cap arguments are interpolated exactly
apart from the mean correction. Include these incident rows
in $f_i$. The blocks on the outer boundary may be taken as
rectangles of comparable size in a pinned box. Include each
bond to the fixed boundary in both costs.

\subsection{A successful annulus at an arbitrary exterior}

We specify the four charts in this assertion. The two interior
choices are indexed by $1$ (old) and $0$ (ideal). Use these
interiors with either the actual exterior or a regular exterior,
giving $G_1,G_0$ and $G_1^*,G_0^*$ respectively. There is a
complete common annulus of radius and width comparable to $r$
between the differing interiors and the differing exteriors.
Assume $r\ge L^3$ and take $H\ge 200$ in \eqref{eq:ex-weak}.
No mass is used on the annulus. Displacements there are relative
to the same affine chart, with the same contact rows, cap
offsets and local weak terms on all four charts. Terms on
the old interior may include fixed pins. They can be singular
and need not admit a centered comparison. Terms or factors
entirely outside the annulus that are kept unchanged must
depend only on their respective side, except for weak terms
already covered by \eqref{eq:ex-weak}. In particular all
constraints that could be affected by changing the annulus are
the stated local ones. A retained factor evaluated on the
unchanged exterior may also be included in the actual energies.
All four energies use the same convention for additive graph
constants. The changes under the exchange involve at most
$C r^3$ sites.

Write $Z_{\rm id}$ for the integral on $G_0$ with the given
trace. For $G_0^*$ use the centered regular law $\mu_*$ and
write $F_*$ for its centered log integral. We give two choices
of regular exterior.
\begin{enumerate}
\item One can use a regular periodic chart of side comparable
to a sufficiently large multiple of $r$. To keep every site
coordinate free, include the energy
$r|\overline v_{\rm far}|^2/2$ on the average over a fixed remote
region of at least a fixed fraction of the torus. Use this same
energy on $G_1^*$. In the zero-average gauge subtract the remote
average, then add an independent translation with covariance
$r^{-1}I$. This gives the claimed density by a linear change
of variables of constant Jacobian. Thus the gradient transport
and block estimates in \eqref{eq:ex-regular} persist, and the
extra term is unchanged throughout both comparisons. In
orthonormal zero-average coordinates the additional factor
in the integral is $|\Lambda|^{3/2}(2\pi/r)^{3/2}$, with
logarithm $O(\log r)$. The source is zero for a homogeneous
periodic law.
\item An affine Dirichlet boundary on a box of side $O(r)$ is
also allowed. The box has a full buffer of width comparable
to $r$ around the common annulus. Use the same boundary on
$G_1^*$.
\end{enumerate}
Unless $\mu_*$ itself has zero source we require that a homogeneous
periodic law as in the first choice matches it on this annulus,
with a further complete buffer of width comparable to $r$.
One may use the tolerance after \eqref{eq:ex-cost} for this
match. In particular a varying cap offset within $O(r^{-6})$
of a constant is allowed. The $O(1)$ condition for weak terms
is satisfied if the sum of the corresponding parameter derivative
bounds at a site is bounded, by varying the offsets and summing
over $O(r^3)$ sites. In the periodic choice the proof of
Proposition~\ref{prop:matchlarge} still applies with the remote
Gaussian energy, since it is unchanged and positioned outside
the match. For positive masses in other comparisons one may also
use pinned charts embedded periodically, provided
\eqref{eq:ex-regular} holds. For example at mass at least the
reciprocal of the side length, periodic Sobolev with the mass
term controls the constant in the Sobolev norm.

We now specify a test on the \emph{sample} in the common
annulus. Fix $0<\eta<1/100$, put $N=\lceil L^{.65}r^\eta\rceil$ and
$l=r/N$. For large $r$ we have $N\le r^{1/3}$ and
\begin{equation}\label{eq:ex-smallN}
 L N^{-2}(1+\log r)^C=o(1)
\end{equation}
for each fixed power $C$. Use the annuli $Q_0,\ldots,Q_J$ of
the preceding proof with $n=1$, a plateau of width comparable
to $r$ in the smallest annulus, and a further buffer of width
comparable to $r$ on both sides of the largest. Each inner and
outer radius may be chosen in a window of $\lfloor r^{.1}\rfloor$
consecutive layers with the same gap conditions. The middle
of each window can be fixed in advance since $s_J\gg r^{.1}$.
For any choice of a single annulus use the rectangular partition
of \eqref{eq:ex-block}. On the part of the input under consideration
we require the following bounds, after subtracting a fixed
translation in the thermal coordinates.
\begin{enumerate}
\item $|X_i|\le C r^{.04}$ throughout the annulus.
\item For every allowed individual annulus and its partition,
\[
                 r^{-2}\|P_l X\|_2^2\le T .
\]
\item There is a choice of the two cuts in each window on which
every crossing edge has lower and upper margins at least
$r^{-P_0}$. Use a fixed $P_0$ large enough for the preceding good
event estimates.
\end{enumerate}
It suffices to test the maximum of the individual block statistics.
There are polynomially many separate partitions. The particular
list of successful radii can be fixed by splitting the input at
a total cost $O((1+\log r)^2)$ in log count. A failed window
forces tiny margins at $c r^{.1}$ separated edges by retaining
one out of every fixed number of consecutive cuts. If instead
the displacement tests are given relative to a sample average,
bin that average at precision $r^{-1}$ in each coordinate.
This changes the second bound to $2T+O(1)$ and preserves the
first with an adjusted constant. It costs $O(\log r)$ in log count
whenever a fixed anchor and the path bounds in the chart put
the averages in a box of polynomial side. Shift the positions
and old pins by the same constant translation on each part,
undoing it for the actual output. Translations do not change
the conditional entropies or the local interactions.

\begin{proposition}[Exchange at a successful annulus]\label{prop:exchange}
Let $X$ be a density of finite entropy on $G_1$ satisfying the
test on a fixed part as above, with finite expected energy and
bounded support.
Then $Z_{\rm id}>0$. There is a trial law $\Pi$ on $G_1^*$
with exactly the same marginal on the old interior inside the
inner cut of $Q_0$, and with the regular input marginal outside
the outer cut of $Q_J$ up to restriction of the regular input
to an event of probability $1-O(r^{-P})$. For this law
\begin{equation}\label{eq:ex-final}
 \exPhi(X)-\log Z_{\rm id}
 \le \exPhi(\Pi)-F_*+ C T+C N .
\end{equation}
The constant multiplying $T$ does not depend on $r,L,\eta$
or the number of tests. The required starting size of $r$ may
depend on $\eta$. All trial laws have the prescribed old
interior pins. If $X$ is obtained by normalizing the old weight
times additional factors in $[0,1]$, its log integral is bounded
above by $\exPhi(X)$.
\end{proposition}

\begin{proof}
Denote by $Y$ the regular input $\mu_*$ restricted to one good
event as in the preceding construction. In the periodic case
the Gaussian translation can also be restricted in this event.
With $h_{\mu}$ denoting the optimizing source on $G_0^*$ we have
\[
 F_*-\exPhi(Y)=\exD(Y\Vert\mu_*)+ h_{\mu}\cdot\exE Y=O(r^{-10}).
\]
Indeed the relative entropy of the restriction is $O(r^{-P})$.
Each source coordinate is bounded by integration by parts, the
uniform face densities of Proposition~\ref{prop:contactweakshape},
the cap derivative estimates and \eqref{eq:ex-weak}.
In the periodic gauge with remote Gaussian term the additional
mean force vanishes. Thus the pairing of the source with
the change of mean is $O(r^3 r^{-P/2})$. The exterior site means of the restricted law differ from zero
by $O(r^{-P/2})$, uniformly over all allowed choices of cuts.

For each $1\le j\le J$ couple $X,Y$ on $Q_j$ with cost
\eqref{eq:ex-K}, writing $A_j$ for the squared optimal cost and
$B_j$ for $B(Q_j)$. Use the exchange in
\eqref{eq:ex-change} with $a_i=0$, interchanging the two entire
interiors. The outputs $X'_j,Y'_j$ are admissible on $G_0,G_1^*$
by Lemma~\ref{lem:swap-caps} and the matching assumptions.
They have densities by the proof of
Lemma~\ref{lem:ex-entropy}. The unchanged factors retain their
input laws and the estimates give finite expected energies.
In particular $Z_{\rm id}>0$ and the variational principle gives
$\exPhi(X'_j)\le\log Z_{\rm id}$. Define
\[
 \varepsilon_r=C\delta+C N^{-2}(1+\log r)^C .
\]
Constants may increase in this notation, but the first term
carries no growing factor. By \eqref{eq:ex-cost} and
\eqref{eq:ex-block},
\begin{equation}\label{eq:ex-first}
 \exPhi(X)-\log Z_{\rm id}\le
 \exPhi(Y'_j)-F_*+C(j+1)^4(T+N)+\varepsilon_r A_j .
\end{equation}
No moment estimate for $X$ under a regular law was used.

Let $Z$ be the restricted homogeneous periodic input and $\mu_Z$
its unconditioned law, with zero source. If $\mu_*$ has zero source,
homogeneous or otherwise, simply use $\mu_Z=\mu_*$ and $Z=Y$ in law.
Otherwise Proposition~\ref{prop:matchlarge} with the general
choice of $N$, the buffer and \eqref{eq:ex-smallN} gives
\begin{equation}\label{eq:ex-regularpair}
 \exW_{g,Q_j}^2(Y,Z)+\exW_{K,Q_j}^2(Y,Z)\le C (L+(j+1)^4) N .
\end{equation}
For the second term apply \eqref{eq:ex-transfer} if using a
coupling only in the gradient seminorm. More explicitly, the
site part from the averages in that estimate is at most
$C(j+1)^4 N$, as included on the right.
The cost of the restrictions is negligible by the good event
probability and fourth moments. All the matches may use the
same buffer about the largest $Q_J$.

Couple $Y'_j,Z$ optimally on \emph{the same} $Q_j$, with squared
cost $\widetilde A_j$. On the first coupling $Y'_j-Y=-P_\lambda w$.
By \eqref{eq:ex-contract}, $\|P_\lambda\|_{K\to K}\le1$. Hence
\begin{equation}\label{eq:ex-secondA}
 \widetilde A_j\le2 A_j+C(L+(j+1)^4)N .
\end{equation}
Now make a second change, using the fraction $\gamma$ returning
to zero at both cuts and using $Z$ to supply the lengths. Keep
all coordinates outside $Q_j$ fixed. In $Q_j$ put
\[
 \Pi_j=Y'_j+\gamma(Z-Y'_j),\qquad Z'_j=Z-\gamma(Z-Y'_j).
\]
The cut margins of $Y'_j$ are at least $r^{-P_0}/2$, by the
first crossing estimate. Its site bounds follow from its
interpolation formula. This time it is essential that
Lemma~\ref{lem:swap-caps} imposes no lower bound on the
\emph{internal} margins of the first input. Both $Y'_j$ and
$\Pi_j$ have the old interior marginal and the regular exterior
marginal specified in the proposition.

Choose $\Pi$ attaining the maximum $U$ of $\exPhi$ on the
$2J$ trial laws $Y'_j,\Pi_j$, and put
\[
 D_j'=U-\exPhi(Y'_j)\ge0.
\]
To use \eqref{eq:ex-block} in the second comparison we need
the averages of $Y'_j$. On a block of side comparable to $l$
the oscillation of $\lambda$ is at most $C l u_i/D_i$ by
\eqref{eq:swap-lambda} and comparability of the coefficients.
In averaging $Y'_j=Y-\lambda w$ replace $\lambda$ by any of
its values in the block. The main terms are bounded by the
block tests on $X,Y$, and by Jensen the squared residual summed
on the blocks is at most $C l^2 B_j$. Thus
\[
 r^{-2}\exE\|P_l Y'_j\|_2^2\le C(T+N)+C N^{-2} B_j .
\]
The calculation of \eqref{eq:ex-cost}, with the bounded offset
tolerance if necessary, and \eqref{eq:ex-block} now give
\begin{align}
 \exD(Z'_j\Vert\mu_Z)
 &\le \exPhi(\Pi_j)-\exPhi(Y'_j)+
 C(j+1)^4(T+N)+\varepsilon_r(\widetilde A_j+A_j)\nonumber\\
 &\le D'_j+C(j+1)^4(T+N)+\varepsilon_r(\widetilde A_j+A_j).
 \label{eq:ex-second}
\end{align}
Here the variational identity on the periodic chart uses the
zero source. The contribution $C(j+1)^4N^{-2} B_j$ from
the residual of the block averages has been included on the right
by \eqref{eq:ex-block} and $j\le C\log r$.

On $Q_{j-1}$ the two changes have constant fractions $1-b$.
In the respective couplings,
\[
 Y'_j-X=b(Y-X),\qquad Z'_j-Y'_j=b(Z-Y'_j)
                 \quad\text{on }Q_{j-1}.
\]
The old $K$ weight is one on these gradients. Use the triangle
inequality on $Q_{j-1}$ along the chain of laws
$X,Y'_j,Z'_j,Z,Y$. The first two distances have squared sum at
most $b^2(A_j+\widetilde A_j)$. For the third use
\eqref{eq:ex-regular} at $\mu_Z$ and \eqref{eq:ex-second},
and for the last use \eqref{eq:ex-regularpair}. Applying
\eqref{eq:ex-transfer} to the left and
\eqref{eq:ex-secondA} to the right yields
\begin{equation}\label{eq:ex-recur}
 A_{j-1}\le\tfrac18 A_j+C L\big[D'_j+(j+1)^4(T+N)\big].
\end{equation}
In fact the coefficient of $A_j$ is at most
$12(1+o(1))b^2+C L\varepsilon_r$, which suffices by
\eqref{eq:ex-smallN} and smallness of $L\delta$.

Sum \eqref{eq:ex-recur} with weights $2^{-j}$ for $1\le j\le J$.
If $S=\sum_{j=1}^J2^{-j}A_j$, the left side sums to
$(A_0+S-2^{-J}A_J)/2$. The terminal term is negligible since
$A_J\le C r^4$ by the site bounds. As $\sum_j2^{-j}(j+1)^4$
is finite,
\[
 \sum_{j=1}^J 2^{-j} A_j
 \le C L\left(\sum_{j=1}^J 2^{-j}D'_j+T+N\right).
\]
In the weighted sum of \eqref{eq:ex-first} replace
$\exPhi(Y'_j)$ by $U-D'_j$ and use the preceding inequality.
The deficit term is absorbed since $C L\varepsilon_r$ is small.
Division by $\sum_{j=1}^J 2^{-j}$ proves \eqref{eq:ex-final}.
Finally the normalization of a density containing an extra
factor $F\in[0,1]$ has logarithm
$\exPhi(X)+\exE\log F\le\exPhi(X)$, as claimed.
\end{proof}
\endgroup

\section{Local comparison in the regular contact law}
\label{sec:match}

The exchange of Section~\ref{sec:exchange} compares regular laws
on sufficiently large cubes. We now remove the lower cutoff on
the scale and derive estimates for the stresses and site variances
used in Section~\ref{sec:pp}. On a cube of side $r$ the total
mean squared error in the bond differences will be bounded by
$C_\kappa r^\kappa$ for arbitrarily small $\kappa>0$. At scales
bounded by a fixed power of $L$, we exploit the smallness of
the smooth forces and estimate the transport directly at the
contact facets.

Use the hypotheses of Sections~\ref{sec:contact} and
\ref{sec:contactweak} with hard contacts, caps of widths comparable
to $L$ and regular parameters on the two whole charts. A fixed
rescaling allows hard supports near two instead of one. Denote full
bond differences by $d$, root projections by $B$, and the centered
fields by $X,Y$. Assume that the weak terms, as functions of bond
differences, have summed $C^2$ norm per incident site at most
$\epsilon=O_j(L^{-j})$ for every fixed $j$ needed below. The same
bound with fixed diameter moments suffices for all truncations.
One can impose just the finitely many moment bounds used for any
given conclusion. An interaction's diameter includes its whole
determining patch. Masses are diagonal in the site coordinates,
with coefficient $m_i^2$ at site $i$.

On a complete free cube of side $C r$ the two charts have identical
coefficients except possibly the optimizing linear tilts.
In particular the two mass profiles agree site by site there. This
includes all interactions whose determining patches are contained
there. Here $C$ is a sufficiently large geometric constant.
Cubes are in primitive coordinates, and changes of their fixed
proportions are immaterial. We take the domains pinned as in
Section~\ref{sec:contact}, or periodic. In the zero-mass full
torus use the zero-average representative for translation-invariant
quantities. For local calculations one can fix the average on a
disjoint remote cube of side at least $r$ instead. For positive
masses include the full translation variable in the unpinned
case. On periodic charts of side $n$ with or without inserted
pins, require either the full unpinned zero-mass case or positive
masses satisfying $n\min_i m_i\ge c>0$. This
condition allows the mean in the Sobolev estimate. The tori in
limits can be taken as large as desired.

\begin{proposition}[Comparison on all scales]\label{prop:match}
Take $0<\kappa<1/10$. For constant common mass in $[0,1]$
on the matched cube, with all masses on the full charts in $[0,1]$,
there is a coupling on the central cube $Q$ of side $r$ with
$w=Y-X$ satisfying
\begin{equation}\label{eq:matchcoupling}
 \mathbb E\left[\sum_{e\subset Q}|d_e w|^2+
       \sum_{i\in Q}(m_i^2+r^{-2})|w_i|^2\right]\le C_\kappa r^\kappa .
\end{equation}
For comparisons in the zero-mass periodic case use the local
representative just described in the site term. The sum of absolute
differences of the site variance traces on $Q$ is at most
$C_\kappa r^{2+\kappa}$. Write $\lambda_e$ for the derivative of the centered log integral
in the hard support $c_e$, and $\tau_j$ for its derivative in
a scalar cap offset. For sufficiently small $c>0$,
\[
 \sum_{e\subset Q}|\lambda_e^X-\lambda_e^Y|^2
 +e^{2cL}\sum_{j\text{ on }Q}|\tau_j^X-\tau_j^Y|^2
 \le C_\kappa r^\kappa .
\]

For any fixed $N$, if the common masses on the match are in
$[m,2m]$ with $m\ge r^{-1+\kappa}$ and all masses on the charts
are at most one, the bounds on the coupling, traces and both sums
can be replaced by $C_{N,\kappa}r^{-N}$. The coupling and trace
conclusions with this last bound also hold if $m\ge1$ and all
masses on the charts are in $[m,2m]$.
\end{proposition}

For a massless torus the site trace may be taken in the
original zero-average convention, as explained below. Smooth
tests of the bond variables satisfy the corresponding comparison by
Cauchy--Schwarz in \eqref{eq:matchcoupling}. For instance if the
tests have Lipschitz bounds $a_P$ on their patches with bounded
sums of the squares over patches incident to any edge, the sum of
squared differences is controlled by the left side of
\eqref{eq:matchcoupling} times this bound. For tests indexed by
roots with a sum over patches at each root use weighted
Cauchy--Schwarz with the row and column sums of $a_P$.
Patches of diameter larger than a fixed fraction of $r$ require
the corresponding tail bound in supremum norm.

\subsection{Moments and surface tests}

For $m_i\le1$, Proposition~\ref{prop:contactuniform} gives
\begin{equation}\label{eq:matchsob}
 \mathbb E|\langle f,X\rangle|^2\le C\|f\|_{6/5}^2,\qquad
 \Pr(|X_i|>u)\le C e^{-cu}.
\end{equation}
Indeed Korn and Sobolev on the extended, interpolated field give
$\|x\|_6\le C\|Bx\|_2$ with pins in Euclidean space or on the
mean-zero torus. For positive masses on a periodic
domain extend across any pinned region by zero and add the mean,
controlled by $\|(m_i x_i)_i\|_2$ when $n\min_i m_i\ge c$. Use the mass version
of the Poincar\'e estimate at the end of
Section~\ref{sec:uniformcontact}. Subtracting the remote average
preserves the first estimate for $f$ supported on a region of size
$O(r^3)$ by H\"older. For the exponential tail write $Z$ for a signed scalar component
at one site. Apply Poincar\'e to $\exp(sZ/2)$, giving
\[
 (1-Cs^2)\mathbb E e^{sZ}\le (\mathbb E e^{sZ/2})^2 .
\]
Iterate from a small fixed $s$ down to zero, using $\mathbb E Z=0$. The same proof applies to the remote gauge.

Write $H$ for the energy without the source $h$, $g_e=c_e+B_eX$,
and $\pi_e$ for the normalized facet measure, including the density
and divided by the length of the row normal. The pressure is $\lambda_e=\int d\pi_e$. Integrating by parts
in a free site coordinate gives
\[
 h_i=\mathbb E \partial_i H-(B^*\lambda)_i .
\]
Thus $|h_i|\le C$ by centering, the pressure bounds,
\eqref{eq:contactweakcaps} and the smallness of the weak forces.
In fact $\partial_i H-h_i$ has bounded moments of every fixed
order by \eqref{eq:matchsob}. These assertions concern the
regular range $m_i\le1$ and sites away from any gauge constraint.

\paragraph{A volume formula for the contact pressure.}
Fix $e$ well inside a complete unpinned patch.
We construct a bounded field $A^e$ supported in a fixed
neighborhood and depending only on the gaps there, such that
\[
 B_j A^e=\mathbf1_{j=e}\quad\text{almost everywhere on the facet }g_j=0.
\]
More precisely let $J$ be the other rows within eight steps of $e$
and put
\[
 D=\left(1+\sum_{\substack{I\subset J\\ |I|=5}}
                          \left(\sum_{j\in I}g_j\right)^{-1}\right)^{-1}.
\]
We will have $|D_x A^e|\le C/D$ and $|D_x^2 A^e|\le C/D^2$. To construct the field, always select $e$, and select the
other rows by independent coins with a smooth probability equal
to one near $g_j/D=0$ and zero from $1/6$ onwards. At most four
other rows can be selected, since every five have total gap
at least $D$. On the component of $e$ solve the
displayed equations for the selected rows, setting the field to
zero elsewhere, and average over the coins. The component contains at most five edges, so every tight row
touching its field is either $e$ or in $J$ and selected with
probability one, wherever $D>0$.
The derivative estimates follow by differentiating the finite
polynomial, since $|D'|\le C$ and $|D''|\le C/D$.

To justify solvability, any five distinct rows in the free patch
are independent.
In a minimal dependence a degree-one vertex is impossible and a
degree-two vertex lies on a straight continuation. Contract these
continuations. A straight cycle or two distinct straight segments
between the same pair of vertices are impossible in the Euclidean
chart. The resulting simple graph of minimum degree at least three
has at least six edges. Thus only finitely many full-rank systems
are used, with bounded right inverses. The argument of
\eqref{eq:contactweaktiny} applies just as well to any such fixed
list of five independent rows by using its bounded local right inverse
in the change of coordinates. For small $u$, $D<u$ forces all
five gaps in one of a fixed number of lists below $Cu$. Taking
$\rho=1/8$ gives
\[
 \Pr(D<u)\le C u^{35/8},\qquad \mathbb E D^{-4}\le C .
\]
Integration by parts gives, for a bounded smooth test $f$,
\begin{equation}\label{eq:matchsurface}
 \int f\,d\pi_e
    =\mathbb E\big[f((\nabla H-h)\cdot A^e-\operatorname{div} A^e)
                         -A^e\cdot\nabla f\big].
\end{equation}
A smooth cutoff at $D=\eta$ justifies the operation as $\eta$
decreases to zero. The derivative of the cutoff contributes at most
$C\eta^{-1}\Pr(D<2\eta)$, which tends to zero. The omitted
intersections are null on every facet.

Given a long simple path of tiny gaps
$g_f\le u$ starting at $e$, select a matching on the path outside
the support of $A^e$ and impose smooth cutoffs on these gaps,
supported on $g_f\le2u$. The last term of
\eqref{eq:matchsurface} vanishes. Cauchy--Schwarz,
\eqref{eq:contactweakcaps} and \eqref{eq:contactweaktiny} show that
the $\pi_e$-measure of such paths of length $k$ is at most
$C e^{-c k}$ even after counting all paths in the complete match,
for fixed sufficiently small $u$.

\paragraph{Comparing the sources and pressures.}
For any coupling of the original laws on a
complete match and a cube $P$ separated from its boundary by a
fixed fraction of $r$,
\begin{equation}\label{eq:matchstress}
 \sum_{e\subset P}|\lambda_e^X-\lambda_e^Y|^2
 \le C\mathbb E\left[\sum_{e\subset P^+}|d_e w|^2+
                    \sum_{i\in P^+}m_i^2 |w_i|^2\right]+C_N r^{-N},
\end{equation}
where $P^+$ is a fixed fractional enlargement inside the match.
We give the details since neither the sources nor the face
measures are assumed close.

Choose $P\subset P'\subset P^+$ with gaps comparable to $r$,
and write $\mathcal C$ for the expectation on the right of
\eqref{eq:matchstress}. For $i\in P'$ take $f_i$ to be a smooth
product cutoff in the incident gaps, zero when any gap is tiny
and one when all exceed a small fixed constant. Then
$\mathbb E f_i\ge1/2$ in either law by \eqref{eq:contactweaktiny}.
Integration by parts gives
\[
 h_i\mathbb E f_i=\mathbb E(f_i\partial_i H-\partial_i f_i).
\]
With $\Delta$ denoting the difference under the coupling, we claim
\begin{equation}\label{eq:matchforces}
 \sum_{i\in P'}\big[(\mathbb E|\Delta\partial_i H|)^2
                      +|h_i^Y-h_i^X|^2\big]
 \le C\mathcal C+C_N r^{-N}.
\end{equation}
For the mass use $|\Delta\partial_i H_{\rm mass}|=m_i^2|w_i|$.
For a cap with scalar inputs $x,y$, its maximum curvature on
the segment is bounded by a constant times
\[
 |V''(x)|+|V''(y)|+
        \mathbf1_{\{x\text{ or }y\text{ outside the flat interval}\}} .
\]
Indeed this follows from the power law near the walls and
bounded curvature elsewhere. Its $L^2$ norm is $O(e^{-cL})$
by \eqref{eq:contactweakcaps} and the flatness estimate there.
Consequently
\[
 \mathbb E|V'(x)-V'(y)|
 \le C e^{-cL}(\mathbb E|x-y|^2)^{1/2}.
\]
This already proves the comparison for the cap derivatives in
terms of the coupling cost. For each weak term with patch $A$
contained in $P^+$ the contribution at $i\in A$ is at most
$C w_A(\sum_{e\in A}\mathbb E|d_e w|^2)^{1/2}$ in the notation of
\eqref{eq:ex-weak}. Cauchy--Schwarz in $A$ and summation in $i$
use the bounded sums of $w_A$ and $|A|w_A$ per incident site.
Patches reaching outside $P^+$ cost $O_N(r^{-N})$ in the squared
sum by the diameter moments. This proves the force bound.
Subtract the two cutoff identities. Both $\Delta f_i$ and
$\Delta\partial_i f_i$ are bounded by the sum of $C|B_e w|$
on incident edges. Use Cauchy--Schwarz with the second moments
of $\partial_i H-h_i$ to get the source bound.

Finally use \eqref{eq:matchsurface} with $f=1$. Along the segment
between two gap vectors, $D$ stays above the smaller endpoint
value by convexity of $1/D$. Write $D_{\min}$ for that minimum
and $U_e=\sum_{j\in J}|B_j w|$. Then
\[
 |\Delta A^e|\le C U_e/D_{\min},\qquad
 |\Delta\operatorname{div} A^e|\le C U_e/D_{\min}^2 .
\]
The expectations of the divergence difference and of the field
difference times any local force are bounded by
$C(\mathbb E U_e^2)^{1/2}$, using the fourth moments of
$D_{\min}^{-1}$ and the forces. For the other terms use
boundedness of $A^e$ and \eqref{eq:matchforces}. Bounded overlap
now proves \eqref{eq:matchstress}.

\subsection{Comparison at polynomial scales}

Fix any $J_0>0$. For now let $r\le L^{J_0}$ and all masses be at
most one. On the matched region either take the masses comparable
with ratio at most two, or take them all zero. In this range for every fixed $A$ all
smooth forces except the masses have moments of every required
fixed order $O_A(r^{-A})$. This follows from
\eqref{eq:contactweakcaps} and the assumed size of the weak terms.
The same is true of the probability that any cap on a fixed
polynomial number of sites is outside its flat region. In the
proof, errors called negligible can be bounded by $C_A r^{-A}$
with $A$ chosen at the outset as large as required, including any
polynomial losses in summation. We use $r^{o(1)}$ for quantities
bounded by $C_\beta r^\beta$ for every fixed $\beta>0$.

Restrict each law separately to the event that all scalar site
variables on the match are in $[-K,K]$, $K=C_A(1+\log r)^2$.
Leave the sources unchanged. The restrictions have negligible
cost in probability, first moments, and fixed moment estimates on
the match by \eqref{eq:matchsob}. We use a single transport on a
large inner cube throughout the following argument. Take the Brenier
map between the two restricted marginals in the ordinary site metric,
denoted by $T$ with inverse $S$, and write $w=T(X)-X$. Extend the
coupling by the respective conditionals outside the cube. Whenever
integrating by parts we work with each full restricted marginal
separately.

\paragraph{Transport derivatives and boundary fluxes.}
Both projected supports are bounded convex bodies containing zero
in their interiors, and both densities are positive in the interiors.
The hard and cap domains and the extra site boxes are convex, and
the weak terms only modify the density. Use the inverse derivative
identity $DS(Tx)=DT(x)^{-1}$ from
\cite[Theorem~4.4 and Proposition~A.1]{contactMcCann}.
For integration by parts take a smooth probability mollifier
$\rho$ supported in the unit ball and set
\[
 T_\sigma(x)=\int T((1-\sigma)x+c\sigma z)\rho(z)\,dz ,
\]
with the same construction for $S_\sigma$ and with $c>0$ such that
both source interiors contain the closed ball $\overline B(0,c)$. The arguments are in the source interiors
even for boundary $x$. Convexity of the target puts the values
in its closure, and the derivatives are positive semidefinite.
The derivatives converge almost everywhere to the absolutely
continuous derivatives. Indeed the distributional Hessian of
a convex potential is a positive matrix measure, and the
averaging balls at $x$ lie in $B(x,C_x\sigma)$, so differentiation
of measures applies \cite{contactAFP}. The maps themselves also
converge almost everywhere.

Choose a common subsequence for the finitely many limits below
at fixed volume. The integrated positive diagonal derivatives are
bounded there by integration on coordinate lines, since the
targets and projected densities are bounded. The latter assertion
follows from the bounded constrained coordinates and, for the
unrestricted torus, Gaussian decay in the translation coordinate.

For a set $P$ of sites in the interior of the coupling cube let
$\mathcal J(P)$ be the sum of the following nonnegative costs.
\begin{itemize}
\item for scalar coordinates $i$ there, the limits of
$\mathbb E[(DT_\sigma)_{ii}-1]+\mathbb E[(DS_\sigma)_{ii}-1]$,
\item for edges $e$ inside $P$, the limits of the two fluxes
$\int_{g_e(x)=0}g_e(T_\sigma x)\,d\pi_e^X$ and their reverse,
using the restricted marginals and normalized measures,
\item $\sum_{i\in P}m_i^2\mathbb E|w_i|^2$.
\end{itemize}
For $f(t)=(t-1)^2/(1+t)$ the first cost for coordinate $i$ equals the sum of
the limiting expected diagonal entries of $f(DT_\sigma)$ and
$f(DS_\sigma)$. Indeed $f(t)-t$ is bounded and continuous, and
$f(t)+f(1/t)=t+1/t-2$. This also counts any singular contribution
to the positive trace. In particular split $D(T_\sigma-I)$
in the eigenbasis of $DT_\sigma$ at eigenvalue $2$ of the latter.
The small part has squared row norms bounded by $3f(DT_\sigma)_{ii}$.
The other part is positive semidefinite with diagonal bounded by
$C f(DT_\sigma)_{ii}$. Each entry is controlled by the sum of
its two diagonal entries. This second bound is in $L^1$, which is
why we use bounded site boxes.

\paragraph{An upper energy estimate.}
Let $\chi_i\in[0,1]$ be one on a neighborhood of the inner cube
$P$ and zero off an enlargement by a width $s$ comparable with $r$.
Use slope $C/s$, leaving at least $s/10$ constant layers at both
ends. Put $k=C_A\log r$. In the graph ball of radius $k$ about
each $i$, independently open edges with smooth probabilities
$p(g_e)$ equal to one at zero and zero on $[u,\infty)$,
where $u$ is the fixed small threshold used above. Let $q_i(x)$
be the expected average of $\chi$ on the component of $i$.
Where $\chi$ is constant on that ball just take its value. Thus
\[
 |q_i-\chi_i|\le C k/s,\qquad
 |D q_i|+|D^2 q_i|\le C k^C/s
\]
in the local gap coordinates. To see the derivative bound subtract
$\chi_i$ in the average and differentiate the finite Bernoulli
polynomial. The total absolute coefficients from differentiating
one coin are at most two, and for two distinct coins at most four.
Only polynomially many gaps enter. On a facet $g_e=0$ the endpoint
values agree unless a path of tiny gaps from that edge reaches
length $k-2$. The estimate following \eqref{eq:matchsurface}
bounds the exceptional surface measure by a negligible quantity.
Restriction to site boxes only decreases the unnormalized measure.

Write $P^+$ for the enlargement, $M(P)=\sum_{i\in P}\mathbb E|w_i|^2$
and $G(P)=\sum_{e\subset P}\mathbb E|B_e w|^2$. We claim for
$0<\beta<1/10$ that
\begin{equation}\label{eq:matchupper}
 \mathcal J(P)\le r^{-\beta}
               [\mathcal J(P^+)+G(P^+)]
     +C_\beta r^{2\beta}s^{-2}M(P^+) + O_A(r^{-A}).
\end{equation}
Integrate the divergence of the site vector
$q_i^2(T_{\sigma,i}-x_i)$ against the first law, and the reverse
expression against the second. At every hard facet where endpoint
cutoffs agree the outward term is minus a nonnegative flux with the
common squared weight. Exceptional terms cost a negligible amount
by the deterministic site bound. The box facets also have favorable
sign, and the cap walls have zero density. For the trace terms on
$P$ retain the full cost. Elsewhere after passing to the limit the
paired scalar diagonal contributions are at least
$-(q_i(X)-q_i(Y))^2$, since the two diagonal entries of the
derivative and its inverse have product at least one. Fatou applies
after adding the bounded negative part. The derivatives of $q_i^2$
multiply $w_i$ in the difference of the two marginal expressions.
The difference of these derivatives at $X,Y$ is at most
$C k^C s^{-1}\sum_{f\text{ near }i}|B_fw|$, with the sum over
edges within $k+1$ steps. The same holds for $q_i(X)-q_i(Y)$.

Here is the drift calculation, with all terms moved to the
divergence side of the integration by parts identity. Put
$q=q_i(X)$ and $\widehat q=q_i(Y)$. The smooth forces other
than mass are negligible. The remaining drift at site $i$ is
\[
 m_i^2 q^2|w_i|^2+
 m_i^2(\widehat q^2-q^2)Y_i\cdot w_i+
 (q^2h_i^X-\widehat q^2 h_i^Y)\cdot w_i .
\]
Keep the first term on $P$. The expectation of
$\chi_i^2(h_i^X-h_i^Y)\cdot w_i$ is negligible by centering before
restriction. After subtracting it the remaining terms are at most
\[
 C(1+K)|q-\widehat q|\,|w_i|+
 C(k/s)|h_i^X-h_i^Y|\,|w_i|
\]
in absolute value. The source estimate \eqref{eq:matchforces}
now uses only $G$ and the mass part of $\mathcal J$. Indeed the
smooth forces can be discarded in the cutoff identities, whose
other terms depend on the incident projected gaps and $m_i^2 X_i$.
Compute the identities before restriction and then replace the
expectations by the restricted ones at negligible cost. On the
transition and its $(k+1)$-neighborhood we obtain
\[
 \sum_i |h_i^X-h_i^Y|^2
 \le C[G(P^+)+\mathcal J(P^+)]+O_A(r^{-A}).
\]
Thus the total error is at most a fixed polynomial in $\log r$
times
\[
 s^{-2}G(P^+)+s^{-1}
       \sqrt{M(P^+)[G(P^+)+\mathcal J(P^+)]}
\]
plus negligible errors. Young's inequality with a sufficiently
small multiple of $r^{-\beta}$ gives \eqref{eq:matchupper}.
A polynomial initial bound for $\mathcal J$ on an inner cube
follows from the same divergence identity using $|h_i|\le C$
and the site boxes directly in the drift calculation.

\paragraph{Recovering the squared strain.}
We show for an edge $e$ at the center of a box $B$ of radius
$C_A\log r$ with a fixed-factor enlargement $B^+$ that
\begin{equation}\label{eq:matchlower}
       \mathbb E |B_e w|^2\le r^{o(1)}\mathcal J(B^+)+O_A(r^{-A}).
\end{equation}
In the proof of this estimate, all events involving the fields are
taken in the first marginal. If $m_i\ge(1+\log r)^{-2}$ throughout the box,
\eqref{eq:matchlower} follows immediately from the mass term.
Otherwise all masses there are at most $2(1+\log r)^{-2}$,
including the zero case. Thus inside the site boxes the mass drift
is bounded, which permits the fixed translations below. Since
$K=O_A((\log r)^2)$ and $r\le L^{J_0}$, caps are flat throughout
the restricted patch with room for any fixed translation, for
sufficiently large $L$.

We first identify directions which can be tested directly by
transport to a contact. Take a large fixed integer $S_0$, set
$\eta=S_0^{-10}$ and let $I_f$ be the graph ball of radius $S_0$
about the endpoints of $f$. Put
\[
 a_f(x)=\max_v\min\big(\{g_j(x+v):j\text{ touches }I_f\},
                               2.1\eta-g_f(x+v)\big),
\]
where $v$ is supported on $I_f$ and each scalar component
has absolute value at most $S_0^2$. This is a finite linear program. Its value is Lipschitz
and piecewise affine, with gradient, where defined, in the convex
hull of the rows $B_j,-B_f$ active at the optimum. This follows
by duality, since the multipliers for the displayed inequalities
are nonnegative and sum to one. Let $\phi$ be a smooth increasing
cutoff zero up to one and one above $1.02$, with
$|\phi'|^2\le C\phi(1-\phi)$. Define
\[
          p_f(x)=\phi(a_f(x)/\eta)\phi(g_f(x)/\eta).
\]
When $p_f>0$ a maximizing displacement brings the target slack
into $[\eta,1.1\eta]$ and all others touching $I_f$ above $\eta$.
When the derivative through $a_f$ occurs, each active positive
row there has slack at most $1.02\eta$. Thus for the target, or
any row used by a nonzero derivative of $p_f$, we can move to its
facet by two straight segments. First approximate the displacement
by a point of a fixed finite net changing all slacks by at most
$.01\eta$. Then move one endpoint inside $I_f$ toward the chosen
facet, along the appropriate signed root. Every other incident
slack loses at most $.56\eta$, since nonparallel roots have dot
product at most one in absolute value and the opposite collinear
edge opens. Both segments are feasible. The last segment has a
fixed direction and length at most $2\eta$.

Call such a row $j$ reachable, requiring also that on the support of
the segments the starting site coordinates have absolute value at
most $K/2$. For the finite list of templates in a ball of fixed
radius about $j$ we have
\begin{equation}\label{eq:matchreachable}
 \mathbb E\left[\mathbf1_{\{j\ {\rm reachable}\}}|B_jw|^2\right]
       \le C(1+K)\mathcal J(B_{C S_0}(j)).
\end{equation}
Indeed integrate $B_j(T_\sigma-I)$ back from the facet along the
segments. The translated densities are comparable to the original
one by bounded drift on this fixed patch. For the last direction
choose $v$ with $B_j v=-1$. Write the first translate as $z-t v$
where $g_j(z)=0$ and $0\le t\le C\eta$. Its volume element is
$d\mathcal H(z)\,dt/|\nabla g_j|$, so the integral of the
nonnegative terminal value $g_j(T_\sigma z)$ is at most a fixed
multiple of the forward facet flux. This calculation is in the
full restricted law, with fixed exterior coordinates left unmoved.
At fixed time in the first segment or fixed distance on the second,
each template is a translation, hence has Jacobian one. The derivative
parts with small eigenvalues are controlled in squared integral by
Cauchy--Schwarz on the segments, and the remaining positive part
in absolute integral by the matrix bounds above, since all
matrix entries used have both indices in the indicated ball. If $|z|\le a+b$
and $|z|\le C K$, then $|z|^2\le 2a^2+2C K b$ for $a,b\ge0$.
Use this for the two contributions, sum over the fixed net and
let $\sigma$ tend to zero. This proves \eqref{eq:matchreachable}.

\paragraph{A surrounding set of reachable edges.}
Given $x$, toss independent coins with success probabilities
$p_f(x)$. Partition the lattice into primitive blocks of $S_0$
sites on a side. A block is good when all rows in its enlargement
by three block layers succeed. For any $l$ prescribed blocks
separated by a sufficiently large fixed number of block layers
the probability they are all bad is at most $2p^l$, with $p$
arbitrarily small on fixing $S_0$ sufficiently large.

To see this, before imposing the site boxes require for each
tested row that every gap in its ball and one extra layer be
between $3\eta$ and $C\log S_0$. Also require that every simple
path of length $\lfloor S_0/2\rfloor$ from the endpoints or their
neighbors have sum of $\min(1,g_j)$ at least $c S_0$ with $c$
sufficiently small. The monotone field and path cutoff in the
first case of Lemma~\ref{lem:contactfiber} then bring the target
to zero while leaving every other affected slack at least half
its original value. The field fits in $I_f$ since the target
slack is at most $C\log S_0$, while the exit length in the path
metric is at least $cS_0$. Shorten it so the target slack is
$1.04\eta$. This gives $p_f=1$. For separated failures we use three
estimates. For tiny gaps use
\eqref{eq:contactweaktiny} on one selected row in each block,
paying $O(S_0^3)$ choices per block. For large gaps use
\eqref{eq:contactweaklarge} with the positive uniform lower bound
on the hard pressures, taking the coefficient of $\log S_0$
sufficiently large. For paths with too small a sum, each contains
a matching of a fixed positive fraction of its length with gaps
at most $C c$. These matchings unite to a matching. Apply
\eqref{eq:contactweaktiny} and count paths and selected subsets,
choosing $c$ small first. For a combination of failures some type
occurs on at least a third of the blocks, so the estimate follows
after increasing $S_0$. The factor two covers the final restriction
to site boxes.

Start with the $3^3$ blocks surrounding the target. Append every
bad block reachable from these by a chain of bad blocks with jumps
of sup distance at most seven. Enlarge this set by four layers in
sup distance, and fill its finite face-connected holes. Denote the
union of its lattice sites by $C$. Stop and declare failure if the
search approaches the edge of $B$, leaving a fixed number of spare
block layers. By a finite coloring for the separation just used,
a prescribed connected set of $l$ bad blocks has probability at
most $2p^{c'l}$. Counting connected sets by tree traversals gives
a negligible failure probability with $C_A$ sufficiently large.

On success the filled set is face-connected, since the expanded
blocks overlap along the chosen jumps. Its external face boundary
is connected under sup adjacency. For a short proof take the cut
of lattice edges between the set and its exterior, both connected.
On each elementary square the number of cut edges is even and
their outside endpoints are sup adjacent. If the outside endpoints
split into distinct sup components, each subcut therefore has
even intersection with every square, hence with every finite
cycle by commuting coordinate steps. A cycle crossing exactly
two cut edges from distinct components is obtained using paths
in the two connected sides, a contradiction. Every block of this
boundary is good since a bad block within five layers of the
original reached set would have been included. Filling finite holes
does not create new outer faces. The three-layer enlargements of
the good blocks thus furnish a face-connected strip of successful
edges covering both endpoints of every crossing bond, including
diagonal bonds in primitive coordinates.

For each successful mask choose a tetrahedron in this strip
strictly inside $C$ and let $\ell(w)$ be its linear least-squares
infinitesimal rigid fit extended to the patch. Then
\begin{equation}\label{eq:matchrigid}
 \max_{i\text{ on crossing bonds}} |w_i-\ell_i(w)|
       \le C(1+\log r)^C \sum_{j\text{ in the strip}} |B_j w| .
\end{equation}
Indeed the projected increments in a primitive unit cube determine
the field modulo a rigid motion. Its two tetrahedra and middle
octahedron are rigid by the cell computation of
\eqref{eq:contactkorn}, and they agree on triangles. Two adjacent
cube fits at their common face thus differ by an affine field
whose coefficients in local coordinates are bounded by the sum
of the projected errors on the cubes, by fixed-dimensional linear
algebra. In coordinates on $B^+$ this loses at most another factor
$C\log r$. Propagate along chains of at most $C(1+\log r)^3$
cubes. The fit itself as a linear operator has norm bounded by
a polynomial in $1+\log r$.

\paragraph{Integration inside the surrounding strip.}
Condition $X$ on the sites outside $B^+$, the same box for every
mask, and put $a=\mathbb E[w\mid\text{outside}]$. The conditional
estimate we need is
\begin{equation}\label{eq:matchconditional}
 \mathbb E\|w-a\|_{B^+}^2\le C(1+\log r)^C\mathcal J(B^+).
\end{equation}
Indeed the conditional support is convex of diameter at most a
polynomial in $1+\log r$. After dropping the weak terms touching
the box the density is log concave. The dropped terms have total
oscillation $o(1)$ by the polynomial-scale assumption. A log-concave
probability supported in a convex set of diameter $D_0$ satisfies
the $L^1$ Poincar\'e inequality about a median with constant $C D_0$
\cite{exBobkov}.
In fact the $tD_0$-neighborhood of a set of mass $p$ contains
its interpolation with the whole body and has mass at least
$p^{1-t}$ by Pr\'ekopa \cite{Prekopa}. The resulting lower perimeter bound
$p\log(1/p)/D_0$ for $p\le1/2$ gives the assertion by integration
of level sets. A bounded density ratio changes just the constant.
For a scalar component of $T_\sigma-I$ subtract its conditional
median and call the result $v$. Apply the inequality to $v_+^2$
and $v_-^2$, both with median zero. If $g_1,g_2$ denote the small
and large derivative parts restricted to the box coordinates,
then, writing $\mathbb E_o$ for conditional expectation,
\[
 \mathbb E_o v^2
 \le C D_0\left[(\mathbb E_o v^2)^{1/2}
                   (\mathbb E_o|g_1|^2)^{1/2}
                +K\mathbb E_o|g_2|\right].
\]
Absorb half the left side. Only entries with both indices in
$B^+$ occur, so the spectral bounds in the definition of
$\mathcal J$ apply after averaging and summing over the box.
Minimize by the conditional mean and pass to the limit, using
bounded convergence of the components in $L^2$ and contraction
of conditional expectation. This proves \eqref{eq:matchconditional}.
We have conditioned only on the exterior of the fixed box.
Conditioning also on a mask could destroy the convexity used here.

Let $P_\alpha(x)$ be the probability of a given full mask on
the finite box of coins, taking a fixed large enough list even
if the exploration stops early. Use a smooth cutoff $\zeta$
requiring all sites used in the construction to have coordinates
at most $K/2$ in absolute value and equal to one when all are
at most $K/3$. Its derivatives have polynomial bounds and occur
with negligible probability. Given a successful mask, set
\[
 b=B_e a,\qquad F=g_e(x),\qquad
 F_\alpha=\frac{\mathbb E[\zeta P_\alpha F\mid\text{outside}]}
                  {\mathbb E[\zeta P_\alpha\mid\text{outside}]} ,
\]
with value zero when the denominator is zero. At fixed exterior
test the divergence on the sites in $C$ of
\[
     \zeta P_\alpha b(F-F_\alpha)
                 [\,T_\sigma-I-\ell(T_\sigma-I)\,]\big|_C .
\]
There is no box flux. Every crossing row has succeeded on this
mask, hence has $g_j>\eta$ wherever $P_\alpha>0$. On an internal contact the rigid part
has zero projection. The remaining boundary term, in absolute
value after summation over masks, is bounded by a polynomial in
$1+\log r$ times the nonnegative flux cost, since
$\sum_\alpha P_\alpha=1$ and all scalar factors are bounded by
such polynomials. Hold $b,F_\alpha$ fixed in these derivatives.
The mask weights are Lipschitz, which suffices for the divergence
identity by approximation at fixed exterior. All conditional
surface integrals here use the original row coarea factor after
integration over the exterior. In particular each internal row
depends only on sites inside $B^+$.

Differentiating $F$ gives $\zeta P_\alpha b B_e w$ in the limit.
Summing over successful masks and taking expectation yields
$\mathbb E b^2$ up to a negligible error. Indeed, conditionally on
the exterior, $\mathbb E[B_e w\mid\text{outside}]=b$. The discarded
weight $1-\zeta\sum_{\alpha\ {\rm successful}}P_\alpha$ has
negligible expectation and $|b B_e w|\le C K^2$. The other terms
are bounded as follows, allowing a sufficiently small fixed
fraction of $\mathbb E b^2$ for each estimate.
\begin{itemize}
\item Differentiating the transport or its fit costs at most
$C(1+\log r)^C\mathcal J(B^+)$ by the matrix split, using Young's
inequality on the small derivative part and boundedness of $b$
for the other part.
\item In the term from $h$ replace $w$ by $a$ after taking the
limit. The resulting factor $\sum_{i\in C}h_i\cdot(a_i-\ell_i(a))$ is fixed at each
exterior and mask, so this term vanishes by the choice of
$F_\alpha$. The difference costs at most
$C(1+\log r)^C\mathcal J(B^+)$ by \eqref{eq:matchconditional}.
For the mass drift use $|x_i|\le C K$ and comparability of the
masses on this box. The squared norm of
$(m_i^2(w_i-\ell_i(w)))_{i\in C}$ is bounded by $C(1+\log r)^C\sum_{i\in B^+}m_i^2|w_i|^2$,
since the masses are bounded above by one. The remaining forces
and the derivatives of $\zeta$ cost a negligible amount.
\item Write $D P_\alpha=\sum_j c_{\alpha j}B_j$, using the active
rows in the linear programs. Almost everywhere,
\[
 \sum_{\alpha:P_\alpha>0}\sum_j |c_{\alpha j}|^2/P_\alpha
 \le C(1+\log r)^C .
\]
Indeed, for one differentiated coin the other coin probabilities
sum out, leaving the squared norm of the row coefficients of
$D p_f$ divided by $p_f(1-p_f)$. The bound on $\phi'$ and the
convex combination formula for $D a_f$ bound this ratio by a
constant. Sum over the polynomial number of coins in the box by
Cauchy--Schwarz. At zero probabilities the derivatives vanish
almost everywhere.

On $\{\zeta>0\}$ every participating row is reachable. For a row
internal to $C$ its action on the bracketed field tends to $B_jw$.
For a crossing row use \eqref{eq:matchrigid}, all of whose strip
rows are also reachable on this mask. A row outside $C$ acts by
zero. Hence, with
\[
 R(x)=\sum_{j\text{ in the box}}
              \mathbf1_{\{j\ {\rm reachable}\}} |B_j w|^2 ,
\]
the action of each participating row is at most a polynomial
in $1+\log r$ times $R(x)^{1/2}$. For each mask there are only
polynomially many such rows. Applying Cauchy--Schwarz with
$\sum_\alpha P_\alpha b^2=b^2$, the total contribution in the limit
is bounded by
\[
 C(1+\log r)^C(\mathbb E b^2)^{1/2}(\mathbb E R)^{1/2}.
\]
Use \eqref{eq:matchreachable} and Young's inequality. The box
$B^+$ was enlarged by a fixed factor so that all balls used for
these rows lie inside it. The number of masks never enters the bound.
\end{itemize}
This proves the bound for $\mathbb E b^2$. Combining with
\eqref{eq:matchconditional} gives \eqref{eq:matchlower}.

\paragraph{Iteration.}
Let $\mathcal A=\mathcal J+G$. Summing \eqref{eq:matchlower}
on an inner cube costs a polynomial logarithmic overlap. Use
\eqref{eq:matchupper} with another fixed fraction of the available
gap. Thus, on any prescribed finite sequence of nested cubes
separated by fixed fractions of $r$,
\begin{equation}\label{eq:matchrecursive}
 \mathcal A(P)\le r^{-\beta/2}\mathcal A(P^+)
          +C_\beta r^{3\beta-2} M(P^+)+O_A(r^{-A}).
\end{equation}
Here and below the estimates are for sufficiently large $r$,
depending on the chosen finite number of steps. Local Korn gives
\[
 \mathbb E\sum_{e\subset P}|d_e w|^2
      \le C\big[G(P^+)+r^{-2}M(P^+)\big].
\]
For this apply whole-space Korn on the intact lattice after
multiplying by a cutoff of slope $C/r$, using the cell interpolation
of \eqref{eq:contactkorn}. Subdivide $P$ into cubes of side
comparable with $\ell=r^{1-4\beta}$. Their $w$ averages have
second moments $\le C/\ell$ by \eqref{eq:matchsob} for both
marginals. Block Poincar\'e gives
\[
 r^{-2} M(P)\le C r^{4\beta}
          + C r^{-8\beta}\big[G(P^+)+r^{-2}M(P^+)\big].
\]
Combine this bound at two successive enlargements with
\eqref{eq:matchrecursive}. The sum $\mathcal A(P)+r^{-2}M(P)$
is bounded by $C_\beta r^{7\beta}$ plus at most
$r^{-\beta/3}$ times the same sum on a larger cube and a negligible
error. Initially the sum is polynomially bounded, so a fixed
number of iterations gives \eqref{eq:matchcoupling} by taking
$7\beta<\kappa$. For $m\ge r^{-1+\kappa}$ instead use
$M(P^+)\le m^{-2}\mathcal A(P^+)$ in \eqref{eq:matchrecursive}.
Taking $3\beta<\kappa$ and iterating gives every required inverse
power. The original laws have a coupling with the same results
by retaining the restricted coupling with weight the smaller
of the two restriction probabilities and coupling the leftover
marginals independently. Their costs are negligible by
\eqref{eq:matchsob} and Cauchy--Schwarz. This completes the
polynomial-scale coupling proof.

\subsection{Combining scales and large masses}

Use Proposition~\ref{prop:matchlarge} for $r\ge L^{C_*/\kappa}$,
and take $J_0=C_*/\kappa$ in the preceding proof. To apply
the estimates to a periodic domain with inserted pins we use
\eqref{eq:matchsob} and the translation-invariant gradient
estimates on that periodic extension, including the mass term
in the metric. For an unpinned torus with positive but
possibly noncomparable masses, split off the Gaussian
$\sum_i m_i^2 x_i/\sum_i m_i^2$ as at the end of
Section~\ref{sec:uniformcontact}. This is an orthogonal
decomposition for the transport metric. For local changes the
full site variables remain free, with mass drift $m_i^2 x_i$.
Together with \eqref{eq:matchsob} this proves the coupling bounds for
$m_i\le1$, without a comparability condition on the exterior masses.

\paragraph{Large masses.}
We give the details for $m\ge1$ on the full charts. Rescale the
variables to $v_i=m x_i$. The mass coefficients in these
coordinates are in $[1,4]$ in squared units. The lower slacks
are now $m c_e+B_e v$, and caps have shifts and widths multiplied
by $m$. The mass dominates the weak negative Hessian, giving
curvature at least $1/2$ in the site norm. In particular
\eqref{eq:ex-regular} holds with a numerical constant in place
of $CL$. To see this even with a free translation, let $\mu$
be the scaled law, couple $X\sim\mu$ to $Y\sim\nu$ optimally
in the site metric, and put $X_s=(1-s)X+sY$. For each convex
cap $V$ including its affine argument, write
$J_s(V)=(1-s)V(X)+sV(Y)-V(X_s)\ge0$. Displacement convexity
of the negative entropy \cite{contactMcCann} gives
\[
 0\le D(\mathcal L(X_s)\Vert\mu)
 \le sD(\nu\Vert\mu)-\tfrac14s(1-s)\mathbb E|Y-X|^2
                     -\sum_V\mathbb E J_s(V).
\]
For finite relative entropy, finiteness of the site second moments
and cap expectations follows from exponential integrability under
$\mu$ at small positive coefficients. Divide by $s$ and let
$s\downarrow0$. Fatou yields the transport estimate, since
$\|d v\|_2\le C\|v\|_2$, and retains all cap Taylor remainders
as in \eqref{eq:contactOT}.
All centered site linear forms have Gaussian tails by integrating
the Brascamp--Lieb variance inequality \cite{BL} in the tilt
parameter. In particular a scalar form with unit coefficient
norm has log moment generating function at most $s^2$ at tilt $s$.
Each lower pressure is at most $(m c_e)^{-1}$ by log concavity
of the slack survival function. Each cap is flat with probability
$1-O(\exp(-c m^2 L^2))$, and the simultaneous cap-value tail of
Lemma~\ref{lem:swap-short} follows by the conditioning argument
there with these remainders.
All fixed derivative moments of the caps are bounded.

For a matching, the small-interval bound in the scaled slacks
holds with exponent one. To verify it use the translation proof
of \eqref{eq:contacttiny} on disjoint endpoints. The averaged
mass cost is bounded per selected row and likewise the weak cost.
In addition to increasing the incident hard supports by a fixed
constant, widen the two halves of each affected cap by that
constant. More explicitly replace each increasing convex half
$V(s)$, extended by zero to its flat side, by $V(s-a)$ on the
appropriate signed argument. The new potential after each
permitted translation is at most the old one. At the original
tilt the log integral is concave jointly in the new hard supports
and the widenings, by Pr\'ekopa \cite{Prekopa} since the remaining smooth energy
is convex. Its supporting plane costs at most a constant per
row by the bounds on pressures and cap derivatives. This proves
the required estimate exactly as in \eqref{eq:contacttiny}.

We can therefore repeat the massive part of the proof of
Proposition~\ref{prop:matchlarge} in these scaled coordinates
for every $r$ large enough independently of $L,m$. On internal edges Lemma~\ref{lem:swap-caps} uses only
widths at least one. At crossing edges apply its fractional
clearance alternative with the bound $r^{-1/(4P_*+8)}$ imposed
on both regular inputs. Thus no upper bound on $m L$ is required. The upper bound two
on the scaled masses in place of one changes the norm and
correction estimates by fixed factors only. The coefficient of
the cost on the next larger cube in the iteration is now bounded
by $4(1+o(1))b^2+C(\epsilon+r^{-2}(1+\log r)^C)$, using
\eqref{eq:ex-depth} and the lower mass one. The terminal cost
is polynomial in $r$ by the scaled site bounds. At fixed volume the
bounded Gibbs density and its Gaussian tails give finite entropy
and second moments as required in Lemma~\ref{lem:ex-entropy},
including for an unrestricted translation. After rescaling back,
$m_i^2|w_i|^2$ is precisely the scaled mass cost and all gradient
and trace errors gain a factor $m^{-2}$. This proves the stated
large-mass comparison.

\paragraph{Variance traces.}
For an arbitrary subset $I$ of $Q$ the signed sum of variance
differences is
\[
     \mathbb E\sum_{i\in I} w_i\cdot(X_i+Y_i).
\]
In the massive case Cauchy--Schwarz and the comparison with a
sufficiently large inverse power give the result. In the general
case use a dyadic rectangular partition of $Q$, down to single
sites, with sides at a given scale comparable to $l$. On $I$
take the orthogonal projections onto block constants on these
successive partitions, omitting empty intersections. Each
normalized constant on a block intersection has variance at most
$Cl^2$ in each marginal by \eqref{eq:matchsob}, since a unit
vector supported on $O(l^3)$ sites has $\ell^{6/5}$ norm at most
$Cl$. Thus at scale $l$ the expected squared detail norm of
$X+Y$ is at most $Cr^3/l$. For $w$ it is at most
$C l^2 r^\kappa$ by \eqref{eq:matchcoupling} and the ordinary
block Poincar\'e inequality on the full blocks. Use the averages
on the entire blocks as candidate block constants on $I$.
The same two estimates hold on the coarsest constants by the
site term of \eqref{eq:matchcoupling}. Orthogonality and
Cauchy--Schwarz give a total at most
\[
        C_\kappa\sum_{l\ {\rm dyadic},\,l\le C r}
                    (r^3/l)^{1/2}l r^{\kappa/2}
        \le C_\kappa r^{2+\kappa/2}.
\]
Taking separately the subsets of positive and negative differences
proves the absolute bound. On a zero-mass torus changing from
zero-average to the remote average changes this signed sum for
one field by at most $Cr^2$. In fact the removed vector has
second moment $C/r$ or smaller and the sum of the field over
$I$ has second moment at most $Cr^5$, by \eqref{eq:matchsob}
in the original gauge. Finally \eqref{eq:matchstress} and its
cap counterpart apply on a slightly smaller cube, which proves
all the assertions of Proposition~\ref{prop:match}.

\guide{Pressure when the local rotation varies}

\section{Transporting the skew through a defective chart}
\label{sec:pure-gauge}

The sample points for the cap centers must be fixed before we
integrate over the marked edges. We first construct a skew field
on physical space from the curl of the inverse chart. The field
can vary because the chart has exposed faces. Away from them its
oscillations admit bounds even when the chart has nonzero periods
around holes. The error in identifying the field with the local
skew is controlled by the symmetric strain.

Put $t=\log z$, $\psi(x)=\min(|x|^2,|x|)$ and
$\psi_0(x)=\min(|x|^2,1)$ for vectors or matrices. We use Euclidean
norms throughout. Let $S_*(\theta)$ be a bounded symmetric matrix
depending on a skew matrix $\theta$, and write $l$ for its Lipschitz
constant. Take
\[
 0<\delta\ll1,\quad t\delta\ge1,\qquad
             (\delta+l)(\log t)^2=o(1).
\]
No higher derivative of $S_*$ is used below. Let
$A=I+(S_*(\theta_0)+\theta_0)/t$ with $|\theta_0|\le C\delta t$.

On the material tetrahedra of a chart let the physical gradient be
$F_K=I+(S_K+\theta_K)/t$, in symmetric and skew parts, with
$|F_K-I|\le C\delta$. The physical tetrahedra $K$ have disjoint
interiors and uniformly regular shapes. The material coordinates
on neighboring tetrahedra differ by translations on their common
face. We require that outside a compact set the chart be homogeneous
of gradient $A$, or absent. For the latter choice boundary faces
are counted as exposed. Write $D$ for the number of exposed faces
and set
\[
 E=\sum_K\psi(S_K-S_*(\theta_K)).
\]
Throughout we assume that $E$ is finite. The same construction works
with a finite number of exceptions in a constant exterior. For a
finite chart taken from the mean of a packing, use only tetrahedra
a fixed number of layers inside the full-star region. The local
identification and separation in Lemma~\ref{lem:sk-taper} and the
bounded shapes give these geometric assumptions with $D$ bounded by
a constant times the number of deficient sites. Indeed distinct
intersecting tetrahedra would belong to one common lattice patch,
where interpolation is a uniformly small Lipschitz perturbation of
the identity and the prescribed material subdivision is unique.

Use the subdivision of each primitive cube into two tetrahedra
and the octahedron on its six middle vertices. Split each octahedron
on a fixed diameter. This agrees on common faces, includes all root
bonds as simplex edges and gives the local bounds in
\eqref{eq:sk-korn}. Take only whole primitive cubes. A sufficiently
wide pinned collar leaves a fixed number of layers of complete
cubes beyond every free star.

Use
\[
  \beta=t(A^{-1}-F_K^{-1})\quad\text{on }K,\qquad
  \beta=0\quad\text{elsewhere},\qquad
  a=\operatorname{skew}\beta .
\]
Thus the row-wise distributional curl $M$ of $\beta$ is a matrix
measure supported on exposed faces. On internal faces tangential
derivatives of the material coordinates agree, giving zero jump
in the curl. In particular
\[
 |M|(\mathbb R^3)\le C t\delta D=:M_0.
\]
Fix a nonnegative smooth unit-mass kernel $\rho$ supported in the
unit ball. Distances below are ordinary physical distances.

Write $\chi_h(x)=\min(|x|^2,h^2)$, so $\chi_1=\psi_0$.
For $h\ge1$, $\chi_h\le h\psi$. Denote orthogonal projection
onto the ball of skew matrices of radius $h$ by $P_h$.

\begin{proposition}\label{prop:sk-gauge}
There is a skew field $\mathcal R$ determined by $M,A,S_*,\rho$
with the following properties. For each $h\ge1$,
\begin{align}
 \sum_v\chi_h(\theta_{K(v)}-\mathcal R(v))&\le C h E,
                   \label{eq:sk-gaugeclip1}\\
 \sum_P\chi_h(\operatorname{osc}_{3P}\mathcal R)&\le C h M_0.
                   \label{eq:sk-gaugeclip2}
\end{align}
The first sum is over uniformly separated sites with complete
neighborhoods of a sufficiently large fixed radius, using any
incident tetrahedron $K(v)$. The second is over physical unit
grid cubes. For each fixed $q>1$ and all sufficiently large $t$,
\begin{equation}\label{eq:sk-gaugeosc}
 \sum_P\min(1,\operatorname{osc}_{3P}\mathcal R)^q\le C_q M_0 .
\end{equation}
All constants are independent of the diameter of the chart.
\end{proposition}

\begin{proof}
For $|\theta|\le C_1\delta t$ put
\[
 G(\theta)=t\left(A^{-1}
              -[I+(S_*(\theta)+\theta)/t]^{-1}\right),
 \qquad J(\theta)=\operatorname{skew}G(\theta).
\]
Choose $C_1$ large enough to cover all the $\theta_K$ and $\theta_0$.
The inverse matrix identity shows that
$J(\theta)-\theta$ has Lipschitz constant $O(\delta)$ there,
while $\operatorname{sym}G$ has constant $O(\delta+l)$. Extend
$J-\operatorname{id}$ and $\operatorname{sym}G$ by precomposition
with projection onto the ball. Then $J$ is globally bi-Lipschitz
with inverse Lipschitz constant at most two, by contraction.
Write $f=(\operatorname{sym}G)\circ J^{-1}$. Thus $f(0)=0$,
$J^{-1}(0)=\theta_0$ and
\begin{equation}\label{eq:sk-gaugeconstit}
  \operatorname{sym}\beta=f(a)+e,\qquad
  |e|+|J^{-1}(a)-\theta_K|
        \le C|S_K-S_*(\theta_K)|\quad\text{on }K .
\end{equation}
Off the chart $e=0$.

The elementary differential identity for a skew component is
\[
 \partial_k a_{ij}
 =\partial_j(\operatorname{sym}\beta)_{ik}
  -\partial_i(\operatorname{sym}\beta)_{jk}
  +L_{ijk}M
\]
for constant linear combinations $L_{ijk}$ of the curl components.
This follows by expanding the first two terms and commuting the
indices in each row up to its curl. Apply $\sum_k\Delta^{-1}\partial_k$.
With $T$ a fixed combination of double Riesz transforms and $U$
a combination of first derivatives of the Newton kernel, this gives
\begin{equation}\label{eq:sk-gaugehodge}
 a=T(f(a)+e)+UM .
\end{equation}
Read these identities in distributions. The kernel of $U$ has
size $C|x|^{-2}$. Its convolution with a bounded surface density
on one planar triangle has at worst a logarithmic singularity
there and decay $O(|x|^{-2})$ at infinity. Hence $UM\in L^2$.
There is no harmonic term in the displayed identity by $L^2$
uniqueness.

Solve in $L^2(\mathbb R^3)$
\begin{equation}\label{eq:sk-gaugefix}
      R=T f(R)+UM
\end{equation}
by contraction. The sampled parameter is
$\mathcal R(x)=J^{-1}((\rho*R)(x))$.
For the estimate of its error set $k=1/\log t$, $p=1+k$.
The $L^p$ norms of $T$ and $\nabla U$ are at most $C/k$, by
the weak $(1,1)$ and $L^2$ bounds and interpolation
\cite[Sections~5.1--5.3]{skCZ}. The double derivatives of
the Newton kernel here may include a multiple of the identity
operator, which satisfies the same bounds. Put $\lambda=C(\delta+l)$.
We can write $f(a)-f(R)=L(x)(a-R)$ with
$\|L\|_\infty\le\lambda$, by the rank-one map on the difference
direction, zero when the difference vanishes. In particular
\[
 a-R=(I-TL)^{-1}T e.
\]
Split $e=e_s+e_b$ at size one. The small part on the right has
squared $L^2$ norm at most $CE$. For the large part retain $Te_b$.
Since $|e|\le Ct$ and $\int\psi(e)\le CE$, we have
\begin{align*}
 \|e_b\|_p^p&\le C t^k E\le CE,\\
 \|(I-TL)^{-1}TLT e_b\|_p
    &\le C\lambda k^{-2}\|e_b\|_p.
\end{align*}
Here the Neumann series converges in both spaces and gives the
same answer by uniqueness of its limit in measure locally.
The last bound is $o(1)\|e_b\|_p$.

After convolution with $\rho$, each $L^u$ term for $1\le u\le2$
obeys the same norm bound up to a fixed constant on sampling the
supremum on each unit cube, by local averaging and bounded overlap.
For $Te_b$ the analogous weak $(1,1)$ estimate holds after this
sampling. Indeed
\[
 |\nabla(\rho*T)(x)|\le C(1+|x|)^{-4}
\]
for the convolution kernel, by smoothness locally and the kernel
formula at infinity. Thus on each cube the supremum of
$|\rho*T e_b|$ is bounded by its value at any point there plus
$C(1+|\cdot|)^{-4}*|e_b|$ at that point. Use the ordinary weak
bound and the integrability of this latter kernel.
If a field has weak $L^1$ bound $A$, integration of its
distribution function against $2s\,ds$ up to $h$ bounds the
integral of $\chi_h$ by $2hA$. For an $L^u$ bound use
$\chi_h(x)\le h^{2-u}|x|^u$ for $1\le u\le2$. These estimates
also apply with counting measure, so
\[
  \sum_v\chi_h((\rho*(a-R))(v))\le Ch E .
\]
Finally the values of $a$ on adjacent tetrahedra in a complete
neighborhood differ by at most
$C\sum_K |S_K-S_*(\theta_K)|$ on this pair.
In fact the difference of the physical gradients annihilates
the tangent plane to the common material face, so its skew part
is controlled by its symmetric part by the rank-one form.
The term $l|\theta_K-\theta_{K'}|$ is absorbed. Bounded chains
in the complete neighborhood give the same comparison with the
local average of $a$. This and \eqref{eq:sk-gaugeconstit} prove
\eqref{eq:sk-gaugeclip1}, since $\chi_h\le h\psi$ and $J^{-1}$
is Lipschitz.

We next prove the oscillation estimate. Let
$\Delta_h R(x)=R(x+h)-R(x)$. Subtraction in
\eqref{eq:sk-gaugefix} gives
\[
 \Delta_h R=(I-TL_h)^{-1}\Delta_h UM,\qquad
                 \|L_h\|_\infty\le\lambda .
\]
For a smooth unit-mass kernel $\rho_0$ supported on the unit ball,
the field $M_1=\rho_0*M$ has $L^1$ norm at most $M_0$ and
$L^\infty$ norm at most $Ct\delta$ by bounded incidence and packing.
Consequently $\|M_1\|_p^p\le C M_0$.
For $M_2=M-M_1$ choose $\rho_0$ even. Then
$U-U*\rho_0$ has kernel bounded by
$C\min(|x|^{-2},|x|^{-4})$ by Taylor expansion. Its convolution
with the surface sources satisfies
\[
  \|UM_2\|_1+\|UM_2\|_p^p\le C M_0 .
\]
For the integral within distance two of each face use the logarithmic
bound above, uniformly in $1\le p\le3/2$, and bounded overlap.
For the distant parts use the integrable kernel bound, the total mass
and the fixed-scale density bound $Ct\delta$.

Write $d=1+|h|$. Since
$\Delta_h UM_1=\nabla U*\int_0^1 M_1(\cdot+sh)h\,ds$,
with the derivative index paired with $h$, its weak $L^1$ norm is
at most $CdM_0$ and its $L^p$ norm at most $Cd M_0^{1/p}/k$.
Thus the remainder after retaining $\Delta_h UM$ has $L^p$ norm
at most $C\lambda k^{-2}d M_0^{1/p}$. We shall also use this
decomposition in the interior estimate.

For oscillations within a unit cube use instead
\[
 \nabla(\rho*R)=\nabla U*(\rho*M)+T((\nabla\rho)*f(R)).
\]
The first term has the sampled weak $(1,1)$ bound by the same
kernel derivative argument as for $\rho*T$.
For the second, subtract $f(R(x))$ under the convolution and
use Minkowski's inequality and the $L^p$ bound on $\Delta_hR$ for
$|h|\le1$. The resulting $L^p$ norm including $T$ is at most
$C\lambda k^{-2}M_0^{1/p}$. To pass to cube suprema, use the
same calculation for all derivatives through order four, then the
local $W^{4,1}$ bound for the supremum. This latter estimate follows
directly by applying the one-dimensional fundamental theorem and
averaging in each coordinate. The cube suprema of the two
terms therefore have weak $\ell^1$
bound $CM_0$ and $\ell^p$ norm to power $p$ bounded by $CM_0$,
respectively. Passing to the enlarged cubes $3P$ costs a fixed factor.
Apply the clipping estimates above for \eqref{eq:sk-gaugeclip2}.
For \eqref{eq:sk-gaugeosc}, integrate the weak bound against
$qs^{q-1}\,ds$ up to one and use $\min(1,s)^q\le s^p$ for
the other term, since eventually $p<q$.
\end{proof}

\subsection{Passing between cells and bonds}

Assume additionally that $\operatorname{osc} S_*=o(1)$ globally.
On any complete tetrahedron or octahedron $U'$ take the rotation
$\theta$ of one of its simplices. For the thermal increments
$d_e=t(Y_j-Y_i-b_e)$ in this cell, fixed
simplex geometry gives
\begin{equation}\label{eq:sk-gaugerep}
 \sum_{K\subset U'}\psi(S_K-S_*(\theta))
 \le C\sum_{e\in U'}\psi(b_e\cdot d_e-b_e\cdot S_*(\theta)b_e),
\end{equation}
where the sum on the right is over root edges. Indeed subtract the affine field
$S_*(\theta)x$ and apply the local linear identities used for
\eqref{eq:sk-korn}, using equivalence of all norms in a fixed
dimension separately for squared and ordinary norms. Conversely
each scalar residual is controlled by an incident simplex's
symmetric residual. Adjacent simplex rotations differ by at most
a constant times the sum of their symmetric residual norms, by
the tangent-plane argument. Thus we can use the actual rotation
of each simplex on the left, or on both sides, by taking $l$
small. The same argument allows the cell and its chosen simplex
to lie in a bounded connected patch enlarged by a fixed buffer.

The same argument gives a useful version with any prescribed
skews $z_i$ at the vertices. Write $S_e^*$ for the average of
$S_*(z_i)$ at the two endpoints of $e$, and
$\beta_*=\operatorname{osc}S_*+\operatorname{Lip}S_*$. Then
\begin{equation}\label{eq:sk-gaugebonds}
 E\le C\sum_e\psi(b_e\cdot d_e-b_e\cdot S_e^* b_e)
     +C\beta_*^2 \sum_{K}\sum_{i\in K}
                              \psi_0(\theta_K-z_i).
\end{equation}
Indeed, in \eqref{eq:sk-gaugerep} the cost of replacing the common
symmetric reference by the edge references is bounded by the
second term on that cell plus $C\beta_*^2$ times its energy,
using the bounded chains just described. Absorb the latter.
For any part of the chart the estimate uses just the bonds in
its whole cells. Choose the first layer of those cells well beyond
the taper in Lemma~\ref{lem:sk-taper} and choose the free sites
several layers deeper. The required bonds are then free-incident
or deep pinned, in the terminology of Section~\ref{sec:sk-localvolume}.

\subsection{Oscillation on boxes avoiding the exposed faces}
\label{subsec:sk-gaugeinterior}

In this subsection $B$ denotes a cube
of side $r$ and $2B$ the concentric double. The estimates hold
with any fixed enlargement greater than one.

\begin{proposition}\label{prop:sk-gaugeinterior}
If $2B$ misses $\operatorname{supp}M$, then the unsmoothed solution
$R$ of \eqref{eq:sk-gaugefix} has a continuous representative on
$B$. For each $0<b\le2$,
\begin{equation}\label{eq:sk-gaugeinterior}
 \sup_B|R-c|\le C_b\left(\frac1{|2B|}
                   \int_{2B}|R-c|^b\right)^{1/b}
 \qquad\text{for every constant }c.
\end{equation}
For $r\ge1$ and any such family of cubes with bounded overlap
of the doubles, and each fixed $q>1$,
\begin{equation}\label{eq:sk-gaugeoscsharp}
 \sum_B r^3\min(1,\operatorname{osc}_B R)^q
    \le C_q r^{1+1/\log t} M_0.
\end{equation}
This also holds with the sampled $\mathcal R$ in place of $R$.
\end{proposition}

\begin{proof}
On $2B$, \eqref{eq:sk-gaugefix} gives the distributional system
$\Delta R=\partial_i\partial_j F_{ij}(R)$ with summation over
indices and fixed linear combinations of $f$ denoted by $F_{ij}$.
Their Lipschitz constants are $O(\lambda)$ with
$\lambda=C(\delta+l)$ as before. For a constant
$c$ put $w=R-c$, $g_{ij}=F_{ij}(R)-F_{ij}(c)$.
Take a smooth compact cutoff $\chi$ on $2B$ which is one on
$3B/2$, with the usual first and second derivative bounds.
Then
\[
 \Delta(\chi w)=\partial_i\partial_j(\chi g_{ij})
                       +\operatorname{div}H+K ,
 \qquad |H|\le C|w|/r,\quad |K|\le C|w|/r^2,
\]
where $H,K$ are supported on $2B$. This follows from the product
rule in divergence form. Apply $\Delta^{-1}$ and put
$h=\Delta^{-1}(\operatorname{div}H+K)$.
For $p=2,4$,
\[
 \|\nabla h\|_{L^p(\mathbb R^3)}\le C r^{-1}\|w\|_{L^p(2B)}.
\]
For $H$ this is the double Riesz estimate. For $K$ use the
kernel $C|x|^{-2}$ of $\nabla\Delta^{-1}$, its $L^1$ norm
$O(r)$ on a ball of radius $10r$, and its $L^p$ tail times
$\|K\|_1$ farther out. The representation for $\chi w$ has
no harmonic term since the other terms tend to zero at infinity.

For $|y|$ less than the distance from the cutoff support to the
exterior of $2B$, the first difference satisfies
\[
 \|\Delta_y(\chi g)\|_p\le
 C\lambda\big(\|\Delta_y(\chi w)\|_p+
                      |y|r^{-1}\|w\|_{L^p(2B)}\big).
\]
Use $\chi(x+y)(w(x+y)-w(x))=\Delta_y(\chi w)-w(x)\Delta_y\chi$
and Lipschitz continuity. Apply the double Riesz estimate to the
difference of the representation for $\chi w$ and absorb the
first term. Difference quotients and weak compactness give
\[
 \|\nabla R\|_{L^p(3B/2)}\le C r^{-1}\|R-c\|_{L^p(2B)}
\]
whenever the right side is finite. For $p=2$ this is immediate
from $R\in L^2$. Sobolev on an intermediate cube gives the
normalized $L^6$ norm of $R-c$ bounded by its normalized $L^2$
norm on $2B$, so the same gradient estimate for $p=4$ on a
slightly smaller cube and Morrey's inequality
\cite[Section~5.6]{skSob} give \eqref{eq:sk-gaugeinterior} for $b=2$.

For any $0<b<2$, use a chain of concentric cubes increasing from
$B$ to $3B/2$ with successive gaps comparable to $2^{-j}r$.
The supremum $M_j$ of $|R-c|$ on the $j$th cube satisfies
\[
 M_j\le C2^{3j/2}M_{j+1}^{1-b/2}
       \left(|2B|^{-1}\int_{2B}|R-c|^b\right)^{1/2}.
\]
Apply the just-proved bound to small cubes with radius comparable
to the gap. Iteration proves the supremum estimate since
$\sum j(1-b/2)^j<\infty$ and the suprema are bounded in $3B/2$.

For the summation take $b=1/2$ and average the right side before
the power $1/b$ over $c=R(y)$ for $y\in 2B$. The pairs $(x,y)$
have $h=y-x$ of size at most $4r$. From the proof of
Proposition~\ref{prop:sk-gauge}, write
\[
 R(x+h)-R(x)=X(x,h)+Y(x,h)
\]
with $X=\Delta_h UM$ of weak $L^1(dx)$ norm at most $Cr M_0$,
and $Y$ of $L^p(dx)$ norm to the power $p=1+1/\log t$
at most $C r^p M_0$. These estimates hold uniformly in $|h|\le4r$.
Give each $B$ mass $r^3$ and, conditionally, take a uniform pair
in $2B$. The resulting measure in $(x,h)$ has density bounded by
$Cr^{-3}\mathbf1_{|h|\le4r}$ by bounded overlap. Thus both estimates
hold also in this joint measure.

The conditional quantity $Z_B=(\mathbb E(|X|^{1/2}\mid B))^2$
retains the weak $L^1$ bound. In fact on any set of boxes of mass
$V$ the integral of $|X|^{1/2}$ is at most $C(r M_0 V)^{1/2}$,
by integrating the weak estimate. Take the set where $Z_B>s$ to
obtain mass at most $C r M_0/s$. The corresponding quantity for
$Y$ has $L^p$ norm to power $p$ at most $Cr^pM_0$ by Jensen.
Since $q>p$ for large $t$, integrate the first bound against
$q s^{q-1}\,ds$ up to one and use the $L^p$ estimate on the
second. This proves \eqref{eq:sk-gaugeoscsharp}.
For the convolution and $J^{-1}$ use an intermediate enlargement
of $B$ when $r$ is large, and \eqref{eq:sk-gaugeosc} for bounded
$r$.
\end{proof}

\section{The volume calculation for a varying reference}
\label{sec:sk-localvolume}

Use the notation and hypotheses of Lemma~\ref{lem:sk-taper}, including
the interpolation from $X$ to $Y$. At each site choose
$M_i=S_i+\Theta_i$, $A_i=I+M_i/t$ with $S_i$ uniformly bounded
and $|\Theta_i|\le H$, $1\le H\le C\delta t$.
Here $M_i$ denotes a matrix at a site, unrelated to the curl
measure $M$. At an edge $e=(i,j)$ put
\[
 M_e=(M_i+M_j)/2,\quad
 Q_e=t(Y_j-Y_i-b_e)-M_e b_e,\quad q_e=b_e\cdot Q_e,\quad
 C_e=\tfrac14(\operatorname{cof}A_i+\operatorname{cof}A_j)b_e .
\]
Let
$\mathcal V=\sum_{i,j:\operatorname{dist}_G(i,j)\le k_2}|M_i-M_j|^2$
at a fixed large local range $k_2$. It is enough to count pairs
lying a fixed distance inside complete charts. Count the compulsory
collar as pins. Call a pinned-only edge deep if it is at least
a sufficiently large fixed number of layers beyond the end of
the taper. The pin width may be increased to leave as many
deep pinned layers as required.

\begin{proposition}\label{prop:sk-localvolume}
There are constants $c,C>0$ such that
\begin{align}
 t(|\Omega|-2n) &\ge
 \sum_i t(2\det A_i-2)+t V_\varnothing(X)+c t\delta^2 |D_0|
                     -C(1+H\delta)N_p-C\mathcal V/t\nonumber\\
 &\quad+\sum_{e\in E_f}
      \left(C_e\cdot Q_e+\frac c t|Q_e|^2
                                  -\frac C t q_e^2\right)
                + c\sum_{e\text{ deep pinned}}\psi(q_e) .
 \label{eq:sk-localvolume}
\end{align}
For a free box take the unit enlargement as in the vacancy identity
and count a bounded physical boundary layer as extra pins and
exceptions, allowing $O(t|\partial\Omega|)$ in the estimate.
In a local comparison cap the complete exterior by a common
affine chart and use the same estimates inside the common cutoff.
Only defects and pins in the changed region are then counted.
The ideal chart has the upper Taylor estimate with $C|Q_e|^2/t$
in place of the two signed quadratic terms and the opposite sign
on the variation error. In particular the upper estimate applies
to the complete ideal chart with constant reference.
\end{proposition}

\begin{proof}
At a full site $i$, denote by $\Gamma_{ie}(M_i)$ the coefficient
of the vector increment at $e$ in the differential $\ell_i^{A_i}$
used in Lemma~\ref{lem:sk-taper}. These coefficients depend
smoothly on $M_i/t$ with bounded derivatives in that argument.
Choose the bump $\phi$ even. One can and does use rules invariant
under lattice inversion, by averaging the extended differential
from that proof with its inversion. Under this inversion the
physical relative positions and the roots both change sign, so
in the fixed orientation of an undirected translated edge the
coefficient is unchanged. Affine gradients $A_i$ are unchanged.
Thus the family $\Gamma_{ie}(B)\otimes b_e$ is invariant under
simultaneous inversion of the source site and the edge around any
lattice midpoint, for a common matrix $B$. We have
\[
 \Gamma_{ie}(0)=a_{ie} b_e,\qquad
 \sum_i\Gamma_{ie}(B)
              =\tfrac12 \operatorname{cof}(I+B/t)b_e
\]
on every complete neighborhood.
For $e\in J_i$ write
$Q_{ie}=Q_e+(M_e-M_i)b_e$.
Apply the tapered Taylor inequalities at $A_i$, multiplied by $t$.

The constant part of site $i$ has size $O(1+H^2/t)$ by the
determinant identity. Thus untapering constants costs
$C(1+H\delta)N_p$. For a pinned edge the change of the coefficient
from $a_{ie} b_e$ costs $C(1+H)\delta$ per incident site, since
$|Q_{ie}|\le C\delta t$. Its linear term at the identity is
$a_{ie}t b_e\cdot(Y_j-Y_k-b_e)+O(1)$ when $e=(k,j)$.
The main term is nonnegative and the adverse quadratic terms
are absorbed exactly as in the proof of Lemma~\ref{lem:sk-taper}.
Keeping a fixed fraction of this nonnegative term on deep pinned
edges pays for $c\psi(q_e)$ there up to $O(1)$ per edge.

On every free-incident edge the whole differential is present
without taper. The positive quadratic terms from the two endpoints
give at least $c|Q_e|^2/t$ by averaging. The adverse terms are
bounded by $Cq_e^2/t$ plus variations contributing at most
$C\mathcal V/t$ on summation. For the linear part write
\begin{align*}
 \sum_i \Gamma_{ie}(M_i)\cdot Q_{ie}
 &= C_e\cdot Q_e+
     \left(\sum_i\Gamma_{ie}(M_i)-C_e\right)\cdot Q_e\\
 &\quad +\sum_i\Gamma_{ie}(M_i)\cdot (M_e-M_i)b_e .
\end{align*}
The middle term costs an arbitrarily small fixed part of
$|Q_e|^2/t$ and $C/t$ times local squared variations, by the
Lipschitz bound $C/t$ and the constant-coefficient identity.

For the last term expand $M_e$ into its endpoint average. The
coefficient pairing $M_j-M_i$ is
\[
 D_{ij}(B)=\tfrac12\sum_{e\ni j}\Gamma_{ie}(B)\otimes b_e
\]
with the sum over $e\in J_i$ included in the comparison.
Away from the compulsory pins the inversion through the midpoint
of $i,j$ gives $D_{ij}(B)=D_{ji}(B)$.
Pairing the two orders leaves a cost
$C|M_i-M_j|^2/t$ by Lipschitz continuity. The missing partners
lie in a bounded neighborhood of the compulsory pins. There each
unpaired term has size at most $C(1+H^2/t)$ because at zero
the coefficient pairs only with symmetric matrices, and its
change is $O((1+H)/t)$. This proves
\eqref{eq:sk-localvolume}. The same calculation with the upper
Taylor remainder proves the stated upper estimate on the complete
chart.

For the free box one can disregard a fixed number of boundary
layers in the taper, using nonnegativity there and the extra
boundary allowance. In a framed comparison extend both fillings
by the same outer chart, affine outside a large box, and take an
even larger period of that affine chart. Use the constant reference
in a neighborhood of and beyond the outer cut. All terms beyond
it cancel when the old lower estimate and the ideal upper estimate
are subtracted, if the cut lies in the affine region where $Q=0$.

\end{proof}

\paragraph{Use on the torus of the exchange.}
The initial configuration for the interpolation in
Lemma~\ref{lem:sk-taper} may be an artificial continuation
of a genuine packing through a complete annulus. It need not
itself satisfy hard constraints at the remote end. To see
this, first continue by blending to the prescribed affine
map through the annulus as in Section~\ref{subsec:sk-freeze}.
Take the torus much larger than this annulus, with the periods
of the affine map. Keep the actual interior, a complete
common band, and all incomplete sites with their fixed collars.
The continuation has a full lattice chart with bounded
distortion $1+C\delta$ around every changed site. Nonlocal
pairs between the new exterior and the old interior, away
from this common band, are separated by the distance to the
surface, which has a buffer much greater than the fixed
interaction radii. Indeed the annulus extends to a global
small Lipschitz perturbation of the identity as in the
chart geometry, and the old interior lies on its bounded
side. In particular the initial minimum separation is at
least $1.3$ for small $\delta$. All terms in the identity
for signed vacancies therefore make sense. Nonnegativity
of the discarded vacancies and the missing-star reserve
are used only at sites with fixed neighborhoods in the
genuine packing. On the artificial extension one has
$w_\varnothing=0$ throughout the range of influence of the
changed sites. The first-separation argument during the
interpolation, and the entire signed calculation, now apply
without change. Thus \eqref{eq:sk-localvolume} holds on the
common torus for a trial satisfying the root conditions and
edge tolerance there, using just the original interior
$V_\varnothing$. This use requires no common nonaffine
continuation error.

\subsection{Comparing the skew on an annulus}
\label{subsec:sk-gaugeframe}

Let $U$ be a primitive block or cubical annulus of size and
thickness comparable to $r$, made up of whole cells. In a single
development put $y_v=t(Y_v-v)$ and write $S_K+\theta_K$ for its
simplex gradients. Let $\theta_U$ be the skew part of the
least-squares affine fit to $y$ at the vertices of $U$. We claim
that for all $h\ge1$,
\begin{equation}\label{eq:sk-annular}
 \sum_{K\subset U}\chi_h(\theta_K-\theta_U)\le C h E_U,
 \qquad E_U=\sum_{K\subset U}\psi(S_K-S_*(\theta_K)).
\end{equation}
The estimate includes cells touching either boundary. In this
argument the bonds of $U$ are those of the constituent complete
cells. When testing a band we take a fixed buffer, so every
tested bond belongs to one of these cells.

First replace $S_*(\theta_K)$ on the right by the constant
$S_*(\theta_U)$, calling the resulting sum $E_U^0$. Subtract
$S_*(\theta_U)v+\theta_U v$ and a translation giving zero
average, and call the residual $w$. Then
\[
    \int_U\{\psi(w/r)+\psi(\operatorname{sym}\nabla w)\}
                        \le C E_U^0.
\]
Indeed the displacement estimate follows from the discrete
kernel of Lemma~\ref{lem:ha-korn} below, with the projection
using the skew of the affine fit. Its proof uses only
\eqref{eq:sk-korn} and the geometry of blocks. Apply the
$\ell^1$ and $\ell^2$ bounds divided by $r$ to the large and
small normal strains separately. Each such strain is a linear
functional of the symmetric gradient in an incident simplex.
Jensen's inequality for $\sqrt{1+|x|^2}-1\asymp\psi(x)$
transfers the displacement estimate to the interpolant.

Cover $U$ by a bounded number of rectangular slabs of size
comparable to $r$. On each extend $w$ across the faces into
a layer of width $cr$. In orthogonal coordinates with the
face $x_3=0$ use $J_j=\operatorname{diag}(1,1,-j)$ and define
the extension on the other side by
\[
                  3J_1 w(J_1x)-2J_2 w(J_2x).
\]
The traces agree because $3J_1-2J_2=I$. Each symmetric gradient
is a sum of conjugations of the original symmetric gradients.
For a primitive slab first pass to the field $T^{\mathsf T}w(Tx)$
in the primitive basis $T$, which has the same conjugation
property. Extend successively across the three pairs of faces,
then cut off in the added layer at slope $C/r$. The integral of
$\psi$ of the extended symmetric gradient is at most $CE_U^0$.

Recover the full gradient on space by the double Riesz transforms
as in Lemma~\ref{lem:sk-cubic}. Splitting the symmetric gradient
at one gives an $L^2$ part of squared norm at most $CE_U^0$ and
a weak $L^1$ output of bound $CE_U^0$. Integration up to $h$
therefore bounds $\int_U\chi_h(\nabla w)$ by $ChE_U^0$.
All simplex volumes are bounded below. At $h=1$ we can now use
\[
 E_U^0\le C E_U+C\beta_*^2\sum_{K\subset U}\psi_0(\theta_K-\theta_U),
 \qquad \beta_*=\operatorname{Lip}S_*+\operatorname{osc}S_*=o(1).
\]
Absorption gives $E_U^0\le CE_U$, proving \eqref{eq:sk-annular}.

\paragraph{An affine exterior.}
Suppose that on a solid block $B\subset U$ of side at least $cr$
the displacement $u_v=y_v-(S_0+\theta_0)v-b$ satisfies
$r^{-2}\sum_B|u_v|^2\le T_0$. Then
\begin{equation}\label{eq:sk-gaugeexchange}
 \sum_{K\subset U}\chi_h(\theta_K-\theta_0)+
 \sum_{e\subset U}\chi_h(d_eu)
 \le Ch\big(E_U+T_0+r^3|S_0-S_*(\theta_0)|^2\big).
\end{equation}
In fact $u-w$ is affine. Its average absolute size divided by
$r$ on $B$ controls its gradient and hence $|\theta_U-\theta_0|$,
by scaling. Jensen and the displacement bound give
$r^3\psi(\theta_U-\theta_0)\le C(E_U+T_0)$. Now use
$\chi_h\le h\psi$, \eqref{eq:sk-annular} and the bound on
$E_U^0$ for the bonds. The block will lie in a regular exterior
whose law is restricted to an event of probability $1-O(r^{-P})$.
Its mean has $T_0=O(r^{1-P})$ by Cauchy--Schwarz and the site
second-moment bound.

\paragraph{A family of disjoint annuli.}
Write $Z_v=P_{C\delta t}\mathcal R(Y_v)$, choosing the ball large
enough to contain all actual skews. For each annulus $U$ let $z_U$
be the coordinatewise median of $Z_v$ on a set of at least $cr^3$
of its vertices. If $|\Omega_U-z_U|\le a_U$, then
\begin{equation}\label{eq:sk-many}
 \sum_U\sum_{v\in U}\chi_h(Z_v-\Omega_U)
       \le C h E+C\sum_U|U|a_U^2 .
\end{equation}
Indeed \eqref{eq:sk-gaugeclip1} and \eqref{eq:sk-annular}
bound the sum with $\theta_U$ in place of $\Omega_U$ by $ChE$.
At least half the values in each coordinate are on the side
of the median farther from the corresponding coordinate of
$\theta_U$. Hence $|U|\chi_h(z_U-\theta_U)$ is bounded by a
constant times the same sum on $U$. Use
$\chi_h(x+y)\le2\chi_h(x)+2\chi_h(y)$.

For $|x|\le D$ with $D\ge1$ the elementary comparison
\[
 \psi(x)\asymp \chi_1(x)+\int_1^{2D}\chi_h(x)\,\frac{dh}{h^2}
\]
follows by splitting at $h=|x|$. Thus for skews of size $O(t)$,
\eqref{eq:sk-many} also bounds the sum of $\psi(Z_v-\Omega_U)$
by $C\log(2+t)E+C\sum_U|U|a_U^2$.

\subsection{Freezing the sampling positions before any auxiliary marks}
\label{subsec:sk-freeze}

The prescription $Z_v=P_{C\delta t}\mathcal R(Y_v)$ still
depends on the positions. We now fix the sampling points using
only the graph, its geometric pins and any prescribed affine end.

Fix the geometric pins and their lifts, including the exposed
simplices' faces. For a framed estimate include a thick complete
outer annulus and prescribe the selected affine positions, up to
the already fixed translation, at its outer end. For the geometric
comparison only, including the minimization below, if that
gradient is $A=I+(S_0+\theta_0)/t$ use the predictor
$S_*(\theta)+S_0-S_*(\theta_0)$ throughout. Its Lipschitz constant
and oscillation are unchanged. In the comparison of graphs the
exterior prescription is artificial. In particular it imposes
no condition on the actual old trace. Minimize $E$ over trial
positions $Y^*$ with these fixed data, allowing a sufficiently
large constant multiple of the original geometric tolerance for
every edge, and requiring the local lifts to be the prescribed ones.
No hard-contact or axial inequality is required in this minimization.
On a connected component without a fixed vertex take a translation
gauge. All sets are then compact and all integrands continuous.
A measurable approximate minimizer to additive error one would do.
For example intersect a fixed finite bounding rectangle with
successive closed dyadic subrectangles, taking the first child
on which the same minimum is attained. For data in a compact
set the sublevel graphs are compact, hence their projections
onto the data are closed. This gives a Borel choice by repeated
subdivision, using a countable exhaustion for the bounding rectangle.

For nonemptiness in a framed chart use one original realization
on the interior and through a complete annulus. Relative to the
desired affine map its physical derivative differs by $O(\delta)$
in the annulus. Once anchored there its values differ by
$O(r\delta)$ on the band of radius $r$. Blend to the affine
positions with a cutoff of slope $C/r$ on this band and continue
affinely outside. One can use the specified translation provided
its difference from this anchor is $O(r\delta)$, as for the
tested displacement bin in Section~\ref{subsec:cal-timing}. The entire map on the complete annulus is a
small Lipschitz perturbation of the identity, by bounded detour.
The same local identification and interpolation argument as for
Lemma~\ref{lem:sk-taper} ensures that the complete subcomplex is
embedded for every trial within the enlarged tolerance. One may
first fix the blended realization as the initial realization for
this argument. All sites near missing ports are fixed. Distinct
moving sites have their complete regular stars and so cannot be
the first pair to lose separation.

Construct $\mathcal R$ from $Y^*$ and fix
$Z_v=P_{C\delta t}\mathcal R(Y^*_v)$ with the larger projection
radius containing all actual rotations. Now let $Y$ be any
other admissible trial with those same geometric pins. In a
framed chart it is enough that the mean displacement from the
chosen affine exterior has size $O(r^{-10})$ throughout a remote
annulus and beyond, in thermal units. Indeed alter the mean to
the affine map through the remote annulus for this comparison
only, at energy cost $O(1)$ by bounded incidence, and leave the
actual gradient data in all pressure estimates. The temporary shift of
the predictor costs at most
$C r^3|S_0-S_*(\theta_0)|^2$ in the finite trial energy for small
offsets, using $\psi(x+y)\le C(\psi(x)+\psi(y))$.
Write $E_+$ for $1+E(Y)$ plus this calibration cost, counting
only the finite chart before continuation.

We claim that for $1\le h\le C\delta t$,
\begin{align}
 \sum_{v}\min(h^2,|\theta_{K(v)}(Y)-Z_v|^2)&\le C h E_+,
        \label{eq:sk-frozenclip}\\
 \sum_v\psi(\theta_{K(v)}(Y)-Z_v)&\le C\log(2+t) E_+ .
        \label{eq:sk-frozenhuber}
\end{align}
Here the sums use sites with complete neighborhoods, and all
constants are independent of the number of later pins. To see
this define $v=t(Y-Y^*)$ in the physical coordinates of the
reference realization $Y^*$ by simplex interpolation. This function
is single valued since the material periods of the two realizations
agree. The traces on exposed faces are zero because their
vertices are fixed. Extend by zero across the holes and the
outer boundary. In the common affine continuation it
already vanishes. Set $D=\nabla v$. On each reference simplex
\[
 D=(S-S^*+\theta-\theta^*)(F_K^*)^{-1},\qquad
 \operatorname{sym}D=e+L(x)D,
\]
where $e=(S-S_*(\theta))-(S^*-S_*(\theta^*))$ and
$\|L\|_\infty\le C(\delta+l)$.
Indeed $F_K^*$ is $O(\delta)$ from the identity and
$|S_*(\theta)-S_*(\theta^*)|\le Cl|D|$. Represent their
combined remainder by a rank-one linear map as above.
By minimization and fixed simplex shape
$\int\psi(e)\le C E_+$ and $|e|\le Ct$.

The whole-space gradient identity now reads
$D=T_0(e+LD)$ for a fixed combination $T_0$ of double Riesz
transforms. The same Neumann-series argument as for
\eqref{eq:sk-gaugefix} writes $D$ as a sum of a field of squared
$L^2$ norm $O(E_+)$, a field of weak $L^1$ norm $O(E_+)$,
and a field of $L^{1+1/\log t}$ norm to that power $O(E_+)$.
Thus $\int\min(h^2,|D|^2)\le Ch E_+$.
The gradient is constant on each reference simplex, of uniformly
positive volume. Transfer to vertices by bounded incidence and
use \eqref{eq:sk-gaugeclip1} at $Y^*$. This proves
\eqref{eq:sk-frozenclip}. Integrate as in \eqref{eq:sk-many} to
get \eqref{eq:sk-frozenhuber}. The median argument for
\eqref{eq:sk-many} now applies with $Z_v$ and $E_+$, using
the fixed vertices of each material band and the rotations
of the later trial $Y$. No estimate on the movement of
individual vertices is needed.

\section{Pressure on a chart with varying skew}\label{sec:pp}

Cutting a chart into homogeneous boxes would cost a surface
free energy at every cut. Instead we add a quadratic mass,
compute the change of log integral when the mass is halved, and
localize these differences. At mass $1/r$ the relevant regions
have diameter slightly larger than $r$. Summation over opposite
material displacements cancels the linear error of freezing the
coefficients there. We never differentiate the prescribed field.

\subsection{Parameters and statement}

Write $F(P;m)$ for the centered log integral of the linear contact
chart, with energy as in \eqref{eq:contactweaklaw}. The nonnegative
masses $m_i$ have energy $\sum_i m_i^2|u_i|^2/2$. A common mass
is denoted by a scalar. Retain all position-independent summands
of the regular interactions. The pressure with every mass zero
is $F(P)$. Use the usual zero-average quotient when a periodic
chart has no pins. The constant support $1$ in the contact estimates
can equivalently be $2$, by fixed rescaling.

Here is the parameter convention. A site has data
$P_i=(C_i,q_i,Z_i)$. The contact and cap shifts are fixed linear
functions of the endpoint averages of $C$ and $q$, respectively,
plus fixed constants. Site coordinates can have separate entries
for different orientations. All these shifts lie in a slightly
smaller regular box than in Proposition~\ref{prop:contactweakshape}.
Use convex parameter ranges, with the same fixed margin in
each site or edge variable.
The weak terms are sums of rules
\[
 W_{i,J}\big((d_eu)_{e\in i+J},(Z_v)_{v\in i+J}\big).
\]
Let $s_J$ be the radius about $i$ of the full determining patch
of a rule, including the sites and edges of its placement test. Require
bounds $a_J$ on the full $C^2$ norms in independent variables,
including the functions themselves. We take
\[
 \sum_J (1+s_J)^N a_J\le C_N\epsilon,\qquad
 \epsilon\le \gamma^2,\qquad e^{-c_*L}\le\gamma^2,
 \qquad 0<\gamma<1.
\]
Here $c_*>0$ is sufficiently small for the cap estimates. Use the
smallness hypotheses of Sections~\ref{sec:uniformcontact} and
\ref{sec:match} with fixed slack, in particular
$\epsilon=O_A(L^{-A})$ for every required fixed power $A$.
The range moments include all the fixed powers used below.
Equivalently fix the required powers in the proof first.
Require every rule on its complete free patch. It may be
omitted on an incomplete patch or one meeting pins. In particular $Z_i$ may contain both
an explicit gauge and the matrix of a physical affine shift. For
the latter substitute its endpoint average applied to $b_e$ in
each edge argument of the interaction. Any polynomial factors
from the number of entries are included in the range moments.
There is no restriction on the diameter of the range of $Z$.
Use weak rules defined on a fixed neighborhood of the parameter
range with these bounds. For the explicit skews this neighborhood
is supplied in Section~\ref{sec:auxsmooth}.

In local material coordinates require exactly the same rooted
rules at all sites, translated along with their placement
tests, supports and truncations. This holds for the regular
singleton calculation because all addresses are relative to
the root. We require the list and its range cutoffs to commute
with
$(v,u_v)\mapsto(-v,-u_v)$, keeping the affine matrices unchanged.
The choices in Sections~\ref{sec:geometry} and \ref{sec:step}
give this symmetry. A class uses a fair choice of its extreme
centers, and both reflected readings of the logarithm have half
weight. Use reflected partners also for the windows, their tests
and the smooth extensions of the rules. Averaging the regular
extension with its reflection preserves its compatible values
and derivative bounds. Use symmetric pinned comparison boxes.

Write $f(P_*)$ for the pressure per site of a constant array $P_*$
on the complete lattice. We prove its existence below. Define
\[
 d(P,P')=|C-C'|+\gamma|q-q'|
                           +\gamma\min(1,|Z-Z'|).
\]
For measuring derivatives use Euclidean coordinates $(C,\gamma q,
\gamma Z)$, without clipping. The stresses $\sigma_i$ are the
derivatives of $F$ in those coordinates. We also allow independent
derivatives of the contact, cap and weak physical edge arguments,
with the same normalization. For an edge, the homogeneous stress
used for comparison is the average of the two endpoint homogeneous
stresses in its orientation.

Let $\mathcal D$ be a set of exceptional points containing the
missing stars, pins and boundary. At distance $d$ from this set
there is a complete chart of radius $c d$, with bounded distortion
in physical space. The density of sites is bounded. Use the pinned
domains of Section~\ref{sec:contact}, or their periodic extensions
of side comparable to $n$ in the three directions. Take $n$ dyadic,
comparable to the diameter, and add a dummy exceptional point if
necessary. For dyadic $1\le l\le n$ let $N_l$ count physical cubes
of side $l$ meeting a fixed $O(l)$ enlargement of $\mathcal D$.
Increasing the enlargement changes upper bounds by a fixed factor.
For any fixed $\nu>0$ put
\[
                \mathcal B=\sum_l l^\nu N_l .
\]
The estimate uses just two properties of a prescribed field $R$
on this chart. With $p=11/10$ and $k=1/\log t$, assume
\begin{align}
 \sum_U \min(1,\operatorname{osc}_{3U}R)^p &\le C M_0,
                    \label{eq:ppunit}\\
 \sum_Q b^3\min(1,\operatorname{osc}_{Q^+}R)^p
 &\le C b^{1+k}M_0 .\label{eq:pposc}
\end{align}
The first sum is over physical unit cubes. On a periodic chart
these estimates are required locally in the periodic metric,
up to a small fixed fraction of the period. For instance a gauge
constant on the outer collar of a period box can be extended across
the faces by the same constant. As in Proposition~\ref{prop:sk-gauge},
the field is specified also in the empty ambient cubes.
The second sum is on physical cubes
of side $b\ge1$ with fixed enlargements still having complete
buffers, at a single scale and with bounded overlap.
For the gauge these bounds follow from \eqref{eq:sk-gaugeosc}
and \eqref{eq:sk-gaugeoscsharp}, also after projecting the gauge onto a
ball. For the periodic application we justify a modification below.
Use an array $P_v=P(R_v)$ with
\begin{equation}\label{eq:ppparam}
 |C_i-C_j|+\sqrt{\gamma}|q_i-q_j|
       +\sqrt{\gamma}\min(1,|Z_i-Z_j|)
 \le \alpha \min(1,|R_i-R_j|),\qquad 0<\alpha\le1 .
\end{equation}
One can increase $\alpha$ to include a fixed multiple of
$\sqrt{\gamma}(1+L)$. For the application the cap shift
is bounded, since its large skew part cancels, and the weak terms
may depend on the full skew. No derivative of the function $P(R)$
will be taken.

\begin{proposition}\label{prop:pp}
For all sufficiently large $t$ we have, uniformly in $n,L$
and the diameter of the range of $Z$,
\begin{align}
 \left|F(P)-\sum_{v\ {\rm free}} f(P_v)\right|
       &\le C_\nu(\mathcal B+\alpha M_0),\label{eq:pppressure}\\
 \sum_v |\sigma_v-\bar\sigma(P_v)|^2
       &\le C_\nu(\mathcal B+\alpha^p M_0).
                            \label{eq:ppstress}
\end{align}
Here $\bar\sigma$ denotes the homogeneous stress. In the second
line use the endpoint convention for stresses indexed by edges.
Both conclusions hold on replacing the array by any other regular
array $P'$ everywhere on the left, including in $f$ and
$\bar\sigma$, and adding $C\sum_v d(P_v,P'_v)^2$ to the
right sides.
\end{proposition}

A quadratic term $\frac{n}{2}|\bar u_{\rm far}|^2$ in the
average over a remote positive fraction of an unpinned torus
can be handled by integrating the translation mode. Its contribution
to the normalization is $O(\log(2+n))$ and the gradient law is
unchanged. For the upper bound in a pinned chart the same
nonnegative energy can simply be dropped.

Take $0<\kappa<1/10$ as small as necessary.
On a match of side $l$, Proposition~\ref{prop:match} gives a
total absolute error $O_\kappa(l^{2+\kappa})$ in site variance
traces on a central subcube, and a total squared error
$O_\kappa(l^\kappa)$ in stresses, for constant matched mass in
$[0,1]$. If the common masses lie in $[m,2m]$ with
$m\ge l^{-1+\kappa}$, the trace error is $O_{\kappa,N}(l^{-N})$
for any fixed $N$. We use this last bound for masses at most one,
or with all masses in $[m,2m]$ for $m\ge1$. All periodic trace
comparisons use positive masses at least $c/n$. The following
argument treats the endpoint at zero separately.

\subsection{Two consequences of the centered estimates}

\paragraph{Changes of the parameters.}
For arrays $P,P'$ set $D^2=\sum_v d(P_v,P'_v)^2$. If the masses
are at most one, the centered measures satisfy
\begin{equation}\label{eq:ppshape}
 W_{2,B}(\mu_P,\mu_{P'})+\|\sigma(P)-\sigma(P')\|_2\le C D .
\end{equation}
The cost in $W_{2,B}$ is squared Euclidean distance of $Bu$.
The ordinary untruncated Hessian bound for $F$ in the normalized
coordinates is $C$. There is also the estimate
\begin{equation}\label{eq:ppclip}
 \left|F(P')-F(P)-\sum_v \sigma_v(P)\cdot \Delta_v\right|\le C D^2,
\end{equation}
where $\Delta_v=(C'_v-C_v,\gamma(q'_v-q_v),\gamma T(Z'_v-Z_v))$
and $T(x)=x/(1+|x|)$.
The last sum uses the site stresses. In these estimates the term
$\gamma^2$ in the metric can in particular be much larger than
$\epsilon$.

To check this, use the \(C^2\) functions of the centered gradients
themselves as independent parameters. Between two arrays interpolate
those functions linearly, and write $U$ for their total velocity.
Then in strain coordinates
\[
 \sup \|\nabla U\|_2
 \le C\epsilon\left(\sum_v\min(1,|Z_v-Z'_v|)^2\right)^{1/2}.
\]
For each incident derivative use the bound on the Hessian times
the sum of the changes of the inputs, or twice the first derivative
bound, whichever is smaller. Sum by the row and column bounds
on the incidence matrix with weights $a_J$, and use Korn.
In \eqref{eq:contactweakvar} the additional mixed term on a
velocity $V$ is $2\nabla U\cdot V$. Cauchy--Schwarz and uniform
coercivity on centered fields give the lower bound $-CD^2$ on
the minimizing value. For its upper bound use the same trial as
in \eqref{eq:contactweaklocal}. Thus the proof there gives the
Wasserstein estimate and the Hessian bound along this path.
It also gives the change of the contact and cap derivatives by
polarization against a test in those parameters at each intermediate
point. Indeed the same quadratic bound holds on the span of the
velocity and that test. One can polarize in the smooth
regularizations before taking limits. For weak stresses the change
of the differentiated functions is bounded by the same incidence
calculation, and the change in their expectations is bounded by
$C\epsilon W_{2,B}$ in $\ell^2$. This proves \eqref{eq:ppshape}.
For ordinary untruncated changes the direct second derivative of
the potential contributes at most $C\epsilon\sum_v|\delta Z_v|^2$.
Finally the parameter derivative in an independent function
direction is minus its expectation. Replacing $U$ by the first
variation of the original weak rules with directions $T(Z'_v-Z_v)$
costs at most $C\epsilon\sum_v\min(1,|Z'_v-Z_v|)^2$ in uniform
norm. On a patch where all changes are small use Taylor's formula
and $|T(x)-x|\le|x|^2$. Otherwise the bounded rule and first
derivative suffice, with a polynomial range factor. This proves
\eqref{eq:ppclip}. Only first derivative differences of the
independent functions were estimated.

\paragraph{Mass and trace.}
Write $K=B^*B+\operatorname{diag}(m_i^2)$ in site coordinates.
By the mass estimates at the end of Section~\ref{sec:uniformcontact},
\[
 \mathbb E f^2\le C\mathbb E\langle\nabla f,K^{-1}\nabla f\rangle
 \quad(\mathbb E f=0),\qquad
 \operatorname{Cov}(u)\preceq C K^{-1}.
\]
One can replace $W_{2,B}$ in \eqref{eq:ppshape} by the distance
with quadratic form $K$, retaining the mass term in the same
variational proof. In the absence of pins with positive total mass
the weighted average with weights $m_i^2$ splits off as an
independent Gaussian. With zero mass remove translations.

For restriction $P_S$ to at most $C l^3$ sites, $l\le n$, we have
\begin{equation}\label{eq:pptrace}
  \operatorname{tr}\big[(P_SK^{-1}P_S^*)^2\big]\le C l^4,
\end{equation}
with $m_i\ge c/n$ required on periodic domains. Indeed interpolate
a field on the physical cells, extending by zero. Its Dirichlet
integral is bounded by $C|Bu|^2$ by Korn. Evaluation at a vertex
equals integration against a bounded scalar function $g_i$ on
one incident simplex, using the affine dual basis. By the Dirichlet
principle $K^{-1}$ is bounded in quadratic forms by a constant times
the matrix
\[
   \left[\iint g_i(x)G(x,y)g_j(y)\,dx\,dy\right]_{ij}\otimes I_3,
\]
where $G$ is the Newton kernel in the pinned case in Euclidean
space. In the periodic case use the kernel of
$(-\Delta+c'/n^2)^{-1}$ on the torus, using the bound on the
interpolated $L^2$ norm by the site norm. This kernel is the
periodization of $e^{-\sqrt{c'}|x-y|/n}/(4\pi |x-y|)$, by the
fundamental solution formula. In either case the matrix entries
are bounded by $C/(1+\operatorname{dist}(x_i,x_j))$. Restriction,
eigenvalue monotonicity and summation of the squares using bounded
density prove \eqref{eq:pptrace}.

For $T_a=\sum_{i\in S} a_i |u_i|^2$, $|a_i|\le1$, it follows that
\begin{equation}\label{eq:ppmom}
 \operatorname{Var} T_a\le C l^4,\qquad
 |\mathbb E_PT_a-\mathbb E_{P'}T_a|\le C l^2 D .
\end{equation}
For the first apply Poincar\'e and the covariance bound to its
linear gradient. For the second use a coupling optimal in $K$ and
apply Cauchy--Schwarz to the pairing of $u-u'$ with
$P_S^* a P_S(u+u')$. The second factor in the dual norm is bounded
by $C l^2$ by \eqref{eq:pptrace} and Hilbert--Schmidt
Cauchy--Schwarz. Differentiating expectations in squared masses
gives $-1/2$ times the covariance with the corresponding $T_a$
after orthogonal projection off constants and all linear functions.
This follows by differentiating the centering equation. Thus
changing squared masses by at most $\beta$ on $O(l^3)$ sites
costs at most $C\beta l^4$ in any expectation in \eqref{eq:ppmom}.

Here is the endpoint convention on the periodic domains, including
possibly very few pins. For common squared mass $s\le n^{-2}$
the global estimate replacing \eqref{eq:pptrace} is
\[
        \operatorname{tr}K^{-2}
             \le C\big(n^4+(s+n^{-3})^{-2}\big).
\]
If there are no pins omit the free translations throughout this
estimate. On the subspace where the spatial average of the
interpolant is zero, use the periodic mean-zero Poincar\'e
inequality and simplex norm equivalence to dominate the form at
$s=n^{-2}$ by a constant times the form at $s=0$. Eigenvalue
interlacing leaves at most three additional eigenvalues to check.
With a pin the mean of the interpolant is bounded by $C|Bu|$
by applying periodic Sobolev to the mean-subtracted field and
evaluating on the pin simplex. This works also with a fixed ball of zero
exterior. Hence $|u|^2\le C n^3 |Bu|^2$. Without pins one can
choose either zero-average convention, which are uniformly
equivalent on the quotient. These facts prove the displayed bound.

Writing $T=n^{-2}$, the resulting endpoint formulas are
\begin{align}
 F(P)-F(P;1/n)&=\tfrac T2 \sum_i\mathbb E_{1/n}|u_i|^2+
                               O(\log(2+n)),\label{eq:ppend}\\
 \|\sigma(P;0)-\sigma(P;1/n)\|_2&\le C\log(2+n).
                                      \label{eq:ppendstress}
\end{align}
Indeed the second derivative in $s$ is bounded by $C\operatorname{tr}
K^{-2}$ by the projection formula. Integrate with weight $s$ from
zero to $T$. For stresses apply the second estimate of \eqref{eq:ppmom}
with $\sqrt{\operatorname{tr}K^{-2}}$ in place of $Cl^2$ to
a parameter increment of size $\eta$ in any unit direction.
Integrate in $s$, then divide by $\eta$ and let $\eta\downarrow0$.
This argument works also for separate edge derivatives. Without pins the Gaussian
translation contributes an additional $O(\log(2+n))$ in
\eqref{eq:ppend}, and nothing in \eqref{eq:ppendstress}.
These bounds also hold in ordinary pinned boxes, without the
three exceptional modes.

\paragraph{The large masses.}
For $m_i\in[m,2m]$, $m\ge1$, the mass dominates the negative
curvature of the weak interaction. The large-mass argument in
Section~\ref{sec:match} gives subgaussian scale $C/m$ for
centered site linear forms of unit norm at any tilt.
The hard-facet densities are at most
$C e^{-c m^2}$. Indeed a scalar slack has a log-concave density
and mean $c_e$ bounded away from zero. For large $m$ its mode is
above $c_e/4$, by comparing the masses of the intervals
$[c_e/4,c_e/2]$ and $[c_e/2,3c_e/2]$. Integrate on $[0,c_e/4]$.
For bounded $m$ the survival estimate suffices. The same argument
works after one additional site tilt $\pm c_1m$ componentwise,
since each mean slack changes by at most $Cc_1/m$. Exponential
tilting on the facet therefore gives
$\int (1+m|u_i|)\,d\pi_e\le C e^{-c m^2}$ for the normalized
coarea measure $\pi_e$. For the cap derivatives
\eqref{eq:contactweakcaps} holds with $e^{-c_k m^2 L^2}$,
using the same transport proof for the tail in the value of the
cap and the subgaussian bound outside its flat part. Integration
by parts against $u_i$, using the bounded weak forces, gives
\begin{equation}\label{eq:pplarge}
            |m_i^2\mathbb E|u_i|^2-3|\le C/m .
\end{equation}

We also need the upper Hessian bound in absolute value and
\eqref{eq:ppclip} for these masses. The only extra cost in the
trial for \eqref{eq:contactweakvar} is $O(m^2)$ times its
mean squared site norm. For a matching augmented by at most three
independent rows on disjoint endpoints, the short-interval
argument in scaled coordinates in Section~\ref{sec:match} gives
the bound $\prod_{e\in J}(Cm|I_e|)$ in the original slacks.
The additional rows have the same bounded right inverse as in
\eqref{eq:contacttiny}. When all $I_e$ lie in a fixed small
interval at zero, the subgaussian bound on the sum of the slacks
also gives $Ce^{-cm^2|J|}$, since the mean is at least $c|J|$
and the coefficient norm is $O(\sqrt{|J|})$. Taking the geometric
mean with weights $7/8,1/8$ gives
\[
            e^{-c' m^2|J|}\prod_{e\in J}(C|I_e|)^{7/8}.
\]
Thus the trial supported on components of small gaps in
Section~\ref{sec:contact} gains an extra $e^{-c'm^2}$ in the
second moment estimate, reducing $c'$ if needed. Its centering
correction has the same bound since the probability of all
incident slacks exceeding their cutoffs is bounded below.
This absorbs the mass cost. The opposite estimate follows
from the positive curvature in site variables. In particular
the same polarization and clipping proof gives the stress part
of \eqref{eq:ppshape} uniformly for $m\ge1$.

\subsection{A localized difference of pressures}

For $r=1,2,4,\ldots,n/2$ pass from mass $1/r$ to $1/(2r)$.
We change the mass on small sets of sites at a time. Use material
balls of radius $r$ in a fixed symmetric lattice norm, with $n_r$
vertices, $n_r\asymp r^3$. Assign independent continuous uniform
priorities to the free vertices. A site $v$ of distance at least
$C_0r$ from $\mathcal D$ changes mass in the round of the
lowest-priority center in its $r$-ball. Run the rounds in priority
order. All other sites change in a single last round.
On a torus we take $C_0$ large enough that these balls and
the larger charts of eligible sites are injectively lifted.
When $r$ is too large for such lifts the last round takes all sites. For $C_0$
large, any center that wins a site has a full neighborhood of radius
$4r$. Its probability of winning any site is $O(r^{-3})$.
In fact every competitor ball about a possible assigned site
contains one of a bounded list of balls of radius $r/4$, by a
fixed mesh of spacing a small multiple of $r$. Winning requires
beating the other priorities in one of these smaller balls.
In particular the expected number of rounds meeting a cube of
side $l$ is $O(1+(l/r)^3)$, including the last round.

Let $J_x$ be the expected change of the centered log integral
in the round at $x$. For fixed priorities the increment is
\begin{equation}\label{eq:ppround}
  \frac3{8r^2}\int_0^1
       \sum_{v\ {\rm assigned\ to}\ x}\mathbb E_s|u_v|^2\,ds ,
\end{equation}
where $s$ interpolates the assigned squared masses linearly.
At each $s$ the optimizing tilt has been used. The sum over
all rounds, with the last round included, is exact before taking
the expectation. Except for the last round,
\begin{equation}\label{eq:pproundbounds}
 |J_x|\le Cr^{-2},\qquad
 |J_x(P)-J_x(P')|\le Cr^{-3} D,\qquad
          \|D_P^2 J_x\|_{\rm op}\le Cr^{-3}.
\end{equation}
The first two follow from \eqref{eq:ppmom}, site second moments
and the winning probability. For the third use the difference
of the endpoint pressures on the event of winning, and the same
probability bound. The clipped expansion \eqref{eq:ppclip}
and derivative Lipschitz estimate \eqref{eq:ppshape} likewise
carry a factor $Cr^{-3}$.

Fix $\lambda>0$ small and put
$b_0=C_1\lceil r^{1+\lambda}\rceil$, $b_j=2^j b_0$. In a material
box of radius $b_j$ about the origin use the priority prescription
of the full lattice, then restrict the mass profiles to the box.
The box is pinned on its boundary. Its parameter list includes
the boundary layers, with interactions of radius above $b_j/10$
omitted. Let $J^{[j]}$ be the expected central increment and set
\[
      \Phi_0=J^{[0]},\qquad
      \Phi_j=J^{[j]}-J^{[j-1]}\quad(j\ge1).
\]
These functions and their parameter bounds are the same at
every root. For $j\ge1$, and any required fixed $N$,
\begin{equation}\label{eq:ppdecay}
                  |\Phi_j|\le C_N r^{-3} b_j^{-N}.
\end{equation}
Indeed couple the priorities in the two boxes. The assigned
sites and the masses in a fixed central fraction of the smaller
box agree. Apply the massive comparison in \eqref{eq:ppround}
with exponent smaller than $\lambda/(1+\lambda)$ and use the
winning probability. The same comparison holds between the true
increment and the largest available box, where availability means
$x\in\Omega_j=\{x:\operatorname{dist}(x,\mathcal D)\ge C_2 b_j\}$.
Choose $C_2$ sufficiently large for all the enlarged patches below.
For $x\in\Omega_0$ the actual priorities give the same local rule
as in these boxes. For each such $x$ stop at the last available
$j$. A distance layer of thickness and distance comparable to
$d$ has at most $Cd^3 N_d$ sites, with terminal radius comparable
to $d$. Both the terminal error and the omitted homogeneous
tail there cost $C_N r^{-3}d^{-N}$ per site. The sum over $x,r$
is $O(\mathcal B)$. For a constant array the infinite sum
$j_r(P_*)=\sum_j\Phi_j(P_*)$ is the per-site homogeneous increment.
To check this, first use large homogeneous tori at that fixed
positive mass with every site eligible. The same argument compares
each expected increment to the localized one, and translation
invariance identifies the increment per site. These tori can be
used at any aspect ratios bounded above and below.

For the upper end of the mass integral use $m=1,2,4,\dots$
and the difference $F(P;m)-F(P;2m)-3n_f\log2$, where $n_f$ is
the number of free vertices. Use a random order of the individual
sites, taking the negative of each increment from $m$ to $2m$,
and subtract $3\log2$ per site. These terms are bounded by $C/m$
by \eqref{eq:pplarge}, and satisfy \eqref{eq:pproundbounds} with
$r=1$ except that the Lipschitz bound for a whole box can cost
$C b_j^{3/2}$ by the bounded first derivatives of each endpoint
pressure. With $r=1$ use the same boxes. The localized differences
for $j\ge1$ and terminal errors satisfy
$C_N m^{-c} b_j^{-N}$ by the massive comparison and interpolation
with $C/m$. Indeed the loss from \eqref{eq:ppround} with the new
masses and the comparison is at most $C m^2$, so a sufficiently
small fixed power of this estimate suffices. At fixed chart
the Gaussian-normalized log integral at infinite mass is the
negative of the regular energy at zero, by rescaling. For instance
in the centered variational formula the independent Gaussian
conditioned on all site variables lying in a small symmetric cube
is a centered lower trial, and the untilted integral is an upper
bound. Both give the stated limit.

For clarity, the homogeneous bulk value $f$ is the sum of these
normalized upper increments, the lower increments $j_r$ for all
dyadic $r$, the site Gaussian constant $\tfrac32\log(2\pi)$,
and the homogeneous negative energy at zero. The series converge
uniformly by the value estimates. Convergence of pressure per
site on homogeneous tori follows first with mass cutoffs fixed.
At the small-mass end the zero-average law has bounded site
variance uniformly in the side by the periodic mean-zero Sobolev
bound and Proposition~\ref{prop:contactuniform}. Thus the remainder
per site up to a fixed mass $m$ is $O(m^2)$ with the translation
mode removed. Adding that mode at fixed $m$ affects the limiting
pressure per site by zero. This also proves convergence for arbitrary
fixed homogeneous data in the regular parameter region.
For the endpoint comparison to \eqref{eq:ppend},
\begin{equation}\label{eq:ppbulkendpoint}
 f(P_*)-f(P_*;1/n)=
       \frac1{2n^2}V(P_*;1/n)+O(n^{-3}),
\end{equation}
where $V$ is the infinite homogeneous single-site trace. It exists
at each positive mass by massive comparison. For the second
derivative in squared mass $s$ on a large mean-zero torus,
the trace in the proof of \eqref{eq:ppend} divided by the number
of sites is bounded by $C s^{-1/2}$. Sum the inverse squares of
$s+c|k|^2$ over nonzero Fourier frequencies, with frequency norm
measured in a fundamental cell of the dual lattice. The estimate
follows by annuli, using periodic Korn and the ordinary lattice
Laplacian. Integrate with weight $s$ up to $n^{-2}$ and take
the limit. The corresponding homogeneous stress at masses zero
and $1/n$ differs by at most $C n^{-3/2}$ per orientation.
For a uniform parameter test divide the analogue of
\eqref{eq:ppmom} by volume, obtaining a bound $C s^{-1/4}$ on
the derivative of the trace per site. Integrate in $s$ up to
$n^{-2}$ as in \eqref{eq:ppendstress}.

To see existence of each homogeneous derivative, give a common
increment to that parameter at every site or every edge of one
orientation. Translation invariance makes the derivative per site
equal to the corresponding single stress. The common $C^{1,1}$
bound makes the difference quotient error $O(|\eta|)$ uniformly
in volume for step $\eta$. First pass to the pressure limit,
then let $\eta$ tend to zero. This includes independent physical
shifts in each orientation of the weak and cap terms.

\subsection{The regular part of the sum}

Write $b=b_j$, and use $d_0=1$, $d_j=C_N b_j^{-N}$ for $j\ge1$.
For the high-mass increments multiply $d_j$ by $m^{-c'}$, reducing
the positive exponent as necessary. We give details of how the
large diameter of $Z$ is handled. At a constant array let
$K_h(P_*)$ be the derivative of $\Phi_j$ in the normalized site
coordinates at material offset $h$. The offsets in its arguments
form a symmetric set. Inversion gives
$K_h(P_*)=K_{-h}(P_*)$. For any array, in the $C$ sector the
derivative norm is at most $C r^{-3}d_j$, and in the two other
sectors at most $C r^{-3}d_j/\sqrt{\gamma}$.
Indeed for the decaying terms apply a difference quotient in
an arbitrary unit direction. Use steps $b^{-A}$ for $C$ and
$c\gamma b^{-A}$ in the normalized other sectors. The value bound
\eqref{eq:ppdecay} with sufficiently large exponent and the
Hessian bound in \eqref{eq:pproundbounds} give the asserted
estimates upon interpolation with the crude derivative bound.
For the high-mass terms include a factor $m^{-c/2}$ in the step
and use the crude derivative bound $C b^{3/2}$ in interpolation.
Explicitly, before interpolation the bound for the other sectors
has a factor $1/\gamma$. Its geometric mean with the crude
bound loses only $1/\sqrt\gamma$, by starting with twice the
desired decay. The steps in the unscaled parameters stay in
the fixed neighborhood required above.

For $x\in\Omega_j$ compare the contribution $\Phi_j$ at the
actual array to its value at the constant array $P_x$. Define
\[
 \Delta_{xy}=(C_y-C_x,\gamma(q_y-q_x),\gamma T(Z_y-Z_x)),\quad
 d_{xy}^* = |C_y-C_x|+\sqrt{\gamma}
       (|q_y-q_x|+\min(1,|Z_y-Z_x|)).
\]
Its linear part is $\sum_h K_h(P_x)\cdot\Delta_{x,x+h}$.
The absolute value of this linear part and of the original
comparison are each at most
\begin{equation}\label{eq:pplinear}
                 C r^{-3}d_j\left(\sum_h (d_{x,x+h}^*)^2\right)^{1/2}.
\end{equation}
For the original comparison, this follows by integration
when all $Z$ changes have size at most one. If a larger change
occurs, first change $C,q$ only, then use the clipped Lipschitz
estimate in \eqref{eq:pproundbounds} for the $Z$ change.
Its factor $\gamma$ can be reduced to $\sqrt\gamma$ by taking
the geometric mean with the value bound, since at least one
clipped change is one. This gives the stated decay using a larger
power in \eqref{eq:ppdecay}. For the nondecaying base term use
the clipped estimate directly. The high-mass case uses the same
argument with the extra factor $b^{3/2}$ absorbed by the decay.
By \eqref{eq:ppclip} the remainder after the linear part is
also bounded by $C r^{-3}\sum_h(d_{x,x+h}^*)^2$.

Sum over $x\in\Omega_j$. For pairs with both endpoints in this
set, pair each direction with its reverse, obtaining half the sum of
\begin{equation}\label{eq:pppair}
        [K_h(P_x)-K_h(P_{x+h})]\cdot\Delta_{x,x+h}.
\end{equation}
Here $T$ is odd. Pair reversal uses only consistency of local
material translations on the complete neighborhoods. Partition
the centers into physical cubes $Q$ of side $b$ and put
$U_Q=\min(1,\operatorname{osc}_{Q^+}R)$, with a fixed enlargement
covering all the pairs. For each interior cube, the sum of
absolute remainders and of the absolute values in
\eqref{eq:pppair} with first endpoint in $Q$ is at most
\begin{equation}\label{eq:ppinterior}
       C(b/r)^3\min\{b^3\alpha^2 U_Q^2,\ d_j b^{3/2}\alpha U_Q\}.
\end{equation}
For the first bound on the pairs subtract $K_h(P_*)$ from both
terms, using one common value $P_*$ from the enlarged cube.
The full vector $K(P_x)-K(P_*)$ has norm at most
$Cr^{-3} b^{3/2}\alpha U_Q$ by \eqref{eq:ppshape}, applied to
constant arrays on the two localized boxes and multiplied by
the winning probability. Use Cauchy--Schwarz in $h$, and reverse
the pairs from the other term, now allowing centers in $Q^+$.
This avoids summing separate supremum bounds on individual
derivative components. The second bound follows from
\eqref{eq:pplinear} and the same reversal.

Interpolate the two bounds in \eqref{eq:ppinterior} with weights
$p-1,2-p$ and apply \eqref{eq:pposc}. At this scale the total is
\[
        C\alpha^p (b/r)^3 d_j^{2-p}
                 b^{-2+3p/2+k} M_0 .
\]
This is summable over $r,j$ and the high masses if $\lambda$
is sufficiently small, since $-2+3p/2+k$ stays negative.

For the cubes touching the boundary of $\Omega_j$ we give a
different bound that handles all unpaired terms. On any comparable
cube choose a representative $R_*$ such that
\begin{equation}\label{eq:ppbad}
 z_Q=\left(\sum_{v\in Q^+}\min(1,|R_v-R_*|)^2\right)^{1/2}
     \le C H_Q^a,\quad a=\frac3{2(3-p)}<1,\quad
                       \sum_Q H_Q\le C M_0 .
\end{equation}
Indeed take one value on each unit cube and a coordinatewise
median on a containing grid box. Clip deviations from the median
to $[-1,1]$. Their discrete $\ell^{3p/(3-p)}$ norms are bounded
by a constant times the $\ell^p$ norms of their nearest-neighbor
differences. Indeed interpolate on the unit tetrahedra,
subtract the average and rescale to the unit cube. Apply
Poincar\'e by integration in successive coordinates, then
Sobolev after even reflection and cutoff
\cite[Section~5.6]{skSob}. Simplex norm equivalence
transfers the estimate to the vertices. The zero median lets
one remove the constant in that estimate, since at least
half the values have opposite weak sign to the constant.
The exponent is less than two and clipped values have modulus
at most one, so the sum of their squares is at most
$C H_Q^{3/(3-p)}$. Take $H_Q$ to be the sum in
\eqref{eq:ppunit} on this enlarged box. Returning to the actual
site values contributes at most $C H_Q^{1/p}$ in $\ell^2$
when $H_Q\le1$ and $C H_Q^{1/2}$ otherwise, both sufficient.
If the gauge is specified on the continuum, use these same
representatives. Alternatively a site of the patch with closest
value to $R_*$ up to the clipped distance gives the same bound.

By \eqref{eq:pplinear} and Cauchy--Schwarz the cost on such a
cube is bounded by
\[
                 C\alpha (b/r)^3 d_j z_Q.
\]
Indeed for each $x$ bound the norm in \eqref{eq:pplinear}
by $C\alpha(z_Q+b^{3/2}\min(1,|R_x-R_*|))$ and sum over $x$.
This also bounds any subset of the linear terms and the sum after
reversing the pairs. There are $O(N_b)$ cubes, rounding to dyadic
scales by fixed factors. Thus their total is at most
\begin{equation}\label{eq:ppbd}
              C\alpha (b/r)^3 d_j N_b^{1-a}M_0^a.
\end{equation}
For $j=0$ choose $3\lambda<\nu(1-a)/2$, and for $j\ge1$
take the power in $d_j$ sufficiently large. Since
$N_b\le C b^{-\nu}\mathcal B$, the sum is
$O_\nu(\alpha\mathcal B^{1-a} M_0^a)$.

The negative energy at zero is even simpler. Assign the weak
terms to their roots, grouped by dyadic radii, and apply
\eqref{eq:pppair} and the same Taylor argument directly to each
group. In place of the factor $r^{-3}$ both derivative bounds
and the second derivative bound have an arbitrarily high inverse
power of the radius by the range moments. Incomplete patches cost
$O(\mathcal B)$ by their value bounds. This argument allows
position-independent terms in the rules. Gaussian constants count
the free sites exactly.

\subsection{The remaining rounds and the small-mass endpoint}

Write $\Omega=\Omega_0$, $b=b_0$. For a site $v$ let $\pi_v$ be
the probability that it changes mass in a round outside $\Omega$,
including the last round. This vanishes outside a distance $O(b)$
of the exceptional points. The homogeneous subtraction obeys
\begin{align*}
 &\sum_{x\in\Omega} j_r(P_x)+\sum_v\pi_v j_r(P_v)-\sum_v j_r(P_v)\\
 &\hspace{18mm}=\frac1{n_r}\sum_{x\in\Omega}\sum_{v\in B_r(x)}
                               [j_r(P_x)-j_r(P_v)] .
\end{align*}
All pairs on the right have assignment probability $1/n_r$,
whether or not $v$ itself is a regular center. Pairs within
$\Omega$ cancel exactly. For the remaining pairs use
\[
 |j_r(P_x)-j_r(P_v)|\le C r^{-3} b^{3/2} d^*_{xv}
\]
by \eqref{eq:pplinear} applied to constant arrays and summed
over the localized differences. Cauchy--Schwarz, using the row
and column sum bounds of the ball average, gives
\eqref{eq:ppbd} at $j=0$. For single-site jumps at the upper end
no such adjustment occurs. The high-mass rounds outside
$\Omega$ have roots at bounded distance from the exceptional
points and cost $O(\mathcal B)$ in all by \eqref{eq:pplarge}.

Group the remaining low-mass sites by dyadic distance and cover
each layer by grid cubes of side $l$ a small fixed fraction of
the distance, with bounded overlap of the fixed enlargements.
Use $l=1$ at bounded distances. Each cube has $l\le C b$,
and we can restrict to arbitrary subsets of its sites. For
$l>1$ take an enlarged complete patch of side comparable to $l$
containing $Q$ in its central part. Define $V_l(P_*)$ as the
per-site variance trace on a homogeneous periodic box of side
$C l$, with mass $1/l$, including the translation variable.
On this comparison torus omit rules beyond a fixed small
fraction of the period, taking $C$ large enough that every
rule supported on the matched patch is kept.
For any subset $S$ of $Q$ and any of the mass profiles of the
round we have
\begin{equation}\label{eq:ppwhitney}
 \left|\sum_{i\in S}(\mathbb E|u_i|^2-V_l(P_*))\right|
   \le C_\kappa l^2
       \big(l^\kappa+1+(l/r)^2+\alpha z_Q\big),
 \qquad P_*=P(R_*).
\end{equation}
Take the representative in \eqref{eq:ppbad} on a sufficient
enlargement. First set the masses to $1/l$ throughout the
enlarged patch, costing $C l^2(1+(l/r)^2)$ by
\eqref{eq:ppmom}. Compare with a periodic box with the same
data on the patch, extending by $P_*$ on the rest of that box.
The matched comparison costs $C_\kappa l^{2+\kappa}$. Finally
change the parameters to $P_*$ in that box for a cost at most
$C l^2\alpha z_Q$ by \eqref{eq:ppmom}. The bounded-size version
uses only the site trace bound.

Use the same argument on a large homogeneous torus at constant
data $P_*$. Average the actual increments of the sites in a
fixed cube of order $l^3$ sites. Conditional on priorities,
each subset assigned to a winning center satisfies
\eqref{eq:ppwhitney} with $z_Q=0$. The expected number of
nonempty subsets is $O(1+(l/r)^3)$. Passing to the limit gives
\[
 \left|j_r(P_*)-\frac{3}{8r^2}V_l(P_*)\right|
 \le C_\kappa r^{-2}l^{-1}(1+(l/r)^3)
                       (l^\kappa+1+(l/r)^2).
\]
Also $|V_l(P_*)-V_l(P')|\le C l^{1/2}d(P_*,P')$ by
\eqref{eq:ppmom} on the whole small torus. Thus using $V_l(P_v)$
instead of $V_l(P_*)$ on any weighted subset in $Q$ costs
$C l^2\alpha z_Q$ in trace.

Return to the actual chart and apply \eqref{eq:ppwhitney}
to the subsets assigned outside $\Omega$. The leading term
after expectation over the priorities is exactly
$3(8r^2)^{-1}\sum_{v\in Q}\pi_v V_l(P_*)$.
By the two preceding estimates the absolute error on comparing
the actual contribution with $\sum_{v\in Q}\pi_v j_r(P_v)$
is bounded by
\begin{equation}\label{eq:pplast}
 C_\kappa(l/r)^2(1+(l/r)^3)
                  \big(l^\kappa+1+(l/r)^2+\alpha z_Q\big).
\end{equation}
No independence of the winning subsets and the assigned mass
profiles has been used.

At the endpoint \eqref{eq:ppend} compare site traces to
\eqref{eq:ppbulkendpoint} on the same cubes, now over the entire
chart, with $r=n$. The proof of \eqref{eq:ppwhitney} and its
homogeneous version with constant mass $1/n$ give
\eqref{eq:pplast} without the count of winning subsets.
The errors $O(\log(2+n))$ and $O(n_f n^{-3})$ are included in
$C_\nu\mathcal B$. Summing \eqref{eq:pplast} first over
$r\ge c l^{1/(1+\lambda)}$ costs at most
$C_\kappa l^{7\lambda+\kappa}(1+\alpha z_Q)$ per cube. The
same dyadic cover can be used throughout, keeping different
subsets for different $r$. Choose $7\lambda+\kappa<\nu(1-a)/2$.
Sum by \eqref{eq:ppbad} as in \eqref{eq:ppbd}, and use
$\mathcal B^{1-a}M_0^a\le\mathcal B+M_0$. This proves
\eqref{eq:pppressure}.

\subsection{The stresses}

Apply Proposition~\ref{prop:match} at common mass $1/n$.
Its cap estimate allows division by $\gamma$, choosing $c_*$
in our hypotheses sufficiently small. For weak forces,
Cauchy--Schwarz with the incidence bounds on both indices
bounds the squared sum by $C\epsilon^2$ times the coupled
gradient sum, plus $C_N\epsilon^2 l^{-N}$ from the tail of
rules reaching outside the match. Again one can divide the
forces by $\gamma$.
From \eqref{eq:ppendstress} and its homogeneous counterpart the
total squared cost of using this mass in place of zero is
$O(\log^2(2+n))$.

Consider a cube $Q$ of side $l$ with the required complete
enlargements. Replace all its parameters on an enlargement by a
single value taken there. Estimate the change in stresses by
\eqref{eq:ppshape}, then use the constant-patch comparison to
a large homogeneous torus. For the homogeneous stresses compare
parameters on a torus by \eqref{eq:ppshape} and translation
invariance, then pass to the limit. With $U_Q$ as before this gives
\[
  \sum_{v\in Q}|\sigma_v(P;1/n)-\bar\sigma(P_v;1/n)|^2
        \le C_\kappa l^\kappa+C l^3\alpha^2 U_Q^2 .
\]
The same holds for the separate edge stresses with endpoint
averaging, enlarging the cube by a fixed number of sites.

Subdivide a dyadic cube if it lacks the required complete buffer
or if $l^3\alpha^2 U_Q^2>1$. Use the bounded stresses at the
bottom scale. Each leaf costs $C_\kappa l^\kappa$. The number
of children of incomplete parents at scale $l$ is $O(N_l)$,
and by \eqref{eq:pposc} the number from the other subdivision
test is at most
$C\alpha^p l^{-2+3p/2+k}M_0$. Choose $\kappa<\nu$ small
enough for summability. Including a bounded number of top cubes
gives \eqref{eq:ppstress}.

Finally let $P'$ be an additional change as in the proposition.
The stress claim follows from \eqref{eq:ppshape} in the chart
and on homogeneous tori. Subtract \eqref{eq:ppclip} in the
chart and at each corresponding homogeneous parameter. The site
linear terms pair the stress error with $\Delta_v$, so
Cauchy--Schwarz and \eqref{eq:ppstress} give the asserted bound.
If the array also uses pinned sites, their bounded first
derivatives cost $O(N_1)+C D^2$ by Young's inequality,
since packing bounds the number of pinned sites by $C N_1$.
This completes the proof of Proposition~\ref{prop:pp}.

\subsection{The remote collar on a periodic extension}

The gauge from \eqref{eq:sk-gaugefix} is constructed in the
whole space. In the periodic exchange we use a chart of side
comparable to $n$ with a complete remote collar of width $cn$,
on which the reference realization is affine with skew $\theta_0$.
Take the period box large enough to separate this collar from the
support of the curl by $cn$.

To justify periodic continuation, write $R_0$ for the unsmoothed
solution in \eqref{eq:sk-gaugefix}. We claim
\[
         \sup_{0<|A|<\infty}|A|^{-1/3}\int_A|R_0|
                    \le C M_0 .
\]
Indeed the kernel $C|x|^{-2}$ gives this bound for $UM$ by direct
integration over a set of prescribed volume. The displayed norm
is equivalent, by integration of the level sets, to the weak
$L^{3/2}$ norm. The operator $T$ of \eqref{eq:sk-gaugefix}
is bounded for this norm. To see it, normalize the input to weak
norm one. Its part above level $s$ has $L^1$ norm at most
$C s^{-1/2}$ and the remaining part has squared $L^2$ norm at
most $C s^{1/2}$. Apply the weak $(1,1)$ and strong $(2,2)$
bounds used in the gauge construction to obtain the bound
$C s^{-3/2}$ on the volume of the output above level $2s$.
Since $f(0)=0$ and its Lipschitz norm is sufficiently small,
iteration from zero stays bounded in the displayed norm by
$CM_0$. Pass to the $L^2$ limit. By \eqref{eq:sk-gaugeinterior}
with $b=1$ and $c=0$,
we conclude throughout the middle of the collar that
\[
             |\mathcal R-\theta_0|\le CM_0/n^2.
\]
Here use the fixed smoothing and $J^{-1}(0)=\theta_0$.

Multiply $\mathcal R-\theta_0$ by a cutoff equal to one on the
inside and zero on the outside, changing at rate at most $C/n$
through this middle region, and add back $\theta_0$. Extend by
periodicity. On a cube of side $b$ up to a sufficiently small
fixed multiple of $n$ the additional oscillation is at most
$C b M_0/n^3$ wherever the cutoff changes. Its cost in
\eqref{eq:pposc} is therefore bounded by
$C n^3\min(1,b M_0/n^3)^p\le C bM_0$.
The same holds for \eqref{eq:ppunit}. For larger cubes one can
use the dummy exceptional point and enlarge the fixed buffer
required for complete matches. Projection onto a ball containing
$\theta_0$ preserves the estimates. The clipped squared change of
the sampled gauge through the affine collar is bounded by
$C E_+$ by \eqref{eq:sk-frozenclip}. Thus using the originally
prescribed array there, or the constant one, costs at most
$C\alpha^2 E_+$ by the last assertion of Proposition~\ref{prop:pp}.
This avoids counting a surface of physical pins at the outer cut.

\guide{Estimates for failed replacements and surviving defects}

\section{Differentiation of an auxiliary insertion}
\label{sec:auxsmooth}

We prove the regularity implication used in the induction. Assume
the previous auxiliary coefficients satisfy the bounds below.
Once the \emph{value} estimate \eqref{eq:Abound} holds with
$b-C_3\rho\ge .89d$ at the current level, it implies the same
regularity bounds at this level. The value estimate will use
only the older bounds. Here $d=d_a$, $\rho=\rho_a$, and
$r,h,R,m$ are the current auxiliary scales. Write
\[
 P=(2+h+L+\log(2+t))^C .
\]
The fixed power may increase from line to line. Uniformly in the
level, $\log P=o(m)$ by Section~\ref{sec:setup}.

Keep the labelled graph fixed. The independent parameters
$\Theta_v=R_v$ are the prescribed skew matrices in
\eqref{eq:splitbase}. No derivative of the procedure producing
them is taken. We run the estimates on $|\Theta_v|<H+2$,
which still gives $|\Theta_e b_e|_\infty+L<\delta t$ for large
$t$. The extra interval will allow a smooth cutoff.

\subsection{The numerical tests}

On the auxiliary graph use just occupied footprints, fixed walls
and port orders for the discrete decisions of Section~\ref{sec:step}.
In particular a frame of zero numerical acceptance keeps its
rank. The two choices of sign use reflected tests, partitions
and orders. Use products for simultaneous conditions and
$1-\prod(1-f_i)$ for a disjunction of tests of weights $f_i$.
A step from zero to one on $[0,1]$ is
\[
 \vartheta(x)=\frac{b(x)}{b(x)+b(1-x)},\qquad
 b(x)=\begin{cases}e^{-1/x}& x>0,\\0&x\le0.\end{cases}
\]
Test norms by steps on their squares. For either $u=\vartheta$
or $1-\vartheta$, direct differentiation gives
\begin{equation}\label{eq:auxflat}
 |u^{(a)}|\le C u(1+|\log u|)^{2a},\qquad a=1,2 ,
\end{equation}
with right side zero at $u=0$.

\paragraph{Gauge and candidate masks.}
Anchor the full determining patch at the center $v_0$ of the frame.
Include both collars and all regular queries at the cut. Require
$|\Theta_v-\Theta_{v_0}|\le h^{-6}$ at every vertex for full
weight, tapering to zero at $2h^{-6}$. For the inner test use
a fixed mesh $h^{-8}$ in the nine coordinates of
$(S-I,\Omega-\Theta_{v_0})$ with $S$ symmetric and $\Omega$ skew.
Take a small fixed $a_S>0$ strictly inside the regular symmetric
range and $a_\infty=.05$. The two candidate masks are one for
\[
 |S-I|\le a_S+r^{-1},\qquad
 |\Omega-\Theta_{v_0}|\le a_\infty+r^{-1}
\]
and vanish from the respective bounds with $2r^{-1}$ in
place of $r^{-1}$. List a fixed box containing these supports.
The list has polynomial size even for very large $\Theta_{v_0}$.

These masks are nested. If a level-$j$ gauge mask is positive,
every level-$i$ patch contained in it, $i<j$, has oscillation
at most $4h_j^{-6}<h_i^{-6}$. A positive level-$j$ candidate
satisfies at the earlier anchor
\[
 |\Omega-\Theta_{v_0^{(i)}}|
 \le a_\infty+2r_j^{-1}+4h_j^{-6}
 \le a_\infty+\tfrac12r_i^{-1}.
\]
The symmetric estimate has no anchor error. Hence the earlier
mesh approximates this candidate at \emph{full} mask weight.

\paragraph{Inner test.}
Take the disjunction over masked candidates. For each, center
$x_v=y_v-(S+\Omega)v$ by subtracting its average on the fixed
observed annulus. Test $|x_v|^2$ at every site and
$h^{-2}\|P_l x\|_2^2$ on every individual partition of
Section~\ref{sec:witness}, with upper cutoffs one up to half
the stated bound and zero from the bound on. Use $h$ as the
size parameter there. The windows of allowed radii are disjoint.
In each window take the disjunction over cuts of the products
of $\vartheta(h^{P_0}s_e-1)$ on the required hard and scalar
cap margins $s_e$. These margins use the actual local gauge.
Multiply the window tests. Thus positive weight suffices for
exchange, and a weight below one at a fully admitted candidate
forces failure at the tighter thresholds. All observations are
strictly inside the erased region. Varying the candidate by $u$
changes the centered sample by at most $Ch|u|$ per site and
$h^{-1}\|P_l x\|_2$ by at most $Ch^{3/2}|u|$. This proves the
mesh assertion with fixed slack. It also bounds the gauge
derivatives of the test arguments by $P$ on their transitions,
using the norm bound there for each squared statistic.

\paragraph{Outer test.}
For retained positions $z$ define
\[
 \sigma_{\rm fill}(z,\Theta)=\sup_{y_{\rm free}}\min
 \{b_e\cdot d_e y,\ L\pm(d_e y-\Theta_e b_e)_i:
       e\text{ incident to a free site},\ 1\le i\le3\}.
\]
Each affine row is uniformly Lipschitz in the supremum norm of
the parameters, hence so is $\sigma_{\rm fill}$. Paths to the trace bound the
free coordinates on any nonempty superlevel set, giving attainment.
Put $\alpha=e^{-\rho m}$ and $\beta=\alpha/4$.
Convolve $\mathbf1_{\{\sigma_{\rm fill}>2\alpha\}}$ in $z,\Theta$ with a product
of even smooth probability kernels of radius $c\alpha$,
rescaled from the bump $\exp[-1/(1-x^2)]$ on $|x|<1$.
For small fixed $c$ this outer gate $\chi$ is one for $\sigma_{\rm fill}\ge9\alpha/4$
and supported on $\sigma_{\rm fill}\ge7\alpha/4$. Finally put
\[
 G(y)=\prod_{e\ {\rm crossing\ the\ cut}}
       \vartheta\big((b_e\cdot d_e y)/\beta-1\big).
\]
Include $\chi G$ in the old acceptance, and $G$ in the new
density before normalization as in Section~\ref{sec:step}.
In both integrals $G$ absorbs every crossing hard indicator.
The output factor $G$ in \eqref{eq:slotgas} is retained.
The exchange leaves the crossing rows unchanged, so the
comparison uses this same normalizer including $G$.

\subsection{Differentiating positive integrals}

Say that $0\le f\le1$ satisfies the derivative bound with constant
$B\ge1$ if \eqref{eq:auxflat} holds for the joint derivative norms
with $B^a$ replacing $C$. Products of $n$ such factors satisfy it
with $Cn\max B$. Integration against a fixed positive measure of
mass $\le e^Q$, $Q\ge0$, gives the bound for the integral $F$
with constant $C(1+Q)^2B$, allowing $F>1$. Indeed split at
$-\log f=2(Q+|\log F|+1)$ and on the smaller values of $f$ use
$f(1+|\log f|)^4\le C\sqrt f$. At $F=0$ all derivatives vanish.
The bounds give domination for differentiation. This proof also
covers positive sums and, by expanding $1-\prod f_i$ according
to the first failure, complements of products when both choices
satisfy the bounds.

All masks and inner tests and their complements therefore obey
the derivative bound with constant $P$, since the depth of the
products and disjunctions is fixed. For $\chi,1-\chi$ use
$P/\alpha$ by differentiating the kernels. At each parameter
evaluate the derivative integrals on the support of the kernel,
rescaling the integration measure by the interval lengths.
The product of the rescaled bumps satisfies the bound there,
and the normalization constants give log mass at most $P$.
For $G,1-G$ use $P/\beta$. In particular either sign of an
earlier rejection and its average have first two log derivatives
bounded by $P\beta_i^{-2}$, where $\beta_i$ uses its own grade.
Indeed the rejection is the positive sum of the floor and a
multiple of the complementary test, and its log magnitude is
at most $\rho m_i$.

The cap weight $e^{-V_L}$ has the derivative bound by the
power law at the walls. The complementary mark also has it.
In the scaled distance $x>0$ from the first point of increase,
$b_*''\asymp e^{-c/x}$, $b_*'\le Cx^2e^{-c/x}$ and
$b_*\asymp x^4e^{-c/x}$, by integration, using the last interval
of length $x^2$ for the lower bound. These imply \eqref{eq:auxflat}
for $1-e^{-b_*}$ there. At the other end the cap weight continues
smoothly by zero. Use the complement rule for vector increments.

\paragraph{The regular normalizer.}
Cancel the common constant activities. Write $p_*=100$ for the
power of the cap singularity. On a neighborhood of the
joint gauge and feasibility supports there is a filling $y_*$
with every margin at least $\alpha$. Its total cap cost is at
most $P\alpha^{-p_*}$. Subtracting an anchored affine skew,
regular paths bound all free coordinates by $P$. A box of side
$c\alpha$ about $y_*$ and the volume upper bound give
\[
                  |\log Z_0^G|\le P\alpha^{-p_*}.
\]
Here $Z_0^G$ is the regular normalizer including $G$. All other
terms have bounded summed first and second derivatives per
site by induction, including the axial extension of
\eqref{eq:axial-upper}. Apply the preceding integral bound to
the cap weights and $G$, with bounded log factors divided by
constant majorants. Interior hard indicators are fixed.
Taking log derivatives gives
\begin{equation}\label{eq:auxden}
 \|D^a\log Z_0^G\|\le P\exp(C(p_*+1)\rho m),\qquad a=1,2 .
\end{equation}
This holds jointly in the retained positions and the prescribed
gauges. Work locally with a fixed integration box, subtracting
the affine skew at the central parameter held fixed. Use the
quotient only on this neighborhood, extending the gated expression
by zero outside it.

\paragraph{Which old factors are differentiated.}
In \eqref{eq:slotgas} take a component of $k$ slots. On general
marked output data take only gauge derivatives. For the regular
singleton also differentiate in the output positions, including
mixed derivatives. Fix an origin on the retained trace and hold
the old interior positions fixed in these coordinates. The
sector restrictions have the following properties.
\begin{enumerate}
\item Every selected physical singleton $U$ has its full
connected determining patch protected from changes until
activation. At an erasure it is wholly internal or cancels.
An absent choice has weight one. The original $U$, including
any measurable domain test, belongs to the fixed integration
measure. Any auxiliary choices used to construct $U$ were
already integrated out on its physical data. They have no
dependence on the present explicit gauge. The earlier blocking conventions are evaluated on
the current carrier. The comparison of Section~\ref{sec:unblock}
is used only for the value estimate.
\item At fixed physical data the indicator in
\eqref{eq:axial-upper} is fixed. The two summands have the
gauge derivative bound by the step estimates. Their switch
is separate from the outer gate $\chi$. On the clear
collar the axial weight equals the smooth regular extension,
including on a neighborhood of the closed cap domains wherever
the indicator coefficient is positive. Regular crossing edges
automatically obey the original port bound. The remaining
interior port and hard tests are fixed. Thus no differentiated
boundary cuts through a moving hard indicator.
\item Use the deterministic maximal footprints of
Section~\ref{sec:unblock}, including for invalid codes.
The clear collar and Section~\ref{subsec:ge-dependence}
put every uncanceled older tag, rejection or exceptional
summand wholly inside the cut. At the regular singleton the
current rejection quotient is one by
Section~\ref{subsec:regular-singleton}. Consequently none of
these factors requires a position derivative. For general
components the quotient requires only the gauge derivatives
of the two rejection products. The logarithmic derivatives
are sums, with no division by a product of floors.
\end{enumerate}

Suppose at every earlier level $i$ the regular rules have
$C^2$ norm at most $e^{-.85d m_i}$ and the exceptional summands
the same bound up to a factor two for gauge derivatives.
For each occupied tag of order $q\ge2$ suppose
\[
 a_{i,q}\le T\le4a_{i,q},\qquad
 a_{i,q}=e^{-.87d q m_i},\qquad
 \|D^a T\|/T\le e^{-.005d q m_i}\quad(a=1,2).
\]
The product of the older tags then has bounded log derivatives
per root, summing $(C R_i)^{Cq}$ possibilities. Put the majorants
$4a_{i,q}$ in the fixed measure. Summing over all finite subsets
costs at most $\prod(1+4a_{i,q})$ with all code multiplicities.
Group the normalized occupied product as one factor with bounded
log derivatives. This avoids a bound depending on the number
of tags actually present.

These assertions for general carriers are needed only on the
positive set of their original marks. In an old sector being
integrated keep every raw factor that can vanish there. On
approaching its zero the factor and its first two derivatives
vanish by \eqref{eq:auxflat}. The remaining normalized terms have
locally bounded derivatives on the positive set, so the whole
product extends by zero with matching derivatives. This follows
by integration on each open component along a coordinate line,
first for the function and then for its first derivatives.
Canceled exterior raw factors are positive on the output domain.
For the regular singleton the collar formulas above apply
up to its boundary, and all potentially irregular interior
observations depend only on the integrated positions and gauges.

The log mass of the fixed measure is at most $kP$.
A thermal box of diameter $Cth$ costs only $O(\log(2+th))$
per coordinate, by the port paths. Ordinary edge marks have
two choices and physical choices sum by their price bounds.
The changed neighborhoods have $O(kR^3)$ vertices.
The number of older exceptional and rejection terms is at
most $Ck(1+j)R^3$, including those affected by earlier
temporary walls as in \eqref{eq:aux-dormant}. Every erased
physical mark has activated by this level. Unchanged factors
cancel. The log majorant of the current rejection quotient
is $Ck\rho m$ by Lemma~\ref{lem:ge-pass}. These are all
polynomial costs in the log mass.

Write $A(\mathcal P)$ for the component weight. Apply the positive
integral bound before division by the $k$ normalizers, including
the output factors $G$. Then \eqref{eq:auxden} and
$|\log \prod Z_0^G|\le kP\alpha^{-p_*}$ give
\begin{equation}\label{eq:auxA}
 \|D^a A(\mathcal P)\|\le k^C P\exp(C(p_*+1)\rho m)
          A(\mathcal P)(1+|\log A(\mathcal P)|)^4,\qquad a=1,2 .
\end{equation}
Indeed the log of the numerator differs from $\log A(\mathcal P)$ by
the log normalizers and any constant majorants removed above.
Only fixed powers of these bounds occur. Older rejection
derivatives cost at most $P\beta^{-2}$ each, and older
coefficient derivatives use the small inductive bounds.
Thus the constant in the exponential is independent of the
number of levels.

Under $A(\mathcal P)\le e^{-.89dkm}$, choose $\rho$ sufficiently
small compared with $d/(1+p_*)$. Equation \eqref{eq:auxA}
then bounds all derivatives through order two by
$e^{-.885dkm}$, uniformly in $k$. For a logarithm term of
total order $k$, the product rule has at most $Ck^2$ terms.
Hence $\|D^a\Phi_\sigma\|\le e^{-.88dkm}$. For $k\ge2$,
$T_\sigma=e^{2a_{j,k}+\Phi_\sigma}-1$ is between $a_{j,k}$
and $4a_{j,k}$, and its derivative ratios are at most
$C e^{-(.88-.87)dkm}\le e^{-.005dkm}$. The sharper value estimate \eqref{eq:treemajorant}
gives a log likelihood ratio $O(e^{-.02dkm})$ for either
coin outcome at any two valid carriers. This also covers invalid
codes, for which $\Phi_\sigma=0$.

\subsection{Extension to independent edge arguments}

On the complete patch put $q_e=d_e y-\Theta_{v_0}b_e$.
The compatible $q$ form a linear subspace $E_0$. Recovering
the output positions relative to a trace vertex by paths has
operator norm at most $P$. The regular singleton $f$ has the
preceding joint derivative bounds, up to this polynomial cost,
on the compatible domain
\[
 b_e\cdot q_e\ge0,\qquad
 |q_e-(\Theta_e-\Theta_{v_0})b_e|_\infty\le L .
\]
The insertion bound is local on this patch with its determining
collar. No continuation to a larger packing is required. The
integral formulas give continuous derivatives up to the closed
domain by domination, approaching the boundary along segments
from strict data.

In a slightly larger oscillation neighborhood the compatible
array $q^*_e=b_e$ has clearance at least one in all inequalities
$\ell_i(q,\Theta)\le0$ above. Set
$d_*=(\sum_i(\ell_i)_+^4)^{1/4}$ and $V=-2d_*(q-q^*)$.
For $0<d_*<1/16$ the points $q+jV$, $j=1,2,3$, are strict
by affinity. Extend $f$ in this strip by the reflection formula
(cf.\ \cite{Hestenes})
\[
 \vartheta(2-32d_*)\big[3f(q+V,\Theta)-3f(q+2V,\Theta)
                                      +f(q+3V,\Theta)\big],
\]
using zero farther out. On the strip $|V|\le P d_*$,
$\|DV\|\le P$, $\|D^2V\|\le P/d_*$ jointly in both variables.
Near $d_*=0$ this formula reproduces every joint quadratic
polynomial since the first two displacement moments vanish.
Subtract the Taylor polynomial at the first interior point,
holding that polynomial fixed in differentiation. If $\omega$
is the local modulus of continuity of the interior Hessian
up to the boundary, the resulting Hessian has norm at most
$P\omega(C|V|)$. Indeed the $P/d_*$ term multiplies a gradient
remainder $O(|V|\omega(C|V|))$. This proves matching of all
derivatives by the segment criterion, since the original
inequalities are jointly affine. The full norm bound costs
only a factor $P$.

Extend by zero beyond the oscillation neighborhood, where the
mask is already zero. Compose with orthogonal projection onto
$E_0$ in the shifted variables. Full matrix gauge arguments
may first be projected onto the skew subspace. For use on
unrestricted parameter spaces multiply also by smooth radial cutoffs at
each vertex equal to one on $|\Theta_v|\le H$ and zero from
$H+1$ on. This last operation is made only for the global
extension, keeping the uncut rules on $|\Theta_v|<H+2$ in
the induction. The projections and cutoffs commute with
inversion and cost at most another fixed polynomial. The
negative of the extended singleton therefore has
$\|W_j\|_{C^2}\le e^{-.85d m_j}$. Adding it to the actual
singleton gives the claimed exceptional bound. This closes
the implication, starting with no earlier coefficients.

\section{Paying for simultaneous failures of the sample tests}
\label{sec:witness}

A numerical failure is an observation on a sample. We record enough
information that every subsequent restriction of positive mass
retains either a strain bound at its \emph{mean} or a set of
margins confined to short intervals. This permits one joint
partition and one entropy estimate for the whole list of failures.

Work on a developed annulus $D$ of radius and thickness comparable
to $s$, with fixed shape constants. For a candidate thermal
affine gradient $A=S+\Omega$, let $u_v=y_v-Av$. Write
$(Bu)_e=b_e\cdot d_eu$, and let $F_D(u)$ be the skew part of
the gradient of the least-squares affine fit to $u$ on $D$.
Taking the full affine fit before taking the skew part avoids
any dependence on orthogonality of the primitive axes. Put
\[
 \psi(x)=\min(|x|^2,|x|),\qquad
 J_D(u)=\sum_{e\subset D}\psi((Bu)_e)
              +s^3\min(1,|F_D(u)|^2).
\]
All the tests except the outer auxiliary gate are in a fixed
inner portion of the clear annulus. We use fixed shape buffers
to include their incident edges. We use $m$ for the cost at the
level of the packet, so $m\le C s^{.005}$ and the estimates of
\eqref{eq:clockpowers} apply.

\subsection{Displacements from the radial strains}

\begin{lemma}\label{lem:ha-korn}
Let $D$ be a primitive cube, a rectangular block of bounded aspect
ratio or one of the cubical annuli of fixed proportions here. Write
$l$ for its size and $P_D$ for orthogonal projection in the vertex
norm onto the rigid fields. There is a linear map $K_D$ such that
\[
 (I-P_D)u=K_D Bu,\qquad |K_D(v,e)|\le C(1+\operatorname{dist}(v,e))^{-2}.
\]
Consequently each row has Euclidean norm at most $C$, and the
operator norms on $\ell^1,\ell^2,\ell^\infty$ are at most $Cl$.
Also $\|P_D\|_{\infty\to\infty}\le C$.
\end{lemma}

\begin{proof}
Each primitive unit cube is infinitesimally rigid with its root edges.
Its six middle vertices form an octahedron at $\pm e_i$ relative
to its center, in ordinary Cartesian coordinates. For displacements
$a_i\pm b_i$ there, equating to zero the strain on the edge from
$\sigma e_i$ to $\tau e_j$ for each choice of signs gives
$a_i=a_j$ for all $i,j$ and a skew matrix with columns $b_i$.
Indeed the linear coefficients say that the $i$ and $j$ components
of $a_i-a_j$ vanish. The constant coefficients give
$(b_i)_i+(b_j)_j=0$, and the mixed coefficients give
$(b_i)_j+(b_j)_i=0$. Each of the two remaining vertices has three
independent edges to this octahedron. Thus, on each simplex of
the Freudenthal subdivision of Section~\ref{sec:geometry}, the symmetric gradient $E$ of the affine
interpolant is a bounded linear function of these local edge strains.

We give the kernel argument on a solid block, following the
representation of a field modulo rigid motions by its symmetric
gradient (cf.\ \cite{ReshKorn}). Take a smooth probability density $\phi$ supported
in an interior ball of radius comparable to $l$, with
$|\phi|+l|\nabla\phi|\le Cl^{-3}$. Average Taylor's formula from
$y$ to $x$ against $\phi(y)$. Retain the rigid field
\[
 L u(x)=\int \phi(y)\big[u(y)+\operatorname{skew}Du(y)(x-y)\big]\,dy .
\]
The linear term left over has kernel bounded by $Cl^{-2}$ on $E$.
In the remainder use
$\partial_{jk}u_i=\partial_j E_{ik}+\partial_k E_{ij}-\partial_i E_{jk}$.
At $z=tx+(1-t)y$ integration by parts in $y$ cancels the factor
$1-t$ in the Taylor remainder. Changing $y$ to $z$ bounds the
kernel in absolute value by
\[
 C l^{-2}\int_0^1(1-t)^{-3}
             \mathbf 1_{\{|x-z|\le Cl(1-t)\}}\,dt
 \le C|x-z|^{-2}.
\]
Mollify a Lipschitz extension of the piecewise affine interpolant. The gradients stay bounded and
converge almost everywhere, so this locally integrable kernel
permits passage to the limit even for a boundary vertex $x$.
Integration over unit simplices and the local strain formula
give the asserted entries for $u-Lu$.

For an annulus use a bounded number of rectangular face slabs of
size comparable to $l$. Adjacent slabs overlap in blocks of volume
comparable to $l^3$. On the overlap the difference of their rigid
fields is determined by projecting the difference of the two
remainders. Evaluating a projected rigid field anywhere in $D$
costs at most $Cl^{-3}$ times the sum of absolute values on the
overlap, by scaling the finite-dimensional Gram matrix of the
rigid fields. The resulting kernel has entries bounded by
$Cl^{-3}\sum_{v\in D}(1+\operatorname{dist}(v,e))^{-2}\le Cl^{-2}$.
Comparing along chains of slabs gives one rigid field on $D$.
Subtracting the orthogonal projection of the remainder costs the
same amount. The row and operator bounds follow by summing the
kernel and its square.
\end{proof}

On $D$ of size $s$ we may replace $P_D$ in this lemma by the projection
\[
  u\longmapsto \operatorname{avg}_D u+
                   F_D(u)(v-\operatorname{avg}_D v).
\]
Indeed this map fixes every rigid field, and by scaling its
matrix entries are bounded by $C s^{-3}$. Applying its complement
to the original residual thus preserves the kernel estimate.
Use $K_D$ for this new kernel also. Let $P_l$ denote repeated
block averages on disjoint rectangular blocks of sizes comparable
to $l\le s$, extended by zero off those blocks. Then
\begin{equation}\label{eq:wit-columns}
       \sup_e \|P_l K_D(\cdot,e)\|_2\le C l^{-1/2}.
\end{equation}
On a block the average kernel is bounded by $C l^{-2}$ by
summing the pointwise bound up to distance $C l$, or by
$C\operatorname{dist}(v,e)^{-2}$ if that distance is larger
than twice the block diameter. Summing the squares on the
vertices within $C l$ and on the successive dyadic shells
proves \eqref{eq:wit-columns}.

Set $v=u-\operatorname{avg}_D u$ and
$E=\sum_{e\subset D}\psi((Bu)_e)$. Split $Bu$ at absolute
value one. Its small part has squared norm at most $E$ and
its large part has $\ell^1$ norm at most $E$. The lemma and
\eqref{eq:wit-columns} give
\begin{align}
 \|v\|_\infty
 &\le C\big(\sqrt E+E+s|F_D(u)|\big),\label{eq:wit-site}\\
 s^{-2}\|P_l v\|_2^2
 &\le C\big(E+s^{-2}l^{-1}E^2+s^3|F_D(u)|^2\big).
                                                     \label{eq:wit-block}
\end{align}
The centering may use a fixed positive-fraction subannulus
instead, by the same averaged kernel bounds.

\subsection{Recording the observations}

Use
\[
        N=\lceil L^{.65}s^\eta\rceil,\qquad l=s/N
\]
with integer rounding in the blocks. Here $N$ is a local block
count, distinct from the initial power in Section~\ref{sec:setup}.
We use the following conditions with score coefficient
$\epsilon>0$, equal to $\epsilon_a$ or $\epsilon_p$ as appropriate.
\begin{enumerate}
\item The centered field $v$ has sup norm at most $s^{.04}$.
\item On each of the prescribed annular partitions,
$s^{-2}\|P_l v\|_2^2\le \epsilon m$. Each partition uses
$O(N^3)$ blocks of bounded aspect ratio. There are at most
polynomially many individual partitions because each of the
$O(1+\log s)$ nested annuli has only two boundary radii to
specify, and the partition is deterministic given these radii.
Impose it on every allowed pair of radii.
\item For each required annular boundary one can choose its
radius in a window of $\lfloor s^{.1}\rfloor$ allowed layers,
with every hard and cap margin in a fixed-width neighborhood
of the cut at least $s^{-P_0}$.
\end{enumerate}
The windows in the third condition are disjoint, and all choices
have the buffers of the exchange. In the local experiment of a
physical frame use indicators for these three observations.
In the auxiliary expansion take
the smooth steps of Section~\ref{sec:auxsmooth} with fixed-factor
room at the thresholds. Require a slightly smaller displacement
and block score and a slightly larger margin to make the gate
one. The following proofs allow such fixed factors in every
threshold. In particular a failure of the simultaneous margin
test means that, for one prescribed boundary, every possible
cut exhibits some margin below $C s^{-P_0}$.

\begin{lemma}\label{lem:wit-data}
A site or block failure can be recorded in
$O((1+N^3)\log(2s))=o(m)$ bits so that on every further
positive-mass restriction of the record the mean $\bar u$
satisfies $J_D(\bar u)\ge c\epsilon m$. A site failure alone gives
$J_D(\bar u)\ge c s^{.04}$.
\end{lemma}
\begin{proof}
For a site violation record the vertex, component and sign.
The chosen signed component exceeds a fixed multiple of
$s^{.04}$ at the mean by linearity. If $J_D(\bar u)<c s^{.04}$
the fitted skew has norm less than one and
$s|F_D(\bar u)|\le\sqrt{J_D(\bar u)/s}$. Equation
\eqref{eq:wit-site} contradicts the violation for small $c$.
For the block test we may assume the site bound. Record the
failed partition and each block average of $v$ to mesh $s^{-1}$.
The claimed count follows since all entries are polynomially
bounded. Within a record the change of $s^{-1}\|P_l v\|_2$
at any subsequent mean is at most $C s^{-1/2}$. Thus the
squared score at that mean is at least $c_1\epsilon m$. If
$J_D(\bar u)<c\epsilon m$ then $|F_D(\bar u)|<1$ and the quadratic
term $s^{-2}l^{-1}E^2$ in \eqref{eq:wit-block} is $o(E)$
when $E>0$. This contradicts the score for small enough $c$.
The final log count uses \eqref{eq:clockpowers}.
\end{proof}

For a rejection of positive complementary test weight, use
any fully admitted candidate fixed before this partition.
The estimates of Section~\ref{sec:auxsmooth} allow the records
to use the intended affine matrix even if the actual candidate
is rounded to the mesh. The hard and cap margins are unchanged.
On a physical band we use the chosen candidate itself.

\subsection{The outer auxiliary test}

Let $h$ be the cut radius, comparable to the test size. Put
$D=\{3h/4\le |v|_{\rm prim}\le h\}$, adding the incident
fixed-width boundary layers. Here $|\cdot|_{\rm prim}$ is the
maximum norm in primitive coordinates. Assume the gauge mask
is one and take the candidate in the fixed parameter range of
Section~\ref{sec:auxsmooth}. Throughout the ideal filling the
affine field $Av$ has hard and cap margins bounded below by
a numerical $a_0>0$. This follows from $S$ near $I$, the skew
near the prescribed gauge, and the large cap width. Write
$\alpha=e^{-\rho m}$ and $\beta=\alpha/4$ as there.

\begin{lemma}\label{lem:wit-outer}
If the old outer factor $\chi G$ is below one then either
the site bound on this shell fails or a hard or scalar cap
margin there is at most $16\alpha$.
\end{lemma}
\begin{proof}
If neither occurs then $G=1$. Let $b=\operatorname{avg}_D u$.
Preserve the old positions on the outer part of the shell,
interpolate there by
\[
     y'_v=Av+b+(1-\kappa_v)(u_v-b)
\]
and use $Av+b$ throughout the interior. Choose the cutoff to
increase inward from zero to one across a fixed positive fraction
of the shell, with
\[
 |d_e\kappa|\le C(1+\rho m)h^{-1}(\min_e\kappa+\alpha).
\]
For example let $\kappa+\alpha$ grow exponentially from
$\alpha$ to $1+\alpha$. The one-edge ratio tends to one.
In a changed row the slack differs from its constant-fraction
interpolation by at most $C h^{.04}|d_e\kappa|$. This is
$o(1)(\min_e\kappa+\alpha)$, whereas the interpolated
slack is at least $(1-\min_e\kappa)16\alpha+
a_0\min_e\kappa$. Consequently every incident margin is at
least $4\alpha$ for large scales. This filling proves
$\sigma_{\rm fill}(z,\Theta)\ge4\alpha$, hence $\chi=1$.
\end{proof}
We use the outer displacement only to diagnose rejection.

\subsection{The entropy gain on short rows}

We give the calculation for arbitrary restrictions of the
input. This is useful because the variables near a failed
annulus may have a singularly constrained exterior. Apply the
argument in the trial law for the absolute pressure bound.
After an exchange, the observations in question are carried
on the unchanged part of the old interior.

Take a separated list $I$ of scalar margins $z_i$, hard
or either signed cap margin, on regular unpinned
neighborhoods of these tests. Use the full coordinate laws
of the pressure comparison with any translation mode restored
by the indicated Gaussian. Assume $0\le z_i\le w_i<1$
on the recorded event. Choose one free endpoint of each row,
with endpoints of distinct chosen rows at distance at least
four. The upper variational functional is entropy minus
expected energy, with graph constants included as usual.

\begin{lemma}\label{lem:wit-entropy}
Suppose the upper estimate uses the centered regular comparison
with the tangent bound \eqref{eq:uniformrestore}. At unchanged
means it can also deduct
\[
               \sum_{i\in I}\log(1/w_i)-C|I|
\]
for the recorded rows, retaining fixed fractions of the Huber losses.
\end{lemma}
\begin{proof}
At the chosen endpoint of each row add an independent uniform
translation in $[-1,1]$ along a signed coordinate axis giving
speed one in that margin. The roots have entries $0,\pm1$,
and no other selected margin moves. Use the margins as coordinates
together with a linear complement annihilating these directions.
Conditioned on the complement, the old entropy of the margins
is at most $\sum_i\log w_i$. The new one is at least
$|I|\log2$ by concavity, as a mixture of translates of the
product noise. The complement is unchanged and the Jacobian
cancels in the entropy chain rule \cite[Ch.~8]{CT}. These
identities apply to finite-entropy inputs of finite second
moment, including when the global translation is Gaussian,
by the chain rule relative to a product Gaussian.

Increase touched hard supports by four at the target end and
use width $5L$ on touched caps at both ends. All constraints
then hold and the changed caps are flat since the arguments
have magnitude at most $L+1$. There are $O(|I|)$ touched rows.
The change of weak energy costs $O(|I|)$ by the summed site
derivative bound, as do bounded quadratic masses by centering
and independence. The trial has the old means. Geometric
estimates and recorded observations use these means or the
original trial before the translation. No additional test is
imposed on the perturbed samples.

We detail the reference error for use also when adding noise
to pins. With $q$ changed widths let $F_+$ and $F$ denote
the enlarged and original centered reference values. Uniformly
on a small regular parameter neighborhood,
\begin{equation}\label{eq:wit-width}
 0\le F_+-F\le C e^{-cL}q,\qquad
 \|DF_+-DF\|_2^2\le C e^{-cL}q .
\end{equation}
For the first bound integrate \eqref{eq:contactweakcaps} in
the log widths. For the second use the normalized coordinates
of Section~\ref{sec:pp}, including independent edge arguments.
Both gradients have bounded hard entries, cap and weak entries
$O(\gamma)$, and bounded Lipschitz constants by the local shape
estimate. A sufficiently small fixed multiple of their difference
is therefore an admissible increment. Taylor's inequality in
this direction gives the second bound. Widths up to $5L$ are
allowed in \eqref{eq:uniformrestore}, including the further
relaxation up to $25L$ in its proof.

The four added units cost $O(1)$ per changed row in the
linear term and $\psi(x+4)\ge c\psi(x)-C$. On bounded hard
changes absorb the stress error by Young's inequality with
a small fraction of the Huber loss and \eqref{eq:wit-width}.
For the excess $u_e=(c'_e-A)_+$ the enlarged slope
$\lambda_{+,e}$ contributes at most
\[
 \lambda_{+,e}u_e-(\lambda_{+,e}-\lambda_0/2)u_e
       \le \lambda_{\rm ref,e}u_e ,
\]
by \eqref{eq:uniformrestore} and the common lower bound
$\lambda_0$ for the desired reference slopes. The cap and
weak changes are handled in the same normalized squared
error estimate as in the original comparison. This proves
the asserted extra expense.
\end{proof}

\subsection{Summing the records once}

On failure at a boundary window select
$n=\lceil m/\log s\rceil$ separated rows with margins at most
$C s^{-P_0}$. They exist since one can take a fixed fraction
of the $\lfloor s^{.1}\rfloor$ candidate layers with disjoint
fixed-width neighborhoods. Their logarithmic count is
$C n\log s$ with the coefficient independent of $P_0$.
Lemma~\ref{lem:wit-entropy} gives at least
$n(P_0\log s-C)$ before this count. Choose $P_0$ sufficiently
large, then the taper exponent in the exchange. This leaves
at least a fixed multiple of $m$. A single outer observation
of margin $16\alpha$ gives $\rho m-C$ at cost $O(\log s)$.
The site alternative in Lemma~\ref{lem:wit-outer} gives a
larger strain loss. Gauge mask failures, when present, are
counted separately among the unavailable regions.

For disjoint tested bands including the outer shells, split
simultaneously by the recorded data on every failure. The
logarithmic count is at most the sum of the individual log
counts. Equivalently the entropy decomposition uses just the
entropy of this one joint index. Apply Lemma~\ref{lem:wit-data}
at the resulting means and Lemma~\ref{lem:wit-entropy} to
the union of all recorded short rows. With bounded overlap,
color the short rows by proximity and retain the color with
largest total $\sum_i\log(1/w_i)$. A bounded number of colors
suffices by separation within each band and bounded overlap of
their buffers. Increase $P_0$ by this fixed factor if needed.
Thus, whenever the upper comparison retains a fixed multiple
of the sum of $J_D$ on the failed bands, each failed inner
test supplies at least $c\epsilon m$ and a failed auxiliary outer
gate at least $c\rho m$, after counting. If the $J_D$ bounds
come with additional calibration errors, these are subtracted
once in this same comparison. There is no repeated charge to
the entropy of the input measure.

\section{Removing the temporary walls of surviving physical marks}
\label{sec:unblock}

This argument is for the auxiliary expansion. The material sites,
the graph, all topological pins and the gauge are fixed. There is
a volume bound $C(1+r)^3$ on every graph ball, and the constants
in the local update rules below are independent of the total
number of sites. The difficulty is that an unremoved physical mark may have
prevented many earlier auxiliary moves. Bounding the local factors
of that entire region by their suprema would cost its volume
times the first auxiliary error. Instead, at the instant the mark
becomes active, we compare the measures on the outside of a
slightly enlarged region. The comparison integrates out the
unobserved inside, including all earlier factors. It must precede
the choice of auxiliary sectors and conditional means.

\subsection{The forward conventions}

Write $R_l=R_0 B^l$ and $m_l=m_0\tau^l$, with $B>2\tau$,
$\log R_0=o(m_0)$. Time $h$ means after the levels
$0,\ldots,h-1$. A physical factor $1+U_\alpha$ can be expanded
into a binary presence variable with weights $1,U_\alpha$.
Use the entire complete determining patch, with the
layers needed for its tests, as a deterministic connected
footprint $D_\alpha$. On a fixed graph make the list of
indices independent of the positions, using weight zero wherever
the physical factor is undefined. The index includes its root and its physical
birth. The weights use the physical data alone, independently
of all other presence variables. We use
\[
  0\le U_\alpha\le u_\alpha=\exp(-d' m^p_i),\qquad
  h(\alpha)=h(i)+1,\qquad
  \operatorname{diam} D_\alpha\le C_p R_{h(\alpha)-1}
\]
for a physical mark of birth $i$. Here $d'>0$ is fixed. The
clock relation is $m_{h(i)}\in[\zeta m_i^p,\tau\zeta m_i^p)$.
We take $B$ sufficiently large relative to the fixed reach factors,
including $C_p$. Until time $h=h(\alpha)$ the footprint of a
present mark is a wall. Inhibit moves at levels $l<h$ whose
determining neighborhoods meet it. Here the determining
neighborhood includes the entire proposed change. This convention also suppresses selection
of a packet on account of this mark alone at these levels. Other
objects in a neighborhood of the wall may be left unresolved.
At time $h$ use the larger connected footprint
\[
         V_\alpha=D_\alpha^{+C_{\rm prop} R_{h-1}},
\]
where a superscript $+r$ denotes the closed graph neighborhood.
The constant $C_{\rm prop}$ will be fixed below. From then on the mark
is an ordinary active obstruction with this whole footprint
until it is erased. Erasing it requires containing the entire
footprint. No movement at an earlier time can change $U_\alpha$,
so at time $h$ it still has its original value. The larger footprint
is used by the actual numerical algorithm as well as by the
estimates. On a fixed pinned or finite domain truncate neighborhoods
to the graph and use the same permanent walls in every run. Also
allow additional deterministic prohibitions, imposed from fixed
levels onwards. The observed regions in Section~\ref{sec:phys-test}
will use such a schedule.

We use two conventions on the auxiliary marks.
\begin{enumerate}
\item At level $l$ the occupied set consists of both endpoints of each
marked edge, the certificates of tags born at levels $<l$, and
$V_\alpha$ for each present physical mark with $h(\alpha)\le l$.
The dormant walls use $D_\alpha$ for $h(\alpha)>l$.
Keep these two sets of flags separate. The class rule, including
both representative choices, uses the fixed graph, the occupied
union and the wall flags, independently of multiplicities.
All gauge tests use fixed data. The other numerical arguments of
a rejection are read only on clear traces and test bands, including
the crossing edges and the pins of the outer feasibility test.
In particular the supremum defining feasibility in
Section~\ref{sec:auxsmooth} uses a hypothetical regular filling
with the given trace. It does not inspect the actual occupied core.
Use the same rules to read an earlier prefix on any later carrier.
\item A tree code $\sigma$ of order $k\ge2$ and level $l$ has
a deterministic connected footprint $C_{l\sigma}$ on the fixed
graph. Trace every tree link by the prescribed rank in the parent's
full graph ball, ignoring all occupancy and validity tests. For
a missing rank repeat the parent vertex. Use graph identities
modulo the periods on a torus. Take the union of the $k$ resulting
query balls of radius $C R_l$, including the paths between centers.
This maximal footprint is occupied even when a validity check fails
early. Its diameter is at most $C k R_l$. Each root has the same
list of at most $(C R_l)^{Ck}$ codes of order $k$. The function
$\Phi_{l\sigma}$ queries only this footprint given the flags
there for the older obstructions. For every code use
\[
 e^{\Phi_{l\sigma}}=e^{-2a_{lk}}(1+T_{l\sigma}),\qquad
 T_{l\sigma}=e^{2a_{lk}+\Phi_{l\sigma}}-1,\qquad
 a_{lk}=e^{-b k m_l},
 \quad |\Phi_{l\sigma}|\le a_{lk}e^{-b' k m_l},
\]
with $b=.87d_a$ and $b'=.02d_a$ by
\eqref{eq:treemajorant}. In particular issue a tag coin even at
$\Phi_{l\sigma}=0$. Its conditional probability of presence
is $T/(1+T)$. These coins are conditionally independent, given
the state just after the moves at their level. Older tag
weights are not queried by value. Only the appropriate
occupancy flags are queried.
\end{enumerate}
For any two inputs and either specified outcome of a tag coin,
the ratio of the two probabilities is between
$\exp(-C e^{-b' k m_l})$ and $\exp(Ce^{-b' k m_l})$.
The same holds for the ratio of the two positive weights $T$
at a present tag. Indeed $a_{lk}\le T\le 4a_{lk}$ and
$|T-T'|\le C a_{lk}e^{-b' k m_l}$. The estimate holds uniformly
even if the entire validity test changes. This uniform estimate
would fail if impossible codes were assigned zero probability
of presence.

\subsection{A comparison of the remote marginals}

The non-tag part of a forward move consists of the simultaneous
packet decisions and the independent resamplings in the accepted
regions. Given the occupancy flags, each decision and conditional
draw uses data in a neighborhood of radius $C R_l$ by
Section~\ref{sec:step}.
Use independent random variables indexed by level and least
class center to couple decisions and resamplings identically
when the data agree. For every older mark, including an active
physical mark, one may update the prefix flags site by site,
clearing them in the erased regions.
A connected occupied set meeting both sides of a cut would
cross the clear band. Thus a label present in both runs but
removed in just one lies entirely inside a differing move.
All these statements apply simultaneously to every older prefix.

Fix a finite set $G$ of marks of common activation time $h$,
all present. Put $D=\bigcup_{\alpha\in G}D_\alpha$ and
$V=\bigcup_{\alpha\in G}V_\alpha$. In one process block $D$
through the levels $l<h$. In the other, omit just the marks $G$
and do not block $D$ on their account. Keep all other rules
and walls identical. For the moment the two processes start
from the very same raw state, including any other physical
presence variables. At time $h$ use the following remote data.
They include all site and edge coordinates outside $V$, with
a fixed number of additional layers just inside $V$, and the
codes and presence labels of all surviving earlier tags whose
footprints meet that region. The same convention applies to
edge marks and to other physical marks. Include also the
entire list of other physical marks still dormant just before
activation at $h$, since they have not been touched in either
process. Prefix flags on this remote region are then known.
Throughout the comparison omit $G$ itself from these data,
including its occupancy at the instant of activation.
\begin{lemma}\label{lem:unblock-marginal}
Uniformly in the common input, the law of these data in the
blocked process is at most $\exp(o(1)|G|)$ times its law in
the unblocked process. Here $o(1)$ tends to zero as $m_0\to
\infty$ uniformly in $h$, the volume and every overlap pattern
of $G$. The dominating unblocked process uses its original
probability law.
\end{lemma}
\begin{proof}
We construct a comparison law whose first marginal is the
blocked process and whose second marginal is dominated by the
unblocked one. Use a common random draw wherever the data agree.
For the rare long tags whose data differ, prescribe the same
outcome in both runs and compare its likelihoods. Put $n=h-1-l$
and
$K_l=(B/2)^n$ for $l<h$. Locate a differing label on its
entire current footprint. Initially all differences are confined to
$D$. If at the beginning of level $l$ all differences
are confined to $D^{+q_l}$, couple all agreeing decision and
resampling data identically. Immediately after the moves
the differences are confined to $D^{+q_l+C R_l}$. At each code
of order $k\ge K_l$ whose footprint meets this enlarged set,
use the very same coin outcome in both processes, sampled from
the blocked conditional probability. Do the same at all codes
whose data agree, at no expense. For shorter codes with different
data use any coupling of the correct marginals, independently
across codes. The new differing labels and all their locations
are confined to $D^{+q_{l+1}}$ with
\[
 q_0=0,\qquad q_{l+1}=q_l+C(1+K_l)R_l .
\]
No other deterministic activation can spread the differences.
Each such activation concerns a common initial mark still
protected in both runs. Stop this argument immediately before
adding the footprints of $G$ at $h$. Numerical values of old
weights are not part of the state queried by later moves. Crossing active labels
agree in identity even when a function determining their
original weight used different data in the two histories.
Since $K_lR_l=2^{-n}R_{h-1}$, we have $q_h\le C'R_{h-1}$.
Choose $C_{\rm prop}>2C'+10$ to leave the claimed additional layers.
The remote data then agree pathwise.

For each $l$ the logarithm of the likelihood loss for the
second conditional transition is at most
\[
 C|G|\sum_{k\ge K_l,\ k\ge2}
     (R_{h-1}+kR_l)^C(CR_l)^{Ck} e^{-b' k m_l}.
\]
This uses the intersection with the affected set to count the
possible roots. In particular it does not sum a cost over the
entire exterior. Uniformly in $l$, $\log R_l=o(m_l)$.
For $k\ge K_l$, $n\le\log k/\log(B/2)$, so that the whole
polynomial and code factors are absorbed by
$\exp(b' k m_l/2)$ for large $m_0$. Also
$K_l m_l=m_{h-1}(B/(2\tau))^n$. The sum over all levels is
therefore $O(|G|e^{-c m_{h-1}})$. These estimates extend to
the countably many codes by finite cylinder probabilities
and monotone classes. To see that the estimates compose, condition on both pasts.
The moves have the correct second marginal. Given both states
after the moves, the second tag law is dominated by its prescribed
law times the exponential of the displayed bound, uniformly in
the first state. Integrating the last level first and repeating
gives the product bound on the second path law. Equality of the remote variables
proves the lemma.
\end{proof}

Integrate the comparison against the same initial measure for
the remaining variables, with the forward kernels fixed. This
measure may include fixed exterior coordinates and arbitrary
other passive weights.
Specifying the physical presence pattern at grade $h$ gives the
additional factor $\prod_{\alpha\in G}u_\alpha$ on deleting their
weights. Indeed the initial measure uses the unnormalized two
weights $1,U_\alpha$, and every member of $G$ is still present at
time $h$. This is where we take the supremum of $U_\alpha$.
All other physical weights are left as they are in the common
input. We conclude for the unnormalized output measures
\begin{equation}\label{eq:unblock-bound}
 \int f(\mathrm{remote})\,d\mu_h^G
   \le \exp(o(1)|G|)\prod_{\alpha\in G}u_\alpha
          \int f(\mathrm{remote})\,d\mu_h^0
\end{equation}
for every nonnegative measurable $f$. Here $\mu_h^0$ is the
exact law with these marks absent. Other marks of grade $h$
are absent in both integrals when $G$ specifies that whole
pattern. We may also specify the pattern on only a prescribed
subset of indices and keep the remaining indices in the common
initial measure. A common fixed exterior at the raw boundary may be
included from the start, before applying the lemma. Taking
densities of remote output variables gives the corresponding
inequality almost everywhere for unnormalized densities.
We will use the joint measure in this proof as well. Retain the
factors $U_\alpha$, $\alpha\in G$, on the common initial state.
The first marginal at $h$ is $\mu_h^G$, the second is bounded by
the multiplier in \eqref{eq:unblock-bound} times $\mu_h^0$, and
their remote data agree. No bound on the normalized conditionals
of the hidden variables is needed.

A crossing tag illustrates the distinction. Its entire code and
presence may be specified in \eqref{eq:unblock-bound}. The hidden
arguments of its numerical weight have been integrated out.
No new test of those arguments is justified.

\subsection{Restoring the later factors}

Let $J$ be the terminal time. For a terminal carrier $x$, denote by
$x_{<l}$ the same carrier with the ordinary auxiliary tags of levels
$\ge l$ removed. Its edge marks and physical marks are retained,
using their prescribed statuses at $l$. Write $F_l(x)$ for the set
of ordinary tags of birth $l$. Section~\ref{sec:step} gives the
following identity for densities, with respect to the same
coordinate measure and counting measure on the indicated marks,
\[
 \omega_J(x)=\omega_h(x_{<h})
   \prod_{h\le l<J}\left[
     \mathcal L_l
     \exp\!\left(n(h^{(l+1)}-h^{(l)})-\sum_v W_l[v]+E_l\right)
     \prod_{\sigma\in F_l(x)} T_{l\sigma}
   \right].
\]
Here $n$ is the fixed number of sites and the level-$l$ functions
use $x_{<l}$. In particular the measure preceding the product
is the exact time-$h$ law, evaluated at the terminal coordinates.
It is integrated against the remaining factors and summed over the
additional tag choices. This identity does not condition on a
trajectory from time $h$ to $J$.

Fix the surviving physical indices $G$ of activation time $h$
in the region being treated. Since none can be erased before $h$,
the restriction of $\omega_h$ to this pattern is exactly the first
measure of \eqref{eq:unblock-bound}. Keep marks with earlier
activation times summed over. Pair this first state with the second
state of the joint measure just constructed. In the product on the
second side put an occupied footprint $V_\alpha$ at every prefix
$l\ge h$ for each $\alpha\in G$. We call these \emph{replacement
marks}. They have no factor $U_\alpha$ on the new coordinates.
For any fixed later tag choices, compare the products as follows.
\begin{enumerate}
\item The occupied set at every prefix $l\ge h$ is unchanged.
Inside $V$ this follows from the replacement marks. Outside
it follows from the remote data, including crossing labels.
The other physical marks dormant at $h$ have common labels, so
their subsequent wall and occupation flags also agree. In the
fixed buffer the actual states agree. These facts hold for every
overlap pattern of the $V_\alpha$. Each selection rule and
rejection factor at $l\ge h$ gives the same result in the two
products.
An isolated packet containing a replacement mark is tested
away from its whole footprint. There is no need to bound the
ratio of two different small rejection probabilities. A packet
which is not isolated requires no such factor. Here we use that the representative cannot depend on
which hidden object occupies a vertex already covered by a
replacement mark.
\item The change in the logarithm of all regular increments and
exceptional corrections from levels $l\ge h$ is bounded by
\[
   C|G|\sum_{l\ge h}(R_{h-1}+R_l)^C e^{-c m_l}=o(1)|G| .
\]
A center contributes only if its determining neighborhood
meets the hidden region. Presence or absence of a regular term
at such a center costs at most its uniform norm. Per-site
constant subtractions are unchanged on a fixed graph. At a
present new tag the ratio bound for $T$ gives the corresponding
logarithmic cost at most
\[
 C|G|\sum_{l\ge h}\sum_{k\ge2}
 (R_{h-1}+kR_l)^C(C R_l)^{Ck}e^{-b' k m_l}=o(1)|G|.
\]
The choice of which new labels are present has no effect on
this bound. Inactive choices have unit weight. The hard contacts and cap weights belong to
the time-$h$ density itself, so they require no lower bound.
\item Numerical data of a protected regular test after time
$h$ remain the same when its clean annulus with its traces
excludes $V$. If that test records an obstruction, the union of
occupancies, including $V$, suffices. For a test already stopped before $h$,
the prior comparison in Section~\ref{sec:phys-test} enforces
absence of surviving later physical marks whose enlarged
footprints could reach the test or its determining buffer.
Thus every admissible $V$ misses the test. In particular a translation bin
must refer to the protected output positions. A numerical gating restriction that
still looks inside $V$ is not covered by this argument.
\end{enumerate}

We specify the extension on regenerated coordinates in this
argument. An artificial occupied footprint need not have
positive $U_\alpha$ at its new positions. At levels $l\ge h$
set the exceptional summands whose determining balls meet $V$
to zero, and for every tag whose maximal footprint meets $V$
set its logarithmic coefficient to zero, retaining its weight
$e^{2a_{lk}}-1$ if present. Make these changes also on the
original side before comparing. The same sums in the second
check bound the log cost by $o(1)|G|$, using the diameter
bound for each $V_\alpha$. All regular terms
have global bounded extensions and can be retained. The
unchanged numerical terms use only remote arguments on
their original domains. In particular a later numerical
coefficient never has to be evaluated by dividing by the
weight of an artificial presence. In a descent through
several times use the union of the indicated replacements at
each level. A term already replaced stays replaced. The
changed terms satisfy the same upper bounds and have the
same footprints as in the ordinary count.

For each fixed choice of the later tags, integrate this product
comparison against the joint measure following
\eqref{eq:unblock-bound}. The first marginal gives the desired
integral and the second marginal is dominated as stated there.
The same inequality holds after summing the later tags by
positivity. We obtain an upper bound with the exact law through
time $h$ with these physical indices absent, with the replacement
marks only in the later factors and observations, and with extracted
price
\[
                 \exp(o(1)|G|)\prod_{\alpha\in G}u_\alpha .
\]
In particular the hidden earlier rejection factors have been
integrated. They supply no separate credit.

\subsection{Descending the activation times}

Process every physical grade in decreasing order of activation
time, starting at the last one in the list, allowing an empty
pattern. At time $h$ sum over the entire surviving pattern of
that grade, keeping all earlier grades free except for permitted
remote restrictions. For each pattern the comparison leaves an
exact density through $h$ in which all the processed indices
are absent. The remaining product is just a list of functions
evaluated on the regenerated carrier. No forward evolution of
this modified density is asserted.

Here is why the next step at $h'<h$ still has an exact input.
In factoring the time-$h$ density at $h'$, absence of a processed
index is also absence in its initial state. Its activation time
is at least $h$, so none of the moves at levels $<h$ could have
erased it. Thus the time-$h'$ measure with these absences is
the output of the original kernels from precisely the restricted
initial measure. The factors at levels $h',\ldots,h-1$ join the
later product. At levels $\ge h$ the previously introduced
replacements are fixed additional occupancies, and terms previously
set to their constant values stay constant. The three checks above
apply again. The choices at $h'$ are made on the regenerated
carrier, with no multiplicity for its discarded predecessor.
The total logarithmic loss, beyond the physical prices, is
$o(1)$ per removed mark.

In the region of the descent the final upper measure has only
charged replacement marks and ordinary auxiliary objects on the
newly chosen coordinates.
All restrictions on its otherwise hidden preactivation histories
have disappeared. At this point it is permissible to split it
into arbitrary measurable sectors of these new coordinates for
the purpose of an upper bound. In particular, one may specify
all ordinary terminal obstruction locations, the earlier
rejection branches on this carrier, pins required by the
regular comparison, and indices for the sample tests. One
uses the entropic variational inequality afresh on each such
sector. This statement is distinct from transferring a
restriction imposed on an old hidden variable through the
comparison. Such a restriction must first be dropped or
verified to be remote.

Each replacement mark that is still present at the end is
given the mass for a new object born just after level $h-1$.
Its center and code are its original physical index and its
footprint is the prescribed enlargement. Neither an independent
position for the regenerated state nor an extra code for the
old hidden objects is required. Taking $\zeta$ sufficiently
small gives at least $2m_{h-1}$ mass in auxiliary units and
reserves a positive fraction of its physical price. The center
and reach factor have logarithmic cost $O(\log(2R_{h-1}))$
on the ordinary forest. The mass and diameter induction then
uses the new objects in the same way as other tags. At levels
$l<h$ the replacement has no effect at all on the obstruction
set. Hence arbitrarily many earlier small defects near it must
be counted by the ordinary forest on the regenerated carrier,
with no free wall there. No error of order
$|D_\alpha|e^{-c m_0}$ is incurred.

\subsection{Exterior data in the two insertions}\label{subsec:unblock-boundary}

In both applications a clear collar separates the interior
marks from the cut by much more than the largest earlier
single-patch range. The two uses of exterior data are different.

\paragraph{An exterior specified at the output.}
In the physical comparison of Section~\ref{sec:cmp-physical}
the auxiliary calculation has already been run on the whole
given graph. Keep that graph, its gauge, and the actual
protection schedule. Require the observed clear collar, and
unblock only the surviving physical marks inside it. Classify
physical indices by their deterministic enlarged footprints.
An index meeting the collar is absent there, and any remaining
footprint lies wholly on one side by connectedness. This applies
also to ordinary tag certificates of arbitrary length.

For the descent take the interior indices as the prescribed
subset at each grade. Every condition fixing an exterior
position or a surviving exterior label is remote for the paired
states. A later tag choice is fixed during the product comparison.
The clear collar itself is remote, including absence of labels
reaching it from either side. All exterior physical factors and
their temporary walls remain in the exact calculation. At each
stage an indicator specifying their terminal pattern is carried
as a test, with no deletion of their weights. In particular the
descent applies with an arbitrary nonnegative multiplier of the
retained exterior data. Taking densities gives the inequality
almost everywhere in those data, for the unnormalized interior
integrals. There is no need to run a process conditioned to
produce that exterior.

\paragraph{A trace given in a local integral.}
For the old side of the auxiliary insertion in
Lemma~\ref{lem:cmp-aux} at level $J$, the object to be bounded
is the local weight $w_1$ of Section~\ref{sec:step} with the
trace held fixed. To realize its earlier factors, use the
developed patch with a fixed outer collar and prohibit all
earlier moves whose determining neighborhoods reach the trace
or its exterior. Freeze those coordinates from the beginning.
Keep every raw factor with a free argument, including crossings.
Use the physical list with activation times $\le J$. A later
presence meeting this insertion would forbid it. Omit purely
fixed raw factors from the outset. Take all marks absent on
the clear part of the terminal patch and strip off the common
constant shifts on the extra fixed vertices.

We check how to recover $w_1$ from this auxiliary density with
the extra wall. The raw factors agree. For $l<J$ the factors
of a single patch that can differ have centers within $C R_l$
of the trace or in the fixed collar. This follows from the
locality in Section~\ref{sec:step}, including the test for the
presence of a wall. The sum of the earlier ranges is also
$O(R_{J-1})$. The entire affected strip is clear and far from
the core. A surviving tag in the core cannot read it, since
that would require a certificate crossing the clear band.
The lists of absent codes need no comparison, since their
weight is one and the shifts per site are identical on the
common domain. The same argument works if the graph is
truncated at the outside of the fixed collar. Any rank search
detecting that boundary would have reached the band first.

Consequently the needed correction is just the product of the
original local factors divided by their wall versions on the
affected strip. Include any regular terms centered on the
fixed side that cross the trace. These exponential factors
are positive, and the rejection factors have a positive floor.
All arguments of the correction are remote in every step of
the descent. Multiply the test by this same function throughout,
so that the original factors are restored on the regenerated
carrier as well. In particular no supremum estimate proportional
to the surface area of the artificial wall is taken. For $J=0$
there are no earlier factors to restore.

\section{Annular tests on the physical carrier}
\label{sec:phys-test}

In the physical algorithm each candidate is tried with a fresh
local auxiliary calculation. For the upper bound we retain at
most one candidate per test band. We show that their joint
observations, made at different levels, can all be read on the
terminal carrier of a single auxiliary calculation on the given
graph. The candidates and the protection schedule are fixed
before that calculation.

\subsection{A choice independent of all the auxiliary marks}

For a fixed reference skew $\Theta$, let $S_*(\Theta)$ be the
symmetric gradient that maximizes the centered log integral
including activity, less the reference pressure times the cell
volume. Write $\Delta(\Theta)$ for the negative of this maximum.
Section~\ref{sec:purecal} constructs these quantities and proves
that $\Delta\ge0$. Here we only need the resulting bounds on the
available candidates. Write $P_H$ for projection onto the ball of
skew matrices of radius $H$. Candidate matrices in this section
are thermal gradients, so a candidate $A$ gives physical matrix
$I+A/t$.

Write $D$ in this subsection for a developed material annulus,
including the buffers for an earlier physical test, of size
$s\asymp r_i^p$. Put $m=m_i^p$. Use the test well inside
the clear annulus and keep its fixed enlargements there also.
These enlarged annuli are disjoint. For two frames at the same
level use the separation in Lemma~\ref{lem:ge-packets}. For
different levels the smaller frame has a trigger still present
when testing the larger prefix on this carrier. It lies in the
inner hole or outside the whole larger frame. Its smaller
annulus reaches only $O(Kr_{i-1}^p)\ll r_i^p$ from the trigger
if $i$ is the larger level. This also separates the earlier
annuli from the band of a current successful frame. All these
facts about labels can be checked in any one original realization.

Fix the graph and its geometric pins. Use $Z_v$ at the
labelled vertices from Section~\ref{subsec:sk-freeze} and
let $z_D$ be their coordinatewise median on $D$.
For a subsequent comparison mean let $S_Q,\theta_Q$ denote
the symmetric and skew thermal gradients on simplex $Q$,
and let $\theta_D$ be the skew of the affine least-squares
fit on $D$. Put $\psi_0(x)=\min(1,|x|^2)$ and
\[
 E_D=\sum_{Q\subset D}\psi(S_Q-S_*(\theta_Q)),\qquad
 \mathcal F_D=\sum_{v\in D}\psi_0(\theta_{Q(v)}-Z_v),\qquad
 B_D=\sum_{v\in D}\Delta(P_H Z_v),
\]
choosing an incident simplex in $D$ for each $v$.
Use complete cells throughout. By the annular Korn estimate
\eqref{eq:sk-annular} with clipping height one,
$\sum_{Q\subset D}\psi_0(\theta_Q-\theta_D)\le C E_D$.
The clipped triangle inequality and the median property give
\begin{equation}\label{eq:phys-median}
 s^3\psi_0(\theta_D-z_D)+\sum_{v\in D}\psi_0(Z_v-z_D)
     +\sum_{Q\subset D}\psi_0(\theta_Q-z_D)\le C(E_D+\mathcal F_D).
\end{equation}
Indeed in each coordinate at least half the sampled values
are on the side of the median farther from the fitted value.
The first term holds as well for $\theta_{D'}$ on any fixed
inner subannulus $D'$ of comparable volume. Apply the same
Korn estimate there and use the common volume to compare
the two fitted skews. For all these annuli together
$\sum \mathcal F_D\le CE_+$ by \eqref{eq:sk-frozenclip}.

Take $a^2=\xi m/s^3$ with $\xi>0$ a small fixed coefficient.
Use the earlier full matrix net of mesh at most $a/10$
from Section~\ref{subsec:cal-timing}. Let $K_i$ be the skew
projection of the whole near-optimal window from which the net
was taken. In particular
$\Delta(\Theta)\le a^2$ implies $\Theta\in K_i$ by
\eqref{eq:cal-selector}. These skews have norm less than $H/2$
by \eqref{eq:cal-large}. If $\operatorname{dist}(z_D,K_i)>2a$,
then
\begin{equation}\label{eq:phys-incompatible}
             E_D+\mathcal F_D+B_D\ge c\xi m.
\end{equation}
Indeed either at least half of the vertices have deficit
greater than $a^2$, or on at least half $P_H Z_v$ belongs to
$K_i$ and so $Z_v=P_H Z_v$. Now use \eqref{eq:phys-median}.
On this alternative leave the gauge unchanged on $D$ and
discard all its numerical restrictions. Thus $B_D$ really is
part of $\mathcal D$ in \eqref{eq:cal-pressure}.

Otherwise take the first candidate $A=S_0+\Omega$ on the
fixed list with $|\Omega-z_D|\le 3a$. Such a candidate exists
by the net property. We have
$|\Omega-z_D|+|S_0-S_*(\Omega)|\le C a$ by
\eqref{eq:cal-selector}. Replace the assigned gauge by
$\Omega$ throughout $D$, including the full determining
region of the local auxiliary calculation. The substitutions
are abrupt. Their simultaneous cost is covered by
\eqref{eq:sk-many} and Proposition~\ref{prop:cal-pressure}
with budget $C\sum_D\xi m$ over the compatible tests only,
in addition to any calibration of the current successful
frame. Addresses made unavailable at the interfaces are
covered by \eqref{eq:aux-wallpay}. For each inner annulus
$D'$ of fixed proportions,
\begin{align}
 s^3\psi_0(\theta_{D'}-\Omega)
      +\sum_{Q\subset D}\psi_0(\theta_Q-\Omega)
     &\le C(E_D+\mathcal F_D+\xi m),\nonumber\\
 \sum_{Q\subset D}\psi(S_Q-S_0)
     &\le C(E_D+\mathcal F_D+\xi m).
                                      \label{eq:phys-local}
\end{align}
Use \eqref{eq:phys-median} for the first line and the bounded
diameter and Lipschitz estimate \eqref{eq:cal-predict} for
the second. In particular neither the choice nor its assigned
locations depend on the auxiliary marks, their positions or
the subsequent restrictions used to form this mean.

\subsection{Paying for the observations}

Take the sample tests in Section~\ref{sec:witness} with
inner score threshold $\epsilon m$. In a compatible annulus
the bound \eqref{eq:phys-local} implies
\[
       J_{D'}(y-A v)\le C(E_D+\mathcal F_D+\xi m)
\]
on every branch mean. Indeed the skew part uses
\eqref{eq:phys-local} directly and each radial increment is
controlled by the symmetric gradient on one incident simplex
in the buffered $D$. The $O(a)$ calibration error costs
$C s^3a^2=C\xi m$.
For a site or block failure, Lemma~\ref{lem:wit-data} therefore
gives a loss $c\epsilon m-C\xi m$ using a fixed fraction of the
global $E$ and the estimate
for $\sum \mathcal F_D$ above. The additive term in $E_+$ is paid
once for the whole family. For a failed margin window the
short rows give the loss directly by
Lemma~\ref{lem:wit-entropy} and the record count in that section.
An incompatible band supplies $c\xi m$ by
\eqref{eq:phys-incompatible} with no calibration cost on that
band. The constants in this conclusion are independent of the
number of disjoint tests. Use the one simultaneous partition of
Section~\ref{sec:witness}, including the auxiliary rejection
records. In particular on a regular observed band there
are no surviving auxiliary obstructions in a fixed proportional
margin at the time of observation. An earlier auxiliary test
read on the terminal carrier has a surviving obstruction at
that time within $O(R_{h(i)-1}^a)$ of its test. Thus it misses
the inner observed region by the margin. Later tests there
are excluded by protection, as explained below. The short
rows of the two calculations can therefore be used together.
For the marked graph with a variable gauge the auxiliary
strain losses are justified in \eqref{eq:cal-auxwitness}.
A successful sample condition is preserved in every part
and can be used in Proposition~\ref{prop:exchange}.

\subsection{The two clocks}

Every level-$i$ physical test reads the auxiliary output after
levels $0,\ldots,h(i)-1$. A physical singleton of birth $k$
activates at time $h(k)+1$, with enlarged reach at most
$C R_{h(k)}^a$. The local test uses only the physical factors
with $k<i$. All have activated by time $h(i)$, the last ones
exactly then if $i>0$. Read the occupation \emph{after} these
activations. By Section~\ref{sec:setup}, $s\gg t^3$ and
$s^{.04}\gg m$ uniformly at all physical tests.

\subsection{Comparing the joint observations}

Fix the physical configuration. For each candidate $A$ in a test
use a fresh experiment on the band at prescribed gauge
$\operatorname{skew}A$. This includes the independent edge choices
of \eqref{eq:splitbase} and the physical singleton choices with
probabilities $U/(1+U)$. Failure means an obstruction in the
observed band, including a fixed proportional margin around the
numerical annulus and its traces, or a failed sample test there.
Write $P_A$ for this conditional failure probability. For each
sign choice the numerical physical rejection weight in the
density of Section~\ref{sec:cmp-physical} is
\[
     e^{-\rho_p m}+(1-e^{-\rho_p m})\prod_A P_A .
\]
On the second branch keep the single factor selected above on a
compatible band, and use the bound one on an incompatible band.
On a current success sum over the successful candidate by the
union bound. Thus the observations to compare are on disjoint
bands. The actual physical rejection rule uses the full list,
independently of the selection for this upper bound.

Fix the retained tests, including the winning candidate and
translation bin when prescribed. Index the tests by $u$, write
$i_u$ for the physical level, and set $h_u=h(i_u)$. Use the
constant selected gauge on every determining annulus including
its buffers. The axial weight there is the true one since every
selected skew has transverse size at least $cM$ in all three axial
directions. From level $h_u$ onward prohibit moves whose whole
determining neighborhoods intersect the observed band and its
fixed margin. This schedule applies equally to both outcomes of a
test. There is no protection for a discarded test.

Denote the global auxiliary law with this schedule by $\mathbb P$,
still conditional on the physical configuration. Let $O_u$ be the
observed positions and occupied union on the band at time $h_u$.
Let $\mathcal N$ be the terminal absence event in the next paragraph.
For nonnegative measurable functions $f_u$ we show
\begin{equation}\label{eq:phys-joint}
 \prod_u \mathbb E_{\rm loc,\,u} f_u(O_u)
 \ \le\ \exp\!\big(o(1)\,\#\{u\}\big)\,
 \mathbb E_{\mathbb P}\!\left[\mathbf1_{\mathcal N}
                              \prod_u f_u(O_u)\right].
\end{equation}
The left side uses the local truncations specified below.
The estimate includes indicators of both success and failure,
also with a bin restriction on the successful output.

\paragraph{The physical indices.}
Modify the global draws by forcing the absence at the initial toss
of every physical index of birth $k\ge i_u$ centered within
$C'R_{h(k)}^a$ of the full determining buffer of test $u$. Take
$C'$ larger than ten times the enlarged footprint constant.
Use the union over $u$. The event $\mathcal N$ requires just
that none of these indices survive at the terminal time. They
have an absent alternative of weight one, and a present one
of weight $U_k\le e^{-c m_k^p}$ independent of all other coins.
The logarithm of the likelihood ratio for these forced draws
is bounded per test of size $s$ at level $i$ by
\[
           C\sum_{k\ge i}(s+R_k^p)^C e^{-c m_k^p}=o(1).
\]
Indeed each forced absence costs a factor $1+U_k$, and the
index count follows from graph ball growth and the two clocks.
No required local toss at another test is lost. Such a test
would have level $i'>k$, and its determining region is separated
by a fixed fraction of $r_{i'}^p\gg C'R_{h(k)}^a$.

Keep the full deterministic formulas for the global kernels.
At $l<h(i)$ an index of birth $k\ge i$ is still dormant and
cannot be integrated in a slot coefficient. With its flag
absent this gives exactly the rule of the shorter list.
The same reasoning applies recursively to all earlier regular
terms and tag coefficients on the patch.

\paragraph{The auxiliary codes.}
At a test of level $i$ and size $s$ put $h=h(i)$. For $l<h$
let
\[
             w_l=c_*s\,2^{l-h}
\]
with $c_*>0$ small and fixed. In the local experiment issue
only the new tag coins of orders $k$ with $CkR_l^a\le w_l$.
Take $C$ large enough to bound the whole diameter of every
maximal footprint including its query balls. This truncation
applies to the new random labels alone. Retain the exact
coefficient formulas of Section~\ref{sec:step}, including their
sums over old marks.

To determine the needed draws, start from the observed band and
work backwards. Given earlier flags, all decisions and resamplings
of level $l$ use data within $C R_l^a$. An older flag is cleared
locally at an accepted change, by connectedness of the mark.
A retained new tag reaching the queried region uses only its
own footprint and earlier flags there. Thus it suffices to enlarge
the region by $C(R_l^a+w_l)$ at this stage. A query of an initial
physical index, whether through a dormant wall or at activation,
ends at the original coin and its physical arguments. The extra
distance for all such terminal queries is bounded by the largest
initial reach, $C R_{h-1}^a$. The total enlargement is at most
\[
       C R_{h-1}^a+C\sum_{l<h}(R_l^a+w_l)
                      \le C'_{\!1} R_{h-1}^a+C'_{\!1}c_* s .
\]
Choose $c_*$ small and then $B$ large so that the resulting
regions, including all queries of the coefficients, lie strictly
inside the determining annuli. This defines the local experiments
without unspecified boundary draws.

In the global procedure force absent every code violating the
threshold for some test and meeting its corresponding query
region. Use the deterministic maximal footprints to make these
lists before drawing any labels. A short code needed by one test
lies with its whole footprint inside that test's buffer. Hence it
cannot be suppressed on behalf of any other test. At level $l<h$,
conditionally on any state after the moves, the log likelihood
cost for the absences at a single band is bounded by
\[
 C\sum_{k:\,CkR_l^a>w_l}
   (s+kR_l^a)^C(C R_l^a)^{Ck}e^{-c k m_l^a}.
\]
Here the conditional tag probabilities are bounded by
$C e^{-c k m_l^a}$ for every code, including invalid ones.
The threshold implies $k\ge c'(B/2)^{h-l}$. As in
Lemma~\ref{lem:unblock-marginal}, this absorbs the polynomial
and code counts, and the sum over $l<h$ is $o(1)$ uniformly in
$h$, since $B>2\tau$. Use addition for the union of the lists.

\paragraph{Proof of the comparison.}
Use independent random variables indexed by the initial edges,
physical indices, possible class anchors and levels, and tag
codes. Use separate randomness for a class decision and its
regular draw. A common class can be indexed by its least center
before choosing the sign. On the queried regions, the modified
global experiment uses exactly the independent random variables
of the local runs. Indeed proceed forward through the nested
regions just constructed. On identical data the classes, their
acceptances and resampling laws coincide. The retained tag coins
have identical parameters, and all omitted flags which could be
read are absent. A deterministic activation reads the same initial
index. Protection of a different band cannot reach these queries
before observation, by the disjoint buffers. This proves the joint
equality in law with the local outputs under the modified draws.

The modified law assigns probability one to $\mathcal N$.
The uniform conditional likelihood bounds above multiply to
$\exp(o(1)\,\#\{u\})$ on paths, by successive integration,
with finite cylinder approximation for the countable tag lists.
Thus \eqref{eq:phys-joint} follows by discarding the other
restrictions, including all the long-code absences. This
comparison uses no lower bound on a success probability.

\paragraph{Which observations survive?}
Each $O_u$ can be read on the terminal carrier. Protection
preserves the observed positions. An earlier label meeting
the protected band could be removed only by a move containing
its entire footprint, which is prohibited. Ignore later births
and later activations in reading this prefix. The sum of local
exceptional-term costs due to the protection is bounded per test by
\[
             \sum_{l\ge h} C(s+R_l^a)^C e^{-c m_l^a}=o(1).
\]
The cost of the unavailable addresses is treated separately
in Section~\ref{sec:auxcount}. All these estimates use the
global law with the indicated deterministic prohibitions.

In applying Section~\ref{sec:unblock}, use only the failure
indicator on a failed band and the successful sample and its
bin on a successful band. If a physical mark activates by the
observation time, its enlarged footprint is already in the
occupied union. A clear observation misses that footprint.
An obstructed observation tests only the occupied union.
If the mark activates later, $\mathcal N$ keeps its footprint
away from the test. The absence requirements for smaller births
are remote during descent through larger births, as checked
in Section~\ref{sec:cmp-physical}. Thus these particular tests
survive regeneration. The general functions in
\eqref{eq:phys-joint} need not survive it.

\subsection{Paying for the obstructed alternatives}

A region protected at time $h$ contributes to the unavailable
addresses only from level $h$ on. Its cost in the logarithm
is $o(1)$ by \eqref{eq:aux-wallpay} and \eqref{eq:aux-E}.
Before the observation a fixed enlargement of its band is
developed and has constant gauge, with no unavailable
addresses at those levels. Use here the carrier after
Section~\ref{sec:unblock}. The last assertion of
Section~\ref{sec:auxcount} gives at least $m_h^a\ge\zeta m_i^p$
paid mass within the enlarged band whenever an obstruction
is observed. Reserve a fixed fraction of its price before
applying Proposition~\ref{prop:aux-entropy}. This use of a
local mass bound permits one connected tag to meet several
tests without charging its price more than once.

\paragraph{The net gain at a physical test.}
For fixed prices $d_a,d_p$ choose $\zeta>0$ small enough for
the replacement marks. Choose the physical success threshold
$\epsilon$ so that its $C\epsilon m_i^p$ expense is a small
fraction of $d_p m_i^p$. Next take $\xi$ sufficiently small
relative to $\epsilon$ and $d_a\zeta$ to pay for the simultaneous
substitutions on the compatible bands. Once the auxiliary
comparison has reserved the stated fractions for these tests,
a physical numerical rejection supplies at least
\[
       m_i^p\min\{c_1\xi,c_2\epsilon,c_3d_a\zeta\}.
\]
Disjoint bands contribute additively, allowing the single
constant from $E_+$. The floor branch supplies $\rho_p m_i^p$.
Take $4d_p\lambda_p$ below all these coefficients. They are
independent of the number of tests and of the scale ratio $B$.
This permits the final scale choices in
Section~\ref{sec:cmp-physical}. The counts of the short-margin
records, which may have logarithm of order $m_i^p$, have already
been paid in Section~\ref{sec:witness}. The remaining branch and
observation choices have log count $o(m_i^p)$ per physical packet.

\section{Counting the positions of the remaining defects}\label{sec:entropy}

We first count the physical bins needed in Lemma~\ref{lem:chartcount}. A defect
far from all others has many possible positions. Away from the wall,
each level at which it remains isolated gives us either a rejection
factor or empty space. Both help pay for its position.

Use physical scales, $m_0=t\delta^2$, and distances in
$|\cdot|_{\rm ph}$. At fixed graph, geometric pins and active
physical tags choose any legal realization $X$ of these data.
The pins include all deficient vertices. Record their actual bins
and use the chosen realization to locate tag carriers. A carrier
may move when we integrate or take a mean. Its bin name is a
label of the graph only. The vacancy term $V_\varnothing(X)$
stays fixed by Lemma~\ref{lem:sk-taper}, so the estimate from
this realization also applies after exchange.
Only tags of order at least two are active.
The factors $1+U_i$ are part of the regular physical weight.
We count either the entire free box after $j$ steps or the old
contents of a proposed level-$j$ insertion.
In the latter case require a trigger and the clear annulus through
$\lfloor R_j/2\rfloor$ used in \eqref{eq:Abound}. All interior
triggers are within $2r_j$ of the virtual center by \eqref{eq:ge-anchor}.
Take the comparison cut at radius $s\ge100r_j$ inside this annulus.
Earlier tests fit inside the cut since $R_{j-1}\ll r_j$.

\subsection{The cost of isolation}

Fix $0<\lambda<1/10$ and $1<\tau<1+\lambda$. Give each deficient
vertex mass $m_0$ and each active tag of order $k$ born at level $i$
mass $.70 k m_i$. The location of a tag is its entire certificate.
We group these objects on the \emph{same carrier} at every level,
adding tags just after their birth level. At level $i<j$ do the
following.
\begin{enumerate}
\item Join objects whose locations come within $20R_i$ of each other,
keeping all previous joins. In a free box also join to a single wall
vertex $\partial$ when a location comes within $20R_i$ of the boundary.
\item For each selected packet with a rejection factor, add
$\lambda m_i$ to its component. All its objects are in one component
by the packet diameter bound. Make this addition on either rejection
branch, even when the component already has enough mass.
\item For a component still below $m_{i+1}$ and disjoint from the wall,
add $\lambda m_i$ for an empty annulus as justified below. Finally
introduce each tag born at $i$ as a separate object.
\end{enumerate}

Before level $i$, each component disjoint from the wall has mass
$m'\ge m_i$ and, for $i\ge1$, diameter at most
\begin{equation}\label{eq:massdiam}
                      C_4 R_{i-1}m'/m_{i-1}.
\end{equation}
At $i=0$ we have single points of mass $m_0$. For the induction,
joining two components away from the wall gives at least $2m_i$.
A single component still short of $\tau m_i$ has diameter less
than $r_i/200$. Indeed for $i\ge1$ its diameter is at most
$C_4\tau^2 R_{i-1}$ and we choose $B$ large. Pick any trigger $x$
in it. No other component is within $20R_i$, and the wall, if
present, is farther away as well. Lemma~\ref{lem:ge-packets} gives
a selected packet containing $x$ or an empty annulus. The first
would already give mass at least $(1+\lambda)m_i$. In the second
case record the empty annulus $[R_i,2R_i]$ about $x$ and make the
third addition above. Each new tag has $k\ge2$, hence mass at least
$1.4m_i$ and diameter at most $CkR_i$ by its certificate. For a
merged component sum the old diameters and the joining distances
along a spanning tree. The coefficient of $R_i m'/m_i$ is at most
$C_4\tau/B+20$, which is at most $C_4$ on choosing $C_4$ and then
$B$ large. This proves the induction.

The recorded annuli are disjoint. At the same level their centers
are more than $20R_i$ apart. At level $l>i$ an earlier center is
still a trigger. Its distance from the later center is either less
than $r_l/100$ or greater than $10R_l$, and $2R_i+r_l/100<R_l$.
The middle bands $[5R_i/4,7R_i/4]$ are inside the free box,
or within $2r_j+2R_{j-1}$ of the virtual center in a framed
filling, well inside the comparison cut. For $j=0$ there are
no such bands. No center lies within Euclidean distance four,
so the integrand of $V_\varnothing(X)$ in
Section~\ref{sec:sk-void} is one there. We obtain
\begin{equation}\label{eq:vacuumcount}
 V_\varnothing(X)\ge c\sum_{\rm annuli} R_i^3,\qquad
 \sum_{\rm annuli} m_i
 \le C\sup_{i\ge0}\frac{m_i}{R_i^3} V_\varnothing(X)=o_t(1)V_\varnothing(X).
\end{equation}
The last step uses $\tau<B^3$ and $R_0\gg t^3$.
Writing $N_D$ for the number of deficient vertices, the total mass is
\begin{equation}\label{eq:totalmass}
 \mathcal M=m_0 N_D+.70\sum_{\rm tags}k m_i
      +\lambda\sum_{\rm rejections}m_i
      +\lambda\sum_{\rm annuli}m_i ,
\end{equation}
where $i$ denotes the respective birth, rejection or recording level.

\subsection{A forest of positions}\label{subsec:entropy-forest}

We encode the positions of the deficient vertices and tag carriers
on the grid of Lemma~\ref{lem:chartcount}. At each level contract
the old components, choose a spanning forest of the new joins and
retain one actual link for each forest edge. Thus old components
remain internally connected. In the framed case connect all remaining
components at level $j$, possible since the triggers lie within
$2r_j$ of the virtual center. In a box delete $\partial$ and remember
its incident links. Each resulting boundary branch has exactly one
wall link by acyclicity.

Write $e_i$ for the total number of retained links at level $i$,
including wall links. If there are $n$ old components away from
the wall, each has mass at least $m_i$. The contracted forest has
at most $n+1$ vertices including the wall, hence at most $n$ edges.
It follows that
\begin{equation}\label{eq:treelevels}
 e_i\le\mathcal M/m_i,\qquad
 \sum_T a_T\le\mathcal M,\qquad
 a_T=
 \begin{cases}
 m_0&\text{for a boundary branch},\\
 m_j&\text{for an interior or framed tree}.
 \end{cases}
\end{equation}
Indeed each boundary branch contains at least one object of mass
at least $m_0$. The other trees have the final component bound, and
in a nonempty framed insertion there is just one tree.

A tag can meet many links at widely separated points. To record
their positions, replace a tag of order $k$ born at level $l$ by
a tree of $k$ balls of radius $CR_l$ covering its certificate,
one centered at the carrier. The centers are joined by steps of
length at most $CR_l$, as in Section~\ref{sec:geometry}. Repeat
centers if necessary. Represent a deficient vertex by a single
ball of radius zero. Attach each retained link to a ball at either
end containing the chosen location. This still gives a forest.
Mark the carrier of each tag and distinguish the edges within a tag
from the joining links. Deleting the latter recovers the individual
objects. Even at a tag of high degree the tree itself now specifies
which ball receives each link.

Root each boundary branch at the ball incident to the wall link.
Its external address is the bin of the chosen endpoint on the wall.
For each interior tree use the bin of a deficient vertex or a tag
carrier as root address. In a framed tree take such a root and
encode its bin relative to a fixed exterior trace vertex, at a cost
of $O(\log(2R_j))$ bits by the frame diameter.

Use the following binary record for each rooted tree $T$.
\begin{itemize}
\item Order the children at each vertex and give the resulting plane
tree by opening a parenthesis on entry to each vertex and closing it
on exit. Mark vertex and edge types by a fixed
number of bits. At each carrier give the birth level $l$, order $k$
and tag code from the list of size at most $(CR_l)^{Ck}$ of
Section~\ref{sec:step}.
\item Give each edge its level and the difference of the endpoint
bins, including the first link from the wall bin. At level $i$ this
difference has $(CR_i)^C$ choices. Within a tag this follows from
the steps of the covering tree. For a joining link use its length
at most $20R_i$ and the fact that all participating tags were born
before $i$.
\end{itemize}
These data locate each carrier and each deficient vertex. The balls
only encode positions. The tag code on the graph determines the actual
certificate, so no permutation of its occurrences has to be specified.

Give levels and orders in unary, and use fixed-length indices for
the finite lists once their sizes are known. For fixed tree type
and external address these codes are prefix-free, since the tree
shape determines how many records to read. If $\ell(T)$ is the bit
length, then
\begin{equation}\label{eq:treebits}
 \sum_T\ell(T)\le C\left(
 N_D+\mathbf1_{\rm fr}\log(2R_j)+
 \sum_{\rm tags} k\log(2R_i)+
 \sum_{i=0}^j e_i\log(2R_i)\right).
\end{equation}
Here $\mathbf1_{\rm fr}$ indicates a framed tree and $i+1\le
C\log(2R_i)$. With the scales fixed,
\[
 \sum_{i\ge0}\frac{\log(2R_i)}{m_i}
 =\frac1{m_0}\left(\frac{\log(2R_0)}{1-\tau^{-1}}
     +\frac{\tau^{-1}\log B}{(1-\tau^{-1})^2}\right)=o_t(1).
\]
Using \eqref{eq:totalmass} and \eqref{eq:treelevels}, including
$\mathcal M\ge m_j$ in the framed case, gives
\begin{equation}\label{eq:entropy-small}
                    \sum_T\ell(T)\le o_t(1)\mathcal M
\end{equation}
uniformly in $j$ and the volume.

\subsection{The multiscale cost of the permanent pins}

Use the exponent $\nu>0$ of the centered estimates, taking it
small enough that $\nu<1$ and \eqref{eq:clockpowers} holds with
$\nu$ in place of $20\eta$. Only missing stars and a bounded
collar of their neighbors, the boundary and possibly one
additional point have to be counted. The auxiliary pins do
not enter this estimate by the argument removing those pins
in Section~\ref{subsec:cal-absolute}.

Write $N_b$ for the number of dyadic cubes of side $b$ meeting
a fixed multiple of their size from these exceptions. For
a framed chart the top size is $O(R_j)$. In a free box
$\Omega$ assume bounded aspect ratio and write $V=|\Omega|$.
Then the cost in the centered comparison satisfies
\begin{align}
 \sum_b b^\nu N_b
 &\le o(1)\mathcal M
       &&\text{in a nonempty framed insertion},\label{eq:entropy-locfr}\\
 \sum_b b^\nu N_b
 &\le o(1)\mathcal M+C|\partial\Omega|
                    +C V R_j^{-3+\nu}
       &&\text{in a free box}.\label{eq:entropy-locbox}
\end{align}
Here and below a top point costs at most $C R_j^\nu$ in a
frame, or $C V^{\nu/3}$ in a free box. Use $\mathcal M\ge m_j$
in the first case and $V^{\nu/3}\le C|\partial\Omega|$ in
the second. There is no physical boundary in an affine
periodic continuation of a framed comparison.

To see the bounds, for $1\le b\le R_0$ use at most $C N_D$
cubes plus the boundary and top point. For
$R_{i-1}<b\le R_i$, $1\le i\le j$, keep the physical forest
immediately before the joins at $i$. There are at most
$\mathcal M/m_i$ components disjoint from the wall. Realize
their links, and those of the boundary branches, by straight
segments between the corresponding ball centers, including
the short links inside the tag trees. Their total length is
at most
\[
 C\mathcal M\sum_{l<i}R_l/m_l
             \le C'\mathcal M R_{i-1}/m_{i-1}.
\]
This follows from \eqref{eq:treelevels} and the tag masses.
The bin rounding cost is absorbed in the same bound.
A connected tree of length $d$ is covered by $C(1+d/b)$
balls of radius $b$, by traversing each edge twice. A branch
rooted at the wall of length less than $b$ is already in its
boundary neighborhood. For longer branches charge $C d/b$.
Thus, apart from $C(1+|\partial\Omega|/b^2)$ boundary and
top cubes in a box and $O(1)$ top cubes in a frame,
\[
              N_b\le C\mathcal M/m_{i-1}.
\]
This uses only the positions of the permanent exceptions.
If the graph is evaluated at another admissible realization,
these pinned positions have not changed. Summing over $b$
costs at most $C\mathcal M\sum_{i\le j}R_i^\nu/
m_{\max(0,i-1)}=o(1)\mathcal M$. Above $R_j$ in a free box
there are at most $C V/b^3$ cubes to the top size. Their
dyadic sum gives the last term in \eqref{eq:entropy-locbox}.
A bounded number of further dyadic scales in a frame uses
the final tree and the same estimate at $R_j$.

\subsection{The sector sum on physical graphs}

\begin{proposition}[Cost of the physical sector sum]\label{prop:entropy}
Fix $d>0$. After removing common bulk and boundary bounds,
suppose the remaining sector weight before integrating the
remaining pins is bounded above by
\begin{equation}\label{eq:entropy-weight}
             \exp\{-d\mathcal M\}
\end{equation}
for each witnessing record. In a framed filling use the cut of
Lemma~\ref{lem:chartcount} at radius $100r_j\le s\le CR_j$
with a complete inner half-annulus enclosing the triggers and all
earlier tests. The labels farther out are fixed by continuation.

Sum over marked graphs with the unordered measure, tag codes and
placements, and the floor or trace choice at each rejection. Integrate
the thermal coordinates of the deficient vertices and their fixed
graph neighborhoods, pinned to their positions in $X$. At fixed
graph, pins and branch one may take the supremum over admissible
realizations. For sufficiently large $t$ the sum in a nonempty framed
insertion, even allowing a fixed polynomial in $R_j,t$ for the cut
and successful test, is at most
\begin{equation}\label{eq:entropy-framed}
                         e^{-.95d m_j}.
\end{equation}
For a free parallelepiped $\Omega$ assume bounded ratio of
diameter to inradius and side lengths at least one. Then the sum is at most
\begin{equation}\label{eq:entropy-free}
           \exp\{C|\Omega|e^{-c m_j}+C_j|\partial\Omega|\log(2+|\Omega|)\},
\end{equation}
where $C,c>0$ are independent of $j$ and $C_j$ is independent of
the box.
\end{proposition}

\begin{proof}
Choose a forest for a witnessing realization as above.
The addresses, including the roots and the points in tag
certificates, need only be valid in this one realization.
For each possible record bound the whole sector at those
geometric pins, allowing all tag carriers to move. Summing the
bounds over records dominates the supremum, even if different
pin values use different witnesses. For a fixed record only the
deficient bins constrain the pin integral.

Fix an unordered collection of tree records with their addresses. Each
distinct occupied bin of a deficient vertex or tag carrier now
names one vertex, with its deficiency flag and list of tag codes.
Discard inconsistent assignments. The named graph determines all
certificates in birth order and hence the eligible representatives
at each earlier level. Thus the number $n_{\rm rej}$ of rejections
is fixed before choosing their branches.

Here the unordered measure matters. For a graph decorated with
its tags let $U$ be the automorphism group preserving the exterior.
Its prefactor in vertex coordinates is $1/|U|$. For an assignment
$a$ of distinct bin names to vertices, the whole orbit contributes
the prefactor
\[
                 |Ua|/|U|=1/|\operatorname{Stab}_U(a)|\le1
\]
by invariance under relabelling. The orbits give the named graph
types since the lists at the names recover the tags. This accounts
also for identical disconnected components.

Each pin in the fixed neighborhood of a deficiency is
identified by a bounded port word and lies at bounded distance
from its recorded deficient bin. Thus the whole pin volume
in thermal coordinates is at most $(Ct)^{C N_D}$. A free
boundary layer of fixed thickness obeys the same rule. Follow
a root with uniformly positive outward projection toward a
nearest face. Within boundedly many steps a port must fail. At most $N_D+n_{\rm tag}$ names
occur. Lemma~\ref{lem:chartcount} and the root translation
count of Section~\ref{sec:chartcount} bound the remaining
choices by $C^{N_D+n_{\rm tag}}$ times the lattice values
counted as follows. Include in each tree record the nearest
lattice-value differences on all its links, including the
edges inside tags. This costs $C\log(2R_i)$ bits per step
of level $i$, already covered by \eqref{eq:treebits}. For
the framed tree add the first lattice value at cost
$O(\log(2R_j))$. In a free box encode the differences between
roots along the minimum spanning tree of their known addresses.
The extra logarithm is at most
\[
 .005d m_j k_0 + C V e^{-c m_j}+
               C|\partial\Omega|\log(2+V),
\]
where $k_0$ is the number of interior roots. Use only the
distinct wall addresses in this count. In particular there
is no need for an energy of the inverse charts.
An empty forest in a free box gives just the empty graph.
Indeed in any component without a deficiency one could follow
a fixed positive root forever, strictly increasing the coordinate
along it. Thus every detached component has a named vertex.

For a nonempty forest, $.03d\mathcal M$ pays for these losses,
the polynomial overhead, the $k_0$ term and the bounded
number of choices of sign and rejection branch per rejected class. Indeed
$N_D+n_{\rm tag}\le\mathcal M/m_0$, $n_{\rm rej}\le\mathcal M/(\lambda m_0)$
and $\log(2t)=O(\log t)$. In the framed case
$\log(2R_j)=o_t(1)m_j$. First extract $4^{-n_{\rm rej}}$ to cancel
the branch sum for each graph. The remaining allowances for pins
and the graph sum depend only on the records. By
\eqref{eq:treelevels} and \eqref{eq:entropy-small} we have
\[
 e^{-.97d\mathcal M}\le
       \prod_T 2^{-\ell(T)} e^{-.95d a_T}.
\]
This holds before any supremum and the right side depends only on
the individual tree records.

For each type and external address Kraft's inequality \cite[Theorem~5.2.2]{CT}
gives $\sum_T 2^{-\ell(T)}\le1$. This proves
\eqref{eq:entropy-framed} since the single framed tree encodes its
root position. In the box there are at most $C|\Omega|$ interior
addresses and $C|\partial\Omega|$ wall addresses, by counting bins
meeting the box and its faces. Allow all unordered multisets of the
addressed records. Each record of weight
$z_T=2^{-\ell(T)}e^{-.95d a_T}$ gives a factor $(1-z_T)^{-1}$
whose logarithm is at most $2z_T$ for large $t$. Summing over
addresses proves \eqref{eq:entropy-free}.
\end{proof}

\section{Counting the marks on the fixed material graph}
\label{sec:auxcount}
\subsection{The location forest}
\label{subsec:aux-forest}

Use auxiliary scales, so $m_0=L^{5/2}$. We count on the fixed
graph after the removal of temporary walls in
Section~\ref{sec:unblock}. Graph balls of radius $r\ge1$ have
at most $C r^3$ vertices by packing. We can therefore repeat
Section~\ref{sec:entropy} using graph distance, increasing the
joining distance from $20R_i$ to $C_5 R_i$ to include all the
fixed comparison buffers. The main change is at a wall, where
a single initial mark may cost only order $L$.

\paragraph{Unavailable vertices.}
At level $i$ let $A_i$ consist of the vertices $v$ for which the
graph ball of radius $C R_i$ about $v$
\begin{enumerate}
\item meets a geometric defect or compulsory pin, or fails to
develop into the required chart,
\item meets a protected set whose protection has begun by
level $i$, or
\item has oscillation of the prescribed gauge above $c h_i^{-6}$.
\end{enumerate}
A test stopped at time $h$ is protected only for $i\ge h$.
Periods exceed all individual query sizes. Choose $C$ large
and $c$ small to include the determining neighborhoods and
gauge tests of both representatives. These sets are fixed
before choosing any marks or taking conditional means.

For an upper bound discard the rejection of any class where
either representative fails the wall or chart requirements or
has gauge mask below one. Make this decision on the actual
tests. The enlargement defining $A_i$ ensures that every
trigger of such a packet is in $A_i$. Do not apply the discard
rule again to the enlarged sets. Every component of diameter
less than $r_i/200$ isolated by $C_5R_i$ and avoiding $A_i$
then gives a retained rejection, by the fixed-graph rule in
Section~\ref{sec:geometry}. In a single auxiliary insertion the
outer buffer and the current gauge mask ensure that the earlier
tests have no such exceptions. A dormant mark in the determining
region would already prohibit the insertion.

\paragraph{The masses.}
Let $D$ count the deficient sites and geometric boundary
exceptions, so the compulsory collar has $O(D)$ vertices.
Its cap marks cost $O(D)$ in log multiplicity and lie at
permanent wall addresses. Denote the other marked edges by
$J$, counting each once. Each has a price $cL$ in
\eqref{eq:cal-markcost} or \eqref{eq:hom-mark}. Call the
material ball of radius $L$ about a marked edge available
when complete, disjoint from the compulsory collar and its
fixed buffer, and of gauge oscillation at most one. Take
a maximal disjoint family of $n_L$ available balls. Assign
every available mark to a selected ball it meets. Each group
has diameter $O(L)$ and receives mass $m_0$ from the price
$c L^3$ of its selected ball. Attach every other mark in $J$
directly to the wall before the first joins, at an address
in $A_0$. Such marks keep their individual price $cL$.

A replacement mark entering at time $l+1$ is one object born
at $l$ with mass $2m_l$. Its center and physical index determine
its entire footprint in a ball of radius $C R_l$. Indeed for
physical birth $i$ one has $l=h(i)$ and $R_i^p$ is a fixed
multiple of $R_l$. An ordinary tag of order $k\ge2$ born at
$l$ receives mass $.70 k m_l$. Excluding individual edge
prices, the total mass is
\begin{equation}\label{eq:auxmass}
 \mathcal M_a=m_0 n_L
      +.70\sum_{\rm ordinary}k m_l
      +2\sum_{\rm replacement}m_l
      +\lambda_a\sum_{\rm retained\ rejections}m_l .
\end{equation}
Here $1<\tau<1+\lambda_a$, $0<\lambda_a<1/10$.
At each level join nearby objects as above, and join to a
single wall vertex whenever any occupied location lies in $A_i$.
Keep all earlier joins and add the new tags and replacements
after this level's decisions. The induction in
\eqref{eq:massdiam} applies without the empty annuli. Initial
groups away from the wall have diameter $O(L)\ll r_0/200$.
At a later join, a component still below $m_{i+1}$ is either
attached to the wall or single, small and isolated. In the latter
case its retained rejection gives the required $\lambda_a m_i$.
New objects already have the required mass and diameter.
Thus every component off the wall before level $i$ has mass at
least $m_i$. In an auxiliary insertion count only the objects
inside the comparison cut. The final join at $j$ gives one
tree, with $\mathcal M_a\ge m_j$ even if a replacement mark
is the only trigger.

\begin{proposition}[Auxiliary sector sum]\label{prop:aux-entropy}
Let $d_a,c_0>0$ be fixed. Sum weights at most
\begin{equation}\label{eq:aux-entropy}
                 \exp(-d_a\mathcal M_a-c_0 L|J|)
\end{equation}
over the locations of marks, ordinary and replacement tag
records and the sign and branch choices of retained rejections.
In an auxiliary frame with no unavailable addresses the sum for
a nonempty insertion is at most $\exp(-.95 d_a m_j)$.
This includes a polynomial in $R_j,L,\log(2+t)$ and
$\exp(o(m_j))$ further choices for the successful test. For
an unrestricted calculation on $n$ sites the sum is at most
\begin{equation}\label{eq:aux-free}
 \exp\left(CD+C n e^{-c m_j}+C |A_0|e^{-c L}
                        + C\sum_{i<j}|A_i| e^{-c m_i}\right).
\end{equation}
The first term allows the compulsory collar and includes its
boundary exceptions. The constants $C,c>0$ are uniform in the
number of levels and in the domain. The estimates also allow
a factor $C^{|J|}$ or any other fixed constant per cap mark.
\end{proposition}

\begin{proof}
Use the ordered plane trees of Section~\ref{subsec:entropy-forest}.
The rank in a graph ball of radius $C R_i$ specifies a relative
address in $O(\log(2R_i))$ bits. For each initial group join
its marked edges to the selected center as a star, using
$O(\log(2R_0))$ bits per edge including its direction. Mark the
ordinary tag trees and the replacement vertices separately.
The replacement index has polynomially many choices in $R_l$
at birth $l$. All occupied sets are recovered from the codes,
including the maximal footprints of failed queries.

Contract old components before each spanning forest is chosen.
The new links at level $i$, including wall links, number at
most $\mathcal M_a/m_i$ by \eqref{eq:treelevels}. On deleting
the wall, keep a branch attached to a previous branch as part
of it, using the actual link. Each direct wall link at $i$
has an external address in $A_i$ and leads to an old nonwall
component of mass at least $m_i$. Its first step to a covering
ball center costs $O(\log(2R_i))$ bits. A link to a fixed
compulsory mark can use that mark's permanent wall address.
Initial unavailable edges were attached before these joins,
each with its own external address. The ordinary wall branches
thus receive disjoint masses $a_T=m_i$, interior trees receive
$a_T=m_j$, and each initial unavailable branch retains one
individual mark price. In particular $\sum_T a_T\le\mathcal M_a$
with $a_T=0$ on the last type.

By \eqref{eq:treebits} the prefix-free codes have total length
at most
\[
 C|J|\log(2R_0)+o(1)\mathcal M_a
       +C\mathbf1_{\rm fr}\log(2R_j).
\]
Here $\sum_i\log(2R_i)/m_i=o(1)$ and
$\log R_0=O(\log L)=o(L)$. The marks, graph and prescribed
gauge determine the retained classes before the sign and
branch choices. These cost $O(\mathcal M_a/(\lambda_a m_0))$
bits. Hence \eqref{eq:aux-entropy} pays the stated overheads
and the prefix weights $2^{-\ell(T)}$, leaving
$e^{-.95d_a a_T}$ per ordinary root and $e^{-c_0L/2}$ per
initial unavailable root.

A framed tree encodes its own address, so Kraft's inequality
\cite[Theorem~5.2.2]{CT} proves its bound. Otherwise use the same inequality
at each fixed address and level, allowing unordered multisets
as in Proposition~\ref{prop:entropy}. There are at most $n$
interior addresses, $C|A_i|$ ordinary wall addresses at $i$
and $C|A_0|$ initial unavailable addresses, also when $j=0$.
The compulsory collar patterns have at most $e^{CD}$ choices.
This proves \eqref{eq:aux-free}.
\end{proof}

\paragraph{The cost of unavailable addresses.}
For the geometric, gauge and protection rules above,
\begin{equation}\label{eq:aux-wallcount}
 |A_i|\le C R_i^{17}
     \left(D+\sum_{v\sim w}\min(1,|\Theta_v-\Theta_w|^2)
               +\#\{U:h_U\le i\}\right).
\end{equation}
Here $U$ ranges over protected physical test regions, $h_U$
is the first level at which protection is imposed, and $D$
includes geometric boundary exceptions. Separately
prescribed walls, if used, add their actual $C R_i$
neighborhoods to this bound.
For a geometric defect use the graph volume bound. A mask
failure on a complete patch gives an edge on a path of length
$C R_i$ with difference at least $c R_i^{-7}$. Count the
at most $C R_i^3$ possible centers per such edge, which
costs $C R_i^{3+14}$ times the clipped squared difference.
Finally each protected region at time $h_U$ has size at most
$C R_{h_U}$ in diameter, so its enlarged neighborhood fits
inside a ball of radius $C' R_i$ when $i\ge h_U$. This proves
\eqref{eq:aux-wallcount}.

For physical observations $h_U>0$ at large $t$. The costs in
\eqref{eq:aux-free} associated to these addresses, apart from
$C D$, are at most
\begin{equation}\label{eq:aux-wallpay}
 C e^{-c' L}(D+M_0+1+E+\Xi)
                 +C\sum_U e^{-c'm_{h_U}} .
\end{equation}
Use the clipped neighboring differences at $h_1=1$ in the
proof of \eqref{eq:cal-neighbor} and sum the polynomial
factors against the corresponding prices. In particular
$e^{-c'L}M_0=o(t\delta^2)D$ since $M_0=Ct\delta D$.
Setting the gauge by hand on incomplete stars adds $O(D)$
to the clipped sum. The actual address cost
$C|A_0|e^{-cL}+C\sum_{i<j}|A_i| e^{-c m_i}$ is fixed before
any auxiliary branch is specified. Use \eqref{eq:aux-wallpay}
to subtract this same number from the available gains at every
branch mean. It can then pay for the sum of addresses after a
supremum over those means.

\paragraph{Local mass of a surviving obstruction.}
We need to reserve distinct parts of $\mathcal M_a$ for physical
observations on disjoint bands. Place $m_0$ at each selected
initial ball center, $.70m_i$ at each occurrence of a new
ordinary tag and $2m_i$ at each replacement center at birth $i$.
Count repetitions. Assign each retained rejection to a single
location of its packet.

Set $s_0=C L$ and $s_l=C_7 R_{l-1}$ for $l\ge1$. If $x$ is
occupied at time $l$ and no $A_i$, $i<l$, meets its ball of
radius $2s_l$, there is mass at least $m_l$ within $s_l$ of $x$
from the prefix through that time. For $l=0$ require also that
the initial mark has an available ball. Its selected center
then supplies the mass. Choose $C_7$ larger than twice $C_5$
and all certificate reach constants, and then $B$ large enough
that $6s_l<r_l/200$.

For the induction to $l+1$ a new replacement suffices by itself.
In a new ordinary tag the ball covering $x$ and an adjacent ball
of its tree give two occurrences within $s_{l+1}$, since $k\ge2$.
For an older location $x$ we have mass $m_l$ within $s_l$.
At $l=0$ absence of $A_0$ in the buffer ensures availability.
If another location present at time $l$ has distance between
$3s_l$ and $C_5 R_l$, the two $s_l$ balls are disjoint and
both induction hypotheses hold within the enlarged buffer.
Otherwise all time-$l$ locations near $x$ have diameter at
most $6s_l$, with no further locations in the detection annulus.
The fixed-graph rule supplies a retained rejection in this
packet, adding $\lambda_a m_l$ within $s_{l+1}$. Each case
gives at least $m_{l+1}$ as claimed.

In particular an auxiliary obstruction in the numerical band
observed at time $h(i)$, with a homogeneous buffer until the
observation and protection thereafter, has paid $m_{h(i)}^a$
inside the enlarged band, at least $\zeta m_i^p$. The smaller
balls used for different physical tests lie in disjoint enlarged
bands. Connected tags crossing several observations therefore
pay from disjoint lists of occurrences. A replacement contributes
only from its activation time onward.

\subsection{Exceptional terms and the prefixes used for counting}
\label{subsec:aux-prefix}

Let $k_l$ count ordinary tag occurrences and replacement marks
born at $l$. A tag of order $k$ counts $k$ times, including
repeated centers for failed queries. After removing the temporary
walls we have
\begin{align}
 \|E_i\|_\infty
  &\le C e^{-.85d_a m_i}\!
       \left(|A_i|+R_i^3\left(D+|J|+\sum_{l<i} k_l\right)\right),
                                      \label{eq:aux-Elevel}\\
 \sum_{i<j}\|E_i\|_\infty
  &\le C e^{-cL}(1+D+M_0+E+\Xi)
      +C\sum_U e^{-c m_{h_U}}
      +C e^{-c m_0}\left(|J|+\sum_{l<j} k_l\right).
                                      \label{eq:aux-E}
\end{align}
The supremum on the first line is on the indicated pattern,
with the fixed neighborhoods $A_i$. The second line is valid
for every ensuing admissible comparison mean. When the sets
$A_i$ are empty, use the first line directly, omitting all
wall costs. Indeed the summands of $E_i$ in
Section~\ref{subsec:regular-singleton} have sup norm at most
$2e^{-.85d_a m_i}$. Apart from the stated walls and the bounded
collar of compulsory pins, a nonzero summand requires an
obstruction in its $C R_i$ determining region. A cap mark has
two endpoints, and the full determining footprint of a tag
born at $l<i$ lies in $k$ balls of radius $C R_l$. An activated
physical mark uses one ball. The volume bound for the graph
proves \eqref{eq:aux-Elevel}, and summation with
\eqref{eq:aux-wallcount} proves \eqref{eq:aux-E}.
The identical covering bound applies if regular terms in the
indicated neighborhoods are dropped or restored at their
supremum cost. A physical calculation, before any auxiliary
marks are introduced, uses the same argument with physical
scales, $d_p$ and no cap marks or gauge walls. Its exceptional
terms cost at most
\[
 C e^{-c m_0^p}\left(D+\sum_{l<j}k_l^p\right)
\]
plus boundary costs, with $k_l^p$ the total physical order
born at $l$. No physical singleton is counted as an active
physical obstruction.

Before removal of the temporary walls, \eqref{eq:aux-Elevel}
needs the additional term
\begin{equation}\label{eq:aux-dormant}
 C e^{-.85d_a m_i}
    \sum_{\alpha:\ i<h(\alpha)}
                  (R_i+C_p R_{h(\alpha)-1})^3 .
\end{equation}
Indeed one must cover the $C R_i$ neighborhoods of the dormant
footprints. For differentiation in Section~\ref{sec:auxsmooth}
a polynomial count suffices. In an insertion at $j$ every erased
physical mark satisfies $h(\alpha)\le j$, so counting each
center only once per level gives at most $C(1+j)R_j^3$
relevant summands.

For the upper bound \eqref{eq:aux-dormant} could cost more
than the price of a large physical mark. Keep these exceptional
terms inside the prefix measure through time $h(\alpha)$ in
\eqref{eq:unblock-bound}. The change of subsequent factors
costs at most $C\sum_{i\ge h(\alpha)}R_i^C e^{-c m_i}$ per
replacement, by Section~\ref{sec:unblock}. After descent the
earlier terms satisfy \eqref{eq:aux-Elevel}. This argument
requires activation by the stopping time $j$. If necessary
omit later grades at the raw stage at log cost at most the
sum of their suprema. At $j=h(i)$ all physical factors of
birth $<i$ have activated.

\paragraph{Allocating the branch costs.}
Use a fixed $c_0>0$ below the available single-edge price in
\eqref{eq:cal-markcost} or the homogeneous estimate, leaving
room for integration of each extra pin and the last term in
\eqref{eq:aux-E}. The ball price $c L^3$ dominates any fixed
multiple of $m_0=L^{5/2}$ for large $t$. Each order-$k$ tag
comes with $T\le4e^{-.87 d_a k m_l}$ by
Section~\ref{subsec:regular-singleton}. After paying $.70d_a k m_l$
there is room for the cost in \eqref{eq:aux-E} and fixed
constants per occurrence. A physical replacement receives
$2d_a m_l$ from its extracted price on taking $\zeta$ small
relative to $d'/d_a$ in Section~\ref{sec:unblock}. The
$e^{o(1)}$ losses per replacement are then covered as well.

For a retained rejection, average over the two signs and
use the two alternatives in \eqref{eq:ge-floor}, a floor
$e^{-\rho_a m_i}$ or a failure of the numerical test. The
mask is one on a retained class. Section~\ref{sec:witness}
gives a loss $c_*m_i$ on failure whenever the comparison
retains the indicated local strains and the short-row savings.
On the constant comparison use \eqref{eq:hom-mark}, and on
a varying gauge use \eqref{eq:cal-auxwitness}.
In making this deduction include the count of the short-row
records, which by itself need not be $o(m_i)$. The other
observation indices and the constant number of extra
branches cost $o(m_i)$. The tested bands of retained packets
are disjoint, including the outer shells. At the same grade
use separation in Section~\ref{subsec:ge-packets}. At different
grades the smaller packet has a trigger still present in
the larger prefix on this carrier. That trigger lies deep
inside or far outside the larger clear band. The smaller
test reaches only $O(Kr_{i-1})\ll r_i$ from it at the
larger level $i$. Thus the joint records in
Section~\ref{sec:witness} give the sum of the individual
savings. The same proof works for obstructions present from
a deterministic activation time, since only earlier active
prefixes are being read. Take $d_a\lambda_a$ below a fixed
fraction of $\min(c_*,\rho_a)$. This gives the last term
of \eqref{eq:auxmass} and leaves the fixed branch choices
used in Proposition~\ref{prop:aux-entropy}.

\guide{The two inductions and the infinite-volume limit}

\section{The absolute comparison on a complete auxiliary chart}
\label{sec:homogeneous}

The auxiliary exchange preserves every label. On the comparison
torus we can therefore compare to the same affine field on both
sides, with any gradient in the range of the inner test.
For a symmetric $S$ in the regular range, a skew $W$ with
$|W-\Theta_v|\le1$ and the prescribed gauges
$\Theta_v=R_v$ with $|\Theta_v|<H+2$, write
\[
 A=S+W,\qquad y_v=Av+u_v,\qquad
 c_e=b_e\cdot S b_e,\qquad q_e=(A-\Theta_e)b_e .
\]
Here $u$ is periodic, $c_e$ is the hard support and $q_e$ is
the vector cap offset. The weak terms use physical increments
$A b_e+d_eu$ and the independent gauges. They are the smooth
axial term and the regular rules from all earlier auxiliary
levels. Assuming the bounds of Section~\ref{sec:auxsmooth}
for these levels, \eqref{eq:ex-weak} and the range moments of
Section~\ref{sec:pp} hold uniformly. Indeed any fixed power
of the range, including incidence factors, is summable against
$e^{-.85d_a m_i^a}$ by Section~\ref{sec:setup}. We take the
weak bound $\epsilon$ and the normalization $\gamma$ smaller
than any fixed inverse power of $L$.

Use a material torus with $n$ sites, of bounded shape and
periods much larger than $L$ and the ranges in use. Assume
\begin{equation}\label{eq:hom-gauge}
                 \sum_v|\Theta_v-\Theta_0|\le 1
\end{equation}
for some constant gauge $|\Theta_0|\le H+2$, with the offsets in the
regular box. The applications have constant gauge
or deviations $O(r^{-6})$ on $O(r^3)$ sites. To allow
independent site coordinates take a set $D_*$ of at least a
fixed fraction of the sites and include
\[
         \tfrac12 a|\bar u_*|^2,\qquad
         \bar u_*=|D_*|^{-1}\sum_{v\in D_*}u_v
\]
in the energy, with $1\le a\le n$. Write $F_*$ for the centered
regular log integral with this convention. The translation
coordinate splits off exactly, as in
Proposition~\ref{prop:exchange}. Thus the Gaussian factor is
independent of the parameters. All pressures and their derivatives
in the next argument are finite-volume quantities.

Let $J$ be the set of cap marks. Pin both endpoints of every
edge in $J$ to their individual positions, counting a pin only
once. Write $\Phi$ for entropy in the remaining variables minus
expected energy, including the term in $\bar u_*$. Use the
regular energy off $J$, omit the cap
energy on $J$, and retain every hard root inequality and the
port cutoff on marked edges. Additional nonpositive log weights
can be discarded. In particular the axial weights on pairs
using a path through a mark can be bounded by one, then the
regular axial terms restored at cost $C|J|$. Common activity
constants per site are included on both sides or omitted on
both. The marks have
$|d_e y-\Theta_e b_e|_\infty>L/2$. Let $n_L$ count any
disjoint family of material balls of radius $L$ about such
edges.

\begin{lemma}\label{lem:hom-torus}
Let $\Pi$ be a trial density of finite entropy and finite
expected energy at these pins, and $v=\mathbb E_\Pi u$.
Let $I$ be a separated family of short-margin observations
of widths $w_i$ as in Lemma~\ref{lem:wit-entropy}, away from
the pins. Allow also disjoint tested annuli $D$ as in
Section~\ref{sec:witness}. Put $E=\sum_e\psi((Bv)_e)$.
Then
\begin{align}
 \Phi(\Pi)-F_* \ \le\ &
 C(1+|J|+|I|)-\sum_{i\in I}\log(1/w_i)\nonumber\\
 &-c\left(E+a|\bar v_*|^2+
              L|J|+L^3 n_L+\sum_D J_D(v)\right).
 \label{eq:hom-mark}
\end{align}
A fixed bounded overlap of the annuli is allowed. At constant
gauge the initial $C$ independent of $J,I$ can be omitted.
At fixed records the pins may subsequently be integrated at
cost $C^{|J|}$ by retaining a fraction of $E+a|\bar v_*|^2$.
\end{lemma}

\begin{proof}
We first control the marks and the annular scores by $E$.
Write $\Delta_e=d_ev$, $p_e=b_e\cdot\Delta_e$. For every $H_1\ge1$
we have
\begin{equation}\label{eq:hom-clip}
 \sum_e\min(H_1^2,|\Delta_e|^2)\le C H_1 E,\qquad
 \sum_e\psi(\Delta_e)\le C\log(2+t)E .
\end{equation}
Indeed interpolate $v$ as in \eqref{eq:sk-korn}. Split the
bond extensions $p_e$ at one in the local linear representation
of the symmetric gradient. The two pieces have squared $L^2$
norm and $L^1$ norm, respectively, at most $CE$. Recover the
gradient by the periodic double Riesz transforms in the proof of
Lemma~\ref{lem:sk-cubic}. The first output has squared norm
at most $CE$. The second has distribution function bounded by
$CE/s$ at height $s>0$, by the weak $(1,1)$ estimate
\cite[Section~5.3]{skCZ}. Integrating $2s$ times this bound up
to $H_1$ and using the fixed incident simplices proves the first
inequality. For the second, use the first at one and integrate
the tail bound $\#\{|\Delta_e|>H_1\}\le CE/H_1$ up to $Ct$,
using the port and affine bounds.
The first estimate holds for arbitrary periodic fields.
For a bounded-shape period cell the local periodic kernel proof
in Lemma~\ref{lem:sk-cubic} applies after rescaling.

On a marked edge both pins are fixed, so $|\Delta_e|\ge cL$.
The first estimate at $H_1=L$ gives $L|J|\le CE$. The deterministic
part of the proof of Lemma~\ref{lem:sk-cubic} at threshold
$c'L$ gives $L^3 n_L\le CE$. Its hypotheses are exactly
the root inequalities at the mean and the separated large
increments, with support constants bounded near two.
There is no conditioning on the other marks in this deterministic
argument.

For a tested annulus $D$ of size $s$ write $U$ for $v$ minus
the rigid fit with skew $F_D(v)$ used in
Lemma~\ref{lem:ha-korn}. That lemma gives
\[
      \sum_{i\in D}\psi(U_i/s)
                  \le C\sum_{e\subset D}\psi(p_e).
\]
Indeed apply the $\ell^2$ and $\ell^1$ bounds separately to the
small and large inputs, using $\psi(x+y)\le C(\psi(x)+\psi(y))$.
Multiply $U$ by a cutoff supported in $D$, one on a middle
subannulus of comparable size and of slope at most $C/s$.
Extend by zero to the torus. By the product rule the total
Huber cost of the radial extensions of this field is bounded
by $C\sum_{e\subset D}\psi(p_e)$. Use the first estimate of
\eqref{eq:hom-clip} at one on this new field. On the middle
subannulus the increments are $\Delta_e-F_D(v)b_e$.
Summing over the root directions there gives
\[
 s^3\min(1,|F_D(v)|^2)
 \le C\sum_{e\subset D}
            \{\psi(p_e)+\min(1,|\Delta_e|^2)\}.
\]
Thus $\sum_D J_D(v)\le CE$ by bounded overlap and
\eqref{eq:hom-clip} on $v$ itself.

\paragraph{Comparison of the centered integrals.}
Set $q=|I|+|J|$. Give each frozen pin independent uniform
noise in $[-1/2,1/2]^3$, which restores its three variables at
zero entropy cost. Make the translations of
Lemma~\ref{lem:wit-entropy} at the separated rows, gaining at
least $\sum_{i\in I}\log(1/w_i)-C|I|$. Neither operation
changes the means. The change in weak energy and expected
Gaussian cost is at most $Cq$ by the site derivative bound
and $a/|D_*|^2\le C$. Increase the hard supports of touched
edges by four at the target. Use cap width $5L$ on touched
edges at both ends. Subtract the mean $v$ in this trial.
The Gaussian contributes $a|\bar v_*|^2/2$ separately. The
target supports, cap offsets and retained weak shifts are
\[
 c'_e=c_e+p_e+4\mathbf1_{\{e\ {\rm touched}\}},\qquad
 q'_e=q_e+z_e,\quad z_e=\Delta_e\mathbf1_{\{e\notin J\}},\qquad
 w_e=\Delta_e\mathbf1_{\{|\Delta_e|\le1\}} .
\]
On marked edges the centered differences are differences of
pin noises, so $q_e$ suffices. All touched caps are flat.
The target supports are strictly positive by the extra
clearance or absolute continuity on untouched free sites.
The cap offsets are strictly inside their widths by finite
energy. By \eqref{eq:hom-clip},
\[
 \sum_e |w_e|^2\le CE,\qquad
 \sum_e |z_e|^2\le CLE,\qquad
 \sum_e |\Delta_e-w_e|\le C\log(2+t) E .
\]
For the middle bound use $|\Delta_e|\le CL$ off $J$.
Omitting the larger weak changes therefore costs at most
$C\epsilon\log(2+t)E=o(1)E$ since $\log t=L^4$.

Let $F_+$ be the centered reference with enlarged widths and
$F_0$ the original-width reference at the constant gauge
$\Theta_0$, keeping the same $S,W$. Use unscaled slopes
$\lambda,\tau,\rho$ for hard, cap and weak physical edge
arguments. Write $D$ for the gradient in the corresponding
normalized coordinates. By \eqref{eq:wit-width} and the local
shape estimate for the change to constant gauge,
\[
 0\le F_+-F_*\le C e^{-cL}q,\qquad
 \|DF_+-DF_0\|_2^2\le
 C\big(q+\textstyle\sum_v|\Theta_v-\Theta_0|^2\big).
\]
Indeed this last change affects only the cap offsets and the
explicit weak arguments, by a bounded linear map.

Apply the centered variational bound at the target, followed
by \eqref{eq:uniformrestore}. Its weak and cap remainder is
$O(\epsilon L E)$. Put $d_e=c'_e-c_e$ and
$u_e^+=(c'_e-A_0)_+$ for the fixed large cutoff $A_0$ in
that estimate. The linear terms and the hard loss give
\begin{align*}
 \Phi(\Pi)-F_* &\le Cq-\sum_{i\in I}\log(1/w_i)
 -\tfrac12a|\bar v_*|^2-cE+o(1)E\\
 &\quad+\sum_e\big[
 \lambda_{+,e}d_e+\tau_{+,e}\cdot z_e+\rho_{+,e}\cdot w_e
 -(\lambda_{+,e}-\lambda_0/2)u_e^+\big] .
\end{align*}
Here $\lambda_0$ denotes the uniform lower bound on hard slopes.
Replace the enlarged slopes by those at the constant reference.
The last subtraction pays the full discrepancy on $u_e^+$ as
in Lemma~\ref{lem:wit-entropy}. The remaining hard changes
are bounded, so the normalized squared sum satisfies
\[
 \sum_e\big(|d_e-u_e^+|^2+\gamma^2(|z_e|^2+|w_e|^2)\big)
 \le C(E+q).
\]
Young's inequality thus uses only a small fraction of $cE$
and $C(q+\sum_v|\Theta_v-\Theta_0|^2)$. The four added units
cost $O(q)$. Restore the omitted weak linear terms and the cap
linear terms on $J$ at cost
$C(\epsilon+e^{-cL})\log(2+t)E=o(1)E$, using
$|\Delta_e|\ge cL$ on $J$. The remaining linear expression is
\[
             \sum_{b\in V_+}\sigma_b\cdot
                         \sum_x(v_{x+b}-v_x)=0 .
\]
Indeed the slopes at the constant reference depend only on
orientation by material translation invariance, since the
Gaussian factor separates. Equation \eqref{eq:hom-gauge}
bounds the gauge error by a constant, zero at constant gauge.
Allocating fixed fractions of $E$ to the three deterministic
bounds proves \eqref{eq:hom-mark}.

\paragraph{Integrating the pins.}
Each pin position, after a fixed translation and the
affine shift, is an entry of $v$. It is a linear function of
$(Bv,\sqrt a\,\bar v_*)$ with row norm at most $C$. To see
this, periodic Korn and the three-dimensional Sobolev inequality
\cite[Ch.~5]{skSob} bound
$\|v-\operatorname{avg} v\|_\infty$ by $C\|Bv\|_2$ by
interpolation and unit-simplex norm equivalence. Subtraction
of $\bar v_*$ costs at most twice that bound. Extend the
resulting functional on the range of $B$ by orthogonal
projection. Lemma~\ref{lem:ha-pins} now applies since
$\psi(x)\le |x|^2$. It allows the supremum over all trial
means at the fixed pins, so no measurable selection of the
trial as a function of the pins is required.
\end{proof}

\section{The auxiliary induction on a fixed graph}\label{sec:comparison}

Fix the physical list at time $j$, consisting of the log activity
$h_p$ and the rules $1+U_i$ of births $i<j$. At $j=0$ the list
of rules is empty. We assume only that the $U_i$ are measurable
functions of relative positions, translation and inversion
covariant, with
\[
      0\le U_i\le e^{-.85d_p m_i^p}.
\]
Use the same prescription on every complete determining patch
of radius $C_1R_i^p$, setting $U_i=0$ on locally illegal data.
Include the domain test in its connected footprint. With this
list fixed the next induction runs over \emph{all} auxiliary
levels. Its tests use the full affine nets of
Section~\ref{sec:auxsmooth}. The pressure and symmetric predictor
used in the later physical induction play no part here.

\subsection{The auxiliary insertion}

Fix the port graph, geometric pins and gauges. Allow fixed
prohibitions on moves whose determining patches meet specified
sets, each starting at a prescribed time and persisting thereafter.
Use also the temporary walls and deterministic footprints of
Section~\ref{sec:unblock}. An eligible move at level $l$ sees
no wall or dormant mark on its determining patch. It uses regular
terms of levels $<l$. Write $s=h_l^a$, $m=m_l^a$. The acceptance
factor $\chi_C$ in \eqref{eq:ge-floor} is the product of the
gauge mask, the outer gates $\chi G$, and the smooth disjunction
over masked candidates with inner score $T=\epsilon_a m$.
Use the exchange annuli and buffers of Section~\ref{sec:exchange}
between radii $s/4$ and $s/2$, leaving fixed proportional gaps to
the outer shell and central triggers. Choose $K$ so that
$s/4>100r_l^a$. Both endpoints of a marked edge are occupied.

\begin{lemma}\label{lem:cmp-aux}
At every auxiliary level the old integral of Section~\ref{sec:step}
with a trigger and the shortened clear annulus, omitting the
representative test, satisfies for either fixed sign
\[
             Z_1^{\rm acc}\le e^{-.90d_a m_l^a} Z_0^G .
\]
The regular coefficients on complete patches have the independent
edge and gauge extensions and the bounds through order two of
Section~\ref{sec:auxsmooth}. All constants are uniform in the
physical list.
\end{lemma}

\begin{proof}
Assume the bounds through level $l-1$. Fix the retained trace
and collar. If $\chi$ or the gauge mask vanishes the old
acceptance is zero. Otherwise $Z_0^G>0$ by the interior box
in Section~\ref{sec:auxsmooth}. The same site activities occur
on both sides and may be canceled.

\paragraph{Removing the interior walls.}
Only physical grades already active at time $l$ can be present
in this insertion. A later presence would forbid the slot,
and its absence has weight one. For the active grades use
the fixed-collar comparison of Section~\ref{subsec:unblock-boundary} in
the numerator, in decreasing order of activation. The enlarged
footprint of every present physical mark lies wholly in the core.
Replacing its hidden contents preserves both the trigger
and the clear annulus. If none is present there is no hidden
change. All current numerical observations and trace restrictions
are remote. The artificial wall is at the outer cut with the
exterior fixed from the start. The corrections restoring the
original density in the clear collar are common functions of
the remote variables. In particular no exceptional term at an
earlier blocked level has been taken out by its supremum.
This is a comparison of unnormalized integrals at the given
exterior. No individual auxiliary survivor is prescribed until
after the comparison.

\paragraph{One partition of the regenerated variables.}
Sum over successful candidates. Fix the cuts and the average
bin in Proposition~\ref{prop:exchange} on each part. This costs
$O(\log^2(2s))=o(m)$ in log multiplicity. To see the bin bound,
subtract the anchor skew and fix a trace origin. Differences on
regular paths are then $O(L)$ per step by the gauge mask, so
the trace has diameter $O(sL)$. Even in the core, follow each
primitive root line to the trace in both directions. Its scalar
root projection is nondecreasing by the hard inequalities.
These three projections form coordinates, giving the same
$O(sL)$ bound for every old position.

Specify the remaining marks and pin both endpoints of every
marked edge in $J$. Bound its marking factor by one, retaining
$|d_e y-\Theta_e b_e|_\infty>L/2$. Bound the tags and exceptional
corrections as in Section~\ref{subsec:aux-prefix}, retaining the
regular terms. Split earlier rejections into their signs, then
into the floor and failure of a numerical test. For a failure use
the earlier mesh point approximating the current winning matrix.
It has full weight and the earlier gauge mask equals one by
nesting. Make the simultaneous records of Section~\ref{sec:witness}.

All charged earlier tests lie inside every inner exchange cut.
Indeed each center at level $i<l$ has a trigger within $2r_i^a$
still present on the current carrier. The trigger is in the core
and its test reaches only $O(R_{l-1}^a)\ll r_l^a$. For the
same reason two tests of different grades have disjoint bands
with their margins, since the smaller trigger is either in the
larger core or beyond its clear annulus. At equal grades use
Lemma~\ref{lem:ge-packets}. These statements use prefixes of
the same regenerated carrier.

\paragraph{Comparison at fixed pins.}
Normalize each positive part and use
Proposition~\ref{prop:exchange}. Keep the crossing factor $G$
in both actual energies. The exchange fixes its arguments,
so no lower bound on $G$ is used and $Z_{\rm id}=Z_0^G$.
Take the comparison torus with the winning affine gradient,
the regular terms through time $l$ and the remote Gaussian
of that proposition. Use the actual gauges on the whole
comparison patch with its buffers, continuing by the anchor
gauge elsewhere. Their total deviation is $O(s^{-3})$, as
required in \eqref{eq:hom-gauge}. The first exchange has
identical offsets. In the second change against the constant
chart, cap shifts differ by $O(s^{-6})$ and weak energies by
$O(1)$ in total, by the older derivative bounds. This is
within the tolerance of Section~\ref{sec:exchange}.

Apart from the extracted prices, the log ratio to $Z_0^G$ on
this part is bounded by
\[
 \Phi(\Pi)-F_*+C\epsilon_a m+o(m)
\]
in the notation of Lemma~\ref{lem:hom-torus}, since
$L^{.65}s^\eta=o(m)$ by \eqref{eq:clockpowers}.
The trial $\Pi$ retains the interior observations and pins.
Use \eqref{eq:hom-mark} and integrate those pins at cost
$C^{|J|}$ with the reserved radial and translation losses.
The average bin is already fixed, so the affine shifts in this
integration are independent of the pin values. The variational
steps may first be applied on restrictions to bounded negative
log weights and then exhausted by monotone convergence.

\paragraph{Prices and induction.}
After summing the witness indices, each retained rejection
of grade $i$ supplies $c\min(\rho_a,\epsilon_a)m_i^a$ by
Section~\ref{sec:witness}. There remains $cL$ per marked
edge and $cL^3$ per disjoint marked ball. Earlier tags of
order $k$ supply $.86d_a k m_i^a$ and replacement marks of
physical birth $b$ supply $.84d_p m_b^p$, allowing the loss
in Section~\ref{sec:unblock}. The exceptional costs are
covered as in Section~\ref{subsec:aux-prefix}. There are no
unavailable addresses in this insertion. Choose
$4d_a\lambda_a<c\min(\rho_a,\epsilon_a)$ and
$4\tau\zeta d_a<.8d_p$. Thus each record has the bound
\eqref{eq:aux-entropy} times the common successful-test expense.
The trigger ensures a nonempty insertion. Summing by
Proposition~\ref{prop:aux-entropy} gives
\[
 \log(Z_1^{\rm acc}/Z_0^G)
        \le(-.95d_a+C\epsilon_a+o(1))m .
\]
Taking $C\epsilon_a<.02d_a$ suffices. The coefficient $C$
is independent of the small power $\eta$ and the scale ratios.

Now Section~\ref{sec:step} gives the exact next law, with
\eqref{eq:Abound} at exponent at least $.89d_a$ for small
$\rho_a$. The value argument used only fixed traces and a full
determining collar, so applies on the strict compatible domain
of Section~\ref{sec:auxsmooth}. The argument fixes the trace
before running any auxiliary kernel. In particular there is
no exceptional trace set depending on the gauge. At the closed
boundary use the same formulas with the smooth crossing gates,
approaching along segments from strict affine data.
Section~\ref{sec:auxsmooth} now supplies the derivative bounds,
completing the induction.
\end{proof}

\subsection{Identification of the registered pressure}
\label{subsec:hom-registered}

Keep the list $1+U_i$, $i<j$, and the physical log activity
$h_p$ fixed. On $\Lambda/\ell\Lambda$ with $n=\ell^3$ sites,
or the even tori of Section~\ref{sec:pure-skew} with their own
site count $n$, write $y_v=(S+W)v+u_v$. Use Euclidean measure
on $\sum_v u_v=0$. Denote by $Z_\ell^{\rm reg}(S,W;\Theta)$
the integral with the physical list and activity, hard root
tests, the original port bound $|d_e y|_\infty<\delta t$ and
\eqref{eq:axial-upper} at constant gauge $\Theta$.

Write $h_{a,k}$ for the sum of the auxiliary shifts
\eqref{eq:hupdate} at levels $0,\ldots,k-1$, and $F_{\ell,k}$
for the centered log integral in the same convention using only
regular caps, smooth axial terms and regular interactions of
these levels, without activity. Let $f_k$ be its homogeneous
limit per site from Section~\ref{sec:pp}. A selected physical
mark blocks an insertion meeting its footprint until activation.
Its absence has weight one. Thus the physical list affects these
regular rules only from the corresponding activation times onward.
There is no second multiplication by the physical factors in
$F_{\ell,k}$.

\begin{corollary}\label{cor:reg}
For $|\Theta|\le H$, $|S-I|\le a_S$ and $|W-\Theta|\le .02$,
\begin{equation}\label{eq:hom-registered}
 \lim_{\ell\to\infty}\frac1n\log Z_{\ell}^{\rm reg}(S,W;\Theta)
   =h_p+\lim_{k\to\infty}\big[h_{a,k}+f_k(S,W;\Theta)\big].
\end{equation}
Both limits exist. For $k\ge h(j)$ the error on replacing the
right side by its level-$k$ expression is at most $C e^{-c m_k^a}$
uniformly in the list and its length. When
$\min_i|\Theta e_i|\ge30L$ this gives the true registered
pressure per site, independent of the admissible gauge. Divide
by $2\det(I+(S+W)/t)$ for the pressure per physical volume.

For every finite $k$, the one-sided bound
\[
 \liminf_{\ell\to\infty}\frac1n\log Z_\ell^{\rm reg}(S,W;\Theta)
 \ge h_p+h_{a,k}+f_k(S,W;\Theta)
\]
holds throughout the regular symmetric range with
$|\Theta|\le H$, $|W-\Theta|\le2$, using the prescribed upper
axial tests.
\end{corollary}

\begin{proof}
Take $\ell$ large enough for the local queries through level
$k-1$. Apply the exact integration of Lemma~\ref{lem:cmp-aux}
without walls other than those at dormant marks. To justify
sitewise replacement, first quotient by common \emph{integer}
translations of the thermal displacements. Requiring their
mean to be in a unit cube gives the zero-sum integral times
$n^{3/2}$. For each family of cuts one can instead put a
retained site's value in that cube. The change of representatives
is a piecewise translation of Jacobian one, leaving ordinary
unconstrained integration at erased sites. Every kernel is
equivariant. The comparisons of Section~\ref{sec:unblock}
descend to this quotient by projecting both coupled processes
from a common representative. If there are no remote sites,
only the discrete records and total mass are needed.

The term with no surviving mark has no earlier rejections
or exceptional corrections. Its zero-sum mass is
\[
 Z_{\ell,k}^0=\exp\{n(h_p+h_{a,k})+F_{\ell,k}\},
\]
since the optimizing source is zero by lattice translation
invariance. This term is present even when some grades are still
dormant, by their absence choices. Positivity proves the one-sided
bound after passing to the limit at fixed $k$.

Now take $k\ge h(j)$, so the last possible physical birth $j-1$
has activated by time $k$. For the upper bound apply
Section~\ref{sec:unblock} to total mass before specifying
surviving auxiliary marks, earlier rejection records and
marked endpoints. At this stage replace the unit cube of the
mean by a normalized Gaussian, which gives the same factor
in both integrals. Use Lemma~\ref{lem:hom-torus} with $a=1$
and $D_*$ the whole torus. The gradient $S+W$ is approximable
at full mask weight at every earlier test. The simultaneous
records and pin integrations of Lemma~\ref{lem:cmp-aux}
therefore apply directly, without exchange. All marked balls
are available, the additive gauge error is zero and there is
no successful-test expense. Relative to $Z_{\ell,k}^0$ the
records satisfy \eqref{eq:aux-entropy}. Proposition~\ref{prop:aux-entropy}
with $D=0$ and all unavailable sets empty gives
\[
 0\le\frac1n\log\frac{Z_\ell^{\rm reg}}{Z_{\ell,k}^0}
       \le C e^{-c m_k^a}.
\]
The estimate includes tags winding around the torus since their
entire footprints are counted on the graph.

At fixed $k$ the upper and lower limits in $\ell$ thus lie in
the same interval of length $C e^{-c m_k^a}$ starting at
$h_p+h_{a,k}+f_k$. Letting $k\to\infty$ proves both limits
and the uniform error. At the stated transverse threshold
\eqref{eq:axial-upper} equals the true indicator throughout
the unsplit chamber, and the physical list is gauge independent.
\end{proof}

In particular the registered limit is continuous on the smaller
parameter range, by uniform convergence of the continuous regular
pressures. In the high transverse search region one may take
$\Theta=W$. Upon adding a physical level with activity shift
$\Delta h_p$, the change per site is between $\Delta h_p$ and
$\Delta h_p+e^{-.85d_p m_j^p}$ by direct comparison of the raw
integrals. This requires only the bound on $U_j$.

\section{Pressure calibration and angular selection on the fixed carrier}
\label{sec:purecal}

We now work on a prescribed material graph. The registered pressure
will provide a common upper bound at every reference skew. Its
derivative in the physical skew need not vanish at that reference.
The corresponding pressure deficit will control the linear term.

Use the scales from Section~\ref{sec:setup}. For this section
$m=(\log t)^{1/3}$, $L=(\log t)^{1/4}$ and $H=t\delta/\log t$.
Write $o_{\log}(1)$ for a bound smaller than every fixed inverse
power of $\log t$, uniformly in the stopping level.
A finite homogeneous regular calculation
has log activity $h$ including the thermal Jacobian and any
site constants transferred from the two expansions. The raw
activity is $h_{\rm raw}=t-3\log t$. Every change from the raw
value used here is $o_{\log}(1)$.

Write $S=S^{\mathsf T}$ and let $W,\Theta$ be skew.
The angular parameter $\Theta$ fixes the auxiliary rules, while
$W$ is the physical angular part of an affine displacement.
They are varied independently. At uniform gauge $\Theta$ let
$f(S,W;\Theta)$ be the bulk centered entropy minus energy per
vertex, with physical increment offsets $(S+W)b$ on the root
edges. Thus its hard support is $b\cdot Sb$, its scalar cap
offsets are the components of $(S+W-\Theta)b$, and each
weak term uses its physical shifts and prescribed gauge separately.
As in the initial split, cap centers use the skew only.
Use the nearest-neighbor normalization in \eqref{eq:sk-root}.
We only require this function for $|S-I|\le a_0$ and
$|W-\Theta|\le 2$, with $a_0$ a sufficiently small constant
strictly below the symmetric mask radius $a_S$.
The angular range $|\Theta|\le H$ is far inside the physical
chart tolerance.

\subsection{A one-sided bound uniform in the auxiliary gauge}

The nearest-neighbor entropy $f_{\rm root}(S)$ exists as the
limit of $f_n(S)$ in Section~\ref{sec:pure-skew} along even periods.
Insert convex caps of fixed large width $B$, keeping the middle
half flat. The optimizing source vanishes by translation invariance.
The limit per site with these caps exists by
Proposition~\ref{prop:pp}, applied with $B$ in place of $L$ and
no weak interactions. The values are between the untruncated
and hard $B/3$ truncated values, allowing a bounded cap shift.
Equation \eqref{eq:sk-trunc} then bounds the difference between
the upper and lower limits by $Ce^{-cB^3}$. Send $B$ to infinity.
The common $C^{1,1}$ estimate of Proposition~\ref{prop:contactentropy}
passes to this limit, as do the derivatives by difference quotients.
With the prescribed caps and weak terms we similarly have
\begin{equation}\label{eq:cal-nearroot}
    |f(S,W;\Theta)-f_{\rm root}(S)|
          \le C e^{-c L^3}+C\epsilon=:\varepsilon_f=o_{\log}(1),
\end{equation}
where $\epsilon$ bounds the sum of the weak interactions per site.
The estimate is uniform in the indicated parameters.

Define the current raw pressure $p$ by taking the supremum of
the registered periodic pressure per physical volume, with all
current physical singleton factors, over
$|S|+|W|\le c_0\delta t$. Use the limsup in the volume for each
pair of parameters if necessary. The ordinary registered chamber
has the true axial tests, the root tests, and the physical caps
$|t(X_j-X_i-b)|_\infty\le\delta t$. It has no auxiliary marks.
The sum of logarithmic changes per site from physical singletons
is smaller than every inverse power of $t$. We allow a
spatially constant such change to have been put into the physical
activity. On an enlarged chamber extend each physical singleton
by zero on invalid physical arguments of its determining
patch. Its nonnegativity and uniform bound are preserved and
the extension agrees with the physical term whenever needed.
No derivative of this extension will be taken. For
\[
 p_{\rm face}=
       \frac{h_{\rm raw}+f_{\rm root}(I)}{2(1+1/t)^3}
\]
we have
\begin{equation}\label{eq:cal-p}
 p_{\rm face}-Cm^2/t\le p\le p_{\rm face}+C(\log t/t)^2 .
\end{equation}
The proof of Proposition~\ref{prop:sk-tilt} gives both bounds, and
also applies to sequences of near-suprema. Thus outside a fixed
compact search region
$|S-I|\le C_1 m/\sqrt t$, $|W|\le C_1 m$,
$\min_i|W e_i|\ge c_1 m$
there is a deficit at least $c m^2/t$ for suitable constants.
No continuity of the original singleton functions is needed here.

The error $\varepsilon_f$ in \eqref{eq:cal-nearroot} can exceed
the axial loss. We therefore compare the entire positive regular
summand, with its extracted constants, to the registered integral
with \eqref{eq:axial-upper}, by Corollary~\ref{cor:reg}. This
upper bound holds at every finite auxiliary time and passes to
the limit by summability. In particular only the original
physical singleton bounds are needed on the registered side.

For $|W-\Theta|\le2$ and $\min_i|We_i|\ge c_1m$, the upper
axial tests are the true ones since $L=o(m)$. Otherwise for
some $i$, $|(S+W)e_i|\le 2+c_1m$. The factor in
\eqref{eq:axial-upper} is at most one and at most
$e^{-\epsilon_0}$ in the forced ball of radius $1/4$ about
$-e_i$. Drop the port cutoffs and apply the weighted version
at the end of Proposition~\ref{prop:sk-small} to the face law.
The loss per site is at least
\[
  (1-e^{-\epsilon_0})e^{-C(2+c_1m)^3}\ge t^{-1/2}
\]
after reducing $c_1$, since $\log(1/\epsilon_0)=L^{1/2}=o(\log t)$.
This dominates both the physical singleton errors and the
possible $O(m^2/t)$ advantage in \eqref{eq:cal-p}. Thus
\begin{equation}\label{eq:cal-G}
 G(S,W;\Theta):=h+f(S,W;\Theta)
                -2p\det(I+(S+W)/t)\le0 .
\end{equation}
Throughout this comparison $|W|\le H+2<c_0\delta t$ for large
$t$. The face bound \eqref{eq:sk-upper} also gives
\begin{equation}\label{eq:cal-large}
 G(S,W;\Theta)\le-c|W|^2/t\quad (|W|\ge C_2m)
\end{equation}
for $C_2$ fixed large. On the low transverse region the deficit is
at least $c t^{-1/2}$, and on the high region $-G$ dominates the
raw registered pressure deficit up to the bounded volume factor.
We use equality in the limit only in the smaller region of
Corollary~\ref{cor:reg}.

\subsection{The symmetric predictor}

For each $\Theta$, let $S_*(\Theta)$ maximize
$G(S,\Theta;\Theta)$ in the small symmetric ball.
Choose $\gamma=o_{\log}(1)$ large enough that $\gamma^2$ bounds
both the weak errors and the exponentially small cap errors of
Section~\ref{sec:pp}. The normalized coordinates are
ordinary hard offsets and $\gamma$ times the cap shifts and
physical weak shifts. Use also the independent explicit gauge
arguments of the weak terms in these coordinates. For bounded
changes smaller than one their normalized costs obey the same
estimates, by the derivative bounds on these terms.
Proposition~\ref{prop:contactuniform} and the negative hard
curvature give
\begin{align}
 -C I\preceq G_{SS}\preceq-c I,\qquad
 \|G_{SW}\|&\le C(\gamma+1/t),\qquad
 \|G_{WW}\|\le C(\gamma^2+1/t).
                 \label{eq:cal-hess}
\end{align}
For the first inequality use the six independent root evaluations
of a symmetric matrix. For the mixed estimates use polarization
in the normalized variables, and note that $W$ does not change
the hard offsets. The determinant contributes $O(1/t)$.
These are bounds on the Lipschitz gradients, equivalently on
the almost-everywhere Hessians with the inequalities integrated
on segments. In particular all assertions pass from finite
volumes by the uniform bounds. For simultaneous changes of
$W=\Theta$ the cap offsets are unchanged. The derivative with
respect to $S$ then changes by at most $C(\gamma+1/t)|\Delta\Theta|$,
by the same mixed estimates on the weak terms. Equivalently
interpolate the weak functions at their two prescribed arguments,
using their summed $C^2$ bounds. One can subdivide any longer
segment into increments smaller than one.

Cubic symmetry and homogeneity of the face law give
$D f_{\rm root}(I)[T]=\operatorname{tr}T$ for symmetric $T$,
as in Proposition~\ref{prop:sk-tilt}. By the derivative bound and
\eqref{eq:cal-nearroot}, the corresponding derivative of $f$ at
$I$ differs by at most $C\sqrt{\varepsilon_f}$ by a difference
quotient. The symmetric part of $\operatorname{cof}(I+(I+\Theta)/t)$
differs from $I$ by $O(1/t+H^2/t^2)$, by the polynomial expansion
of the cofactor. Combining with \eqref{eq:cal-p} and
\eqref{eq:cal-hess}, the predictor is unique and interior, and
\begin{align}
 \sup|S_*-I|&\le C\big(\sqrt{\varepsilon_f}+
                   (\log t)/t+H^2/t^2\big),\qquad
 \operatorname{Lip} S_*\le C(\gamma+1/t).
                     \label{eq:cal-predict}
\end{align}
For the Lipschitz inequality subtract the two stationarity
equations and use the strong concavity in $S$.
For $|\Theta|>H$ extend by projection on the ball.
Both estimates meet the requirements of the gauge construction.
In particular set
$\alpha=C(\sup|S_*-I|+\sqrt\gamma+1/t)=o(\delta)$.
Both the diameter and Lipschitz constant of $S_*$ are at most
$\alpha$, increasing $C$ if necessary.
If the chosen pressure is changed by a small amount the estimate
remains valid, with the change divided by $t$ added in the first
bound.

Put $\Delta(\Theta)=-G(S_*(\Theta),\Theta;\Theta)$ and
$B(\Theta)=D_W G(S_*(\Theta),\Theta;\Theta)$, where
the derivative keeps the auxiliary gauge fixed. Then
\begin{equation}\label{eq:cal-angle}
 \|B\|_\infty\le C(H/t+\gamma),\qquad
 B(\Theta):Z\le \tfrac14\Delta(\Theta)+
                  C(\gamma^2+1/t)|Z|^2\quad (|Z|\le1/4).
\end{equation}
For the first bound use the small nonnormal forces, including
cap derivatives, and the skew derivative of the determinant.
For the second evaluate \eqref{eq:cal-G} at $W=\Theta+4Z$
and apply the lower Taylor bound. For $|\Theta|=H$ we also have
\begin{equation}\label{eq:cal-radial}
          B(\Theta):\Theta\le-c H^2/t .
\end{equation}
Indeed the derivative of the negative determinant term in the
radial direction is at most $-c H^2/t$ by the skew determinant
identity, whereas the other terms cost $O(\gamma H)=o(H^2/t)$.
These bounds use no differentiability of the map selecting a
maximizing skew.

\subsection{When the reference choices are made}
\label{subsec:cal-timing}

We give the order of the choices for a physical comparison.
In particular no centered mean in the upper bound is used
to prescribe a term of the integration.

\paragraph{Choosing the affine lists.}
Let $p_i(S,W)$ be the registered pressure per physical volume
with the true axial tests and physical factors from levels
strictly below $i$, including the activity changes. Write
$p_i^{\max}$ for its supremum. At physical time $j$ these data
are known for $i\le j$. The fixed graph calculation for this
finite input is independent of $p_j^{\max}$ and $S_*$. Its tests
already cover a full neighborhood of the affine parameters.
A later physical singleton cannot change an earlier homogeneous
rule before activation, since on the defining clear patch it must
be absent. The effect of marks blocking such a patch is handled
in Section~\ref{sec:unblock}.

Take $p=p_j^{\max}$ and use the regular functions $h,f$ through
any fixed auxiliary time $l\ge h(j)$, where time $l$ means
completion of the levels strictly below $l$. Use this same
time in the predictor and the upper comparison. For $i\le j$
let $s_i$ denote the size of its physical test annulus, and put
$a_i^2=\xi m_i^p/s_i^3$. Let $v(S,\Theta)=2\det(I+(S+\Theta)/t)$.
Uniformly on the high-skew search region,
\[
 \left|\frac{h+f(S,\Theta;\Theta)}{v(S,\Theta)}-p_i(S,\Theta)\right|
 \le C e^{-c m_i^p}+C e^{-c m_l^a}=o(a_i^2).
\]
The first term bounds the physical factors and activity changes
added from $i$ to $j$ by their summed suprema in the registered
integral. It also bounds $|p_i^{\max}-p_j^{\max}|$. The second
is the tail in Corollary~\ref{cor:reg}. Uniformity follows from
$m_l^a\ge\zeta m_i^p$ and \eqref{eq:clockpowers}, with $\xi>0$
fixed.
In particular the maxima exist by the high-skew localization
and continuity there of the uniform limit of the regular
pressures. On this region
\begin{equation}\label{eq:cal-selector}
 \Delta(\Theta)+c|S-S_*(\Theta)|^2
 \ \le\ -G(S,\Theta;\Theta)
 \ =\ v(S,\Theta)(p_i^{\max}-p_i(S,\Theta))+o(a_i^2).
\end{equation}
The first inequality follows from strong concavity in $S$.
Conversely, $\Delta(\Theta)\le a_i^2$ already implies that
$(S_*(\Theta),\Theta)$ is in the search region, by the large
skew and low transverse bounds and the one-sided registered
bound. Indeed the deficit outside that region is bounded below
by $c m^2/t$, while $a_i^2=o(m^2/t)$ uniformly. Take as the
window at level $i$ all pairs in the region with
$p_i^{\max}-p_i(S,\Theta)\le C a_i^2$, with $C$ large enough
for \eqref{eq:cal-selector}. This compact set contains the pairs
just identified for every later comparison. Use a finite $a_i/10$
net of it in the space of full matrices, taking representatives
in the window. Its log cardinality is $O(\log(2+t s_i))$ by
packing in nine dimensions. For each representative $(S_0,\theta_0)$,
$|S_0-S_*(\theta_0)|\le C'a_i$ at every such later comparison.
This yields the stated symmetric calibration costs and the
skew covering property, without selecting a unique maximizing
angle. Only the original pressure at level $i$ enters the list
used by its actual physical test.

\paragraph{Choosing the translation before the global run.}
In a single insertion upper bound, first sum over the winning
candidate $(S_0,\theta_0)$ in the current success test by the
union bound, using its actual local auxiliary randomness.
Fix the physical graph, physical tag data and compulsory
geometric pins, and fix the choices between the floor and
the numerical failure at earlier rejected classes. The current
exterior trace is given. Put $A=I+(S_0+\theta_0)/t$ and use
the developed labels on the successful band. Choose one
retained trace vertex $v_0$ there or in its full outer collar.
Before running a global auxiliary calculation sum also over
the possible bins for the translation $b$ in thermal units,
of mesh $r^{-1}$ at exchange scale $r$. A deterministic
list sufficient for this sum is
\[
       |b-t(X_{v_0}-A v_0)|\le C t\delta h_j^p+C.
\]
Indeed every possible local auxiliary output keeps the
given labels and the port tolerance in the complete annulus.
Extend the local updates by the identity outside their
buffer, or keep the original sites there. Each observed
site can be joined to the retained vertex by a path of
$O(h_j^p)$ root steps through this annulus. Along each step
the deviation from the affine increment is at most
$Ct\delta$ in thermal units. The bound follows by averaging.
In particular the log count is $O(\log(2+t r))$.
A bin specifies a restriction on the \emph{observed output}
of the local calculation. We use no restriction on intermediate
positions generating that bin.

For each bin separately choose the reference realization
$Y^*$ of Section~\ref{subsec:sk-freeze}, prescribing the
affine continuation $A v+b/t$. Its existence only requires
a realization of the physical data with the prescribed
trace. The displayed bin bound gives a physical discrepancy
$O(\delta h_j^p)$ on the complete annulus, so the interpolation
to the artificial exterior costs $O(\delta)$ in its derivative.
The fixed geometric ratios are included in this constant.
Use a torus of a large fixed multiple of the frame size.
The graph up to and across the exchange, including all
earlier tests, is the same labelled graph there as before
the comparison. Outside, put in the regular continuation.
No values at the future auxiliary pins have been specified.

Compute $Z$ on this realization and apply the median rule of
Section~\ref{sec:phys-test} to each earlier numerical failure.
On compatible bands force the chosen gauge throughout
the local dependence region. On incompatible bands omit
the numerical requirement. For the current success prescribe
$\theta_0$ throughout its determining band, across the exchange
and beyond, with no change on the disjoint earlier test regions.
The prescriptions can be copied to the original graph by the
common labels, using $\theta_0$ on its remaining outer collar.
In an absolute free-volume estimate use the same construction
without a winning candidate, a translation bin or an exchange
region.

\paragraph{Using the choices after integration.}
For the chosen bin, the retained local success probability
with the bin restriction and the chosen local failure
probabilities are dominated by the corresponding global
observations with the likelihood allowance in
Section~\ref{sec:phys-test}. The comparison
works separately in every bin since the current local random
law is unchanged by choices outside its buffer. The assignment
of earlier failure candidates may depend on the bin. The
inequality dropping the other failure factors holds pointwise
on the original physical input. On the success band the
translation-bin test is a condition on the regular terminal
coordinates, protected together with the other sample tests.
This is a remote condition in Section~\ref{sec:unblock} because
earlier surviving replacement footprints cannot meet the
prescribed clear band, and no later physical marks are in this
input. Thus one may now perform the upper comparison, remove
temporary walls, and then condition on terminal marks, the
additional pins and witness data. None of these operations
changes $Z$, the geometric pins or the assignment of gauges.

Use the same bin to translate the artificial exterior.
Subtracting $b$ in thermal coordinates from all positions,
pins and reference positions leaves the sampled gauge unchanged.
The exchange of Proposition~\ref{prop:exchange} preserves the
old interior marginal. Beyond the outermost exchange cut it
gives the homogeneous regular marginal restricted to an event
of probability $1-O(r^{-P})$. In the remote Gaussian convention
the original mean is zero. Each site has bounded second moment
by \eqref{eq:matchsob} after subtraction of the remote average
and addition of the independent Gaussian. Thus every exterior
site mean is $O(r^{-P/2})$ by Cauchy--Schwarz. Choose $P>20$.

Take a complete annulus containing the entire band where
$\theta_0$ is imposed and a solid block of side $cr$ beyond
the outermost cut. Continue $\theta_0$ through the remaining
regular exterior to the period boundary. Equation
\eqref{eq:sk-gaugeexchange} applies with $T_0=O(r^{1-P})$
on the block. Beyond the annulus the simplex rotations differ
from $\theta_0$ by $O(r^{-10})$ throughout. The symmetric
cost $r^3|S_0-S_*(\theta_0)|^2$ is at most $C\xi m_j^p$ by
\eqref{eq:cal-selector}. Thus \eqref{eq:sk-frozenclip} applies
to every exchange trial with the same $Z$. This argument does
not impose an affine trace on the original input.

\subsection{A pressure estimate with actual cap marks}
\label{subsec:cal-absolute}

We formulate the estimate for an individual term of the exact
integration, after its history factors with explicit small upper
bounds have been set aside. Let $D$ count missing stars. Pin
a fixed collar of $O(D)$ vertices before constructing the gauge. In a free box add its boundary exceptions, allowing
the usual boundary costs. In a framed comparison use a common
large affine torus with the defective region inside the frame,
and the translation convention of the exchange. Take the physical
angular gauge $Z_i$ fixed in
Section~\ref{subsec:sk-freeze}. We allow replacement by constants
on the following disjoint regions.
\begin{enumerate}
\item On earlier physical tests with the median condition of
\eqref{eq:sk-many} use the chosen $\Omega_U$, counting
$\sum |U|a_U^2$ in a budget $\Xi$.
\item On the complete exchange annulus and throughout the
homogeneous exterior use $\theta_0$, with $|\theta_0|\le Cm$.
Require the regular block, exterior mean and remote collar
of Section~\ref{subsec:cal-timing}, and count
$r^3|S_0-S_*(\theta_0)|^2$ in $\Xi$.
\end{enumerate}
Allow an empty list. Denote the resulting angles by $\widehat Z_i$
and set
\[
 \Theta_i=P_H\widehat Z_i,\qquad S_i=S_*(\Theta_i),\qquad
 M_i=S_i+\Theta_i,\qquad \widehat M_i=S_i+\widehat Z_i.
\]
On fixed neighborhoods of geometric exceptions where the chart
is incomplete one may set all these parameters to fixed bounded
values, adding a fixed number of layers to the exceptions.
We write $\Delta_i=\Delta(\Theta_i)$ and
$\mathcal D=\sum_i\Delta_i$.
A regular reference on an edge $e=ij$ uses the averages of the
two $S$ and the two $\Theta$ parameters. A mark on a root
bond is the second term of \eqref{eq:splitbase}. Let $J$ be the
set of these marked edges. Freeze both endpoints of each edge
in $J$, counting each new pin only once. In particular all edges incident
to still free sites have the regular caps. At a marked bond
outside the compulsory pin collar we have
\begin{equation}\label{eq:cal-mark}
 \left|U_e-((\Theta_i+\Theta_j)/2)b_e\right|\ge c L,
 \qquad U_e=t(Y_j-Y_i-b_e)
\end{equation}
for the actual positions and also for their mean $Y$, since the
endpoints are pinned. Any additional constant thinning is charged separately.

Let $\nu$ be a trial density at these pins, of finite entropy
and expected energy, subject to the root tests, the caps on
regular edges and the port bound on marks. Let $E$ be the
sum of $\psi(S_K-S_*(\theta_K))$ at its mean. In particular it
may be a trial produced by the exchange, with extra conditioning
on records inside the common interior. Treat terms on pins alone as constants.
Write $\mathcal J(\nu)=nh+\mathsf h(\nu)-\mathbb E_\nu K$
for the variational log weight before charging the saved history
factors, where $K$ includes all regular terms and the hard face
constraints. Include the remote Gaussian in the framed
comparison. One may drop nonnegative penalties in an upper
bound. In particular omit all weak rules touching compulsory
pins at a cost at most $C\epsilon D$ by the incidence bound,
using the same convention on the centered reference. This
removes any weak shift on an edge with both endpoints in the
compulsory collar. Include all thermal Jacobians in $h$, so
pin integrations use thermal Lebesgue measure.

For the error in Proposition~\ref{prop:pp} use
$W_{\rm loc}=\sum_s s^{\nu_0}N_s$ at a small fixed $\nu_0>0$.
Here $N_s$ counts covering cubes for geometric exceptions
and their compulsory pins only, including the top cube.
These are measured in $Y^*$, where the geometric pins have
their prescribed positions. The fixed collar has bounded graph
width and hence bounded physical width. We will remove the
additional pins before applying the proposition.

Apply Proposition~\ref{prop:pp} first to $R=P_H Z$ before the
disjoint substitutions, with the remote collar convention there.
In \eqref{eq:ppparam} take $C_i,q_i$ given by $S_*(R_i)$
and take the weak parameters to be the explicit skew $R_i$
and physical matrix $S_*(R_i)+R_i$. As $S_*$ has small diameter and Lipschitz constant, these data
satisfy \eqref{eq:ppparam} with the stated $\alpha=o(\delta)$,
increasing its fixed factor as needed. The full skew in the
weak terms is measured with the clipped distance there. Thus the
errors in \eqref{eq:pppressure} and \eqref{eq:ppstress}
are at most
\[
             C W_{\rm loc} + C\alpha M_0
                   =C W_{\rm loc}+o(t\delta^2)D ,
\]
where $M_0=Ct\delta D$. The constants on $W_{\rm loc}$ may
depend on $\nu_0$. This uses the $11/10$ oscillation estimates
of Propositions~\ref{prop:sk-gauge} and
\ref{prop:sk-gaugeinterior}. The normalized changes from the
disjoint substitutions cost $o(1)(1+E+\Xi)$ by
\eqref{eq:sk-many}, \eqref{eq:sk-gaugeexchange}, and the last
statement of Proposition~\ref{prop:pp}. Thus we use
$\mathcal B=C(1+W_{\rm loc}+D+|J|)$ plus any separately
specified top or boundary error, with a constant independent of
$L$. No portion of a positive multiple of $E$ is included in
$\mathcal B$.

\paragraph{Removing the additional pins.}
We detail the argument since a per-scale cost for an isolated
additional pin could exceed the entire gain of its mark.
Work at fixed values of all pins. Leave the compulsory geometric
pins in place. In the trial law give each additional pin an
independent thermal displacement uniform on $[-1/2,1/2]^3$.
Use thermal coordinates for all Lebesgue measures. This increases
the dimension by three per pin and leaves the entropy unchanged.
It also leaves all means unchanged. At the exchange use the
remote Gaussian energy, whose support misses every additional
pin. With geometric pins simply drop this nonnegative energy.
Otherwise keep the Gaussian on the full unpinned torus.
Subtracting the means in the variational identity separates
an extra cost
\[
                     r|\overline v_{\rm far}|^2/2
\]
where $\overline v_{\rm far}$ is the average of the mean
thermal displacements from the affine positions on the remote
set. The centered integral splits off its Gaussian factor as
in Section~\ref{sec:pp}, with log cost $O(\log(2+r))$ independent
of all supports, so all slope and tangent arguments apply on the
translation quotient unchanged.

On every row incident to an additional pin increase the hard
support by four at the target only. On the same rows use cap
width $5L$ in place of $L$ in both the centered reference and
the target. For unmarked rows the argument of each enlarged cap
has size at most $L+1$, and its energy is zero. For a marked
row put the \emph{target} centered cap offset equal to the
regular \emph{reference} offset. Both endpoints were frozen,
so the centered increment is just a difference of two added
vectors, or of one such vector and zero. The reference offset
is bounded, so again the cap energy is zero. The increased
target hard supports suffice since $|b|_1=2$. A positive
constant factor already saved from the mark is kept separately.
Every weak term is used in its chosen global extension.
The change in weak energy costs $O(|J|)$ by the summed site
derivative bound. Weak terms already dropped on the marked
neighborhoods may be put back for this calculation at the same
cost by the summed suprema. In particular no missing terms at
these pins need be counted in the comparison of centered charts.

Write $F_+$ and $F$ for the centered reference log integrals
with and without the widened caps. We can also make the
translations of Lemma~\ref{lem:wit-entropy} on a separated list
$I$ of short margins of widths $w_i$, away from the marked
edges and the Gaussian anchor. In the normalized physical
derivatives we have
\[
   |F_+-F|+\|DF_+-DF\|_2^2\le C e^{-cL}(|I|+|J|).
\]
Indeed integrate \eqref{eq:contactweakcaps} in the log widths,
then test the difference with a small fixed multiple of its
gradient, using the uniform Hessian bound. The hard slopes
are bounded and the normalized cap and weak slopes are
$O(\gamma)$, so the segment stays in the regular box.

Both operations preserve the means. Denote by $\mathcal H$
the relative entropy of the resulting centered trial with
respect to the optimizing law at its target parameters.
It may be dropped. When $I\ne\varnothing$ add
$C|I|-\sum_{i\in I}\log(1/w_i)$ to the upper bound below.

\begin{proposition}\label{prop:cal-pressure}
With the centered chart estimates and the above conventions,
\begin{align}
 \mathcal J(\nu)-p|\Omega|
 &\le -\mathcal H-c\left(E+\mathcal D+
           t\delta^2 D+p V_\varnothing+
             t^{-1}\sum_{e\in E_f}|Q_e|^2\right)
          +\mathcal B+o(1)\Xi ,
                 \label{eq:cal-pressure}
\end{align}
where $E_f$ denotes edges incident to a vertex outside the
compulsory pin collar, irrespective of the later pins, and
$Q_e=U_e-M_e b_e$ as in \eqref{eq:sk-localvolume}.
One can retain simultaneously on the right
\[
                  -c\sum_{e\in E_f}\psi(b_e\cdot Q_e)
\]
after a fixed reduction of $c$. In particular, for fixed geometric
pins the additional pin coordinates can be integrated at cost
$O(1)$ per pin by the projection estimate in
Lemma~\ref{lem:ha-pins}. Each reference offset is independent
of the additional pin values. Indeed for differences of two
mean arrays with the same geometric pins, interpolate on the
physical realization $Y^*$ and extend by zero across the
complement. The full-space or periodic Korn inequality,
the local cell calculation \eqref{eq:contactkorn} and
absorption of the $O(\delta)$ distortion bound the $L^2$ norm
of the gradient by $C\|Bv\|_2$. Sobolev in dimension three and
unit-simplex norm equivalence bound each value by this quantity,
after subtraction of the space average in the periodic case.
With a geometric pin, the fixed collar or the zero extension
contains a fixed-volume zero set, so the average is bounded
as well. With no geometric pins, the zero-mean estimate applies
to the difference from one vertex or from the remote average.
When the latter is Gaussian, append its three coordinates to
the vector of normal strains in Lemma~\ref{lem:ha-pins}. Each
row gains a coefficient of norm at most one. Their Huber cost
is covered by the retained quadratic cost.

An independent bound on any exceptional terms suppressed in
passing to the regular law has to be added. In particular the
estimate does not assume that the physical singleton or history
factors are smooth.

One may extract an additional negative term
\begin{equation}\label{eq:cal-markcost}
              -c L |J|-c L^3 n_L
\end{equation}
by reducing $c$ and allowing $C(1+\Xi)$ in the error.
Here $n_L$ counts a prescribed disjoint family of complete
material balls of radius $L$ centered at marked edges, in each
of which the assigned $\Theta$ varies by at most one. Omit
the compulsory pin collar and a fixed buffer in counting these
balls. Marks at the compulsory collar alone may instead be
charged by $O(D)$ choices with no gain.
\end{proposition}

\begin{proof}
Put $E'=1+E+\Xi$, $q_e=b_e\cdot Q_e$. The notation
$\sum_{i,b}$ below uses both orientations at an anchor $i$,
and only complete neighborhoods a bounded distance inside the
chart. We first list estimates for the shifts.
For $1\le h_1\le C\delta t$ we have
\begin{align}
 \sum_{i,b}\min(h_1^2,|U_b(i)-\widehat M_i b|^2)&\le C h_1 E',
             \label{eq:cal-clip}\\
 \sum_{i,b}\psi(U_b(i)-\widehat M_i b)
                           &\le C\log(2+t) E',
             \label{eq:cal-huber}\\
 E&\le C\sum_{e\in E_f}\psi(q_e)
          +C\sum_{e\text{ deep pinned}}\psi(q_e)+o(1)E'+O(D),
             \label{eq:cal-e}
\end{align}
where the last display may include a fixed additional interface
buffer of the deep pinned edges. For the first two use
\eqref{eq:sk-frozenclip}, \eqref{eq:sk-frozenhuber} on the
original gauge and \eqref{eq:sk-many} on the changed bands.
On the exchange region use \eqref{eq:sk-gaugeexchange}
with the specified anchor block. Indeed the difference between
the frozen gauge and the imposed $\theta_0$ there is controlled
by comparing both with the same trial rotations. These bounds
give
\[
 \sum_K\sum_{i\in K}\chi_{h_1}(\theta_K-\widehat Z_i)
       \le C h_1 E'
\]
on the complete interior, using bounded incidence. A root
increment is $(S_K+\theta_K)b$ on an incident simplex. Hence
$\chi_{h_1}\le h_1\psi$ on the symmetric residual and the
bounded Lipschitz estimate for $S_*$ give \eqref{eq:cal-clip}.
Integration in $h_1$ gives \eqref{eq:cal-huber}.
For \eqref{eq:cal-e} apply \eqref{eq:sk-gaugebonds} at
$z_i=\widehat Z_i$, using $S_*(\widehat Z_i)=S_*(\Theta_i)$.
The $O(D)$ boundary incidences without the full buffer
contribute at most $C\alpha^2 D$ in this last estimate.
We include that term whenever needed in $\mathcal B$.
Only the construction of $Y^*$ uses the shifted predictor of
Section~\ref{subsec:sk-freeze}. The actual energy here uses
the unshifted predictor.

The corresponding sums of clipped squared neighboring differences
of $\Theta_i$ are bounded by $C h_1(M_0+E')$ by
\eqref{eq:sk-gaugeclip2}, the same substitution estimates,
and the triangle inequality. In particular
\begin{equation}\label{eq:cal-neighbor}
 \sum_{i\sim j}\psi(\Theta_i-\Theta_j)
          \le C\log(2+t)(M_0+E'),\qquad
 \sum_{i\sim j}|M_i-M_j|^2\le C H(M_0+E').
\end{equation}
These estimates also hold at any fixed bounded local range.
On the incomplete chart boundary a change of fixed parameters
need not be included in these sums. If counted on $O(D)$
boundary pairs, its squared cost is at most $C H^2D$
and its linear cost $CHD$, within the same bounds.
The number $N_H$ of sites with $|\Theta_i|=H$ satisfies
\[
                    N_H\le Ct\mathcal D/H^2
\]
by \eqref{eq:cal-large}.

\paragraph{From the centered tangent to the anchored homogeneous stress.}
After freeing the additional pins shift the trial law by its mean.
The variational identity gives the centered integral at the
shifted supports minus $\mathcal H$. Use the uniform global
tangent estimate at the regular gauge. The changed hard supports
are positive, by full-dimensionality on untouched rows and the
added clearance on the others. A hard support changes by
$q_e+4\mathbf 1_{e\text{ touched}}$, where a touched row is
one receiving a noise translation as above. The extra constant
costs $O(1)$ per touched row in the linear part, and
$\psi(q_e+4)\ge c\psi(q_e)-C$ in the loss. The change in a cap
center on an unmarked row is its component of $Q_e$, bounded
by $CL$ by the original feasibility. On a marked row it is zero. Consequently
\begin{equation}\label{eq:cal-capchange}
 \sum_{\text{regular cap rows}} |Q_{e,k}|^2
         \le C L E'+C L^2 N_H .
\end{equation}
Indeed average the two endpoint estimates in \eqref{eq:cal-clip}
at a fixed multiple of $L$, allowing the two clipped angles
to differ from their untruncated versions only at the $N_H$ sites.
Weak shift changes of size at most one have squared sum
$C(E'+N_H)$. On changes larger than one the sum of absolute values
is at most $C\log(2+t)E'+Ct\delta N_H$. To see this,
the average of the endpoint deviations in \eqref{eq:cal-huber}
controls the Huber cost before the $N_H$ corrections.
First set the larger weak shifts to zero in the tangent
inequality. Restore them in the target centered log integral
and in its linear approximation using the uniform bound on the
weak derivatives. This compares the values of two log integrals
after the entropy identity has been applied, leaving
$\mathcal H$ at the original target. The total cap and weak
errors are $o(1)(E'+\mathcal D)$ since fixed powers of $\log t$
preserve $o_{\log}(1)$ and
$t\delta N_H\le C(\log t)^2\mathcal D/\delta$.

Replace the regular slopes by their homogeneous endpoint averages.
On $(c'_e-A)_+$ the gain
$(\lambda_e-\lambda_0/2)(c'_e-A)_+$ in \eqref{eq:uniformrestore}
pays for the entire discrepancy, since both hard slopes are at
least $\lambda_0$. Here $\lambda_e$ denotes the actual reference
slope and $A$ is the fixed cutoff there. The remaining hard
changes have squared sum at most
$C_A(\sum_{e\in E_f}\psi(q_e)+|I|+|J|)$. Young's inequality
uses a small fixed fraction of the Huber loss and a fixed
multiple of the squared stress error. For cap and weak slopes
use the normalized variables and \eqref{eq:cal-capchange}, with
the large weak changes treated as above. The cost is at most
$\mathcal B+C|I|+o(1)(E'+\mathcal D+t\delta^2D)$, increasing
the constant in $\mathcal B$ if needed.

On marked edges insert the omitted cap linear terms to recover
the full homogeneous derivative. Their coefficients have supremum
$o_{\log}(1)$. The sum of $|Q_e|$ over the marked edges is
bounded by
$C(|J|+\log(2+t)E'+t\delta N_H)$ by the Huber estimate,
so the change costs $O(|J|)+o(1)(E'+\mathcal D)$.
The homogeneous values $f$ at geometric pins cost $O(D)$
by \eqref{eq:cal-nearroot}. All linear pairings still range
over $E_f$ only. In particular none of the additional pins
creates a new boundary.

Let $\sigma_b(\Theta_i)$ denote the homogeneous first derivative
on the bond of orientation $b$ with respect to its physical thermal
increment, evaluated at $M_i$ with gauge $\Theta_i$ held fixed.
The scalar cap and weak derivatives are included in it.
Use $\sigma_{-b}=-\sigma_b$ and $U_b(i)=t(Y_{i+b}-Y_i-b)$.
For $e=(i,j)$ of orientation $b$, write $\sigma_i=\sigma_b(\Theta_i)$.
Replacing
\[
 \tfrac12(\sigma_i+\sigma_j)\cdot Q_e
 \quad\text{by}\quad
 \tfrac12\big[\sigma_i\cdot(U_e-M_i b)+
              \sigma_j\cdot(U_e-M_j b)\big]
\]
costs $\tfrac14|(\sigma_i-\sigma_j)\cdot(M_i-M_j)b|$.
The hard force is parallel to $b$, so sees only $S_i-S_j$.
By \eqref{eq:ppshape} on homogeneous tori its difference
is bounded by $C\alpha\min(1,|\Theta_i-\Theta_j|)$. This part
costs $C\alpha^2\psi_0(\Theta_i-\Theta_j)$ per edge.
The cap and weak forces have supremum and Lipschitz norm
$O(\gamma)$ by the normalized mixed shape bound. They cost
$C\gamma\psi(\Theta_i-\Theta_j)$ per edge. The identical conversion
in the volume term costs $C|M_i-M_j|^2/t$. All three sums are
$o(1)(E'+t\delta^2 D)$ by \eqref{eq:cal-neighbor} and its
clipped estimate at one. Here $\alpha^2=o(\delta)$,
$\gamma\log(2+t)=o(\delta)$ and $H/t=o(\delta)$.

\paragraph{The remaining stress.}
Combine with \eqref{eq:sk-localvolume} multiplied by $p/t$.
The site terms sum to $-\mathcal D$. The pin error
$C(1+H\delta)D$ and the variation error $C\mathcal V/t$
are $o(t\delta^2)D+o(1)E'$ by \eqref{eq:cal-neighbor}.
Since $q_e^2/t\le C\delta\psi(q_e)$, \eqref{eq:cal-e}
provides the loss in $E$ while leaving a fixed fraction of the
hard Huber loss. This gives all the negative terms in
\eqref{eq:cal-pressure} except that we still have to bound
\[
 \tfrac12\sum_{i,b} r_b(\Theta_i)\cdot[U_b(i)-M_i b],
\]
summed over both orientations of $E_f$, with
\[
 r_b(\Theta)=\sigma_b(\Theta)
       -\frac{p}{2t}(\operatorname{cof}(I+M/t))b,\qquad
 M=S_*(\Theta)+\Theta .
\]
Summing $r_b b^{\mathsf T}$ over the six positive roots gives
$B(\Theta)$, a skew matrix, by the stationary equation in $S$
and the definition of the physical angular derivative.
The coefficients $r_b^0=r_b-Bb/4$ have zero affine moment and
\begin{equation}\label{eq:cal-null}
 \sup|r_b^0|+\operatorname{Lip}(r_b^0)
                   \le C(\gamma+t^{-1}+H^2/t^2)=:\alpha_1 .
\end{equation}
Indeed put $D_\Theta=(p/2t)\operatorname{cof}(I+M/t)$ and
write $\sigma_b=\lambda_b b+g_b$ with $g_b$ the cap and weak
forces. Set $C_g=\sum_{V_+}g_b b^{\mathsf T}$. Since
$\sum_{V_+}bb^{\mathsf T}=4I$,
\[
 \sum_{V_+}\lambda_b bb^{\mathsf T}=4\operatorname{sym}D_\Theta-
       \operatorname{sym}C_g,\qquad
 r_b^0=(\lambda_b I-\operatorname{sym}D_\Theta)b+
                   g_b-\tfrac14(\operatorname{skew}C_g)b .
\]
The $g_b$ have supremum and Lipschitz norm $O(\gamma)$.
Also $\operatorname{sym}D_\Theta-(p/2t)I$ has supremum
$O(t^{-1}+H^2/t^2)$ and Lipschitz constant $O(1/t)$.
The six matrices $bb^{\mathsf T}$ form a basis, so the first
identity bounds $\lambda_b-p/(2t)$ in the same norms with
an additional $O(\gamma)$ error. The second proves the claim.

For completeness write $a_i$ for the three primitive roots.
For $d=a_j-a_i$ the other contributions of $r^0_d$ by zero affine
moment are $+r^0_d$ on $a_i$ and $-r^0_d$ on $a_j$.
Using both signs and the elementary triangle identities gives
the anchored contribution
\[
 \tfrac12\sum_x r^0_d(\Theta_x)\cdot
             (1-T_d)(1-T_{-a_j})U_{a_i}(x)
\]
with $T$ the local material translation. Indeed
$U_d(x)=U_{a_j}(x)-U_{a_i}(x+d)$ and
$U_d(x-d)=U_{a_j}(x-a_j)-U_{a_i}(x-a_j)$.
Sum the first difference by parts. All lost terms at a boundary
of a complete region cost $C\alpha_1 t\delta D=o(t\delta^2)D$.
The second factor is bounded by a constant times the sum of
$|S_K-S_*(\theta_K)|$ on a fixed local patch, by the adjacent
rank-one estimate in the gauge construction. For values above
one use the small supremum in \eqref{eq:cal-null}. For values
below one use Young with a small fixed fraction of $E$ and
$C\alpha_1^2$ times the clipped squared angular variation.
This costs $o(t\delta^2)D+o(1)E'$ in addition to that fraction.

For $B b/4$, restore complete twelve-edge stars at anchors,
at cost $C(H/t+\gamma)t\delta D=o(t\delta^2)D$.
The contribution at a site is
\[
 B(\Theta_i):(\widehat Z_i-\Theta_i+R_i),\qquad
 R_i=\tfrac18\operatorname{skew}\sum_b
             (U_b(i)-\widehat M_i b)b^{\mathsf T}.
\]
The first difference is a nonnegative radial multiple of
$\Theta_i$ at $|\Theta_i|=H$ and zero elsewhere. Its contribution
is nonpositive by \eqref{eq:cal-radial}. By \eqref{eq:cal-huber}
we have $\sum_i\psi(R_i)\le C\log(2+t)E'$.
For $|R_i|\le1/4$ use \eqref{eq:cal-angle}, retaining three
quarters of $-\mathcal D$. For the other sites use
$|R_i|\le4\psi(R_i)$ and
$(H/t+\gamma)\log(2+t)=o(1)$. This proves
\eqref{eq:cal-pressure}, since fixed fractions of the hard Huber terms remain for $E$ and
for pin integration.

\paragraph{The price of the marks.}
At a marked bond away from the compulsory pins with neither
endpoint at the clipping radius, the average of the two anchored
errors in \eqref{eq:cal-clip} has norm at least $c'L$ by
\eqref{eq:cal-mark}. This pays $L$ per marked edge by taking
$h_1=L$ there. The $O(N_H)$ remaining marks cost at most
$CL N_H=o(1)\mathcal D$ in these units.

Consider now a counted ball of radius $L$. If some gauge in it
has size at least $H/2$, then every gauge there has size
at least $H/3$ by the variation assumption, and
\eqref{eq:cal-large} more than pays the stated rate. Otherwise
none is clipped. Work about the reference $I+\Theta_x$ in
thermal displacement units for a central vertex $x$. The
normal increments about this reference are bounded below by
$-2$ since the actual root slacks are nonnegative.
Take a concentric subcube of radius $s=c_*L$ with $c_*$ a
small numerical constant. If the cell energy there exceeds
$s^3$, it pays for this ball. Otherwise the average norm of the
symmetric gradient of the displacement from the reference
is bounded by a numerical constant, since $S_*$ is bounded.
Use the local rigid-motion estimate and three-ray propagation
in Lemma~\ref{lem:sk-cubic}. The central increment relative
to $I+\Theta_x$ has size at least $cL$ by \eqref{eq:cal-mark}
and the variation bound, forcing
the fitted skew $R$ in these relative coordinates to satisfy
$|R|\ge c'L$. Otherwise a residual of size $c''L$ propagates
to a positive fraction of the cube, contradicting its $O(s)$
mean residual when $c_*$ is sufficiently small.

In this last alternative at least half of a fixed inner subcube
has actual skew of distance at least $c'''L$ from $\Theta_x$.
Indeed subtract the fitted rigid motion and multiply by a local
cutoff of slope $C/s$. The symmetric gradient now has $L^1$
norm $O(s^3)$ by the two average bounds, so the weak $(1,1)$
Korn estimate bounds the volume of residual gradients above
$c'L/2$ by $Cs^3/L$. The prescribed gauges differ from
$\Theta_x$ by at most one. Thus this alternative uses at least
$c L^2s^3$ in the sum of angular errors clipped at $L$.
Their total is bounded by $CL E'$ by the same argument as
\eqref{eq:cal-clip} on individual simplices. Summing over the
disjoint balls yields $L^3 n_L\le C(E'+\mathcal D)$.
Reserve small fixed fractions for the two mark estimates and
for the original negative terms. This proves
\eqref{eq:cal-markcost}.
\end{proof}

\subsection{Retained auxiliary tests on the varying gauge}
\label{subsec:cal-auxwitness}

Let $D$ run over the annuli at the retained auxiliary rejections,
including their fixed margins. Each annulus of size $s_D$ has a
complete patch with
$|\Theta_v-\Theta_{x(D)}|\le C s_D^{-6}$ for the selected
anchor $x(D)$. Use the candidate
\[
      A_D=S_*(\Theta_{x(D)})+\Theta_{x(D)}
\]
in thermal units. This is always inside the region covered by
the candidate masks, by \eqref{eq:cal-predict}. Choosing the
actual net point within $O(s_D^{-6})$ is harmless. We claim
that at any of the admissible trial means $y$, with
$J_D$ as in Section~\ref{sec:witness},
\begin{equation}\label{eq:cal-auxwitness}
 \sum_D J_D(y-A_D v)
      \le C(1+E+\Xi)+o(1)\mathcal D
                                +C\sum_D s_D^{-9}.
\end{equation}
The constant allows a fixed overlap. In particular this
estimate uses no regularity of the actual unaveraged positions
between the tests.

To prove it, the simplex version of \eqref{eq:cal-clip} at one
and the saturation bound after \eqref{eq:cal-neighbor} give
\[
 \sum_D\sum_{K\subset D}
       \psi_0(\theta_K-\Theta_{x(D)})
 \le C(1+E+\Xi)+C N_H+C\sum_D s_D^{-9}.
\]
Use the actual simplices of the complete patches and bounded
incidence. Here $N_H\le C t\mathcal D/H^2=o(1)\mathcal D$.
For the normal increments of the field $y-A_Dv$, the
symmetric reference mismatch on each simplex is bounded in
squared norm by $o(1)\psi_0(\theta_K-\Theta_{x(D)})$.
Thus the Huber sum on these increments is bounded by the same
right side plus $CE$, by the local cell calculation.
For the fitted skew use \eqref{eq:sk-annular} with $h=1$
on the whole material annulus.
It controls the sum of the clipped differences from the
affine-fit skew there by $C E_D$. Compare this fit with
$\Theta_{x(D)}$ by the clipped triangle inequality, and
use $|D|\asymp s_D^3$. This proves \eqref{eq:cal-auxwitness}.

It follows that a fixed fraction of the hard Huber and angular
gains pays for these test strains, allowing $C(1+\Xi)$ and
$o(1)$ per test in the error. Use a separate fixed fraction
for the observations on the earlier physical bands of
Section~\ref{sec:phys-test}. When recording short margins
from both lists use the simultaneous observation rule of
Section~\ref{sec:witness}. On a protected clear physical
band no earlier auxiliary trigger lies within reach of the
recorded rows, and from the observation time onward any
auxiliary class reaching the band is unavailable. Thus the
constants in this use do not depend on the stopping times.

\section{The physical insertion and the free boundary upper bound}
\label{sec:cmp-physical}

We now allow the number of particles and the graph of neighbors
to change. There are two estimates to prove at level $j$.
For the induction we compare a defective filling with a regular
one at fixed exterior positions. For the thermodynamic limit we
bound the whole partition function in a free box. We give the
proofs together. Only the first estimate needs the exchange of
interiors.

\paragraph{The physical test.}
At the start of level $j$ the list of physical factors is fixed
through level $j-1$. Use $p_j=p_j^{\max}$ and the finite list of
candidate matrices of Section~\ref{subsec:cal-timing}, with mesh
$a_j/10$. Stop the auxiliary calculation at time $h=h(j)$,
just as the last physical factors on this list become active.
For $j=0$ the input list of factors is empty.

At each candidate perform the local experiment of
Section~\ref{sec:phys-test} on the annulus of
Lemma~\ref{lem:cmp-aux}, with constant gauge equal to the
candidate skew. Use fresh independent coins for the physical
factors and the truncated list of auxiliary tags. Require the
sample bounds of Section~\ref{sec:witness} with threshold
$\epsilon_p m_j^p$ and no remaining obstruction on the test
annulus with a fixed proportional margin on both sides.
In particular fix a radius beyond all the outer exchange windows
with a clear collar on both sides still inside this margin.
This radius is independent of the outcomes. The annuli, partitions
and ordering of all relative addresses for the two signs are
images of each other under inversion. The matrices themselves
are unchanged by simultaneous inversion of labels and positions.

Use independent experiments for the different candidates.
In \eqref{eq:ge-floor} take $\chi_C$ to be the probability that
at least one succeeds. There is no auxiliary feasibility gate in
this physical step, and $G=1$. If the regular conditional law
has zero normalizer $Z_0$, set the actual acceptance probability
to zero. In the numerator of the following estimate we always
use the numerical probability in \eqref{eq:ge-floor}, even at
$Z_0=0$.

\begin{proposition}\label{prop:cmp-physical}
At each physical level $j$,
\[
                   Z_1^{\rm acc}\le e^{-.90d_p m_j^p}Z_0
\]
in the shortened single-slot comparison. For free boxes
$\Omega$ of bounded shape as in Proposition~\ref{prop:entropy},
the original gas satisfies
\begin{equation}\label{eq:cmp-free}
 \limsup_{|\Omega|\to\infty}
      |\Omega|^{-1}\log Z_\Omega^{\rm fr}
 \le p_j+C\left((R_j^p)^{-3+\nu}
          +e^{-c m_j^p}+e^{-c m_h^a}\right).
\end{equation}
Here $\nu$ is the small exponent of the centered comparison.
\end{proposition}

\begin{proof}
Assume the preceding physical insertion bounds. By
Section~\ref{sec:step}, the density at time $j$ has the same
total mass as the original law. In a free box integrate this
density over all configurations. In the insertion integrate
the old filling with a trigger and the shortened clear annulus,
including its acceptance probability. The input list is now
available for the entire auxiliary induction of
Lemma~\ref{lem:cmp-aux}.

\paragraph{Fixing the physical data.}
In the insertion sum over the choices for the successful candidate
and its average bin as in Section~\ref{subsec:cal-timing}. Specify
a physical graph with its tags, its lifts, and the pins in the
fixed collar of its deficiencies. All the domains still have
the thermal measure on the remaining particle coordinates.
Apply the multiplicities of Proposition~\ref{prop:entropy} when
summing these data. Impose all original geometric restrictions
on the pins. Use the current graph to determine the earlier
selected classes on each prefix. Split off the signs and the
floors and leave the numerical rejections in the integral.

Here is why earlier zero normalizers cause no correction. At each
earlier level the single-slot bound, evaluated with the numerical
acceptance weight, makes its integral zero on $\{Z_0=0\}$ at
fixed retained data. By Fubini, changing that weight to zero
there does not change the pass as a measure. The number of
possible attempts is finite in finite volume. Thus the formula
with numerical rejections gives a version of the output density.
We use this version throughout, before any relaxation of the hard
constraints. We need no assertion about the size of the exceptional
set for a law with relaxed constraints.

Bound the nonregular physical tags by their prices and bound
the exceptional terms by their suprema on this pattern. In
either comparison the resulting logarithmic contribution is
at most
\begin{equation}\label{eq:cmp-physprice}
       -.86 d_p\sum_{\rm tags} k m_i^p
                           +o(1)D .
\end{equation}

Indeed summing the bound $2e^{-.85 d_p m_i^p}$ over affected
roots costs at most $C(R_i^p)^3$ times this amount per deficiency
or per occurrence in an older code. Such a code contributes only
at levels after its birth. The wall of a free volume contributes
at most $C_j|\partial\Omega|$ for fixed $j$. We will allow this
error with a logarithm of the volume throughout. In an insertion,
the earlier rejection and exceptional factors affected by the
old contents are all in the core with its $O(R_{j-1}^p)$
neighborhood, by the shortened annulus. No estimate per site
of the outer collar is used there.

\paragraph{Returning to a fixed graph.}
Keep all regular physical factors, including those with arguments
on both sides of the physical cut. Choose the gauges and the
earlier failure candidates in the order of
Section~\ref{subsec:cal-timing}. The indicator for legality at
axial pairs with a free vertex can be bounded above by
\eqref{eq:axial-upper}. Keep the original port and lower contact
restrictions. The resulting fixed graph integral is an upper
bound. The split \eqref{eq:splitbase} and the thinning of all
remaining $1+U_i$ are identities for this integral. A factor
involving a retained vertex may use its given coordinates.
In particular a choice of softened axial pairs in the core
has no effect on tests in the constant high-skew bands. Any factor
on an incomplete patch retained as a fixed pin factor is at most
one for the original exclusions. For the regular $1+U_i$ use
the complete-patch convention.

\paragraph{Which observations are retained?}
Apply \eqref{eq:phys-joint} simultaneously to the current
success, if present, and the compatible earlier numerical
rejections. The candidate and the translation bin for a success
are fixed before this comparison. Incompatible rejections need
no observation. The determining regions are disjoint by the
separation of the annuli. The joint law of the required local
observations is dominated by the global calculation with a factor
$e^{o(1)}$ per test. Protect each observed region from its
observation time onward. A surviving mark meeting it cannot
be erased later, since erasure would require containing the
entire footprint. Read its presence at the specified time by
ignoring later births.

There is one restriction we must retain in using this domination.
For each test of level $i$, birth $k\ge i$ is absent among the
surviving physical indices centered within $C'R_{h(k)}^a$ of
its determining buffer, with $C'$ as in Section~\ref{sec:phys-test}.
At a larger birth $k'>k$ every surviving footprint lies at least
$C'R_{h(k')}^a/2$ from this buffer. Each forbidden index at $k$
has its whole footprint within $2C'R_{h(k)}^a$. These sets are
disjoint. Thus absence at $k$ is a restriction on the remote
data during the removal of larger births in
Section~\ref{sec:unblock}. At its own birth sum only over
allowed indices, removing the entire grade at once. This keeps
the observations valid without imposing a condition on any
discarded history when taking the subsequent trial mean.

\paragraph{A common exterior measure for the insertion.}
We explain why the normalization is the physical integral
$Z_0$ of the regular filling. Fix the winning candidate with skew
$\theta_0$. Run the auxiliary calculation on the ideal graph up to
time $h$ with this constant gauge. All axial tests are exact at
$\theta_0$, so this preserves $Z_0$. Use the same permanent wall
at the original physical cut in both calculations. A factor
$1+U_i$ straddling that cut has the same prescription, with the
same fixed exterior arguments, on both sides. Its range is at most
$C_1 R_{j-1}^p\ll r_j^p$ when $j>0$.

Use the fixed radius beyond the exchange windows as an auxiliary
cut. Its outer domain consists of named vertices continued from
the physical trace. Write $e$ for the terminal coordinates and
marks on that domain. Require the exterior portion of the clear
collar in $e$ and assign every interaction crossing the auxiliary
cut to the inner integral. Two observations justify this
factorization.
\begin{enumerate}
\item Each occupied certificate is connected, so none crosses
the clear collar. An exterior code has the same interpretation
on both graphs. This includes invalid codes, since any query
reaching a different part of the graph would already meet
the collar. For an unoccupied code the weight is one and its
subtraction is part of the constant activity.
\item The determining radii for earlier rejections and exceptional
terms, given the occupancy flags, are $O(R_{h-1}^a+R_{j-1}^p)$
with the physical summand omitted at $j=0$. Earlier protections
are far inside. Consequently the outer wall, exterior rejections
and exceptional factors have identical effects. All crossing
interactions are regular and use the same formulas on both sides.
\end{enumerate}
The exterior density times the reference measure on $e$ thus
gives one measure $\lambda(de)$, independent of the inner sector.
The naming by port paths cancels the permutation factorial in
this annulus, as in Lemma~\ref{lem:ge-pass}. Let $I_0(e)$ be the
ideal inner integral with no surviving inner marks. There is
no success test in $I_0(e)$. Positivity gives
\begin{equation}\label{eq:trace-integral}
                       \int I_0(e)\,\lambda(de)\le Z_0 .
\end{equation}

On the old graph apply Section~\ref{subsec:unblock-boundary} to the surviving
\emph{inner} physical indices on the full auxiliary graph, leaving
the exterior indices alone. Every region in which earlier variables
are integrated out lies strictly on the inner side of the clear band.
Indeed its enlarged footprint is occupied and cannot meet the
band. We may multiply by any nonnegative function of $e$, keeping
the clear collar and the numerical observations. The resulting
inequality between measures therefore holds for the unnormalized
inner integrals at $\lambda$-almost every $e$. This order avoids
any comparison of normalized conditional laws across the cut.
In a free box apply the same removal to all surviving physical
indices, without an exterior restriction.

\paragraph{The variational comparisons.}
After unblocking, take a sector of the auxiliary objects and pin
both endpoints of each remaining cap mark. For earlier physical
failures split the compatible observations between a survivor
and a failed numerical test. On the clear alternative use
the simultaneous records of Section~\ref{sec:witness}. Add to
these records the auxiliary rejections specified in
Section~\ref{subsec:aux-forest}. The chosen comparison for
each such rejection is the one at the prescribed local gauge
and its symmetric predictor, rounded to the available net.
Split by signs, floors and numerical failures exactly as in
Lemma~\ref{lem:cmp-aux}. Bound the nonregular factors before
normalization. To use the entropy formula, first restrict to a
bounded range of negative log weights, then exhaust by monotone
convergence. Each observation used below holds on every further
restriction of positive weight.

For a free box apply Proposition~\ref{prop:cal-pressure}
directly to this trial. For an insertion first apply
Proposition~\ref{prop:exchange} with $s\asymp h_j^p$ in the
clear numerical band, splitting also by the successful radii
at cost $O(\log^2 s)$. Earlier physical tests are within
$O(R_{j-1}^p)$ of the core when $j>0$, by the physical clear annulus.
An earlier auxiliary rejection being charged on the inner graph
has a trigger on the inner side of the enlarged numerical band,
since occupancy at each prefix of the remaining marks implies
occupancy at the final time. The entire test is within $O(R_{h-1}^a)$
of that trigger, which keeps it inside every inner exchange cut
by the proportional margin in the success condition. Outer
auxiliary rejections belong to the common exterior. Positions
are measured relative to the winning affine field and its
translation bin. The regular periodic chart for the exchange
uses this matrix and the constant gauge $\theta_0$, and the
current weak terms through auxiliary time $h$. Its log activity
is $h_p$ plus all shifts through that time. Each term affected
by the exchange is regular on the common annulus, with those
same parameters. The interior of the old graph may have a
different number of coordinates. In the first change of law
the two entire interiors are interchanged, which preserves
the sum of their dimensions and of the constant log activities.

On the trial side this gives a chart embedded in the common
affine torus $\Omega_*$ of Section~\ref{subsec:cal-timing}.
The interior state including its geometric pins is unchanged,
apart from the prescribed common translation. The exterior
marginal has mean within $O(s^{-10})$ of its affine value in
thermal coordinates by restricting the regular input with
sufficiently small exceptional probability and using its moment
bound. The comparison therefore has the required affine end.
The support after gluing obeys the geometric tolerance. The
interpolations in the exchange preserve contacts and cap
constraints on the common regular patch. Across that patch all
further physical exclusions and absence of extra particles follow
from the full chart geometry. On the old side one can have
weakened axial exclusions inside. This causes no change to the
geometric estimate, which uses the initial legal graph,
unchanged missing-star pins and the root tests along the passage
to the mean. The same volume bound applies to the affine closure
by extending the original realization in the clear collar as
in Sections~\ref{subsec:sk-freeze} and~\ref{sec:sk-localvolume}. One may use a legal
realization for the original graph there up to a surface
strictly inside the band before replacing the continuation.
The vacancy integral used for the empty annuli is supported
well inside that surface and is independent of the continuation.

Let $F_*$ include the homogeneous activity. The periodic
pressure estimate with no geometric exceptions gives
\[
     p_j|\Omega_*|-F_*
       \le C \xi m_j^p+o(m_j^p).
\]
Indeed by \eqref{eq:cal-selector} and the window choice the
bulk deficit is $O(a_j^2+e^{-c m_h^a})$ per vertex. The
periodic error in Proposition~\ref{prop:pp} is
$O_\nu(s^\nu)$, and the Gaussian anchoring costs $O(\log s)$.
Here the reference has constant parameters and no holes,
and the periods are large compared with all retained ranges.

Combining Proposition~\ref{prop:exchange} with this estimate
reduces the old to ideal log ratio, for each part at the
fixed pins and exterior, to the absolute comparison
$\mathcal J(\Pi)-p_j|\Omega_*|$ with an additional
\[
          C(\epsilon_p+\xi)m_j^p+o(m_j^p)
\]
and the extracted prices. If the ideal integral at the
specified exterior is zero, the positive-mass alternative
for any such old part is impossible by the exchange. The
remote Gaussian may be kept in the unpinned comparison, or
dropped in the upper bound when the geometric pins anchor
translation. When only additional pins occur, keep its
mean cost to apply Lemma~\ref{lem:ha-pins}, as in
Lemma~\ref{lem:hom-torus}. In this case work on the full
material torus. Indeed a missing-star-free interior in the
framed graph must be the regular extension by
Lemma~\ref{lem:ge-chart}, continued from the trace.

\paragraph{Accounting for failures and missing stars.}
We give the accounting for the two absolute comparisons together.
In both use Proposition~\ref{prop:cal-pressure}. All costs below
are assigned before the integration over the additional pins.

Allocate fixed fractions of $E+\mathcal D$ to the following uses.
\begin{enumerate}
\item A regular auxiliary failure uses
\eqref{eq:cal-auxwitness} and Section~\ref{sec:witness}.
With the explicit floor each retained auxiliary rejection
supplies at least $c\min(\rho_a,\epsilon_a)m_l^a$,
up to a summable inverse power of the test size per record
and the single allowance $C(1+\Xi)$ in the joint estimate.
All gauge mask losses are charged by
\eqref{eq:aux-wallpay}. The additional pins use the
separate radial reserve of Proposition~\ref{prop:cal-pressure}.
The bounds \eqref{eq:cal-markcost}, \eqref{eq:aux-E}
and the tag prices leave at least
$1.1 d_a\mathcal M_a+cL|J|$, for a small enough
$\lambda_a$. Indeed $.70(1.1)<.86$ for ordinary tags and
$2(1.1)d_a m_{h(i)}^a<.8d_p m_i^p$ for replacements.
Also $m_0^a=o(L^3)$. The sums of the constants and of
the small corrections per edge are absorbed by $L$.
\item By \eqref{eq:phys-incompatible} an incompatible
earlier physical failure pays $c\xi m_i^p$.
A compatible earlier physical failure on a clear band
pays $c\epsilon_p m_i^p$ by \eqref{eq:phys-local} and
Section~\ref{sec:witness}, before the calibration errors.
In applying these two estimates use the frozen version of
the median argument. In the first, where the original
clipped gauge is unaltered, count the deficits at its
assigned values. Indeed a deficit below $a_i^2$ there
puts the assigned skew in the earlier window by
\eqref{eq:cal-selector}. The clipping set itself is
controlled by \eqref{eq:cal-large}. The clipped discrepancies
are bounded in total by $C(1+E+\Xi)$ by
\eqref{eq:sk-frozenclip}.

On a compatible band with an auxiliary survivor reserve
$.05d_a m_{h(i)}^a\ge .05 d_a\zeta m_i^p$ out of
the excess auxiliary mass. The local mass conclusion of
Section~\ref{subsec:aux-forest} applies inside the
prescribed constant buffer with no protection before the
observation. Distinct bands use disjoint portions of the
mass. The explicit physical floor costs $\rho_p m_i^p$.
\item In these allocations one has
\[
 \Xi\le C\xi\left(
    {\bf1}_{\rm fr} m_j^p+
       \sum_{\text{compatible earlier tests}}m_i^p\right).
\]
The earlier cost uses only bands where a substitution was
made. Thus it can be paid by the clear failures and the
survivors themselves by taking $\xi$ sufficiently small
relative to $\epsilon_p$ and $d_a\zeta$. Terms
$C(1+\Xi)$ from using \eqref{eq:sk-frozenclip} and
\eqref{eq:cal-auxwitness} are covered by this same choice,
allowing $O(1)$ once. The observation indices have been
paid simultaneously. Indeed within each family all bands
are disjoint with their buffers. For the two families
one may keep the costlier separated family of margin
witnesses and increase the fixed exponent $P_0$ in both,
as in Section~\ref{sec:witness}. If an outer gate has
exponent $\rho_a$ the available coefficient is reduced
by the fixed overlap factor.
\end{enumerate}
Consequently one may retain $3d_p\lambda_p m_i^p$
per earlier physical rejection if $\lambda_p$ is small
enough. Fixed costs, including the two sign choices and
the alternative between a survivor and a clear failure,
and the $o(1)$ errors per observed physical band, are
absorbed in this allowance.

\paragraph{Summing over the two sets of positions.}
At fixed geometric pins and physical branches, apply
Lemma~\ref{lem:ha-pins} and Proposition~\ref{prop:aux-entropy}
to sum the auxiliary sectors. The terms in \eqref{eq:aux-wallpay}
depending on a trial mean are paid while that bound is still
available, before the supremum, using its left side
which is independent of the sector. In an insertion apply
this count only to the old inner graph inside the clear band.
There is no wall to count at this cut. Every remaining
obstruction being summed lies at least a fixed fraction of
$s$ from this cut. The shorter auxiliary determining sets fit
inside this margin. Its contributions to the comparison are
bounded by
\[
                  CD+Cs^3 e^{-c m_h^a}+O(1)+o(m_j^p)
\]
after the above allowances. Here and below a logarithmic
term in the framed scale may be included in $o(m_j^p)$.
In a free box the volume term is $C|\Omega|e^{-c m_h^a}$.
The number of sites is bounded by packing in the initial
realization in both cases. For the insertion these estimates bound the old inner
integrals by multiples of $I_0(e)$, uniformly in $e$ outside
null sets. Integrate with respect to $\lambda$ and use
\eqref{eq:trace-integral}. This costs a single $Z_0$ for
each set of fixed test parameters, independently of the
number of exterior occupations.

The remaining gains are at least $c t\delta^2 D+
c p_j V_\varnothing$ from \eqref{eq:cal-pressure},
the physical tag prices of \eqref{eq:cmp-physprice}, and
the physical rejection gains. The terms $CD$ are absorbed.
Use \eqref{eq:vacuumcount} for the recorded empty annuli,
and \eqref{eq:entropy-locfr} or \eqref{eq:entropy-locbox}
for the multiscale error $C W_{\rm loc}$. In the free
box this leaves the extra terms
$C|\Omega|(R_j^p)^{-3+\nu}$ and the boundary allowance.

Since $.86>.70$, choosing $d_p$ small compared with the
deficiency coefficient leaves $d_p\mathcal M$ with room
for the $o(1)\mathcal M$ errors. Apply
Proposition~\ref{prop:entropy}. In an insertion the
summation over the net, translation bins and layers costs
$o(m_j^p)$ and the total ratio is at most
\[
       \exp\{(-.95d_p+C(\epsilon_p+\xi)+o(1))m_j^p\}.
\]
Take $C(\epsilon_p+\xi)<.02d_p$. This proves the single
insertion bound. The free estimate gives \eqref{eq:cmp-free}
after division by volume and passage to the limit at fixed $j$.
The construction of Section~\ref{sec:step} now gives the
physical input for level $j+1$, proving the proposition.
\end{proof}

\paragraph{Uniform choice of parameters.}
All leading comparison constants above can be chosen before the
exponents $\lambda_a,\lambda_p$ and the ratio $B$. For clarity,
fix the relative widths, the basic geometric factors $K,C_1,C_2$
and the needed buffer and reach constants first. The reach
ratio between $R_i^p$ and $R_{h(i)}^a$ is fixed by $C_*$ and
the geometric factors, independently of $\zeta$ and $B$.
Choose the two positive prices $d_a,d_p$ sufficiently small,
then $\rho_a,\rho_p$ for \eqref{eq:Abound} and the derivative
bounds, then $\zeta$, then $\epsilon_a,\epsilon_p$, and finally
$\xi$. Use the allowances in the two proofs to fix smaller
positive $\lambda_a,\lambda_p$. Take $\tau$ strictly between one
and $1+\min(\lambda_a,\lambda_p)$, and then $B$ sufficiently
large for all the geometric separations. These include the
fixed enlargements of forbidden physical indices in the coupling.
Choose the fixed initial powers and the small comparison
exponents as in \eqref{eq:clockpowers}.

\section{From a periodic chart to the continuum gas}\label{sec:endgame}

We return to the event $\mathcal E_\ell$ of Lemma~\ref{lem:phase}.
In this section $t$ is fixed and sufficiently large. We will
choose the periods and show that the event has subextensive
logarithmic cost for the original periodic gas.

\subsection{A sector with full pressure}\label{subsec:endgame-torus}

Choose a maximizer of the physical pressure at level $j$
and write $A_j$ for its physical matrix. Along a subsequence
$A_j\to A$ in the angular and symmetric windows obtained above.
Use the shorthand $A'=A_j$. On
$\mathbb T_\ell=\mathbb R^3/A'\ell\Lambda$ put
$n_\ell=\ell^3$, $V_\ell=2\det(A')n_\ell$.
Write $Z_\ell^{\rm per}$ for the ordinary grand partition
function and $Z_\ell^{\rm fr}$ for that in a free fundamental
parallelepiped. Periodic hard exclusion implies free admissibility,
so $Z_\ell^{\rm per}\le Z_\ell^{\rm fr}$.

After $j$ physical steps require the entire graph to admit
a port-preserving identification with $\Lambda/\ell\Lambda$,
with no physical tags and with every material period
$v\in\ell\Lambda$ lifting to $A'v$. Choose a uniform origin at
this stage and carry its label through the auxiliary steps.
On this graph perform the exact auxiliary integration at
the selected uniform skew through time $h(j)$. At this skew
the axial weights are the true hard exclusions. Restrict further
to the full regular choice without any surviving marks.
Denote this last unnormalized mass by $Z_{\ell,j}^{\rm h}$.
The marked steps lift uniquely to short
physical vectors. Around each elementary triangle or square the sum
is a torus period of bounded length, hence zero for large $\ell$.
These relations reduce all paths to words in commuting primitive steps.
Subtracting the affine steps kills the remaining periods, so
\begin{equation}\label{eq:endgame-phase}
 X_v=\theta+A'v+t^{-1}u_v\pmod{A'\ell\Lambda},
 \qquad \theta\in\mathbb T_\ell,\qquad \sum_v u_v=0.
\end{equation}
Conversely the periodic lift of any registered array gives this
graph. Along primitive paths the error from the identity on
a difference $v-w$ is at most $C\delta|v-w|$. This proves
injectivity on the lift and excludes all pairs except the root
and axial pairs by Section~\ref{sec:setup}. All ports are filled.
On the final event the cap bounds and the transverse lower bound
ensure the axial constraints. The root constraints remain in force.
Changing the origin by $w$ shifts the indices of $u$ and adds
$A'w$ to $\theta$. Thus $\theta\bmod A'\Lambda$ is intrinsic.

The Jacobian in Euclidean measure on the zero-sum subspace is
$n_\ell^{3/2}t^{-3(n_\ell-1)}$, since each translation
coordinate has scale $\sqrt{n_\ell}$. Once the origin is fixed the
ports determine all labels. Divide by $n_\ell$ for the possible
origins and integrate $\theta$. With $t^{-3}$ per site
already in the initial physical log activity $t-3\log t$ the remaining factor is
$V_\ell\sqrt{n_\ell}t^{3}$, of logarithm $o(V_\ell)$.

No trigger remains in any earlier prefix. All exceptional
and rejection factors disappear. The energy for the remaining
zero-average field is the homogeneous centered one at the
corresponding stages. The tilt enforcing the mean is zero by
material translation invariance. For each fixed $j$ the regular
terms are the same local terms as in the large boxes once $\ell$
is sufficiently large. A tag may wind around a torus, but a tag
erased inside a frame must be wholly inside its lifted chamber
since its certificate is connected. This also applies to an
invalid code with a positive tag weight.
Thus, in the notation of Section~\ref{subsec:hom-registered},
\[
 Z_{\ell,j}^{\rm h}=
 V_\ell\sqrt{n_\ell}\,t^3
 \exp\{n_\ell(h_p+h_{a,h(j)})+F_{\ell,h(j)}\}.
\]
Corollary~\ref{cor:reg} gives
\[
 \lim_{\ell\to\infty}V_\ell^{-1}\log Z_{\ell,j}^{\rm h}
           = p_j+O(e^{-c m^a_{h(j)}}).
\]
Here the periods $\ell\Lambda$ may equally be used in computing
the homogeneous pressure. The local comparison with fixed-size
boxes is independent of the bounded shape of the period cell.
Choose $\ell=\ell(j)\uparrow\infty$ sufficiently large that
both this estimate and the free upper bound in
\eqref{eq:cmp-free} hold up to $1/(j+1)$.
Together they imply, writing $Z_\ell^{\rm h}=Z_{\ell,j}^{\rm h}$,
\begin{equation}\label{eq:endgame-match}
 0\le\log(Z_\ell^{\rm per}/Z_\ell^{\rm h})=o(V_\ell).
\end{equation}

\subsection{Displacements and the cost of undoing the replacements}
\label{subsec:endgame-undo}

In this sector, with a uniform choice of origin, $\theta$ is uniform
and independent of $u$. The law of $u$ is invariant under lattice
shifts, hence $\mathbb E u_v=0$. By Proposition~\ref{prop:contactuniform}
the covariance is bounded by $C(B^*B)^{-1}$ on zero-sum fields.
Here $B$ is the face increment operator. Put $a_i=Te_i$ for
$1\le i\le3$ and $a_0=0$. The six roots up to sign are
$a_i-a_j$, $i>j$. At frequency $2\pi k/\ell$ in primitive
coordinates put $k_0=0$ and $w_i=e^{2\pi\mathrm{i}k_i/\ell}$.
The symbol of $B^*B$ is
\[
 \sum_{i>j}|w_i-w_j|^2(a_i-a_j)(a_i-a_j)^{\mathsf T}.
\]
Let $d$ be the diameter of the four $w_i$. Join a farthest pair
and join each remaining point to the farther endpoint. The
three selected lengths are at least $d/2$. The corresponding
roots form a basis since these edges form a tree on the vertices
of a tetrahedron. There are only finitely many trees, so the
symbol dominates $c d^2 I$. Taking $|k_i|\le\ell/2$ gives
$d\ge c|k|/\ell$. Thus
\begin{equation}\label{eq:endgame-bl}
 \sup_v\mathbb E|u_v|^2
 \le C\ell^{-3}\sum_{0<|k|\le C\ell}\frac{\ell^2}{|k|^2}\le C.
\end{equation}
Here the sum of $|k|^{-2}$ is $O(\ell)$ in three dimensions.

Use the positive joint law of Section~\ref{sec:step}. Given a carrier
$H$ immediately after replacement, the new tags are drawn independently
of its past. Hence conditioning also on these tags and all later data
leaves the reverse law of the accepted insertions unchanged. It is
the law with weights $A(I)$ from \eqref{eq:slotgas}. The occupation bound \eqref{eq:slot-probability} gives
probability at most $2e^{-(b-C_3\rho)m_i}$ per slot at every level actually performed.
There are at most $C V_\ell$ slots at every stage. The
subsequent restriction only uses the current positions, current
marks and fresh randomness. In particular the replacement
bound holds on undoing all the auxiliary steps first and
then the physical steps. A step changes at most $C(Kr_i)^3$
particles per accepted packet, by hard separation for a
physical step and the fixed number of labels for an auxiliary
step. 

The zero-sum convention does not move any retained particle.
Apply the quotient argument of Section~\ref{subsec:hom-registered}
with thermal period lattice $t A'\ell\Lambda$. Lift using a retained
site and replace only the erased coordinates. If the resulting
array is $\widehat u$, put
\[
       u'=\widehat u-\overline{\widehat u},\qquad
       \theta'=\theta+t^{-1}\overline{\widehat u}
                          \pmod{A'\ell\Lambda}.
\]
Then $\theta'+u'_v/t=\theta+\widehat u_v/t$ on the torus.
This convention works in both directions.

Let $\xi^{\rm h}$ and $\xi$ be the final and original
counting measures on the torus. We use $\|\eta\|_{\rm TV}=|\eta|(\mathbb T_\ell)$, so a
move costs two. The triangle inequality gives
\begin{equation}\label{eq:endgame-edit}
 \frac{1}{n_\ell}\mathbb E
   \left[\|\xi-\xi^{\rm h}\|_{\rm TV}\mid
                \text{terminal chart and positions}\right]
 \le C\sum_{\#\in\{a,p\}}\sum_{i\ge0}
              (K r_i^{\#})^3 e^{-c m_i^{\#}}
 \le e^{-c' L^{5/2}}.
\end{equation}
All intermediate configurations in this coupling are legal packings. The upper models used for other skew parameters in
the pressure estimate do not enter the coupling.

\subsection{A phase event in the original gas}\label{subsec:endgame-gibbs}

Normalize the joint law by $Z_\ell^{\rm per}$. Along the sequence
just chosen take $A_\ell=A_j$ in Lemma~\ref{lem:phase}.
Intersect the terminal sector of unnormalized mass $Z_\ell^{\rm h}$
with the event $\operatorname{dist}(\theta,A_\ell\Lambda)
\le t^{-1}$ and call the intersection $B_\ell$.
By uniformity of the translation this restriction
has conditional probability at least $c t^{-3}$. It leaves the
law of $u$ unchanged. Thus
\[
     \Pr(B_\ell)\ge c t^{-3}Z_\ell^{\rm h}/Z_\ell^{\rm per}.
\]
On $B_\ell$ the following nonnegative variable bounds both the excess particle
count $H_{\ell,0}(\xi)-1$ and each deficit $1-H_{\ell,d}(\xi)$
of the original configuration.
\[
  W=\frac{\|\xi-\xi^{\rm h}\|_{\rm TV}}{n_\ell}
    +\sum_{d=1}^3\big(1-H_{\ell,d}(\xi^{\rm h})\big).
\]
Indeed the terminal chart has exactly $n_\ell$ particles and
each cosine has absolute value at most one. In
\eqref{eq:endgame-phase} the affine term contributes a multiple
of $2\pi$ to the phase. Using $1-\cos x\le x^2/2$,
\eqref{eq:endgame-bl} and \eqref{eq:endgame-edit} we obtain
\[
    \mathbb E[W\mid B_\ell]\le C t^{-2}+e^{-c L^{5/2}}.
\]
Take $\varepsilon$ twice this bound. Markov's inequality gives
\[
 P_\ell(\mathcal E_\ell(\varepsilon))\ \ge\
 \Pr(B_\ell,\ W\le\varepsilon)
 \ \ge\ \tfrac12 c t^{-3} Z_\ell^{\rm h}/Z_\ell^{\rm per}.
\]
Here we used only the original marginal of the joint law.
Equation~\eqref{eq:endgame-match} now proves \eqref{eq:phaseexpense}.
Since $L^{5/2}=(\log t)^{5/8}$, Lemma~\ref{lem:phase} proves
Theorem~\ref{thm:main} after adjusting the constants.
\hfill$\square$

\end{document}